\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\frenchsetup{StandardLayout=true,AutoSpaceFootnotes=false}
\usepackage[leqno]{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Évariste Galois, Œuvres mathématiques (1897) and Manuscrits (1908). Original text with an AI translation into English},
pdfsubject={Mathematical works of Évariste Galois, with an introduction by Émile Picard, and his manuscripts, published by Jules Tannery, in French with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Évariste Galois},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Galois-1897-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Here}{fr}
\newcommand{\Other}{en}
\newcommand{\HereName}{French}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{fr,en}
\csdef{L@fr@code}{FR}\csdef{L@en@code}{EN}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}\setcounter{Division}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Évariste Galois}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Évariste Galois}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-17mm\relax}\@for\LC:=\Languages\do{\addtolength{\TitleCol}{-\PageCol}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Print\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\DeclareMathSymbol{A}{\mathalpha}{operators}{`A}\DeclareMathSymbol{B}{\mathalpha}{operators}{`B}\DeclareMathSymbol{C}{\mathalpha}{operators}{`C}
\DeclareMathSymbol{D}{\mathalpha}{operators}{`D}\DeclareMathSymbol{E}{\mathalpha}{operators}{`E}\DeclareMathSymbol{F}{\mathalpha}{operators}{`F}
\DeclareMathSymbol{G}{\mathalpha}{operators}{`G}\DeclareMathSymbol{H}{\mathalpha}{operators}{`H}\DeclareMathSymbol{I}{\mathalpha}{operators}{`I}
\DeclareMathSymbol{J}{\mathalpha}{operators}{`J}\DeclareMathSymbol{K}{\mathalpha}{operators}{`K}\DeclareMathSymbol{L}{\mathalpha}{operators}{`L}
\DeclareMathSymbol{M}{\mathalpha}{operators}{`M}\DeclareMathSymbol{N}{\mathalpha}{operators}{`N}\DeclareMathSymbol{O}{\mathalpha}{operators}{`O}
\DeclareMathSymbol{P}{\mathalpha}{operators}{`P}\DeclareMathSymbol{Q}{\mathalpha}{operators}{`Q}\DeclareMathSymbol{R}{\mathalpha}{operators}{`R}
\DeclareMathSymbol{S}{\mathalpha}{operators}{`S}\DeclareMathSymbol{T}{\mathalpha}{operators}{`T}\DeclareMathSymbol{U}{\mathalpha}{operators}{`U}
\DeclareMathSymbol{V}{\mathalpha}{operators}{`V}\DeclareMathSymbol{W}{\mathalpha}{operators}{`W}\DeclareMathSymbol{X}{\mathalpha}{operators}{`X}
\DeclareMathSymbol{Y}{\mathalpha}{operators}{`Y}\DeclareMathSymbol{Z}{\mathalpha}{operators}{`Z}
\makeatletter
\newdimen\KBar \KBar=3.1em
\newcommand{\KStep}[1]{\mathord{\raise.25em\hbox{\rlap{\raise.28em\hbox to\KBar{\hss$1$\hss}}\rlap{\vrule height.2pt depth.2pt width\KBar}\lower1.26em\hbox{$\mkern2mu#1$}}}}
\newcommand{\KLast}[2]{\mathord{\raise.25em\hbox{\rlap{\raise.28em\hbox to\KBar{\hss$1$\hss}}\rlap{\vrule height.2pt depth.2pt width\KBar}\rlap{\lower1.08em\hbox to\KBar{\hss$#1$\hss}}\hskip\KBar\lower.25em\hbox{$\,#2$}}}}
\newcommand{\KDots}[1]{\raise-.62em\hbox{$\ddots\mkern1mu#1$}}
\newcommand{\Kp}[2]{\KStep{\K@p#1,\@nil{#2}}}
\def\K@p#1,#2\@nil#3{#1+\ifx\@nil#2\@nil\KDots{#3}\else\KStep{\K@p#2\@nil{#3}}\fi}
\newcommand{\Kf}[3]{\KStep{\K@f#1,\@nil{#2}{#3}}}
\def\K@f#1,#2\@nil#3#4{#1+\ifx\@nil#2\@nil\KLast{#3}{#4}\else\KStep{\K@f#2\@nil{#3}{#4}}\fi}
\allowdisplaybreaks
\AtBeginDocument{\predisplaypenalty=1000\binoppenalty=10000\relpenalty=2500}
\AtBeginDocument{\lineskiplimit=.6pt\lineskip=2.5pt}
\AtBeginDocument{\abovedisplayskip=8pt plus 3pt minus 4pt\belowdisplayskip=8pt plus 3pt minus 4pt\abovedisplayshortskip=3pt plus 3pt\belowdisplayshortskip=6pt plus 3pt minus 2pt}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newif\ifAfterWorkHead
\newcommand{\PaperStart}[3]{
 \par\global\AfterWorkHeadfalse
 \ifnum#1<3 \clearpage\else\ifnum#1=12 \clearpage\setcounter{footnote}{0}\else\ifnum#1=11 \addvspace{26pt plus 3pt minus 3pt}\Needspace{.6\textheight}\else\ifnum#1=36 \clearpage\else
 \ifnum#1>17 \addvspace{34pt plus 4pt minus 4pt}\Needspace{12\baselineskip}\else\addvspace{26pt plus 3pt minus 3pt}\Needspace{15\baselineskip}\fi\fi\fi\fi\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{#2}{#3}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ifnum#1>16\ifnum#1<36 \vskip 8pt\nobreak\fi\fi\ignorespaces}
\newcommand{\WorkHead}[4]{\clearpage#1\vspace*{9pt}\begingroup\centering\color{Ink}{\Large\MakeUppercase{#2}\par}\vskip 4pt{\small\MakeUppercase{#3}\par}\vskip 6pt{\LARGE\MakeUppercase{#4}\par}\vskip 10pt{\color{Hairline}\rule{.72\linewidth}{.5pt}\par}\endgroup\global\AfterWorkHeadtrue}
\newcommand{\Division}[2]{\ifAfterWorkHead\global\AfterWorkHeadfalse\vskip 14pt\else\par\addvspace{44pt plus 4pt minus 6pt}\Needspace{20\baselineskip}\vspace*{6pt}\fi#2\stepcounter{Division}%
 \begingroup\centering\color{Ink}\AtKey{\Here-div-\arabic{Division}}\bookmark[dest=Galois-1897-\Here-div-\arabic{Division},level=1]{\@nameuse{D@\Here @\arabic{Division}}}{\Large #1\par}\endgroup\nobreak\vskip 16pt\nobreak}
\newcounter{Division}
\newcommand{\DivisionName}[3]{\@namedef{D@#1@#2}{#3}}
\newcommand{\PTitle}[3]{\par\nobreak\vskip 15pt\begingroup\centering\interlinepenalty=10000\color{Ink}{\fontsize{15.5}{19.5}\selectfont #1\if\relax\detokenize{#2}\relax\else\Fn{#2}\fi\par}\if\relax\detokenize{#3}\relax\else\nobreak\vskip 5pt{#3\par}\fi\endgroup\nobreak\vskip 11pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{15pt plus 3pt}\Needspace{5\baselineskip}{\centering\interlinepenalty=10000\normalfont\large\color{Ink}#1\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\Ord}[1]{#1\textsuperscript{o}\nobreak}
\newcommand{\ItEmph}[1]{{\itshape #1}}   
\newcommand{\Dated}[1]{\par\addvspace{8pt}\noindent\hspace*{1.35em}#1\par}
\newcommand{\Signed}[1]{\par\nobreak\addvspace{8pt}\noindent\hspace*{\fill}\begin{tabular}{@{}c@{}}#1\end{tabular}\hspace*{9mm}\par}
\newcommand{\Orn}{\par\nobreak\addvspace{15pt}{\centering\color{Ochre}\rule{34mm}{.5pt}\par}\addvspace{4pt}}
\newcommand{\Fine}[1]{\par\addvspace{18pt}{\centering\color{Ink}#1\par}}
\newcommand{\Dotted}{\par\nobreak\vskip 8pt\noindent\leaders\hbox to .7em{\hss.\hss}\hfill\kern0pt\par}
\newcommand{\RowDots}[1]{\makebox[#1][l]{\leaders\hbox to .55em{\hss.\hss}\hfill\kern0pt}}   
\AtBeginDocument{\providecommand{\up}[1]{\textsuperscript{#1}}}
\def\@makefnmark{\hbox{\kern.06em\@textsuperscript{\normalfont\sffamily\color{Sea}(\@thefnmark)}}}
\long\def\@makefntext#1{\parindent1em\noindent\hspace*{1em}\@makefnmark\enspace#1}
\newcommand{\Fn}[1]{\footnote{#1}}\newcommand{\Fm}{\footnotemark{}}\newcommand{\Ft}[1]{\par\footnotetext{#1}}
\newcommand{\RefP}[2]{\Go{\Here-f-G-#1}{#2}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\HalfTitle}[3]{\par\vskip 16pt{\centering\color{Ink}{\Large #1\par}\vskip 4pt{\small #2\par}\vskip 6pt{\LARGE #3\par}}}
\newcommand{\PrinterLine}[3]{\par\vskip 14pt{\centering\footnotesize\color{Ink}{\color{Hairline}\rule{30mm}{.5pt}\par}\vskip 4pt #2\par\if\relax\detokenize{#1}\relax\else\makebox[0pt][r]{\scriptsize #1\hspace{16mm}}\fi #3\par\vskip 1pt{\color{Hairline}\rule{30mm}{.5pt}\par}}}
\newcommand{\Portrait}[3]{\par\vskip 20pt{\centering\begin{minipage}{104mm}\includegraphics[width=\linewidth]{portrait.jpg}\par\vskip 2pt{\scriptsize\color{Ink}#1\hfill#2\par}\vskip 10pt{\centering\color{Ink}#3\par}\end{minipage}\par}\clearpage}
\newcommand{\TitlePage}[9]{\vspace*{12mm}\begingroup\centering\color{Ink}{\fontsize{24}{29}\selectfont #1\par}\vskip 12pt{\large #2\par}\vskip 14pt{\fontsize{29}{35}\selectfont #3\par}\vskip 28pt{\small #4\par}\vskip 24pt{\large #5\par}\vskip 6pt{\small #6\par}\vskip 6pt{\Large #7\par}\vskip 52pt{\large #8\par}\vskip 14pt{\large #9\par}\endgroup\clearpage}
\newcommand{\TocHead}[2]{\par\vskip 16pt{\centering\LARGE\color{Ink}#1\par}\vskip 12pt\noindent\hfill{\footnotesize #2}\par\vskip 2pt}
\newcommand{\TocLine}[3]{\par{\noindent\hangindent=1.6em\hangafter=1\rightskip=3em plus 1fil\parfillskip=-\rightskip\relax #1\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[#2][r]{#3}\par}\vskip 2pt}
\newcommand{\TocEntry}[4]{\TocLine{\Go{\Here-#1}{#3}}{2.4em}{\Go{\Here-f-G-#2}{#4}}}
\newcommand{\TocDivision}[2]{\par\vskip 10pt{\centering\color{Ink}\Go{\Here-div-#1}{#2}\par}\vskip 5pt}
\newcommand{\TocPlate}[2]{\par\vskip 8pt\TocLine{#1}{7em}{#2}}
\newcommand{\URow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\footnotesize\color{Ink}\strut#2\par}%
\parbox[t]{\dimexpr\TitleCol-5mm\relax}{\raggedright\Go{fr-#1}{\strut#3}\par\vskip 1pt\Go{en-#1}{\itshape\strut#4}}%
\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\sffamily\small\Go{\LC-#1}{\PageFor{\LC-#1}}}}}\par\vfil\Rule}
\newcommand{\DRow}[3]{\par\vfil\noindent\hbox to\linewidth{{\sffamily\small\bfseries\color{Ochre}\Go{fr-div-#1}{\textcolor{Ochre}{#2}}\enspace/\enspace\Go{en-div-#1}{\textcolor{Ochre}{#3}}}\hfil}\par\vfil\Rule}
\newcommand{\KSym}[3]{\par\addvspace{4pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{fr-f-G-#1}{French}\quad\Go{en-f-G-#1}{English}}\par\smallskip #3\par\vskip 3.5pt\Rule\end{minipage}\par}
\ExplSyntaxOn\cs_new_protected:Npn\MisEnd#1{\tl_if_in:nnT{#1}{\dfrac}{\par\vskip3.2pt\relax}}\ExplSyntaxOff 
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.6pt\small\AtKey{sic-#1}\parbox[t]{.075\linewidth}{\sffamily\Go{fr-f-G-#2}{p.~#2}}\parbox[t]{.29\linewidth}{\raggedright\strut #3\strut\MisEnd{#3}}\hspace{.01\linewidth}\parbox[t]{.31\linewidth}{\raggedright\strut #4\strut\MisEnd{#4}}\hfill\parbox[t]{.30\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.6pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisM}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.6pt\small\AtKey{sic-#1}\parbox[t]{.075\linewidth}{\sffamily\Go{fr-f-M-#2}{p.~#2}}\parbox[t]{.29\linewidth}{\raggedright\strut #3\strut\MisEnd{#3}}\hspace{.01\linewidth}\parbox[t]{.31\linewidth}{\raggedright\strut #4\strut\MisEnd{#4}}\hfill\parbox[t]{.30\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.6pt\end{minipage}\par\nointerlineskip\Rule}
\DeclareTextCommand{\GrPhi}{PU}{\83\306}
\newcommand{\RefM}[2]{\Go{\Here-f-M-#1}{#2}}
\newcommand{\MMark}[3]{\par\noindent#1{\large\color{Ink}#2}\if\relax\detokenize{#3}\relax\else\Fn{#3}\fi\par\nobreak\vskip 2pt\nobreak}
\newcommand{\MHead}[1]{\par\addvspace{14pt plus 3pt}\Needspace{5\baselineskip}{\centering\interlinepenalty=10000\normalfont\large\color{Ink}#1\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\MCenter}[1]{\par\addvspace{9pt plus 2pt}\Needspace{4\baselineskip}{\centering#1\par}\nobreak\vskip 5pt\nobreak}
\newcommand{\MRight}[1]{\par\nobreak\vskip 3pt{\raggedleft#1\hspace*{9mm}\par}\vskip 2pt}
\newcommand{\MLine}[3][.36\linewidth]{\par{\raggedright\hangindent=6.6em\hangafter=1\noindent\hspace*{4em}\if\relax\detokenize{#3}\relax#2\else\makebox[#1][l]{#2}#3\fi\par}}
\newenvironment{MQuote}{\par\addvspace{6pt plus 2pt}\begingroup\small\leftskip=1.6em\rightskip=.6em\relax}{\par\endgroup\addvspace{6pt plus 2pt}}
\newcounter{MDot}
\newcommand{\MDots}[1]{\setcounter{MDot}{0}\@whilenum\value{MDot}<#1\do{.\kern.12em\stepcounter{MDot}}}
\newcommand{\MTitlePage}[7]{\clearpage\vspace*{18mm}\begingroup\centering\color{Ink}{\fontsize{24}{29}\selectfont #1\par}\vskip 14pt{\small #2\par}\vskip 14pt{\fontsize{29}{35}\selectfont #3\par}\vskip 32pt{\small #4\par}\vskip 14pt{\Large #5\par}\vskip 92pt{\large #6\par}\vskip 14pt{\large #7\par}\endgroup}
\newcommand{\TocTitle}[1]{\par\vskip 10pt{\centering\color{Ink}#1\par}\vskip 5pt}
\newcommand{\TocEntryM}[4]{\TocLine{\Go{\Here-#1}{#3}}{2.4em}{\Go{\Here-f-M-#2}{#4}}}
\newcommand{\BRow}[3]{\par\vfil\noindent\hbox to\linewidth{{\large\color{Ink}\Go{fr-#1}{\textcolor{Ink}{#2}}\enspace/\enspace\Go{en-#1}{\textcolor{Ink}{\itshape #3}}}\hfil}\par\vfil\Rule}
\newcommand{\KSymM}[3]{\par\addvspace{4pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small 1908, p.~#1\quad\Go{fr-f-M-#1}{French}\quad\Go{en-f-M-#1}{English}}\par\smallskip #3\par\vskip 3.5pt\Rule\end{minipage}\par}
\makeatother

\UnitName{fr}{1}{Titre et portrait}
\UnitName{fr}{2}{Introduction}
\UnitName{fr}{3}{Fractions continues périodiques}
\UnitName{fr}{4}{Points d'Analyse}
\UnitName{fr}{5}{Résolution algébrique des équations}
\UnitName{fr}{6}{Équations numériques}
\UnitName{fr}{7}{Théorie des nombres}
\UnitName{fr}{8}{Lettre à Auguste Chevalier}
\UnitName{fr}{9}{Mémoire sur la résolubilité par radicaux}
\UnitName{fr}{10}{Équations primitives}
\UnitName{fr}{11}{Table des matières (1897)}
\UnitName{fr}{12}{Manuscrits, 1908: titre}
\UnitName{fr}{13}{Manuscrits: introduction}
\UnitName{fr}{14}{Manuscrits: la Lettre à Chevalier}
\UnitName{fr}{15}{Manuscrits: le Mémoire}
\UnitName{fr}{16}{Manuscrits: les équations primitives}
\UnitName{fr}{17}{Manuscrits: les pièces A à G}
\UnitName{fr}{18}{A. Discours préliminaire}
\UnitName{fr}{19}{B. Pages de titre et table}
\UnitName{fr}{20}{C. Préface}
\UnitName{fr}{21}{D. Progrès de l’analyse pure}
\UnitName{fr}{22}{E. Il serait en dehors de la gravité}
\UnitName{fr}{23}{F. Ici comme dans toutes les sciences}
\UnitName{fr}{24}{G. Sciences, hiérarchie, écoles}
\UnitName{fr}{25}{Écrits mathématiques: description}
\UnitName{fr}{26}{H. Permutations}
\UnitName{fr}{27}{I. On appelle groupe}
\UnitName{fr}{28}{J. Équations}
\UnitName{fr}{29}{K. Soit donc $\varphi(H)$}
\UnitName{fr}{30}{L. Étant donnée une équation}
\UnitName{fr}{31}{M. Note}
\UnitName{fr}{32}{N. Addition au Mémoire}
\UnitName{fr}{33}{O. Division des fonctions elliptiques}
\UnitName{fr}{34}{P. Équations linéaires}
\UnitName{fr}{35}{Q. Surfaces du second degré}
\UnitName{fr}{36}{Table des matières (1908)}
\UnitName{en}{1}{Title and portrait}
\UnitName{en}{2}{Introduction}
\UnitName{en}{3}{Periodic continued fractions}
\UnitName{en}{4}{Points in analysis}
\UnitName{en}{5}{Algebraic solution of equations}
\UnitName{en}{6}{Numerical equations}
\UnitName{en}{7}{Theory of numbers}
\UnitName{en}{8}{Letter to Auguste Chevalier}
\UnitName{en}{9}{Memoir on solvability by radicals}
\UnitName{en}{10}{Primitive equations}
\UnitName{en}{11}{Table of contents (1897)}
\UnitName{en}{12}{Manuscripts, 1908: title}
\UnitName{en}{13}{Manuscripts: introduction}
\UnitName{en}{14}{Manuscripts: the letter to Chevalier}
\UnitName{en}{15}{Manuscripts: the memoir}
\UnitName{en}{16}{Manuscripts: primitive equations}
\UnitName{en}{17}{Manuscripts: the pieces A to G}
\UnitName{en}{18}{A. Preliminary discourse}
\UnitName{en}{19}{B. Title pages and contents}
\UnitName{en}{20}{C. Preface}
\UnitName{en}{21}{D. The progress of pure analysis}
\UnitName{en}{22}{E. It would be out of keeping}
\UnitName{en}{23}{F. Here as in all the sciences}
\UnitName{en}{24}{G. Sciences, hierarchy, schools}
\UnitName{en}{25}{Mathematical writings: description}
\UnitName{en}{26}{H. Permutations}
\UnitName{en}{27}{I. A group is a system}
\UnitName{en}{28}{J. Equations}
\UnitName{en}{29}{K. So let $\varphi(H)$}
\UnitName{en}{30}{L. Given an equation}
\UnitName{en}{31}{M. Note}
\UnitName{en}{32}{N. Addition to the memoir}
\UnitName{en}{33}{O. Division of the elliptic functions}
\UnitName{en}{34}{P. Linear equations}
\UnitName{en}{35}{Q. Surfaces of the second degree}
\UnitName{en}{36}{Table of contents (1908)}
\DivisionName{fr}{1}{I. Articles publiés par Galois}
\DivisionName{fr}{2}{II. Œuvres posthumes}
\DivisionName{fr}{3}{Papiers inédits}
\DivisionName{fr}{4}{Écrits mathématiques inédits}
\DivisionName{en}{1}{I. Articles published by Galois}
\DivisionName{en}{2}{II. Posthumous works}
\DivisionName{en}{3}{Unpublished papers}
\DivisionName{en}{4}{Unpublished mathematical writings}

\begin{document}
\Drop{cover}{0}{Évariste Galois}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1897, 1908}\par
\vspace*{4mm}
\noindent{\LARGE\color{Ink}Évariste Galois}\par
\vskip 4mm
\noindent{\fontsize{26}{30}\selectfont\color{Ink}\raggedright Œuvres mathématiques\par}
\vskip 2.5mm
\noindent{\large\color{Ink}\raggedright publiées sous les auspices de la Société mathématique de France, avec une introduction par M.~Émile Picard\par}
\vskip 4mm
\noindent{\fontsize{26}{30}\selectfont\color{Ink}\raggedright Manuscrits\par}
\vskip 2.5mm
\noindent{\large\color{Ink}\raggedright publiés par Jules Tannery\par}
\vskip 5mm
\noindent{\Large\color{Ink}Mathematical Works\enspace/\enspace Manuscripts}\par
\vskip 2mm
\noindent{\large\color{Ink}\raggedright published under the auspices of the Mathematical Society of France, with an introduction by Émile Picard; published by Jules Tannery\par}
\vskip 5mm\Rule\vskip 4mm
\noindent{\large The volume of 1897: the five papers that Galois published, the letter he wrote to Auguste Chevalier on the eve of the duel, the memoir on the conditions for the solvability of equations by radicals, and the fragment on primitive equations. The volume of 1908: a description of the manuscripts, with corrections to these texts; the prefaces and maxims that Galois wrote in prison; and his unpublished sketches on groups, equations, elliptic functions, linear differential equations and surfaces of the second degree.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 5pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 4pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{9pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 5pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{fr-1}{Original text, AI-transcribed}{French: Œuvres mathématiques, Paris 1897}
\ReadingChoice{fr-12}{Original text, AI-transcribed}{French: Manuscrits, Paris 1908}
\ReadingChoice{en-1}{English translation}{AI translation of the whole volume of 1897}
\ReadingChoice{en-12}{English translation}{AI translation of the whole volume of 1908}
\endgroup
\vskip 5mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 6pt
\large\raggedright
\Go{list-1}{Both books in both languages}\par\smallskip
\Go{en-11}{The table of contents of 1897}\par\smallskip
\Go{en-36}{The table of contents of 1908}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 6pt
\large\raggedright
\Go{glossary}{French–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same part of the book in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 3mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in both languages}
\THead
\BRow{1}{Œuvres mathématiques, 1897}{Mathematical works, 1897}
\URow{1}{i–iii}{Titre et portrait}{Title and portrait}
\URow{2}{v–x}{Introduction}{Introduction}
\DRow{1}{I. Articles publiés par Galois}{I. Articles published by Galois}
\URow{3}{1–8}{Démonstration d'un théorème sur les fractions continues périodiques}{Proof of a Theorem on Periodic Continued Fractions}
\URow{4}{9–10}{Notes sur quelques points d'Analyse}{Notes on Some Points in Analysis}
\URow{5}{11–12}{Analyse d'un Mémoire sur la résolution algébrique des équations}{Analysis of a Memoir on the Algebraic Solution of Equations}
\URow{6}{13–14}{Note sur la résolution des équations numériques}{Note on the Solution of Numerical Equations}
\URow{7}{15–23}{Sur la théorie des nombres}{On the Theory of Numbers}
\DRow{2}{II. Œuvres posthumes}{II. Posthumous works}
\URow{8}{25–32}{Lettre à Auguste Chevalier}{Letter to Auguste Chevalier}
\URow{9}{33–50}{Mémoire sur les conditions de résolubilité des équations par radicaux}{Memoir on the Conditions for the Solvability of Equations by Radicals}
\URow{10}{51–61}{Des équations primitives qui sont solubles par radicaux}{On Primitive Equations That Are Solvable by Radicals}
\URow{11}{63}{Table des matières (1897)}{Table of contents (1897)}
\clearpage\THead
\BRow{12}{Manuscrits, 1908}{Manuscripts, 1908}
\URow{12}{titre}{Manuscrits de Évariste Galois (1908)}{Manuscripts of Évariste Galois (1908)}
\URow{13}{1–2}{Introduction}{Introduction}
\URow{14}{2–5}{La Lettre à Auguste Chevalier}{The letter to Auguste Chevalier}
\URow{15}{5–12}{Le Mémoire sur les conditions de résolubilité par radicaux}{The memoir on the conditions for solvability by radicals}
\URow{16}{13–15}{Le fragment «~Des équations primitives qui sont résolubles par radicaux~»}{The fragment “On primitive equations that are solvable by radicals”}
\URow{17}{16–19}{Les fragments A, B, C, D, E, F, G}{The fragments A, B, C, D, E, F, G}
\DRow{3}{Papiers inédits}{Unpublished papers}
\URow{18}{21–22}{A. Discours préliminaire}{A. Preliminary discourse}
\URow{19}{23–24}{B. Deux Mémoires d'Analyse pure suivis d'une dissertation sur la classification des problèmes, par Évariste Galois}{B. Two memoirs on pure analysis, followed by a dissertation on the classification of problems, by Évariste Galois}
\URow{20}{25–27}{C. Deux Mémoires d'Analyse pure, par E. Galois}{C. Two memoirs on pure analysis, by E. Galois}
\URow{21}{28–29}{D. Sciences mathématiques. Discussions sur les progrès de l'Analyse pure}{D. Mathematical sciences. Discussions on the progress of pure analysis}
\URow{22}{30}{E. Il serait en dehors de la gravité}{E. It would be out of keeping}
\URow{23}{31}{F. Ici comme dans toutes les sciences}{F. Here as in all the sciences}
\URow{24}{32}{G. Sciences; Hiérarchie; Écoles}{G. Sciences; Hierarchy; Schools}
\clearpage\THead
\DRow{4}{Écrits mathématiques inédits}{Unpublished mathematical writings}
\URow{25}{33–37}{Description des écrits mathématiques inédits de Galois}{Description of the unpublished mathematical writings of Galois}
\URow{26}{39–42}{H. Permutations}{H. Permutations}
\URow{27}{43–44}{I. On appelle groupe}{I. A group is a system}
\URow{28}{45–48}{J. Équations. Nous nous contenterons}{J. Equations. We will therefore be content}
\URow{29}{49–50}{K. Soit donc $\varphi(H)$ une certaine fonction}{K. So let $\varphi(H)$ be a certain function}
\URow{30}{51}{L. Étant donnée une équation}{L. Given an equation}
\URow{31}{52}{M. Note}{M. Note}
\URow{32}{53–54}{N. Addition au Mémoire sur la résolution des équations}{N. Addition to the memoir on the solution of equations}
\URow{33}{55–59}{O. Sur la division des fonctions elliptiques}{O. On the division of the elliptic functions}
\URow{34}{60–62}{P. Sur l'intégration des équations linéaires}{P. On the integration of linear equations}
\URow{35}{63–67}{Q. Recherches sur les surfaces du 2\textsuperscript{d} degré}{Q. Investigation of surfaces of the 2nd degree}
\URow{36}{69}{Table des matières (1908)}{Table of contents (1908)}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{fr}{en}{French}{English}
\bookmark[dest=Galois-1897-fr-1,level=0]{AI-transcribed original text}
\selectlanguage{french}\frenchspacing
\PaperStart{1}{1}{Titre et portrait}
\NFolio{G}{i}\HalfTitle{ŒUVRES}{MATHÉMATIQUES}{D'ÉVARISTE GALOIS.}
\NFolio{G}{ii}\PrinterLine{}{Paris. --- Imprimerie GAUTHIER-VILLARS ET FILS,}{quai des Grands-Augustins, 55.}
\Portrait{Héliog. Dujardin}{Imp. Ch. Wittmann}{E. GALOIS}
\NFolio{G}{iii}\TitlePage
{ŒUVRES}
{MATHÉMATIQUES}
{D'ÉVARISTE GALOIS,}
{PUBLIÉES\\ SOUS LES AUSPICES DE LA SOCIÉTÉ MATHÉMATIQUE DE FRANCE,}
{AVEC UNE INTRODUCTION}
{PAR}
{\textsc{M.~Émile} PICARD,\\ {\small MEMBRE DE L'INSTITUT.}}
{PARIS,\\ {\small GAUTHIER-VILLARS ET FILS, IMPRIMEURS-LIBRAIRES\\ DU BUREAU DES LONGITUDES, DE L'ÉCOLE POLYTECHNIQUE,\\ Quai des Grands-Augustins, 55.}}
{1897\\ {\small (Tous droits réservés.)}}

\PaperStart{2}{1}{Introduction}
\NFolio{G}{v}\PTitle{Introduction.}{}{}

Les Œuvres de Galois ont, comme on sait, été publiées en 1846 par Liouville, dans le \emph{Journal de Mathématiques}. Il était regrettable
que l'on ne pût posséder à part les Œuvres du grand géomètre; aussi la
Société mathématique a-t-elle décidé de faire réimprimer les Mémoires de
Galois. Cette édition est conforme à la précédente; on a seulement
supprimé l'avertissement placé par Liouville au début de la publication.

Un travail, qui paraît définitif, sur la vie de Galois vient d'être publié
par M.~Paul Dupuy, dans les \emph{Annales de l'École Normale supérieure}
(1896). Comme documents antérieurs relatifs à la vie de Galois, il faut
citer la Notice nécrologique que lui consacra son ami Auguste Chevalier,
dans la \emph{Revue encyclopédique} (septembre 1832), et un article paru
dans le \emph{Magasin pittoresque}, en 1848. Évariste Galois est né à
Bourg-la-Reine, près de Paris, le 25 octobre 1811; il quitta la maison
paternelle en 1823, pour entrer en quatrième au collège Louis-le-Grand.
Dès l'âge de quinze ans, ses dispositions extraordinaires pour les
Sciences mathématiques commencent à se manifester; les livres
élémentaires d'Algèbre ne le satisfont pas, et c'est dans les Ouvrages
classiques de Lagrange qu'il fait son éducation algébrique. Il semble
qu'à dix-sept ans Galois avait déjà obtenu des résultats de la plus haute
importance concernant la théorie des équations algébriques. On ne peut
faire que
\NFolio{G}{vi}des conjectures sur la marche de ses idées, les deux Mémoires qu'il
présenta à l'Académie des Sciences ayant été perdus; une chose toutefois
est certaine: il était, au commencement de 1830, en possession de ses
principes généraux, comme le montre l'analyse d'un Mémoire sur la
résolution algébrique des équations dans le \emph{Bulletin de Férussac},
où sont énoncés une série de résultats qui ne sont manifestement que des
applications d'une théorie générale. Ce court article est le plus
important qui ait été publié par Galois lui-même, le Mémoire fondamental
sur l'Algèbre retrouvé dans ses papiers n'ayant été imprimé qu'en 1846.

On trouvera, dans l'article de M.~Dupuy, des renseignements d'un grand
intérêt sur la vie de Galois. Il est peu probable que de nouveaux
documents viennent désormais s'ajouter à ceux que nous possédons
maintenant. Après deux échecs à l'École Polytechnique, Galois entra à
l'École Normale en 1829 et fut obligé de la quitter l'année suivante.
Dans la dernière année de sa vie, il se donna tout entier à la politique,
passa plusieurs mois sous les verrous de Sainte-Pélagie et, blessé
mortellement en duel, mourut le 31 mai 1832. En présence d'une vie si
courte et si tourmentée, l'admiration redouble pour le génie prodigieux
qui a laissé dans la Science une trace aussi profonde; les exemples de
productions précoces ne sont pas rares chez les grands géomètres, mais
celui de Galois est remarquable entre tous. Il semble, hélas! que le
malheureux jeune homme ait tristement payé la rançon de son génie. A
mesure que se déveveloppent\Sic{dev} ses brillantes facultés mathématiques, on voit
s'assombrir son caractère, autrefois gai et ouvert, et le sentiment de
son immense supériorité développe chez lui un orgueil excessif. Ce fut la
cause des déceptions qui eurent tant d'influence sur sa carrière, et dont
la première fut son échec à l'École Polytechnique. Son examen dans cette
\NFolio{G}{vii}École a laissé des souvenirs; sans aller aussi loin que le veut la
légende, disons seulement que Galois refusa de répondre à une question,
qu'il jugeait ridicule, sur la théorie arithmétique des logarithmes. On
ne peut douter aussi qu'il ne se soit pas prêté à fournir sur ses travaux
les explications que lui demandaient les mathématiciens avec qui il s'est
trouvé en relations, explications que rendait nécessaires la rédaction
rapide de ses Mémoires; aussi comprend-on facilement que son mérite
n'ait pas été reconnu de ses contemporains. Ce n'est pas sans peine que
Liouville réussit à saisir l'enchaînement des idées de Galois, et il
fallut encore de nombreux commentateurs pour combler les lacunes qui
subsistaient dans plus d'une démonstration, et amener les théories du
grand géomètre au degré de simplicité qu'elles sont susceptibles de
revêtir aujourd'hui.

La théorie des équations doit à Lagrange, Gauss et Abel des progrès
considérables, mais aucun d'eux n'arriva à mettre en évidence l'élément
fondamental dont dépendent toutes les propriétés de l'équation; cette
gloire était réservée à Galois, qui montra qu'à chaque équation algébrique
correspond un groupe de substitutions dans lequel se reflètent les
caractères essentiels de l'équation. En Algèbre, la théorie des groupes
avait fait auparavant l'objet de nombreuses recherches dues, pour la
plupart, à Cauchy, qui avait introduit déjà certains éléments de
classification; les études de Galois sur la Théorie des équations lui
montrèrent l'importance de la notion de \Example{56}sous-groupe invariant d'un groupe
donné, et il fut ainsi conduit à partager les groupes en \Example{30}groupes simples
et groupes composés, distinction fondamentale qui dépasse de beaucoup,
en réalité, le domaine de l'Algèbre et s'étend au concept de groupes
d'opérations dans son acception la plus étendue.

Les théories générales, pour prendre dans la Science un
\NFolio{G}{viii}droit de cité définitif, ont le plus souvent besoin de s'illustrer par
des applications particulières. Dans plusieurs domaines, celles-ci ne
sont pas toujours faciles à trouver, et l'on pourrait citer, dans les
Mathématiques modernes, plus d'une théorie confinée, si j'ose le dire,
dans sa trop grande généralité; au point de vue artistique, qui joue un
rôle capital dans les Mathématiques pures, rien n'est plus satisfaisant
que le développement de ces grandes théories, cependant de bons esprits
regrettent cette tendance, qui a peut-être ses dangers. On ne peut, pour
Galois, émettre un pareil regret; la résolution algébrique des équations
lui a fourni, dès le début, un champ particulier d'applications où le
suivirent depuis de nombreux géomètres, parmi lesquels il faut citer au
premier rang M.~Camille Jordan.

Les travaux de Galois, sur les équations algébriques, ont rendu son nom
célèbre, mais il semble qu'il avait fait, en Analyse, des découvertes au
moins aussi importantes. Dans sa lettre à Auguste Chevalier, écrite la
veille de sa mort, et qui est une sorte de testament scientifique, Galois
parle d'un Mémoire qu'on pourrait composer avec ses recherches sur les
intégrales. Nous ne connaissons de ces recherches que ce qu'il en dit
dans cette lettre; plusieurs points restent obscurs dans quelques
énoncés de Galois, mais on peut cependant se faire une idée précise de
quelques-uns des résultats auxquels il était arrivé dans la théorie des
intégrales de fonctions algébriques. On acquiert ainsi la conviction
qu'il était en possession des résultats les plus essentiels sur les
\Example{35}intégrales abéliennes que Riemann devait obtenir vingt-cinq ans plus
tard. Nous ne voyons pas sans étonnement Galois parler des \Example{44}périodes d'une
intégrale abélienne relative à une fonction algébrique quelconque; pour
les intégrales hyperelliptiques, nous n'avons aucune difficulté à
comprendre ce qu'il entend par \emph{période}, mais il en est autrement
dans le cas général, et
\NFolio{G}{ix}l'on est presque tenté de supposer que Galois avait tout au moins
pressenti certaines notions sur les fonctions d'une variable complexe,
qui ne devaient être développées que plusieurs années après sa mort. Les
énoncés sont précis; l'illustre auteur fait la classification en trois
espèces des intégrales abéliennes, et affirme que, si $n$ désigne le
nombre des \Example{36}intégrales de première espèce linéairement indépendantes, les
périodes seront en nombre $2n$. Le théorème relatif à \Example{38}l'inversion du
paramètre et de l'argument dans les \Example{37}intégrales de troisième espèce est
nettement indiqué, ainsi que les relations entre les périodes des
intégrales abéliennes; Galois parle aussi d'une généralisation de
l'équation classique de Legendre, où figurent les périodes des intégrales
elliptiques, généralisation qui l'avait probablement conduit aux
importantes relations découvertes depuis par Weierstrass et par M.~Fuchs. Nous en avons dit assez pour montrer l'étendue des découvertes de
Galois en Analyse; si quelques années de plus lui avaient été données
pour développer ses idées dans cette direction, il aurait été le
glorieux continuateur d'Abel et aurait édifié, dans ses parties
essentielles, la théorie des fonctions algébriques d'une variable telle
que nous la connaissons aujourd'hui. Les méditations de Galois portèrent
encore plus loin; il termine sa lettre en parlant de l'application à
l'Analyse transcendante de la \Example{66}théorie de l'ambiguïté. On devine à peu
près ce qu'il entend par là, et sur ce terrain qui, comme il le dit, est
immense, il reste encore aujourd'hui bien des découvertes à faire.

Ce n'est pas sans émotion que l'on achève la lecture du testament
scientifique de ce jeune homme de vingt ans, écrit la veille du jour où
il devait disparaître dans une obscure querelle. Sa mort fut pour la
Science une perte immense; l'influence de Galois, s'il eût vécu, aurait
grandement mo\NFolio{G}{x}difié l'orientation des recherches mathématiques dans notre pays. Je ne
me risquerai pas à des comparaisons périlleuses: Galois a sans doute des
égaux parmi les grands mathématiciens de ce siècle; aucun ne le surpasse
par l'originalité et la profondeur de ses conceptions.

\Signed{\textsc{Émile Picard,}\\ Président de la Société mathématique de France.}

\Orn

\WorkHead{\NFolio{G}{1}}{Œuvres}{mathématiques}{d'Évariste Galois.}
\Division{I. --- Articles publiés par Galois.}{}
\PaperStart{3}{2}{Démonstration d'un théorème sur les fractions continues périodiques}
\PTitle{Démonstration d'un théorème sur les fractions continues périodiques}{Tome XIX des \emph{Annales de Mathématiques} de M.~Gergonne, page 294 (1828-1829). Galois était alors élève au collège Louis-le-Grand. \textsc{(J.~Liouville.)}}{}

On sait que si, par la méthode de Lagrange, on développe en
fraction continue une des racines d'une équation du second degré,
cette \Example{21}fraction continue sera périodique, et qu'il en sera encore de
même de l'une des racines d'une équation de degré quelconque,
si cette racine est racine d'un facteur rationnel du second degré
du premier membre de la proposée, auquel cas cette équation
aura, tout au moins, une autre racine qui sera également périodique.
Dans l'un et dans l'autre cas, la fraction continue pourra
d'ailleurs \Example{33}être immédiatement périodique ou ne l'être pas immé\NFolio{G}{2}diatement; mais, lorsque cette dernière circonstance aura lieu, il
y aura du moins \Example{68}une des transformées dont une des racines sera
immédiatement périodique.

Or, lorsqu'une équation a deux racines périodiques répondant
à un même facteur rationnel du second degré, et que l'une d'elles
est immédiatement périodique, il existe entre ces deux racines
une relation assez singulière qui paraît n'avoir pas encore été remarquée,
et qui peut être exprimée par le théorème suivant:

\textsc{Théorème.} --- \emph{Si une des racines d'une équation de degré
quelconque est une fraction continue immédiatement périodique,
cette équation aura nécessairement une autre racine
également périodique que l'on obtiendra en divisant l'unité
négative par cette même fraction continue périodique, écrite
dans un ordre inverse.}

\emph{Démonstration.} --- Pour fixer les idées, ne prenons que des
\Example{43}périodes de quatre termes; car la marche uniforme du calcul
prouve qu'il en serait de même si nous en admettions un plus
grand nombre. Soit une des racines d'une équation de degré quelconque
exprimée comme il suit:
\[
x=a+\Kp{b,c,d,a,b,c,d}{;}
\]
l'équation du second degré, à laquelle appartiendra cette racine,
et qui contiendra conséquemment sa corrélative, sera
\[
x=a+\Kf{b,c,d}{x}{;}
\]
\NFolio{G}{3}or, on tire de là successivement
\begin{align*}
a-x&=-\Kf{b,c,d}{x}{,}&\qquad\frac{1}{a-x}&=-\Sic{par3}b+\Kf{c,d}{x}{,}\\
b+\frac{1}{a-x}&=-\Kf{c,d}{x}{,}&\Kf{b}{a-x}{}&=-\Sic{par3}c+\Kf{d}{x}{,}\\
c+\Kf{b}{a-x}{}&=-\Kf{d}{x}{,}&\Kf{c,b}{a-x}{}&=-\Sic{par3}d+\frac{1}{x},\\
d+\Kf{c,b}{a-x}{}&=-\frac{1}{x};&\Kf{d,c,b}{a-x}{}&=-x,
\end{align*}
c'est-à-dire
\[
x=-\Kf{d,c,b}{a-x}{;}
\]
c'est donc toujours là l'équation du second degré qui donne les
deux racines dont il s'agit; mais, en mettant continuellement
pour $x$, dans son second membre, ce même second membre, qui
en est, en effet, la valeur, elle donne
\[
x=-\Kp{d,c,b,a,d,c,b,a}{;}
\]
c'est donc là l'autre valeur de $x$, donnée par cette équation, valeur
qui, comme l'on voit, est égale à $-1$ divisé par la première écrite
dans un ordre inverse.

\NFolio{G}{4}Dans ce qui précède, nous avons supposé que la racine proposée
était plus grande que l'unité; mais, si l'on avait
\[
x=\Kp{a,b,c,d,a,b,c,d}{,}
\]
on en conclurait, pour une des valeurs de $\dfrac{1}{x}$,
\[
\frac{1}{x}=a+\Kp{b,c,d,a,b,c,d}{;}
\]
l'autre valeur de $\dfrac{1}{x}$ serait donc, par ce qui précède,
\[
\frac{1}{x}=-\Kp{d,c,b,a,d,c,b,a}{,}
\]
d'où l'on conclurait, pour l'autre valeur de $x$,
\[
x=-\Sic{par4}d+\Kp{c,b,a,d,c,b,a}{}
\]
\NFolio{G}{5}ou
\[
x=-1:\Kp{d,c,b,a,d,c,b,a}{;}
\]
ce qui rentre exactement dans notre théorème.

Soit $A$ une fraction continue immédiatement périodique quelconque,
et soit $B$ la fraction continue qu'on en déduit en renversant
la période; on voit que, si l'une des racines d'une équation
est $x = A$, elle aura nécessairement une autre racine $x = -\dfrac{1}{B}$;
or, si $A$ est un nombre positif plus grand que l'unité, $-\dfrac{1}{B}$ sera
négatif et compris entre $0$ et $-1$; et, à l'inverse, si $A$ est un
nombre négatif compris entre $0$ et $-1$, $-\dfrac{1}{B}$ sera un nombre positif
plus grand que l'unité. Ainsi, lorsque l'une des racines d'une
équation du second degré est une fraction continue immédiatement
périodique, plus grande que l'unité, l'autre est nécessairement
comprise entre $0$ et $-1$; et réciproquement, si l'une d'elles
est comprise entre $0$ et $-1$, l'autre sera nécessairement positive
et plus grande que l'unité.

On peut prouver que, réciproquement, si l'une des deux racines
d'une équation du second degré est positive et plus grande
que l'unité, et que l'autre soit comprise entre $0$ et $-1$, ces racines
seront exprimables en fractions continues immédiatement périodiques.
En effet, soit toujours $A$ une fraction continue immédiatement
périodique quelconque, positive et plus grande que
l'unité, et $B$ la fraction continue immédiatement périodique qu'on
en déduit, en renversant la période, laquelle sera aussi, comme
elle, positive et plus grande que l'unité. La première des racines
de la proposée ne pourra être de la forme
\[
  x = p + \frac{1}{A},
\]
\NFolio{G}{6}car alors, en vertu de notre théorème, la seconde devrait être
\[
  x = a\Sic{ap} + \frac{1}{-\dfrac{1}{B}}
    = a\Sic{ap} - B;
\]
or $a\Sic{ap} - B$ ne saurait être compris entre $0$ et $1\Sic{moins1}$ qu'autant que la
partie entière de $B$ serait égale à $p$, auquel cas la première valeur
serait immédiatement périodique. On ne pourrait avoir davantage,
pour la première valeur de $x$, $x= p + \dfrac{1}{q + \dfrac{1}{A}}$, car alors l'autre
serait
\[
  x = p + \frac{1}{q - B} \qquad \text{ou} \qquad
  x = p - \frac{1}{B - q};
\]
or, pour que cette valeur fût comprise entre $0$ et $-1$, il faudrait
d'abord que $\dfrac{1}{B-q}$ fût égal à $p$, plus une fraction. Il faudrait
donc que $B-q$ fût plus petit que l'unité, ce qui exigerait que $B$
fût égal à $q$, plus une fraction; d'où l'on voit que $q$ et $p$ devraient
être respectivement égaux aux deux premiers termes de la période
qui répond à $B$, ou aux deux derniers de la période qui répond à $A$;
de sorte que, contrairement à l'hypothèse, la valeur $x = p + \dfrac{1}{q + \dfrac{1}{A}}$
serait immédiatement périodique. On prouverait, par un raisonnement
analogue, que les périodes ne sauraient être précédées
d'un plus grand nombre de termes n'en faisant pas partie.

Lors donc que l'on traitera une \Example{15}équation numérique par la méthode
de Lagrange, on sera sûr qu'il n'y a point de racines périodiques
à espérer tant qu'on ne rencontrera pas une transformée
ayant au moins une racine positive plus grande que l'unité, et une
autre comprise entre $0$ et $-1$; et si, en effet, la racine que l'on
poursuit doit être périodique, ce sera tout au plus à cette transformée
que les périodes commenceront.

Si l'une des racines d'une équation du second degré est non
seulement immédiatement périodique, mais encore symétrique,
c'est-à-dire si les termes de la période sont égaux à égale distance
des extrêmes, on aura $B = A$; de sorte que ces deux racines
\NFolio{G}{7}seront $A$ et $-\dfrac{1}{A}$; l'équation sera donc
\[
Ax^{2} - (A^{2}-1)x - A = 0.
\]
Réciproquement, toute équation du second degré de la forme
\[
ax^{2} - bx - a = 0
\]
aura ses racines à la fois immédiatement périodiques et symétriques.
En effet, en mettant tour à tour pour $x$ l'infini et $-1$, on
obtient des résultats positifs, tandis qu'en faisant $x=1$ et $x=0$,
on obtient des résultats négatifs; d'où l'on voit d'abord que cette
équation a une racine positive plus grande que l'unité et une racine
négative comprise entre $0$ et $-1$, et qu'ainsi ces racines sont
immédiatement périodiques; de plus, cette équation ne change
pas en y changeant $x$ en $-\dfrac{1}{x}$; d'où il suit que, si $A$ est une de ses
racines, l'autre sera $-\dfrac{1}{A}$, et qu'ainsi, dans ce cas, $B=A$.

Appliquons ces généralités à l'équation du second degré
\[
3x^{2} - 16x + 18 = 0;
\]
on lui trouve d'abord une racine positive comprise entre $3$ et $4$;
en posant
\[
x = 3 + \frac{1}{y},
\]
on obtient la transformée
\[
3y^{2} - 2y - 3 = 0,
\]
dont la forme nous apprend que les valeurs de $y$ sont à la fois
immédiatement périodiques et symétriques; en effet, en posant
tour à tour
\[
y = 1 + \frac{1}{z}, \qquad
z = 2 + \frac{1}{t}, \qquad
t = 1 + \frac{1}{u},
\]
on obtient les transformées
\[
2z^{2} - 4z - 3 = 0, \qquad
3t^{2} - 4t - 2 = 0, \qquad
3u^{2} - 2u - 3 = 0.
\]
L'identité entre les équations en $u$ et en $y$ prouve que la valeur
\NFolio{G}{8}positive de $y$ est
\[
y=1+\Kp{2,1,1,2,1}{;}
\]
sa valeur négative sera donc
\[
y=-\Kp{1,2,1,1,2,1}{;}
\]
les deux valeurs de $x$ seront donc
\[
x=3+\Kp{1,2,1,1,2,1}{,}\qquad
x=3-\Sic{x3}\Kp{1,2,1,1,2,1}{,}
\]
dont la dernière, en vertu de la formule connue
\[
p-\frac{1}{q}=p-1+\Kf{1}{q-1}{,}
\]
devient
\[
x=1+\Kp{1,1,1,1,2,1,1,2,1}{.}
\]
\Orn

\PaperStart{4}{2}{Notes sur quelques points d'Analyse}
\NFolio{G}{9}\PTitle{Notes sur quelques points d'Analyse}{\emph{Annales de Mathématiques} de M.~Gergonne, tome XXI, page 182 (1830-1831). C'est par suite d'une faute d'impression qu'on y lit: \emph{Galais, élève à l'École normale}, au lieu de \emph{Galois}. \textsc{(J.~Liouville.)}}{}

\HEAD{§~I. --- Démonstration d'un théorème d'Analyse.}

\textsc{Théorème.} --- \emph{Soient $Fx$ et $\mathrm{f}x$ deux fonctions quelconques
données; on aura, quels que soient $x$ et $h$,}
\[
\frac{F(x+h)-Fx}{\mathrm{f}(x+h)-\mathrm{f}x}=\varphi(k),
\]
\emph{$\varphi$ étant une fonction déterminée, et $k$ une quantité intermédiaire
entre $x$ et $x+h$.}

\emph{Démonstration.} --- Posons, en effet,
\[
\frac{F(x+h)-Fx}{\mathrm{f}(x+h)-\mathrm{f}x}=P;
\]
on en déduira
\[
F(x+h)-P\mathrm{f}(x+h)=Fx-P\mathrm{f}x;
\]
d'où l'on voit que la fonction $Fx-P\mathrm{f}x$ ne change pas quand on
y change $x$ en $x+h$; d'où il suit qu'à moins qu'elle ne reste
constante entre ces limites, ce qui ne pourrait avoir lieu que dans
des cas particuliers, cette fonction aura, entre $x$ et $x+h$, un ou
plusieurs maxima et minima. Soit $k$ la valeur de $x$ répondant à
l'un d'eux; on aura évidemment $k=\psi(P)$, $\psi$ étant une fonction
déterminée; donc on doit avoir aussi $P=\varphi(k)$, $\varphi$ étant une autre
fonction également déterminée; ce qui démontre le théorème.

De là on peut conclure, comme corollaire, que la quantité
\[
\operatorname{lim.}\frac{F(x+h)-Fx}{\mathrm{f}(x+h)-\mathrm{f}x}=\varphi(x),
\]
pour $h=0$, est nécessairement une fonction de $x$, ce qui
démontre, \emph{a priori}, l'existence des fonctions dérivées.

\HEAD{\NFolio{G}{10}§~II. --- Rayon de courbure des courbes de l'espace.}

Le rayon de courbure d'une courbe en l'un quelconque de ses
points $M$ est la perpendiculaire abaissée de ce point sur l'intersection
du plan normal au point $M$ avec le plan normal consécutif,
comme il est aisé de s'en assurer par des considérations
géométriques.

Cela posé, soit $(x,y,z)$ un point de la courbe; on sait que le
plan normal en ce point aura pour équation
\[
\tag{N}
(X-x)\dfrac{dx}{ds}+(Y-y)\dfrac{dy}{ds}+(Z-z)\dfrac{dz}{ds}=0,
\]
$X$, $Y$, $Z$ étant les symboles des coordonnées courantes. L'intersection
de ce plan normal avec le plan normal consécutif sera
donnée par le système de cette équation et de la suivante
\[
\tag{I}
(X-x)\dfrac{d.\left(\dfrac{dx}{ds}\right)}{ds}
 +(Y-y)\dfrac{d.\left(\dfrac{dy}{ds}\right)}{ds}
 +(Z-z)\dfrac{d.\left(\dfrac{dz}{ds}\right)}{ds}=1,
\]
attendu que
\[
\left(\frac{dx}{ds}\right)^2+
\left(\frac{dy}{ds}\right)^2+
\left(\frac{dz}{ds}\right)^2=1.
\]
Or, il est aisé de voir que le plan (I) est perpendiculaire au
plan (N), car on a
\[
\frac{dx}{ds}\,d.\left(\frac{dx}{ds}\right)+
\frac{dy}{ds}\,d.\left(\frac{dy}{ds}\right)+
\frac{dz}{ds}\,d.\left(\frac{dz}{ds}\right)=0;
\]
donc la perpendiculaire abaissée du point $(x,y,z)$ sur l'intersection
des deux plans (N) et (I) n'est autre chose que la perpendiculaire
abaissée du même point sur le plan (I). Le rayon de
courbure est donc la perpendiculaire abaissée du point $(x,y,z)$
sur le plan (I). Cette considération donne, très simplement, les
théorèmes connus sur les rayons de courbure des courbes dans
l'espace.

\Orn

\PaperStart{5}{2}{Analyse d'un Mémoire sur la résolution algébrique des équations}
\NFolio{G}{11}\PTitle{Analyse d'un Mémoire sur la résolution algébrique des équations}{\emph{Bulletin des Sciences mathématiques} de M.~Férussac, t.~XIII, p.~271 (année 1830, cahier d'avril). \textsc{(J.~Liouville.)}}{}

On appelle \Example{14}équations non primitives les équations qui, étant,
par exemple, du degré $mn$, se décomposent en $m$ facteurs du
degré $n$, au moyen d'une seule équation du degré $m$. Ce sont les
équations de M.~Gauss. Les équations primitives sont celles qui
ne jouissent pas d'une pareille simplification. Je suis, à l'égard
des équations primitives, parvenu aux résultats suivants:

\Ord{1} Pour qu'une équation de degré premier \Example{55}soit résoluble par
radicaux, il faut et il suffit que, deux quelconques de ses racines
étant connues, les autres s'en déduisent rationnellement.

\Ord{2} Pour qu'une \Example{16}équation primitive du degré $m$ soit résoluble
par radicaux, il faut que $m=p^{\nu}$, $p$ étant un nombre premier.

\Ord{3} A part les cas mentionnés ci-dessous, pour qu'une équation
primitive du degré $p^{\nu}$ soit résoluble par radicaux, il faut que,
deux quelconques de ses racines étant connues, les autres s'en
déduisent rationnellement.

A la règle précédente échappent les cas très particuliers qui
suivent:

\Ord{1} Le cas de $m=p^{\nu}=9$, $=25$;

\Ord{2} Le cas de $m=p^{\nu}=4$ et généralement celui où, $a^{\alpha}$ étant un
diviseur de $\dfrac{p^{\nu}-1}{p-1}$, on aurait $a$ premier, et
\[
\frac{p^{\nu}-1}{a^{\alpha}(p-1)}\,\nu=p\quad(\mathrm{mod.}\ a^{\alpha}).
\]
Ces cas s'écartent toutefois fort peu de la règle générale.

Quand $m=9$, $=25$, l'équation devra être du genre de celles
qui déterminent la trisection et la quintisection des fonctions
elliptiques.

\NFolio{G}{12}Dans le second cas, il faudra toujours que, deux des racines
étant connues, les autres s'en déduisent, du moins au moyen d'un
nombre de radicaux, du degré $p$, égal au nombre des diviseurs $a^{\alpha}$
de $\dfrac{p^{\nu}-1}{p-1}$, qui sont tels que
\[
\frac{p^{\nu}-1}{a^{\alpha}(p-1)}\,\nu=p\quad(\mathrm{mod.}\ a^{\alpha}),\qquad a\text{ premier}.
\]

Toutes ces propositions ont été déduites de la théorie des permutations.

Voici d'autres résultats qui découlent de ma théorie.

\Ord{1} Soit $k$ \Example{41}le module d'une fonction elliptique, $p$ un nombre
premier donné $>3$; pour que l'équation du degré $p+1$, qui
donne les divers modules des fonctions transformées relativement
au nombre $p$, soit résoluble par radicaux, \emph{il faut} de deux choses
l'une: ou bien qu'une des racines soit \Example{50}rationnellement connue,
ou bien que toutes soient des fonctions rationnelles les unes des
autres. Il ne s'agit ici, bien entendu, que des valeurs particulières
du module $k$. Il est évident que la chose n'a pas lieu en général.
Cette règle n'a pas lieu pour $p=5$.

\Ord{2} Il est remarquable que l'équation modulaire générale du
sixième degré, correspondant au nombre 5, peut s'abaisser à une
du cinquième degré \Example{51}dont elle est la réduite. Au contraire, pour
des degrés supérieurs, les équations modulaires ne peuvent s'abaisser\Fn{Cette assertion n'est pas tout à fait exacte, comme Galois en avertit lui-même
dans sa Lettre à M.~Auguste Chevalier, qu'on trouve plus bas. Il dit en général,
au sujet de l'article que nous reproduisons ici: «~La condition que j'ai indiquée
dans le \emph{Bulletin de Férussac}, pour la solubilité par radicaux, est trop
restreinte; il y a peu d'exceptions, mais il y en a.~» Quant aux équations modulaires
en particulier, il déclare l'abaissement du degré $p+1$ au degré $p$ possible, non
seulement pour $p=5$, mais encore pour $p=7$ et $p=11$; mais il en maintient
l'impossibilité pour $p>11$. \textsc{(J.~Liouville.)}}.

\Orn

\PaperStart{6}{2}{Note sur la résolution des équations numériques}
\NFolio{G}{13}\PTitle{Note sur la résolution des équations numériques}{\emph{Bulletin des Sciences mathématiques} de M.~Férussac, t.~XIII, p.~413 (année 1830, cahier de juin). \textsc{(J.~Liouville.)}}{}

M.~Legendre a le premier remarqué que, lorsqu'une équation
algébrique était mise sous la forme
\[
\varphi x=x,
\]
où $\varphi x$ est une fonction de $x$ qui croît constamment en même
temps que $x$, il était facile de trouver la racine de cette équation
immédiatement plus petite qu'un nombre donné $a$, si $\varphi a<a$, et
la racine immédiatement plus grande que $a$, si $\varphi a>a$.

Pour le démontrer, on construit la courbe $y=\varphi x$ et la droite
$y=x$. Soit prise une abscisse $=a$, et supposons, pour fixer les
idées, $\varphi a>a$, je dis qu'il sera aisé d'obtenir la racine immédiatement
supérieure à $a$. En effet, les racines de l'équation $\varphi x=x$
ne sont que les abscisses des points d'intersection de la droite et
de la courbe, et il est clair que l'on s'approchera du point le plus
voisin d'intersection en substituant à l'abscisse $a$ l'abscisse $\varphi a$.
On aura une valeur plus approchée encore en prenant $\varphi\varphi a$,
puis $\varphi\varphi\varphi a$, et ainsi de suite.

Soit $Fx=0$ une équation donnée du degré $n$, et $Fx=X-Y$,
$X$ et $Y$ n'ayant que des termes positifs. Legendre met successivement
l'équation sous ces deux formes:
\[
x=\varphi x=\sqrt[n]{\frac{X}{\left(\dfrac{Y}{x^n}\right)}},
\qquad
x=\psi x=\sqrt[n]{\frac{X}{\left(\dfrac{x^n}{Y}\right)}}\Sic{psi13};
\]
les deux fonctions $\varphi x$ et $\psi x$ sont toujours, comme on voit, l'une
plus grande, l'autre plus petite que $x$. Ainsi, à l'aide de ces deux
fonctions, on pourra avoir les deux racines de l'équation les plus
approchées d'un nombre donné $a$, l'une en plus et l'autre en
moins.

\NFolio{G}{14}Mais cette méthode a l'inconvénient d'exiger, à chaque opération,
l'extraction d'une racine $n^{\text{ième}}$. Voici deux formes plus commodes.
Cherchons un nombre $k$ tel que la fonction
\[
x+\frac{Fx}{kx^n}
\]
croisse avec $x$, quand $x>1$. (Il suffit, en effet, de savoir trouver
les racines d'une équation qui sont plus grandes que l'unité.)

Nous aurons, pour la condition proposée,
\[
1+\frac{d\,\dfrac{X-Y}{kx^n}}{dx}>0,
\qquad\text{ou bien}\qquad
1-\frac{nX-xX'}{kx^{n+1}}+\frac{nY-xY'}{kx^{n+1}}>0;
\]
or on a identiquement
\[
nX-xX'>0,\qquad nY-xY'>0;
\]
il suffit donc de poser
\[
\frac{nX-xX'}{kx^{n+1}}<1\qquad\text{pour}\qquad x>1,
\]
et il suffit, pour cela, de prendre pour $k$ la valeur de la fonction
$nX-xX'$, relative à $x=1$.

On trouvera de même un nombre $h$ tel que la fonction
\[
x-\frac{Fx}{hx^n}
\]
croîtra avec $x$, quand $x$ sera $>1$, en changeant $Y$ en $X$.

Ainsi, l'équation donnée pourra se mettre sous l'une des formes
\[
x=x+\frac{Fx}{kx^n},
\qquad
x=x-\frac{Fx}{hx^n},
\]
qui sont toutes deux rationnelles et donnent pour la résolution
une méthode facile.

\Orn

\PaperStart{7}{2}{Sur la théorie des nombres}
\NFolio{G}{15}\PTitle{Sur la théorie des nombres}{\emph{Bulletin des Sciences mathématiques} de M.~Férussac, t.~XIII, p.~428 (année 1830, cahier de juin); avec la note suivante: «~Ce Mémoire fait partie des recherches de M.~Galois sur la théorie des permutations et des équations algébriques.~» \textsc{(J.~Liouville.)}}{}

Quand on convient de regarder comme nulles toutes les quantités
qui, dans les calculs algébriques, se trouvent multipliées par
un nombre premier donné $p$, et qu'on cherche, dans cette convention,
les solutions d'une équation algébrique $Fx=0$, ce que
M.~Gauss désigne par la notation $Fx\equiv0$, on n'a coutume de
considérer que les solutions entières de ces sortes de questions.
Ayant été conduit par des recherches particulières à considérer
les \Example{34}solutions incommensurables, je suis parvenu à quelques résultats
que je crois nouveaux.

Soit une pareille équation ou congruence, $Fx=0$, et $p$ \Example{40}le module.
Supposons d'abord, pour plus de simplicité, que la congruence
en question n'admette aucun facteur commensurable,
c'est-à-dire qu'on ne puisse pas trouver trois fonctions $\varphi x$, $\psi x$,
$\chi x$ telles que
\[
\varphi x.\psi x=Fx+p.\chi x.
\]
Dans ce cas, la congruence n'admettra donc aucune racine entière,
ni même aucune racine incommensurable de degré inférieur.
Il faut donc regarder les racines de cette congruence comme
des espèces de symboles imaginaires, puisqu'elles ne satisfont pas
aux questions des nombres entiers, symboles dont l'emploi, dans
le calcul, sera souvent aussi utile que celui de l'imaginaire $\sqrt{-1}$
dans l'analyse ordinaire.

C'est \Example{32}la classification de ces imaginaires, et leur réduction au
plus petit nombre possible, qui va nous occuper.

Appelons $i$ l'une des racines de la congruence $Fx=0$, que
nous supposerons du degré $\nu$.

Considérons l'expression générale
\[
\tag{A}
a+a_1i+a_2i^2+\ldots+a_{\nu-1}i^{\nu-1},
\]
\NFolio{G}{16}où $a$, $a_1$, $a_2$, \ldots, $a_{\nu-1}$ représentent des nombres entiers. En donnant
à ces nombres toutes les valeurs, l'expression (A) en
acquiert $p^\nu$, qui jouissent, ainsi que je vais le faire voir, des
mêmes propriétés que les nombres naturels dans la \emph{\Example{53}théorie des
résidus des puissances}.

Ne prenons des expressions (A) que les $p^\nu-1$ valeurs où $a$,
$a_1$, $a_2$, \ldots, $a_{\nu-1}$ ne sont pas toutes nulles: soit $\alpha$ l'une de ces
expressions.

Si l'on élève successivement $\alpha$ aux puissances $2^{\mathrm e}$, $3^{\mathrm e}$, \ldots, on
aura une suite de quantités de même forme [parce que toute
fonction de $i$ peut se réduire au $(\nu-1)^{\text{ième}}$ degré]. Donc on devra
avoir $\alpha^n=1$, $n$ étant un certain nombre; soit $n$ le plus petit
nombre qui soit tel que l'on ait $\alpha^n=1$. On aura un ensemble
de $n$ expressions, toutes différentes entre elles,
\[
1,\ \alpha,\ \alpha^2,\ \alpha^3,\ \ldots,\ \alpha^{n-1}.
\]
Multiplions ces $n$ quantités par une autre expression $\beta$ de la même
forme. Nous obtiendrons encore un nouveau groupe de quantités
toutes différentes des premières et différentes entre elles. Si les
quantités (A) ne sont pas épuisées, on multipliera encore les
puissances de $\alpha$ par une nouvelle expression $\gamma$, et ainsi de suite.
On voit donc que le nombre $n$ divisera nécessairement le nombre
total des quantités (A). Ce nombre étant $p^\nu-1$, on voit que $n$
divise $p^\nu-1$. De là suit encore que l'on aura
\[
\alpha^{p^\nu-1}=1,\qquad\text{ou bien}\qquad \alpha^{p^\nu}=\alpha.
\]

Ensuite on prouvera, comme dans la théorie des nombres, qu'il
y a des \Example{49}racines primitives $\alpha$ pour lesquelles on ait précisément
$p^\nu-1=n$, et qui reproduisent par conséquent, par l'élévation
aux puissances, toute la suite des autres racines.

Et l'une quelconque de ces racines primitives ne dépendra que
d'une congruence du degré $\nu$, \Example{4}congruence \emph{irréductible}, sans quoi
l'équation en $i$ ne le serait pas non plus, parce que les racines de
la congruence en $i$ sont toutes des puissances de la racine primitive.

On voit ici cette conséquence remarquable que toutes les quantités
algébriques qui peuvent se présenter dans la théorie sont
racines d'équations de la forme
\[
x^{p^\nu}=x.
\]

\NFolio{G}{17}Cette proposition, énoncée algébriquement, est celle-ci: Étant
donnés une fonction $Fx$ et un nombre premier $p$, on peut poser
\[
fx.Fx=x^{p^\nu}-x+p\varphi x,
\]
$fx$ et $\varphi x$ étant des \Example{17}fonctions entières, toutes les fois que la congruence
$Fx=0\ (\mathrm{mod.}\ p)$ sera irréductible.

Si l'on veut avoir toutes les racines d'une pareille congruence
au moyen d'une seule, il suffit d'observer que l'on a généralement
\[
(Fx)^{p^n}=F\bigl(x^{p^n}\bigr)
\]
et que, par conséquent, l'une des racines étant $x$, les autres
seront
\[
x^p,\ x^{p^2},\ \ldots,\ x^{p^{\nu-1}}\Fm.
\]
\Ft{De ce que les racines de la congruence irréductible de degré $\nu$
\[
Fx=0
\]
sont exprimées par la suite
\[
x,\ x^p,\ x^{p^2},\ \ldots,\ x^{p^{\nu-1}},
\]
on aurait tort de conclure que ces racines soient toujours des quantités exprimables
par radicaux. Voici un exemple du contraire:

La congruence irréductible
\[
x^2+x+1=0\pmod 2
\]
donne
\[
x=\frac{-1+\sqrt{-3}}{2},
\]
qui se réduit à
\[
\frac{0}{0}\pmod 2,
\]
formule qui n'apprend rien.}

Il s'agit maintenant de faire voir que, réciproquement à ce que
nous venons de dire, les racines de l'équation ou de la congruence
$x^{p^\nu}=x$ dépendront toutes d'une seule congruence du degré $\nu$.

Soit en effet $i$ une racine d'une congruence irréductible et telle
que toutes les racines de la congruence $x^{p^\nu}=x$ soient fonctions
rationnelles de $i$ (Il est clair qu'ici, comme dans les équations
ordinaires, cette propriété a lieu)\Fn{La proposition générale dont il s'agit ici peut s'énoncer ainsi: Étant donnée
une équation algébrique, on pourra trouver une fonction rationnelle $\theta$ de
toutes ses racines, de telle sorte que, réciproquement, chacune des racines s'exprime
rationnellement en $\theta$. Ce théorème était connu d'Abel, ainsi qu'on peut le
voir par la première Partie du Mémoire que ce célèbre géomètre a laissé sur les
fonctions elliptiques.}.

\NFolio{G}{18}Il est d'abord évident que le degré $\mu$ de la congruence en $i$ ne
saurait être plus petit que $\nu$, sans quoi la congruence
\[
\tag{$\nu$}
x^{p^\nu-1}-1=0
\]
aurait toutes ses racines communes avec la congruence
\[
x^{p^\mu-1}-1=0,
\]
ce qui est absurde, puisque la congruence $(\nu)$ n'a pas de racines
égales, comme on le voit en prenant la dérivée du premier
membre. Je dis maintenant que $\mu$ ne peut non plus être $>\nu$.

En effet, s'il en était ainsi, toutes les racines de la congruence
\[
x^{p^\mu}=x
\]
devraient dépendre rationnellement de celles de la congruence
\[
x^{p^\nu}=x.
\]
Mais il est aisé de voir que, si l'on a
\[
i^{p^\nu}=i,
\]
toute fonction rationnelle $h=fi$ donnera encore
\[
(fi)^{p^\nu}=f\bigl(i^{p^\nu}\bigr)=fi,\qquad\text{d'où}\qquad h^{p^\nu}=h.
\]

Donc toutes les racines de la congruence $x^{p^\mu}=x$ lui seraient
communes avec l'équation $x^{p^\nu}=x$, ce qui est absurde.

Nous savons donc enfin que toutes les racines de l'équation ou
congruence $x^{p^\nu}=x$ dépendent nécessairement d'une \emph{seule} congruence
\emph{irréductible} de degré $\nu$.

Maintenant, pour avoir cette congruence irréductible d'où
dépendent les racines de la congruence $x^{p^\nu}=x$, la méthode la
plus générale sera de délivrer d'abord cette congruence de tous
les facteurs communs qu'elle pourrait avoir avec des congruences
de degré inférieur et de la forme
\[
x^{p^\mu}=x.
\]

On obtiendra ainsi une congruence qui devra se partager en
congruences irréductibles de degré $\nu$. Et, comme on sait exprimer
toutes les racines de chacune de ces congruences irréductibles au
\NFolio{G}{19}moyen d'une seule, il sera aisé de les obtenir toutes par la méthode
de M.~Gauss.

Le plus souvent, cependant, il sera aisé de trouver par le tâtonnement
une congruence irréductible d'un degré donné $\nu$, et l'on
doit en déduire toutes les autres.

Soient, pour exemple, $p=7$, $\nu=3$. Cherchons les racines de
la congruence
\[
\tag{1}
x^{7^3}=x\pmod 7.
\]
J'observe que la congruence
\[
\tag{2}
i^3=2\pmod 7
\]
étant irréductible, et du degré $3$, toutes les racines de la congruence (1)
dépendent rationnellement de celles de la congruence (2),
en sorte que toutes les racines de (1) sont de la
forme
\[
\tag{3}
a+a_1i+a_2i^2\qquad\text{ou bien}\qquad
a+a_1\sqrt[3]{2}+a_2\sqrt[3]{4}.
\]

Il faut maintenant trouver une racine primitive, c'est-à-dire une
forme de l'expression (3) qui, élevée à toutes les puissances,
donne toutes les racines de la congruence
\[
x^{7^3-1}=1,\qquad\text{savoir}\qquad
x^{2^1.3^2.19}=1\pmod 7,
\]
et nous n'avons besoin pour cela que d'avoir une racine primitive
de chaque congruence
\[
x^2=1,\qquad x^{3^2}=1,\qquad x^{19}=1.
\]

La racine primitive de la première est $-1$; celles de $x^{3^2}-1=0$
sont données par les équations
\[
x^3=2,\qquad x^3=4,
\]
en sorte que $i$ est une racine primitive de $x^{3^2}=1$.

Il ne reste qu'à trouver une racine de $x^{19}-1=0$, ou plutôt de
\[
\frac{x^{19}-1}{x-1}=0,
\]
et essayons pour cela si l'on ne peut pas satisfaire à la question
\NFolio{G}{20}en posant simplement $x=a+a_1i$, au lieu de $a+a_1i+a_2i^2$;
nous devrons avoir
\[
(a+a_1i)^{19}=1,
\]
ce qui, en développant par la formule de Newton, et réduisant les
puissances de $a$, de $a_1$ et de $i$, par les formules
\[
a^{m(p-1)}=1,\qquad a_1^{m(p-1)}=1,
\qquad i^3=2,
\]
se réduit à
\[
3\bigl[a-a^4a_1^3+(a^5a_1^2+a^2a_1^5)i^2\bigr]=1,
\]
d'où, en séparant,
\[
3a-3a^4a_1^3=1,\qquad a^5a_1^2+a^2a_1^5=0.
\]

Ces deux dernières équations sont satisfaites en posant $a=-1$,
$a_1=1$. Donc
\[
-1+i
\]
est une racine primitive de $x^{19}=1$. Nous avons trouvé plus haut,
pour racines primitives de $x^2=1$ et de $x^{3^2}=1$, les valeurs $-1$
et $i$; il ne reste plus qu'à multiplier entre elles les trois quantités
\[
-1,\qquad i,\qquad -1+i,
\]
et le produit $i-i^2$ sera une racine primitive de la congruence
\[
x^{7^3-1}=1.
\]

Donc ici l'expression $i-i^2$ jouit de la propriété que, en l'élevant
à toutes les puissances, on obtiendra $7^3-1$ expressions différentes
et de la forme
\[
a+a_1i+a_2i^2.
\]

Si nous voulons avoir la congruence de moindre degré d'où
dépend notre racine primitive, il faut éliminer $i$ entre les deux
équations
\[
i^3=2,\qquad \alpha=i-i^2.
\]
On obtient ainsi
\[
\alpha^3-\alpha+2=0.
\]

Il sera convenable de prendre pour base des imaginaires et de
représenter par $i$ la racine de cette équation, en sorte que
\[
\tag{$i$}
i^3-i+2=0,
\]
\NFolio{G}{21}et l'on aura toutes les imaginaires de la forme
\[
a+a_1i+a_2i^2,
\]
en élevant $i$ à toutes les puissances et réduisant par l'équation $(i)$.

Le principal avantage de la nouvelle théorie que nous venons
d'exposer est de ramener les congruences à la propriété (si utile
dans les équations ordinaires), d'admettre précisément autant de
racines qu'il y a d'unités dans l'ordre de leur degré.

La méthode pour avoir toutes ces racines sera très simple. Premièrement,
on pourra toujours préparer la congruence donnée
$Fx=0$ de manière qu'elle n'ait plus de racines égales, ou,
en d'autres termes, qu'elle n'ait plus de facteur commun avec
$F'x=0$, et le moyen de le faire est évidemment le même que
pour les équations ordinaires.

Ensuite, pour avoir les solutions entières, il suffira, ainsi que
M.~Libri paraît en avoir fait le premier la remarque, de chercher
le plus grand facteur commun à $Fx=0$ et à
$x^{p-1}=1$.

Si maintenant on veut avoir les solutions imaginaires du second
degré, on cherchera le plus grand facteur commun à $Fx=0$
et à $x^{p^2-1}=1$, et, en général, les solutions de l'ordre $\nu$ seront
données par le plus grand commun diviseur à $Fx=0$ et à
$x^{p^\nu-1}=1$.

C'est surtout dans la théorie des permutations, où l'on a sans
cesse besoin de varier la forme des indices, que la considération
des racines imaginaires des congruences paraît indispensable.
Elle donne un moyen simple et facile de reconnaître dans quel
cas une équation primitive est soluble par radicaux, comme je
vais essayer d'en donner en deux mots une idée.

Soit une équation algébrique $fx=0$, de degré $p^\nu$; supposons
que les $p^\nu$ racines soient désignées par $x_k$, en donnant à l'indice $k$
les $p^\nu$ valeurs déterminées par la congruence $k^{p^\nu}=k\pmod p$.

Prenons une fonction quelconque rationnelle $V$ des $p^\nu$ racines $x_k$.
Transformons cette fonction en substituant partout à l'indice $k$
l'indice $(ak+b)^{p^r}$, $a$, $b$, $r$ étant des constantes arbitraires satisfaisant
aux conditions de $a^{p^\nu-1}=1$, $b^{p^\nu}=b\pmod p$ et de $r$ entier.

En donnant aux constantes $a$, $b$, $r$ toutes les valeurs dont elles
sont susceptibles, on obtiendra en tout $p^\nu(p^\nu-1)\nu$ manières de
\NFolio{G}{22}permuter les racines entre elles par des substitutions de la forme
$[x_k,x_{(ak+b)^{p^r}}]$, et la fonction $V$ admettra en général par ces substitutions
$p^\nu(p^\nu-1)\nu$ formes différentes.

Admettons maintenant que l'équation proposée $fx=0$ soit
telle que toute fonction des racines, \Example{19}invariable par les $p^\nu(p^\nu-1)\nu$
permutations que nous venons de construire, ait pour cela même
une valeur numérique rationnelle.

On remarque que, dans ces circonstances, l'équation $fx=0$
sera soluble par radicaux, et, pour parvenir à cette conséquence,
il suffit d'observer que la valeur substituée à $k$, dans chaque
indice, peut se mettre sous les trois formes
\[
(ak+b)^{p^r}
=\bigl[a(k+b^{1}\Sic{b1})\bigr]^{p^r}
=a'k^{p^r}+b''
=a'(k+b')^{p^r}.
\]

Les personnes habituées à la théorie des équations le verront
sans peine.

Cette remarque aurait peu d'importance si je n'étais parvenu à
démontrer que, réciproquement, une équation primitive ne saurait
être soluble par radicaux, à moins de satisfaire aux conditions
que je viens d'énoncer. (J'excepte les équations du neuvième et
du vingt-cinquième degré.)

Ainsi, pour chaque nombre de la forme $p^\nu$, on pourra former
un groupe de permutations tel, que toute fonction des racines
invariable par ces permutations devra admettre une valeur rationnelle
quand l'équation de degré $p^\nu$ sera primitive et soluble par
radicaux.

D'ailleurs, il n'y a que les équations d'un pareil degré $p^\nu$ qui
soient à la fois primitives et solubles par radicaux.

Le théorème général que je viens d'énoncer précise et développe
les conditions que j'avais données dans le \emph{Bulletin} du mois
d'avril. Il indique le moyen de former une fonction des racines
dont la valeur sera rationnelle, toutes les fois que l'équation primitive
de degré $p^\nu$ sera soluble par radicaux, et mène, par conséquent,
aux caractères de résolubilité de ces équations, par
des calculs sinon praticables, du moins qui sont possibles en
théorie.

Il est à remarquer que, dans le cas où $\nu=1$, les diverses valeurs
de $k$ ne sont autre chose que la suite des nombres entiers. Les
\NFolio{G}{23}substitutions de la forme $(x_k,x_{ak+b})$ seront au nombre de $p(p-1)$.

La fonction qui, dans le cas des équations solubles par radicaux,
doit avoir une valeur rationnelle, dépendra, en général,
d'une équation de degré $1.2.3\ldots(p-2)$, à laquelle il faudra,
par conséquent, appliquer la méthode des racines rationnelles.

\Orn

\Division{II. --- Œuvres posthumes.}{\NFolio{G}{25}}
\PaperStart{8}{2}{Lettre à Auguste Chevalier}
\PTitle{Lettre à Auguste Chevalier}{Écrite la veille de la mort de l'auteur. (Insérée en 1832 dans la \emph{Revue encyclopédique}, numéro de septembre, page 568.) \textsc{(J.~Liouville.)}}{}

Mon cher ami,

J'ai fait en Analyse plusieurs choses nouvelles.

Les unes concernent la théorie des équations; les autres, \Example{18}les
fonctions intégrales.

Dans la théorie des équations, j'ai recherché dans quels cas les
équations étaient résolubles par des radicaux, ce qui m'a donné
occasion d'approfondir cette théorie et de décrire toutes les transformations
possibles sur une équation, lors même qu'elle n'est
pas soluble par radicaux.

On pourra faire avec tout cela trois Mémoires.

Le premier est écrit, et, malgré ce qu'en a dit Poisson, je le
maintiens, avec les corrections que j'y ai faites.

Le second contient des applications assez curieuses de la
théorie des équations. Voici le résumé des choses les plus importantes:

\Ord{1} D'après les propositions II et III du premier Mémoire, on
voit une grande différence entre adjoindre à une équation une des
racines d'une équation auxiliaire ou les adjoindre toutes.

Dans les deux cas, le \Example{24}groupe de l'équation se partage \Example{2}par l'adjonction
en groupes tels, que l'on passe de l'un à l'autre par une
même substitution; mais la condition que ces groupes aient les
mêmes substitutions n'a lieu certainement que dans le second
cas. Cela s'appelle la \emph{\Example{5}décomposition propre}.

En d'autres termes, quand un groupe $G$ en contient un autre $H$,
\NFolio{G}{26}le groupe $G$ peut se partager en groupes, que l'on obtient chacun
en opérant sur les permutations de $H$ une même substitution; en
sorte que
\[
G=H+HS+HS'+\ldots.
\]
Et aussi il peut se diviser en groupes qui ont tous les mêmes substitutions,
en sorte que
\[
G=H+TH+T'H+\ldots.
\]

Ces deux genres de décompositions ne coïncident pas ordinairement.
Quand ils coïncident, la décomposition est dite \emph{propre}.

Il est aisé de voir que, quand le groupe d'une équation n'est
susceptible d'aucune décomposition propre, on aura beau transformer
cette équation, les groupes des équations transformées
auront toujours le même nombre de permutations.

Au contraire, quand le groupe d'une équation est susceptible
d'une décomposition propre, en sorte qu'il se partage en $M$
groupes de $N$ permutations, on pourra résoudre l'équation donnée
au moyen de deux équations: l'une aura un groupe de $M$ permutations,
l'autre un de $N$ permutations.

Lors donc qu'on aura épuisé sur le groupe d'une équation tout
ce qu'il y a de décompositions propres possibles sur ce groupe,
on arrivera à des groupes qu'on pourra transformer, mais dont
les permutations seront toujours en même nombre.

Si ces groupes ont chacun un nombre premier de permutations,
l'équation sera soluble par radicaux; sinon, non.

Le plus petit nombre de permutations que puisse avoir un
\Example{25}groupe indécomposable, quand ce nombre n'est pas premier,
est $5.4.3$.

\Ord{2} Les décompositions les plus simples sont celles qui ont lieu
par la méthode de M.~Gauss.

Comme ces décompositions sont évidentes, même dans la forme
actuelle du groupe de l'équation, il est inutile de s'arrêter longtemps
sur cet objet.

Quelles décompositions sont praticables sur une équation qui
ne se simplifie pas par la méthode de M.~Gauss?

J'ai appelé \emph{primitives} les équations qui ne peuvent se simplifier
par la méthode de M.~Gauss; non que ces équations soient
\NFolio{G}{27}réellement indécomposables, puisqu'elles peuvent même se
résoudre par radicaux.

Comme lemme à la théorie des équations primitives solubles
par radicaux, j'ai mis en juin 1830, dans le \emph{Bulletin de Férussac},
une analyse sur les imaginaires de la théorie des nombres.

On trouvera ci-jointe\Fn{Galois parle des manuscrits, jusqu'ici inédits, que nous publions. \textsc{(J.~Liouville.)}}
la démonstration des théorèmes suivants:

\Ord{1} Pour qu'une équation primitive soit soluble par radicaux,
elle doit être du degré $p^{\nu}$, $p$ étant premier.

\Ord{2} Toutes les permutations d'une pareille équation sont de la
forme
\[
x_{k,l,m,\ldots}\ \big|\
x_{ak+bl+cm+\ldots+h,\;a'k+b'l+c'm+\ldots+h',\;a''k+\ldots,\ldots},
\]
$k$, $l$, $m$, \ldots\ étant $\nu$ indices, qui, prenant chacun $p$ valeurs, indiquent
toutes les racines. Les indices sont pris suivant le module $p$;
c'est-à-dire que la racine sera la même quand on ajoutera à l'un
des indices un multiple de $p$.

Le groupe qu'on obtient en opérant toutes les substitutions de
cette forme linéaire contient, en tout,
\[
p^{\nu}(p^{\nu}-1)(p^{\nu}-p)\ldots(p^{\nu}-p^{\nu-1})\text{ permutations.}
\]

Il s'en faut que, dans cette généralité, les équations qui lui
répondent soient solubles par radicaux.

La condition que j'ai indiquée dans le \emph{Bulletin de Férussac}
pour que l'équation soit soluble par radicaux est trop restreinte;
il y a peu d'exceptions, mais il y en a.

La dernière application de la théorie des équations est relative
aux \Example{13}équations modulaires des fonctions elliptiques.

On sait que le groupe de l'équation qui a pour racines les sinus
de l'amplitude des $p^2-1$ divisions d'une période est celui-ci:
\[
x_{k,l},\qquad x_{ak+bl,\;ck+dl};
\]
par conséquent l'équation modulaire correspondante aura pour
groupe
\[
x_{\frac{k}{l}},\qquad x_{\frac{ak+bl}{ck+dl}},
\]
\NFolio{G}{28}dans laquelle $\dfrac{k}{l}$ peut avoir les $p+1$ valeurs
\[
\infty,\ 0,\ 1,\ 2,\ \ldots,\ p-1.
\]
Ainsi, en convenant que $k$ peut être infini, on peut écrire simplement
\[
x_k,\qquad x_{\frac{ak+b}{ck+d}}.
\]

En donnant à $a$, $b$, $c$, $d$ toutes les valeurs, on obtient
\[
(p+1)p(p-1)\text{ permutations.}
\]

Or ce groupe se décompose \emph{proprement} en deux groupes,
dont les substitutions sont
\[
x_k,\qquad x_{\frac{ak+b}{ck+d}},
\]
$ad-bc$ étant un \Example{52}résidu quadratique de $p$.

Le groupe ainsi simplifié est de
\[
(p+1)p\frac{p-1}{2}\text{ permutations.}
\]

Mais il est aisé de voir qu'il n'est plus décomposable proprement,
à moins que $p=2$, ou $p=3$.

Ainsi, de quelle\Sic{quelle} manière que l'on transforme l'équation, son
groupe aura toujours le même nombre de permutations.

Mais il est curieux de savoir si le degré peut s'abaisser.

Et d'abord il ne peut s'abaisser plus bas que $p$, puisqu'une
équation de degré moindre que $p$ ne peut avoir $p$ pour facteur
dans le nombre des permutations de son groupe.

Voyons donc si l'équation de degré $p+1$, dont les racines $x_k$
s'indiquent en donnant à $k$ toutes les valeurs, y compris l'infini,
et dont le groupe a pour substitutions
\[
x_k,\qquad x_{\frac{ak+b}{ck+d}},
\]
$ad-bc$ étant un carré, peut s'abaisser au degré $p$.

Or il faut pour cela que le groupe se décompose (improprement,
s'entend) en $p$ groupes de $(p+1)\dfrac{p-1}{2}$ permutations
chacun.

\NFolio{G}{29}Soient $0$ et $\infty$ \Example{39}deux lettres conjointes dans l'un de ces groupes.
Les substitutions qui ne font pas changer $0$ et $\infty$ de place seront
de la forme
\[
x_k,\qquad x_{m^2k}.
\]

Donc si $M$ est la lettre conjointe de $1$, la lettre conjointe de $m^2$
sera $m^2M$. Quand $M$ est un carré, on aura donc $M^2=1$. Mais
cette simplification ne peut avoir lieu que pour $p=5$.

Pour $p=7$ on trouve un groupe de $(p+1)\dfrac{p-1}{2}$ permutations,
où
\[
\infty,\ 1,\ 2,\ 4
\]
ont respectivement pour lettres conjointes
\[
0,\ 3,\ 6,\ 5.
\]
Ce groupe a ses substitutions de la forme
\[
x_k,\qquad x_{a\frac{k-b}{k-c}},
\]
$b$ étant la lettre conjointe de $c$, et $a$ une lettre qui est résidu ou
non résidu en même temps que $c$.

Pour $p=11$, les mêmes substitutions auront lieu avec les
mêmes notations,
\[
\infty,\ 1,\ 3,\ 5\Sic{p29five},\ 5,\ 9
\]
ayant respectivement pour conjointes
\[
0,\ 2,\ 6,\ 8,\ 10,\ 7.
\]

Ainsi, pour le cas de $p=5$, $7$, $11$, l'équation modulaire
s'abaisse au degré $p$.

En toute rigueur, cette équation\Sic{p29eq} n'est pas possible dans les cas
plus élevés.

Le troisième Mémoire concerne les intégrales.

On sait qu'une somme de termes d'une même fonction elliptique
se réduit toujours à un seul terme, plus des quantités algébriques
ou logarithmiques.

Il n'y a pas d'autres fonctions pour lesquelles cette propriété
ait lieu.

Mais des propriétés absolument semblables y suppléent dans
toutes les intégrales de fonctions algébriques.

\NFolio{G}{30}On traite à la fois toutes les intégrales dont la différentielle est
une fonction de la variable et d'une même fonction irrationnelle
de la variable, que cette irrationnelle soit ou ne soit pas un radical,
qu'elle s'exprime ou ne s'exprime pas par des radicaux.

On trouve que le nombre des périodes distinctes de l'intégrale
la plus générale relative à une irrationnelle donnée est toujours
un nombre pair.

Soit $2n$ ce nombre, on aura le théorème suivant:

Une somme quelconque de termes se réduit à $n$ termes, plus
des quantités algébriques et logarithmiques.

Les fonctions de première espèce sont celles pour lesquelles la
partie algébrique et logarithmique est nulle.

Il y en a $n$ distinctes.

Les fonctions de seconde espèce sont celles pour lesquelles la
partie complémentaire est purement algébrique.

Il y en a $n$ distinctes.

On peut supposer que les différentielles des autres fonctions
ne soient jamais infinies qu'une fois pour $x=a$, et, de plus, que
leur partie complémentaire se réduise à un seul logarithme, $\log P$,
$P$ étant une quantité algébrique. En désignant par $\Pi(x,a)$ ces
fonctions, on aura le théorème
\[
\Pi(x,a)-\Pi(a,x)=\sum \varphi a.\psi x,
\]
$\varphi a$ et $\psi x$ étant des fonctions de première et de seconde espèce.

On en déduit, en appelant $\Pi(a)$ et $\psi$ les périodes de $\Pi(x,a)$
et $\psi x$ relatives à une même révolution de $x$,
\[
\Pi(a)=\sum\psi\times\varphi a.
\]
Ainsi les périodes des fonctions de troisième espèce s'expriment
toujours en fonction de première et de seconde espèce.

On peut en déduire aussi des théorèmes analogues au théorème
de Legendre
\[
FE'+EF'-FF'=\frac{\pi}{2}.
\]

La réduction des fonctions de troisième espèce à des intégrales
définies, qui est la plus belle découverte de M.~Jacobi, n'est pas
praticable, hors le cas des fonctions elliptiques.

La multiplication des fonctions intégrales par un nombre entier
\NFolio{G}{31}est toujours possible, comme l'addition, au moyen d'une équation
de degré $n$ dont les racines sont les valeurs à substituer dans
l'intégrale pour avoir les termes réduits.

L'équation qui donne la division des périodes en $p$ parties
égales est du degré $p^{2n}-1$. Son groupe a en tout
\[
(p^{2n}-1)(p^{2n}-p)\ldots(p^{2n}-p^{2n-1})\text{ permutations.}
\]

L'équation qui donne la division d'une somme de $n$ termes
en $p$ parties égales est du degré $p^{2n}$. Elle est soluble par radicaux.

\emph{De la transformation.} --- On peut d'abord, en suivant des raisonnements
analogues à ceux qu'Abel a consignés dans son dernier
Mémoire, démontrer que si, dans une même relation entre
des intégrales, on a les deux fonctions
\[
\int \Phi(x,X)\,dx,\qquad \int \Psi(y,Y)\,dy,
\]
la dernière intégrale ayant $2n$ périodes, il sera permis de supposer
que $y$ et $Y$ s'expriment moyennant une seule équation de
degré $n$ en fonction de $x$ et de $X$.

D'après cela on peut supposer que les transformations aient
lieu constamment entre deux intégrales seulement, puisqu'on
aura évidemment, en prenant une fonction quelconque rationnelle
de $y$ et de $Y$,
\[
\sum\!\int f(y,Y)\,dy=\int F(x,X)\,dx+\text{ une quant. alg. et log.}
\]

Il y aurait sur cette équation des réductions évidentes dans le
cas où les intégrales de l'un et de l'autre membre n'auraient pas
toutes deux le même nombre de périodes.

Ainsi nous n'avons à comparer que des intégrales qui aient
toutes deux le même nombre de périodes.

On démontrera que le plus petit degré d'irrationnalité de deux
pareilles intégrales ne peut être plus grand pour l'une que pour
l'autre.

On fera voir ensuite qu'on peut toujours transformer une intégrale
donnée en une autre dans laquelle une période de la première
soit divisée par le nombre premier $p$, et les $2n-1$ autres
restent les mêmes.

\NFolio{G}{32}Il ne restera donc à comparer que des intégrales où les périodes
seront les mêmes de part et d'autre, et telles, par conséquent,
que $n$ termes de l'une s'expriment sans autre équation qu'une
seule du degré $n$, au moyen de ceux de l'autre, et réciproquement.
Ici nous ne savons rien.

Tu sais, mon cher Auguste, que ces sujets ne sont pas les seuls
que j'aie explorés. Mes principales méditations, depuis quelque
temps, étaient dirigées sur l'application à l'analyse transcendante
de la théorie de l'ambiguïté. Il s'agissait de voir \emph{a priori}, dans
une relation entre des quantités ou fonctions transcendantes,
quels échanges on pouvait faire, quelles quantités on pouvait
substituer aux quantités données, sans que la relation pût cesser
d'avoir lieu. Cela fait reconnaître de suite l'impossibilité de beaucoup
d'expressions que l'on pourrait chercher. Mais je n'ai pas le
temps, et mes idées ne sont pas encore bien développées sur ce
terrain, qui est immense.

Tu feras imprimer cette Lettre dans la \emph{Revue encyclopédique}.

Je me suis souvent hasardé dans ma vie à avancer des propositions
dont je n'étais pas sûr; mais tout ce que j'ai écrit là est depuis
bientôt un an dans ma tête, et il est trop de mon intérêt de
ne pas me tromper pour qu'on me soupçonne d'énoncer des théorèmes
dont je n'aurais pas la démonstration complète.

Tu prieras publiquement Jacobi ou Gauss de donner leur avis,
non sur la vérité, mais sur l'importance des théorèmes.

Après cela, il y aura, j'espère, des gens qui trouveront leur
profit à déchiffrer tout ce gâchis.

Je t'embrasse avec effusion.

\Signed{\textsc{E.~Galois.}}

\Dated{Le 29 mai 1832.}

\Orn

\PaperStart{9}{2}{Mémoire sur les conditions de résolubilité des équations par radicaux}
\NFolio{G}{33}\PTitle{Mémoire sur les conditions de résolubilité des équations par radicaux}{Ce Mémoire et le suivant ont été retrouvés dans les papiers de Galois et
publiés pour la première fois en 1846 par Liouville, qui les avait fait précéder de
la note suivante:

«~En insérant dans leur Recueil la lettre qu'on vient de lire, les éditeurs de la
\emph{Revue encyclopédique} annonçaient qu'ils publieraient prochainement les manuscrits
laissés par Galois. Mais cette promesse n'a pas été tenue. M.~Auguste Chevalier
avait cependant préparé le travail. Il nous a remis et l'on trouvera dans
les feuilles qui vont suivre:

~»~\Ord{1} Un Mémoire entier sur les conditions de résolubilité des équations par
radicaux, avec l'application aux équations de degré premier;

~»~\Ord{2} Un fragment d'un second Mémoire où Galois traite de la théorie générale
des équations qu'il nomme \emph{primitives}.

~»~Nous avons conservé la plupart des notes que M.~Auguste Chevalier avait
jointes aux Mémoires dont nous venons de parler. Ces notes sont toutes marquées
des initiales A.~Ch. Les notes non signées sont de Galois lui-même.

~»~Nous compléterons cette publication par quelques autres morceaux extraits
des papiers de Galois, et qui, sans avoir une grande importance, pourront cependant
encore être lus avec intérêt par les géomètres.~»

Les extraits dont parle Liouville dans la dernière phrase de cette note n'ont
jamais été publiés.}{}

Le Mémoire ci-joint\Fn{J'ai jugé convenable de placer en tête de ce Mémoire la préface qu'on va
lire, bien que je l'aie trouvée biffée dans le manuscrit. \textsc{(A.~Ch.)}} est extrait d'un Ouvrage que j'ai eu
l'honneur de présenter à l'Académie il y a un an. Cet Ouvrage
n'ayant pas été compris, les propositions qu'il renferme ayant été
révoquées en doute, j'ai dû me contenter de donner, sous forme
synthétique, les principes généraux et une \emph{seule} application de
ma théorie. Je supplie mes juges de lire du moins avec attention
ce peu de pages.

On trouvera ici une \emph{condition} générale à laquelle \emph{satisfait
toute équation soluble par radicaux}, et qui réciproquement
assure leur résolubilité. On en fait l'application seulement aux
\NFolio{G}{34}équations dont le degré est un nombre premier. Voici le théorème
donné par notre analyse:

\emph{Pour qu'une équation de degré premier, qui n'a pas de diviseurs
commensurables, soit soluble par radicaux, il \emph{faut} et
il \emph{suffit} que toutes les racines soient des fonctions rationnelles
de deux quelconques d'entre elles.}

Les autres applications de la théorie sont elles-mêmes autant
de théories particulières. Elles nécessitent d'ailleurs l'emploi de
la théorie des nombres, et d'un algorithme particulier: nous les
réservons pour une autre occasion. Elles sont en partie relatives
aux équations modulaires de la théorie des fonctions elliptiques,
que nous démontrons ne pouvoir se résoudre par radicaux.

\Dated{Ce 16 janvier 1831.}

\Signed{\textsc{E.~Galois.}}

\HEAD{Principes.}

Je commencerai par établir quelques définitions et une suite de
lemmes qui sont tous connus.

\emph{Définitions.} --- Une équation est dite \emph{réductible} quand elle
admet des diviseurs rationnels; \emph{irréductible} dans le cas contraire.

Il faut ici expliquer ce qu'on doit entendre par le mot \emph{rationnel},
car il se représentera souvent.

Quand l'équation a \emph{tous} ses coefficients numériques et rationnels,
cela veut dire simplement que l'équation peut se décomposer
en facteurs qui aient leurs coefficients numériques et rationnels.

Mais quand les coefficients d'une équation ne seront \emph{pas tous}
numériques et rationnels, alors il faudra entendre par diviseur
rationnel un diviseur dont les coefficients s'exprimeraient en
fonction rationnelle des coefficients de la proposée.\Sic{p34two}

Il y a plus: on pourra convenir de regarder comme rationnelle
toute fonction rationnelle d'un certain nombre de quantités déterminées,
supposées connues \emph{a priori}. Par exemple, on pourra
\NFolio{G}{35}choisir une certaine racine d'un nombre entier, et regarder comme
rationnelle toute fonction rationnelle de ce radical.

Lorsque nous conviendrons de regarder ainsi comme connues
de certaines quantités, nous dirons que \Example{1}nous les \emph{adjoignons} à
l'équation qu'il s'agit de résoudre. Nous dirons que ces quantités
sont \emph{adjointes} à l'équation.

Cela posé, nous appellerons \emph{rationnelle} toute quantité qui
s'exprimera en fonction rationnelle des coefficients de l'équation
et d'un certain nombre de quantités \emph{adjointes} à l'équation et
convenues arbitrairement.

Quand nous nous servirons \Example{8}d'équations auxiliaires, elles seront
rationnelles, si leurs coefficients sont rationnels en notre sens.

On voit, au surplus, que les propriétés et les difficultés d'une
équation peuvent être tout à fait différentes suivant les quantités
qui lui sont adjointes. Par exemple, l'adjonction d'une quantité
peut rendre réductible une équation irréductible.

Ainsi, quand on adjoint à l'équation
\[
\frac{x^{n}-1}{x-1}=0.\Sic{dot35}
\]
où $n$ est premier, une racine d'une des équations auxiliaires de
M.~Gauss, cette équation se décompose en facteurs et devient, par
conséquent, réductible.

\Example{57}Les substitutions sont le \Example{45}passage d'une permutation à l'autre.

La permutation d'où l'on part pour indiquer les substitutions
est toute arbitraire, quand il s'agit de fonctions; car il n'y a aucune
raison pour que, dans une fonction de plusieurs lettres, une
lettre occupe un rang plutôt qu'un autre.

Cependant, comme on ne peut guère se former l'idée d'une
substitution sans se former celle d'une permutation, nous ferons,
dans le langage, un emploi fréquent des permutations, et nous ne
considérerons les substitutions que comme le passage d'une permutation
à une autre.

Quand nous voudrons grouper des substitutions, nous les ferons
toutes provenir d'une même permutation.

Comme il s'agit toujours de questions où la disposition primitive
des lettres n'influe en rien dans les groupes que nous considérerons,
on devra avoir les mêmes substitutions, quelle que soit
\NFolio{G}{36}la permutation d'où l'on sera parti. Donc, si dans un pareil
groupe on a les substitutions $S$ et $T$, on est sûr d'avoir la substitution $ST$.

Telles sont les définitions que nous avons cru devoir rappeler.

\textsc{Lemme I.} --- \emph{\Example{11}Une équation irréductible ne peut avoir aucune
racine commune avec une équation rationnelle, sans la diviser.}

Car le plus grand commun diviseur entre l'équation irréductible
et l'autre équation sera encore rationnel; donc, etc.

\textsc{Lemme II.} --- \emph{Étant donnée une équation quelconque, qui
n'a pas de racines égales, dont les racines sont $a,b,c,\ldots$, on
peut toujours former une fonction $V$ des racines, telle qu'aucune
des valeurs que l'on obtient en permutant dans cette fonction
les racines de toutes manières, ne soit égale à une autre.}

Par exemple, on peut prendre
\[
V=Aa+Bb+Cc+\ldots,
\]
$A,B,C$ étant des nombres entiers convenablement choisis.

\textsc{Lemme III.} --- \emph{La fonction $V$ étant choisie comme il est indiqué
dans l'article précédent, elle jouira de cette propriété,
que toutes les racines de l'équation proposée s'exprimeront rationnellement
en fonction de $V$.}

En effet, soit
\[
V=\varphi(a,b,c,d,\ldots),
\]
ou bien
\[
V-\varphi(a,b,c,d,\ldots)=0.
\]
Multiplions entre elles toutes les équations semblables, que l'on
obtient en permutant dans celles-ci toutes les lettres, la première
seulement restant fixe; il viendra une expression suivante:
\[
\begin{split}
&[V-\varphi(a,b,c,d,\ldots)]
[V-\varphi(a,c,b,d,\ldots)]\\
&\qquad [V-\varphi(a,b,d,c,\ldots)]\ldots,
\end{split}
\]
symétrique en $b,c,d,\ldots$, laquelle pourra, par conséquent,
s'écrire en fonction de $a$. Nous aurons donc une équation de la
forme
\[
F(V,a)=0.
\]
\NFolio{G}{37}Or je dis que de là on peut tirer la valeur de $a$. Il suffit pour cela
de chercher la solution commune à cette équation et à la proposée.
Cette solution est la seule commune, car on ne peut avoir,
par exemple,
\[
F(V,b)=0,
\]
cette équation ayant un facteur commun avec l'équation semblable,
sans quoi l'une des fonctions $\varphi(a,\ldots)$ serait égale à
l'une des fonctions $\varphi(b,\ldots)$; ce qui est contre l'hypothèse.

Il suit de là que $a$ s'exprime en fonction rationnelle de $V$, et il
en est de même des autres racines.

Cette proposition\Fn{Il est remarquable que de cette proposition on peut conclure que toute
équation dépend d'une équation auxiliaire telle, que toutes les racines de cette
nouvelle équation soient des fonctions rationnelles les unes des autres; car
l'équation auxiliaire en $V$ est dans ce cas.

Au surplus, cette remarque est purement curieuse. En effet, une équation qui
a cette propriété n'est pas, en général, plus facile à résoudre qu'une autre.} est citée sans démonstration par Abel,
dans le Mémoire posthume sur les fonctions elliptiques.

\textsc{Lemme IV.} --- \emph{Supposons que l'on ait formé l'équation en $V$,
et que l'on ait pris l'un de ses facteurs irréductibles, en sorte
que $V$ soit racine d'une équation irréductible. Soient $V,V',V'',\ldots$
les racines de cette équation irréductible. Si $a=f(V)$
est une des racines de la proposée, $f(V')$ de même sera une racine
de la proposée.}

En effet, en multipliant entre eux tous les facteurs de la forme
$V-\varphi(a,b,c,\ldots,d)$, où l'on aura opéré sur les lettres toutes
les permutations possibles, on aura une équation rationnelle en $V$,
laquelle se trouvera nécessairement divisible par l'équation en
question; donc $V'$ doit s'obtenir par l'échange des lettres dans la
fonction $V$. Soit $F(V,a)=0$ l'équation qu'on obtient en permutant
dans $V$ toutes les lettres, hors la première. On aura donc
$F(V',b)=0$, $b$ pouvant être égal à $a$, mais étant certainement
l'une des racines de l'équation proposée; par conséquent, de
même que de la proposée et de $F(V,a)=0$ est résulté $a=f(V)$,
de même il résultera de la proposée et de $F(V',b)=0$ combinées,
la suivante $b=f(V')$.

\HEAD{\NFolio{G}{38}Proposition I.}

\textsc{Théorème.} --- \ItEmph{Soit une équation donnée, dont $a,b,c,\ldots$
sont les $m$ racines. Il y aura toujours un groupe de permutations
des lettres $a,b,c,\ldots$ qui jouira de la propriété suivante:\par

\Ord{1} Que toute fonction des racines, invariable\Fn{Nous appelons ici invariable non seulement une fonction dont la forme est
invariable par les substitutions des racines entre elles, mais encore celle dont la
valeur numérique ne varierait pas par ces substitutions. Par exemple, si $Fx=0$
est une équation, $Fx$ est une fonction des racines qui ne varie par aucune permutation.

Quand nous disons qu'une fonction est rationnellement connue, nous voulons
dire que sa valeur numérique est exprimable en fonction rationnelle des coefficients
de l'équation et des quantités adjointes.} par les substitutions
de ce groupe, soit rationnellement connue;\par

\Ord{2} Réciproquement, que toute fonction des racines, déterminable
rationnellement, soit invariable par les substitutions.\par}

(Dans le cas des équations algébriques, ce groupe n'est autre
chose que l'ensemble des $1.2.3\ldots m$ permutations possibles
sur les $m$ lettres, puisque, dans ce cas, les \Example{20}fonctions symétriques
sont seules déterminables rationnellement.)

(Dans le cas de l'équation $\dfrac{x^{n}-1}{x-1}=0$, si l'on suppose $a=r$,
$b=r^{g}$, $c=r^{g^{2}},\ldots$, $g$ étant une racine primitive, le groupe de
permutations sera simplement celui-ci:
\[
\begin{array}{c}
abcd\ldots k,\\
bcd\ldots ka,\\
cd\ldots kab,\\
\ldots\ldots\ldots\\
kabc\ldots i;
\end{array}
\]
dans ce cas particulier, le nombre des permutations est égal au
degré de l'équation, et la même chose aurait lieu dans les équations
dont toutes les racines seraient des fonctions rationnelles
les unes des autres.)

\emph{Démonstration.} --- Quelle que soit l'équation donnée, on pourra
trouver une fonction rationnelle $V$ des racines, telle que toutes
\NFolio{G}{39}les racines soient fonctions rationnelles de $V$. Cela posé, considérons
l'équation irréductible dont $V$ est racine (lemmes III et IV).
Soient $V,V',V'',\ldots,V^{(n-1)}$ les racines de cette équation.

Soient $\varphi V,\varphi_{1}V,\varphi_{2}V,\ldots,\varphi_{m-1}V$ les racines de la proposée.

Écrivons les $n$ permutations suivantes des racines:
\[
\begin{array}{c@{\quad}ccccc}
(V)&\varphi V&\varphi_{1}V&\varphi_{2}V&\ldots&\varphi_{m-1}V,\\
(V')&\varphi V'&\varphi_{1}V'&\varphi_{2}V'&\ldots&\varphi_{m-1}V',\\
(V'')&\varphi V''&\varphi_{1}V''&\varphi_{2}V''&\ldots&\varphi_{m-1}V'',\\
\ldots&\ldots&\ldots&\ldots&\ldots&\ldots,\\
(V^{(n-1)})&\varphi V^{(n-1)}&\varphi_{1}V^{(n-1)}&\varphi_{2}V^{(n-1)}&\ldots&\varphi_{m-1}V^{(n-1)}:
\end{array}
\]
je dis que ce groupe de permutations jouit de la propriété énoncée.

En effet:

\Ord{1} Toute fonction $F$ des racines, invariable par les substitutions
de ce groupe, pourra être écrite ainsi: $F=\psi V$, et l'on aura
\[
\psi V=\psi V'=\psi V''=\ldots=\psi V^{(n-1)}.
\]
La valeur de $F$ pourra donc se déterminer rationnellement.

\Ord{2} Réciproquement, si une fonction $F$ est déterminable rationnellement,
et que l'on pose $F=\psi V$, on devra avoir
\[
\psi V=\psi V'=\psi V''=\ldots=\psi V^{(n-1)},
\]
puisque l'équation en $V$ n'a pas de diviseur commensurable et que
$V$ satisfait à l'équation $F=\psi V$, $F$ étant une quantité rationnelle.
Donc la fonction $F$ sera nécessairement invariable par les substitutions
du groupe écrit ci-dessus.

Ainsi, ce groupe jouit de la double propriété dont il s'agit dans
le théorème proposé. Le théorème est donc démontré.

Nous appellerons \emph{groupe de l'équation} le groupe en question.

\emph{Scolie I.} --- Il est évident que, dans le groupe de permutations
dont il s'agit ici, la disposition des lettres n'est point à considérer,
mais seulement les substitutions de lettres par lesquelles on passe
d'une permutation à l'autre.

Ainsi l'on peut se donner arbitrairement une première permutation,
pourvu que les autres permutations s'en déduisent toujours
par les mêmes substitutions de lettres. Le nouveau groupe ainsi
formé jouira évidemment des mêmes propriétés que le premier,
\NFolio{G}{40}puisque, dans le théorème précédent, il ne s'agit que des substitutions
que l'on peut faire dans les fonctions.

\emph{Scolie II.} --- Les substitutions sont indépendantes même du
nombre des racines.

\HEAD{Proposition II.}

\textsc{Théorème}\Fn{Dans l'énoncé du théorème, après ces mots: \emph{la racine $r$ d'une équation
auxiliaire irréductible}, Galois avait mis d'abord ceux-ci: \emph{de degré $p$ premier},
qu'il a effacés plus tard. De même, dans la démonstration, au lieu de $r,r',r'',\ldots$
\emph{étant d'autres valeurs de} $r$, la rédaction primitive portait: $r,r',r'',\ldots$
\emph{étant les diverses valeurs de} $r$. Enfin on trouve à la marge du manuscrit la
note suivante de l'auteur:

«~Il y a quelque chose à compléter dans cette démonstration. Je n'ai pas le
temps.~»

Cette ligne a été jetée avec une grande rapidité sur le papier; circonstance
qui, jointe aux mots: «~Je n'ai pas le temps~», me fait penser que Galois a relu
son Mémoire pour le corriger avant d'aller sur le terrain. \textsc{(A.~Ch.)}}. --- \emph{Si l'on adjoint à une équation donnée la
racine $r$ d'une équation auxiliaire irréductible, \Ord{1} il arrivera
de deux choses l'une: ou bien le groupe de l'équation ne sera
pas changé, ou bien il se partagera en $p$ groupes appartenant
chacun à l'équation proposée respectivement quand on lui adjoint
chacune des racines de l'équation auxiliaire; \Ord{2} ces
groupes jouiront de la propriété remarquable, que l'on passera
de l'un à l'autre en opérant dans toutes les permutations du
premier une même substitution de lettres.}

\Ord{1} Si, après l'adjonction de $r$, l'équation en $V$, dont il est
question plus haut, reste irréductible, il est clair que le groupe
de l'équation ne sera pas changé. Si, au contraire, elle se réduit,
alors l'équation en $V$ se décomposera en $p$ facteurs, tous de même
degré et de la forme
\[
f(V,r)\times f(V,r')\times f(V,r'')\times\ldots,
\]
$r,r',r'',\ldots$ étant d'autres valeurs de $r$. Ainsi, le groupe de
l'équation proposée se décomposera aussi en groupes chacun
d'un même nombre de permutations, puisque à chaque valeur
de $V$ correspond une permutation. Ces groupes seront respecti\NFolio{G}{41}vement ceux de l'équation proposée, quand on lui adjoindra successivement
$r,r',r'',\ldots$.

\Ord{2} Nous avons vu plus haut que toutes les valeurs de $V$ étaient
des fonctions rationnelles les unes des autres. D'après cela, supposons
que, $V$ étant une racine de $f(V,r)=0$, $F(V)$ en soit une
autre; il est clair que de même si $V'$ est une racine de $f(V,r')=0$,
$F(V')$ en sera une autre; car on aura
\[
f[F(V),r]=\text{une fonction divisible par }f(V,r).
\]

Donc (\emph{lemme}~1)
\[
f[F(V'),r']=\text{une fonction divisible par }f(V',r').
\]

Cela posé, je dis que l'on obtient le groupe relatif à $r'$ en opérant
partout dans le groupe relatif à $r$ une même substitution de
lettres.

En effet, si l'on a, par exemple,
\[
\varphi_{\mu}F(V)=\varphi_{\nu}(V),
\]
on aura encore (\emph{lemme I}),
\[
\varphi_{\mu}F(V')=\varphi_{\nu}(V').
\]
Donc, pour passer de la permutation $[F(V)]$ à la permutation
$[F(V')]$, il faut faire la même substitution que pour passer de la
permutation $(V)$ à la permutation $(V')$.

Le théorème est donc démontré.

\HEAD{Proposition III.}

\textsc{Théorème.} --- \emph{Si l'on adjoint à une équation \emph{toutes} les racines
d'une équation auxiliaire, les groupes dont il est question
dans le théorème II jouiront, de plus, de cette propriété que
les substitutions sont les mêmes dans chaque groupe.}

On trouvera la démonstration\Fn{Dans le manuscrit, l'énoncé du théorème qu'on vient de lire se trouve en
marge et en remplace un autre que Galois avait écrit avec sa démonstration sous
le même titre: \emph{Proposition III}. Voici le texte primitif: \textsc{Théorème.} --- \emph{Si l'équation en $r$ est de la forme $r^{p}=A$, et que les racines $p^{\text{ièmes}}$ de l'unité se trouvent
au nombre des quantités précédemment adjointes, les $p$ groupes dont il est
question dans le Théorème II jouiront, de plus, de cette propriété que les
substitutions de lettres par lesquelles on passe d'une permutation à une
autre dans chaque groupe soient les mêmes pour tous les groupes.} En effet,
dans ce cas, il revient au même d'adjoindre à l'équation telle ou telle valeur
de $r$. Par conséquent, ses propriétés doivent être les mêmes après l'adjonction de
telle ou telle valeur. Ainsi son groupe doit être le même quant aux substitutions
(Proposition I, scolie). Donc, etc.

Tout cela est effacé avec soin; le nouvel énoncé porte la date 1832 et montre,
par la manière dont il est écrit, que l'auteur était extrêmement pressé, ce qui
confirme l'assertion que j'ai avancée dans la Note précédente. \textsc{(A.~Ch.)}}.
\NFolio{G}{42}

\HEAD{Proposition IV.}

\textsc{Théorème.} --- \emph{Si l'on adjoint à une équation la valeur \emph{numérique}
d'une certaine fonction de ses racines, le groupe de
l'équation s'abaissera de manière à n'avoir plus d'autres
permutations que celles par lesquelles cette fonction est invariable.}

En effet, d'après la proposition I, toute fonction connue doit
être invariable par les permutations du groupe de l'équation.

\HEAD{Proposition V.}

\textsc{Problème.} --- \emph{Dans quel cas une équation est-elle soluble par
de simples radicaux?}

J'observerai d'abord que, pour résoudre une équation, il faut
successivement abaisser son groupe jusqu'à ne contenir plus
qu'une seule permutation. Car, quand une équation est résolue,
une fonction quelconque de ses racines est connue, même quand
elle n'est invariable par aucune permutation.

Cela posé, cherchons à quelle condition doit satisfaire le groupe
d'une équation, pour qu'il puisse s'abaisser ainsi par l'adjonction
de quantités radicales.

Suivons la marche des opérations possibles dans cette solution,
en considérant comme opérations distinctes l'extraction de chaque
racine de degré premier.

\NFolio{G}{43}Adjoignons à l'équation le premier radical extrait dans la solution.
Il pourra arriver deux cas: ou bien, par l'adjonction de ce
radical, le groupe des permutations de l'équation sera diminué; ou
bien, cette extraction de racine n'étant qu'une simple préparation,
le groupe restera le même.

Toujours sera-t-il qu'après un certain nombre \emph{fini} d'extractions
de racines, le groupe devra se trouver diminué, sans quoi l'équation
ne serait pas soluble.

Si, arrivé à ce point, il y avait plusieurs manières de diminuer le
groupe de l'équation proposée par une simple extraction de racine,
il faudrait, pour ce que nous allons dire, considérer seulement un
radical du degré le moins haut possible parmi tous les simples
radicaux, qui sont tels que la connaissance de chacun d'eux
diminue le groupe de l'équation.

Soit donc $p$ le nombre premier qui représente ce degré minimum,
en sorte que par une extraction de racine de degré $p$, on
diminue le groupe de l'équation.

Nous pouvons toujours supposer, du moins pour ce qui est
relatif au groupe de l'équation, que, parmi les quantités adjointes
précédemment à l'équation, se trouve une racine $p^{\text{ième}}$ \Example{48}de l'unité, $\alpha$.
Car, comme cette expression s'obtient par des extractions de
racines de degré inférieur à $p$, sa connaissance n'altérera en rien
le groupe de l'équation.

Par conséquent, d'après les théorèmes II et III, le groupe de
l'équation devra se décomposer en $p$ groupes jouissant les uns par
rapport aux autres de cette double propriété: \Ord{1} que l'on passe
de l'un à l'autre par une seule et même substitution; \Ord{2} que tous
contiennent les mêmes substitutions.

Je dis réciproquement que, si le groupe de l'équation peut se
partager en $p$ groupes qui jouissent de cette double propriété, on
pourra, par une simple extraction de racine $p^{\text{ième}}$, et par l'adjonction
de cette racine $p^{\text{ième}}$, réduire le groupe de l'équation à l'un de
ces \Example{28}groupes partiels.

Prenons, en effet, une fonction des racines qui soit invariable
pour toutes les substitutions de l'un des groupes partiels, et varie
pour toute autre substitution. (Il suffit, pour cela, de choisir une
fonction symétrique des diverses valeurs que prend, par toutes les
\NFolio{G}{44}permutations de l'un des groupes partiels, une fonction qui n'est
invariable par aucune substitution.)

Soit $\theta$ cette fonction des racines.

Opérons sur la fonction $\theta$ une des substitutions du groupe total
qui ne lui sont pas communes avec les groupes partiels. Soit $\theta_{1}$ le
résultat. Opérons sur la fonction $\theta_{1}$ la même substitution, et
soit $\theta_{2}$ le résultat, et ainsi de suite.

Comme $p$ est un nombre premier, cette suite ne pourra s'arrêter
qu'au terme $\theta_{p-1}$; ensuite l'on aura $\theta_{p}=\theta_{1}\Sic{theta}$, $\theta_{p+1}=\theta_{1}$, et ainsi de suite.

Cela posé, il est clair que la fonction

\[
\bigl(\theta+\alpha\theta_{1}
        +\alpha^{2}\theta_{2}+\ldots
        +\alpha^{p-1}\theta_{p-1}\bigr)^{p}
\]
sera invariable par toutes les permutations du groupe total et, par
conséquent, sera actuellement connue.

Si l'on extrait la racine $p^{\text{ième}}$ de cette fonction, et qu'on l'adjoigne
à l'équation, alors, par la proposition IV, le groupe de
l'équation ne contiendra plus d'autres substitutions que celles des
groupes partiels.

Ainsi, pour que le groupe d'une équation puisse s'abaisser par
une simple extraction de racine, la condition ci-dessus est nécessaire
et suffisante.

Adjoignons à l'équation le radical en question; nous pourrons
raisonner maintenant sur le nouveau groupe comme sur le précédent,
et il faudra qu'il se décompose lui-même de la manière
indiquée, et ainsi de suite, jusqu'à un certain groupe qui ne contiendra
plus qu'une seule permutation.

\emph{Scolie.} --- Il est aisé d'observer cette marche dans la résolution
connue des équations générales du quatrième degré. En effet, ces
équations se résolvent au moyen d'une équation du troisième
degré, qui exige elle-même l'extraction d'une racine carrée. Dans
la suite naturelle des idées, c'est donc par cette racine carrée
qu'il faut commencer. Or, en adjoignant à l'équation du quatrième
degré cette racine carrée, le groupe de l'équation, qui contenait
en tout vingt-quatre substitutions, se décompose en deux qui n'en
contiennent que douze. En désignant par $a,b,c,d$ les racines,
\NFolio{G}{45}voici l'un de ces groupes:
\[
\begin{array}{ccc}
  abcd, & acdb, & adbc,  \\
  badc, & cabd, & dacb,  \\
  cdab, & dbac, & bcad,  \\
  dcba, & bdca, & cbda.
\end{array}
\]
Maintenant ce groupe se partage lui-même en trois groupes,
comme il est indiqué aux théorèmes II et III. Ainsi, par l'extraction
d'un seul radical du troisième degré, il reste simplement le
groupe
\[
\begin{array}{l}
  abcd,  \\
  badc,  \\
  cdab,  \\
  dcba:
\end{array}
\]
ce groupe se partage de nouveau en deux groupes:
\[
\begin{array}{ll}
  abcd, & cdab,  \\
  badc, & dcba.
\end{array}
\]
Ainsi, après une simple extraction de racine carrée, il restera
\[
\begin{array}{l}
  abcd,  \\
  badc;
\end{array}
\]
ce qui se résoudra enfin par une simple extraction de racine
carrée.

On obtient ainsi, soit la solution de Descartes, soit celle
d'Euler; car, bien qu'après la résolution de l'équation auxiliaire
du troisième degré ce dernier extraye trois racines carrées, on
sait qu'il suffit de deux, puisque la troisième s'en déduit rationnellement.

Nous allons maintenant appliquer cette condition aux équations
irréductibles dont le degré est premier.

\HEAD{\NFolio{G}{46}Application aux équations irréductibles de degré premier.}

\HEAD{Proposition VI.}

\textsc{Lemme.} --- \ItEmph{Une équation irréductible de degré premier ne
peut devenir réductible par l'adjonction d'un radical dont
l'indice serait autre que le degré même de l'équation.}

Car si $r,r',r'',\ldots$ sont les diverses valeurs du radical, et
$Fx=0$ l'équation proposée, il faudrait que $Fx$ se partageât en
facteurs
\[
f(x,r)\times f(x,r')\times\ldots,
\]
tous de même degré, ce qui ne se peut, à moins que $f(x,r)$ ne
soit du premier degré en $x$.

Ainsi, une équation irréductible de degré premier ne peut
devenir réductible, à moins que son groupe ne se réduise à une
seule permutation.

\HEAD{Proposition VII.}

\textsc{Problème.} --- \ItEmph{Quel est le groupe d'une équation irréductible
d'un degré premier $n$, soluble par radicaux?}

D'après la proposition précédente, le plus petit groupe possible,
avant celui qui n'a qu'une seule permutation, contiendra $n$ permutations.
Or, un groupe de permutations d'un nombre premier $n$
de lettres ne peut se réduire à $n$ permutations, à moins que
l'une de ces permutations ne se déduise de l'autre par une \Example{58}substitution
\Example{42}circulaire de l'ordre $n$. (\emph{Voir} le Mémoire de M.~Cauchy,
\emph{Journal de l'École Polytechnique}, XVII\up{e} cahier.) Ainsi, l'avant-dernier
groupe sera
\[
\tag{G}
\left\{
\begin{array}{cccccccc}
x_{0},    &x_{1}, &x_{2}, &x_{3}, &\ldots, &x_{n-3}, &x_{n-2}, &x_{n-1}, \\
x_{1},    &x_{2}, &x_{3}, &x_{4}, &\ldots, &x_{n-2}, &x_{n-1}, &x_{0}, \\
x_{2},    &x_{3}, &\ldots, &\ldots, &\ldots, &x_{n-1}, &x_{0}, &x_{1}, \\
\ldots,  &\ldots, &\ldots, &\ldots, &\ldots, &\ldots, &\ldots, &\ldots, \\
x_{n-1}, &x_{0}, &x_{1}, &\ldots, &\ldots, &x_{n-4}, &x_{n-3}, &x_{n-2}.
\end{array}
\right.
\]
$x_{0},x_{1},x_{2},\ldots,x_{n-1}$ étant les racines.

\NFolio{G}{47}Maintenant, le groupe qui précédera immédiatement celui-ci
dans l'ordre des décompositions devra se composer d'un certain
nombre de groupes ayant tous les mêmes substitutions que
celui-ci. Or, j'observe que ces substitutions peuvent s'exprimer
ainsi (faisons, en général, $x_{n}=x_{0}$, $x_{n+1}=x_{1}$, $\ldots$; il est clair
que chacune des substitutions du groupe (G) s'obtient en mettant
partout à la place de $x_{k}$, $x_{k+c}$, $c$ étant une constante).

Considérons l'un quelconque des groupes semblables au
groupe (G). D'après le théorème II, il devra s'obtenir en opérant
partout dans ce groupe une même substitution; par exemple, en
mettant partout dans le groupe (G), à la place de $x_{k}$, $x_{f(k)}$, $f$ étant
une certaine fonction.

Les substitutions de ces nouveaux groupes devant être les
mêmes que celles du groupe (G), on devra avoir
\[
f(k+c)=f(k)+C,
\]
$C$ étant indépendant de $k$.

Donc
\[
\begin{aligned}
f(k+2c)&=f(k)+2C,\\
&\hspace{-4.4em}\RowDots{9.6em},\\
f(k+mc)&=f(k)+mC.
\end{aligned}
\]
Si $c=1$, $k=0$, on trouvera
\[
f(m)=am+b,
\]
ou bien
\[
f(k)=ak+b,
\]
$a$ et $b$ étant des constantes.

Donc, le groupe qui précède immédiatement le groupe (G) ne
devra contenir que des substitutions telles que
\[
x_{k},\qquad x_{ak+b},
\]
et ne contiendra pas, par conséquent, d'autre substitution circulaire
que celle du groupe (G).

\NFolio{G}{48}On raisonnera sur ce groupe comme sur le précédent, et il s'ensuivra
que le premier groupe dans l'ordre des décompositions,
c'est-à-dire le groupe \emph{actuel} de l'équation, ne peut contenir que
des substitutions de la forme
\[
x_{k},\qquad x_{ak+b}.
\]

Donc, \ItEmph{si une équation irréductible de degré premier est
soluble par radicaux, le groupe de cette équation ne saurait
contenir que des substitutions de la forme
\[
x_{k},\qquad x_{ak+b},
\]
$a$ et $b$ étant des constantes.}

Réciproquement, si cette condition a lieu, je dis que l'équation
sera soluble par radicaux. Considérons, en effet, les fonctions
\[
\begin{aligned}
&(x_{0}+\alpha x_{1}+\alpha^{2}x_{2}+\ldots+\alpha^{n-1}x_{n-1})^{n}=X_{1},\\
&(x_{0}+\alpha x_{a}+\alpha^{2}x_{2a}+\ldots+\alpha^{n-1}x_{(n-1)a})^{n}=X_{a},\\
&(x_{0}+\alpha x_{a^{2}}+\alpha^{2}x_{2a^{2}}+\ldots+\alpha^{n-1}x_{(n-1)a^{2}})^{n}=X_{a^{2}},\\
&\RowDots{24em},
\end{aligned}
\]
$\alpha$ étant une racine $n^{\text{ième}}$ de l'unité, $a$ une racine primitive de $n$.

Il est clair que toute fonction invariable par les substitutions
circulaires des quantités $X_{1},X_{a},X_{a^{2}},\ldots$ sera, dans ce cas, immédiatement
connue. Donc, on pourra trouver $X_{1},X_{a},X_{a^{2}},\ldots$, par
la méthode de M.~Gauss pour les \Example{9}équations binômes. Donc, etc.

Ainsi, pour qu'une équation irréductible de degré premier soit
soluble par radicaux, il \emph{faut} et il \emph{suffit} que toute fonction invariable
par les substitutions
\[
x_{k},\qquad x_{ak+b}
\]
soit rationnellement connue.

Ainsi, la fonction
\[
(X_{1}-X)(X_{a}-X)(X_{a^{2}}-X)\ldots
\]
devra, quel que soit $X$, être connue.

\NFolio{G}{49}Il \emph{faut} donc et il \emph{suffit} que l'équation qui donne cette fonction
des racines admette, quel que soit $X$, une valeur rationnelle.

Si l'équation proposée a tous ses coefficients rationnels, l'équation
auxiliaire qui donne cette fonction les aura tous aussi, et il
suffira de reconnaître si cette équation auxiliaire du degré
$1.2.3\ldots(n-2)$ a ou non une racine rationnelle, ce que l'on
sait faire.

C'est là le moyen qu'il faudrait employer dans la pratique. Mais
nous allons présenter le théorème sous une autre forme.

\HEAD{Proposition VIII.}

\textsc{Théorème.} --- \ItEmph{Pour qu'une équation irréductible de degré
premier soit soluble par radicaux, il \emph{faut} et il \emph{suffit} que deux
quelconques des racines étant connues, les autres s'en déduisent
rationnellement.}

Premièrement, il le faut, car la substitution
\[
x_{k},\qquad x_{ak+b}
\]
ne laissant jamais deux lettres à la même place, il est clair qu'en
adjoignant deux racines à l'équation, par la proposition IV, son
groupe devra se réduire à une seule permutation.

En second lieu, cela suffit; car, dans ce cas, aucune substitution
du groupe ne laissera deux lettres aux mêmes places. Par conséquent,
le groupe contiendra tout au plus $n(n-1)$ permutations.
Donc, il ne contiendra qu'une seule substitution circulaire (sans
quoi il y aurait au moins $n^{2}$ permutations). Donc, toute substitution
du groupe, $x_{k}$, $x_{fk}$, devra satisfaire à la condition
\[
f(k+c)=f(k)+C.
\]
Donc, etc.

Le théorème est donc démontré.

\HEAD{\NFolio{G}{50}Exemple du théorème~VII.}

Soit $n=5$; le groupe sera le suivant:
\[
\begin{array}{l}
  abcde \\
  bcdea \\
  cdeab \\
  deabc \\
  eabcd \\[1.2ex]
  acebd \\
  cebda \\
  ebdac \\
  bdace \\
  daceb \\[1.2ex]
  aedcb \\
  edcba \\
  dcbae \\
  cbaed \\
  baedc \\[1.2ex]
  adbec \\
  dbeca \\
  becad \\
  ecadb \\
  cadbe
\end{array}
\]

\Orn

\PaperStart{10}{2}{Des équations primitives qui sont solubles par radicaux}
\NFolio{G}{51}\PTitle{Des équations primitives qui sont solubles par radicaux}{\emph{Voir} la \RefP{33}{Note 1 de la page 33}.}{(Fragment.)}

Cherchons, en général, dans quel cas une équation primitive
est soluble par radicaux. Or, nous pouvons de suite établir un
caractère général fondé sur le degré même de ces équations. Ce
caractère est celui-ci: \ItEmph{Pour qu'une équation primitive soit résoluble
par radicaux, il faut que son degré soit de la forme~$p^{\nu}$, $p$~étant
premier.} Et de là suivra immédiatement que, lorsqu'on aura
à résoudre par radicaux une équation irréductible dont le degré
admettrait des facteurs premiers inégaux, on ne pourra le faire
que par la méthode de décomposition due à M.~Gauss; sinon
l'équation sera insoluble.

Pour établir la propriété générale que nous venons d'énoncer
relativement aux équations primitives qu'on peut résoudre par
radicaux, nous pouvons supposer que l'équation que l'on veut
résoudre soit primitive, mais cesse de l'être par l'adjonction d'un
simple radical. En d'autres termes, nous pouvons supposer que,
$n$ étant premier, le groupe de l'équation se partage en $n$ \Example{23}groupes
irréductibles conjugués, mais non primitifs. Car, à moins que le
degré de l'équation soit premier, un pareil groupe se présentera
toujours dans la suite des décompositions.

Soit $N$ le degré de l'équation, et supposons qu'après une extraction
de racine de degré premier~$n$, elle devienne non primitive et
se partage en $Q$~équations primitives de degré~$P$, au moyen d'une
seule équation de degré~$Q$.

Si nous appelons $G$ le groupe de l'équation, ce groupe devra se
partager en $n$~groupes conjugués non primitifs, dans lesquels les
lettres se rangeront en systèmes composés de $P$~lettres conjointes
chacun. Voyons de combien de manières cela pourra se faire.

Soit $H$ l'un des groupes conjugués non primitifs. Il est aisé de
\NFolio{G}{52}voir que, dans ce groupe, deux lettres quelconques prises à volonté
feront partie d'un certain système de $P$~lettres conjointes,
et ne feront partie que d'un seul.

Car, en premier lieu, s'il y avait deux lettres qui ne pussent
faire partie d'un même système de $P$~lettres conjointes, le groupe~$G$,
qui est tel que l'une quelconque de ses substitutions transforme
les unes dans les autres toutes les substitutions du groupe~$H$,
serait non primitif, ce qui est contre l'hypothèse.

En second lieu, si deux lettres faisaient partie de plusieurs
systèmes différents, il s'ensuivrait que les groupes qui répondent
aux divers systèmes de $P$~lettres conjointes ne seraient pas primitifs,
ce qui est encore contre l'hypothèse.

Cela posé, soient
\[
\begin{array}{*{5}{l}}
a_{0}, & a_{1}, & a_{2}, & \ldots, & a_{P-1}, \\
b_{0}, & b_{1}, & b_{2}, & \ldots, & b_{P-1}, \\
c_{0}, & c_{1}, & c_{2}, & \ldots, & c_{P-1}
\end{array}
\]
les $N$~lettres: supposons que chaque ligne horizontale représente
un système de lettres conjointes. Soient
\[
a_{0}\Sic{a00},\quad a_{0,1}, \quad a_{0,2}, \ \ldots, \quad a_{0,P-1}
\]
$P$~lettres conjointes toutes situées dans la première colonne verticale.
(Il est clair que nous pouvons faire qu'il en soit ainsi, en
intervertissant l'ordre des lignes horizontales.)

Soient, de même,
\[
a_{1,0}, \quad a_{1,1}, \quad a_{1,2}, \quad a_{1,3}, \ \ldots, \quad a_{1,P-1}
\]
$P$~lettres conjointes toutes situées dans la seconde colonne verticale,
en sorte que
\[
a_{1,0}, \quad a_{1,1}, \quad a_{1,2}, \quad a_{1,3}, \ \ldots, \quad a_{1,P-1}
\]
appartiennent respectivement aux mêmes lignes horizontales
que
\[
a_{0,0}, \quad a_{0,1}, \quad a_{0,2}, \quad a_{0,3}, \ \ldots, \quad a_{0,P-1};
\]
soient, de même, les systèmes de lettres conjointes
\[
\begin{array}{*{6}{l}}
a_{2,0}, &a_{2,1}, &a_{2,2}, &a_{2,3}, & \ldots, &a_{2,P-1}, \\
a_{3,0}, &a_{3,1}, &a_{3,2}, &a_{3,3}, & \ldots, &a_{3,P-1}, \\
\ldots,  & \ldots,  & \ldots, & \ldots, & \ldots, & \dotfill,
\end{array}
\]
\NFolio{G}{53}nous obtiendrons ainsi, en tout, $P^{2}$~lettres. Si le nombre total
des lettres n'est pas épuisé, on prendra un troisième indice, en
sorte que
\[
a_{m,n,0}, \quad a_{m,n,1}, \quad a_{m,n,2}, \quad a_{m,n,3},\ \ldots, \quad a_{m,n,P-1}
\]
soit, en général, un système de lettres conjointes; et l'on parviendra
ainsi à cette conclusion, que $N = P^{\mu}$, $\mu$~étant un certain
nombre égal à celui des indices différents dont on aura besoin. La
forme générale des lettres sera
\[
a_{k_{1}, k_{3}, k_{3}, \ldots, k_{\mu}}\Sic{k133},
\]
$k_{1}$,~$k_{2}$, $k_{3}$,~\ldots, $k_{\mu}$ étant des indices qui peuvent prendre chacun
les $P$~valeurs $0$,~$1$, $2$, $3$,~\ldots, $P - 1$.

On voit aussi, par la manière dont nous avons procédé, que,
dans le groupe~$H$, toutes les substitutions seront de la forme
\[
\bigl[a_{k_{1}, k_{2}, k_{3} \ldots k_{\mu}}, \quad
      a_{\varphi(k_{1}), \psi(k)_{2}, \chi(k_{3}) \ldots, \sigma(k_{\mu})}\Sic{psi}
\bigr],
\]
puisque chaque indice correspond à un système de lettres conjointes.

Si $P$ n'est pas un nombre premier, on raisonnera sur le groupe
de permutations de l'un quelconque des systèmes de lettres conjointes,
comme sur le groupe~$G$, en remplaçant chaque indice
par un certain nombre de nouveaux indices, et l'on trouvera
$P = R^{\alpha}$, et ainsi de suite; d'où enfin $N = p^{\nu}$, $p$~étant un nombre
premier.

\HEAD{Des équations primitives de degré $p^{2}$.}

Arrêtons-nous un moment pour traiter de suite les équations
primitives d'un degré~$p^{2}$, $p$~étant premier impair. (Le cas de
$p = 2$ a été examiné.) Si une équation du degré~$p^{2}$ est soluble
par radicaux, supposons-la d'abord telle, qu'elle devienne non
primitive par une extraction de radical.

Soit donc $G$ un groupe primitif de $p^{2}$~lettres qui se partage
en $n$~groupes non primitifs conjugués à~$H$.

Les lettres devront nécessairement, dans le groupe~$H$, se ranger
\NFolio{G}{54}ainsi:
\[
\begin{array}{*{6}{l}}
  a_{0,0}, & a_{0,1}, & a_{0,2}, & a_{0,3}, & \ldots, & a_{0,p-1},\\
  a_{1,0}, & a_{1,1}, & a_{1,2}, & a_{1,3}, & \ldots, & a_{1,p-1},\\
  a_{2,0}, & a_{2,1}, & a_{2,2}, & a_{2,3}, & \ldots, & a_{2,p-1},\\
  \ldots,  & \ldots,  & \ldots,  & \ldots,  & \ldots, & \dotfill, \\
  a_{p-1,0}, & a_{p-1,1}, & a_{p-1,2}, & a_{p-1,3}, & \ldots, & \rlap{$a_{p-1,p-1},$}
\end{array}
\]
chaque ligne horizontale et chaque ligne verticale étant un système
de lettres conjointes.

Si l'on permute entre elles les lignes horizontales, le groupe
que l'on obtiendra, étant primitif et de degré premier, ne devra
contenir que des substitutions de la forme
\[
(a_{k_{1},k_{2}},\ a_{mk_{1}+n k_{2}})\Sic{nk},
\]
les indices étant pris relativement au module~$p$.

Il en sera de même pour les lignes\Sic{vertic} qui ne pourront donner que
des substitutions de la forme
\[
(a_{k_{1},k_{2}},\ a_{k_{1}, qk_{2}+r}).
\]
Donc enfin toutes les substitutions du groupe~$H$ seront de la
forme
\[
(a_{k_{2},k_{3}},\ a_{m_{1} k_{1}+n_{1}, m_{2} k_{2}+n_{2}})\Sic{k23}.
\]
Si un groupe~$G$ se partage en $n$~groupes conjugués à celui que
nous venons de décrire, toutes les substitutions du groupe~$G$ devront
transformer les unes dans les autres les substitutions circulaires
du groupe~$H$, qui sont toutes écrites comme il suit:
\[
\tag{$a$}
(a_{k_{1},k_{2}},\ \ldots,\ a_{k_{1}+\alpha_{1}, k_{2}+\alpha_{2}},\ \dots).
\]
Supposons donc que l'une des substitutions du groupe~$G$ se forme
en remplaçant respectivement
\[
\begin{array}{c}
k_{1}\quad\text{par}\quad \varphi_{1} (k_{1}, k_{2}),\\
k_{2}\quad\text{par}\quad \varphi_{2} (k_{1}, k_{2}).
\end{array}
\]
Si, dans les fonctions $\varphi_{1}$,~$\varphi_{2}$, on substitue pour $k_{1}$~et~$k_{2}$ les valeurs
$k_{1} + \alpha_{1}$, $k_{2} + \alpha_{2}$, il devra venir des résultats de la forme
\[
\varphi_{1} + \beta_{1},\quad \varphi_{2} + \beta_{2},
\]
\NFolio{G}{55}et de là il est aisé de conclure immédiatement que les substitutions
du groupe~$G$ doivent être toutes comprises dans la formule
\[
\tag{A}
(a_{k_{1}, k_{2}},\ a_{m_{1} k_{1} + n_{1} k + \alpha_{1} m_{2} k_{1} + n_{2} k_{2} + \alpha_{2}})\Sic{nkA},
\]
Or nous savons, par le n\up{o} \Fn{Ce Mémoire faisant suite à un travail de Galois que je ne possède pas, il
m'est impossible d'indiquer le Mémoire cité ici et plus bas. \textsc{(A.~Ch.)}},
que les substitutions du groupe~$G$
ne peuvent embrasser que $p^{2} - 1$ ou $p^{2} - p$ lettres. Ce n'est
point $p^{2} - p$, puisque, dans ce cas, le groupe~$G$ serait non primitif.
Si donc, dans le groupe~$G$, on ne considère que les permutations
où la lettre~$a_{0,0}$, par exemple, conserve toujours la même
place, on n'aura que des substitutions de l'ordre $p^{2} - 1$ entre les
$p^{2} - 1$ autres lettres.

Mais rappelons-nous ici que c'est simplement pour la démonstration
que nous avons supposé que le groupe primitif~$G$ se partageât
en groupes conjugués non primitifs. Comme cette condition
n'est nullement nécessaire, les groupes seront souvent beaucoup
plus composés.

Il s'agit donc de reconnaître dans quel cas ces groupes pourront
admettre des substitutions où $p^{2} - p$ lettres seulement varieraient,
et cette recherche va nous retenir quelque temps.

Soit donc $G$ un groupe qui contienne quelque substitution de
l'ordre $p^{2} - p$; je dis d'abord que toutes les substitutions de ce
groupe \Example{60}seront linéaires, c'est-à-dire de la forme~(A).

La chose est reconnue vraie pour les substitutions de l'ordre
$p^{2} - 1$; il suffit donc de la démontrer pour celles de l'ordre
$p^{2} - p$. Ne considérons donc qu'un groupe où les substitutions
seraient toutes $m$\Sic{p55m} de l'ordre~$p^{2}$ ou de l'ordre $p^{2} - p$. (\emph{Voyez} l'endroit
cité.)

Alors les $p$~lettres qui, dans une substitution de l'ordre $p^{2} - p$,
ne varieront pas, devront être des lettres conjointes.

Supposons que ces lettres conjointes soient
\[
a_{0,0},\quad a_{0,1},\quad a_{0,2},\quad \ldots, \quad a_{0,p-1}.
\]
Nous pouvons déduire toutes les substitutions où ces $p$~lettres ne
changent pas de place, nous pouvons les déduire de substitutions
\NFolio{G}{56}de la forme
\[
(a_{k_{1},k_{2}},\ a_{k_{1},\varphi k_{2}})
\]
et de substitutions de l'ordre $p^{2} - p$, dont la période serait de $p$~termes.
(\emph{Voyez} encore l'endroit cité.)

Les premiers doivent nécessairement, pour que le groupe
jouisse de la propriété voulue, se réduire à la forme
\[
(a_{k_{1},k_{2}},\ a_{k_{1},m k_{2}}),
\]
d'après ce qu'on a vu pour les équations de degré~$p$.

Quant aux substitutions dont la période serait de $p$~termes,
comme elles sont conjuguées aux précédentes, nous pouvons supposer
un groupe qui les contienne sans contenir celles-ci: donc
elles devront transformer les substitutions circulaires~($a$) les unes
dans les autres; donc elles seront aussi linéaires.

Nous sommes donc arrivés à cette conclusion, que le groupe
primitif de permutations de $p^{2}$~lettres doit ne contenir que des
substitutions de la forme~(A).

Maintenant, prenons le groupe total que l'on obtient en opérant
sur l'expression
\[
a_{k_{1},k_{2}}
\]
toutes les substitutions linéaires possibles, et cherchons \Example{7}quels
sont les diviseurs de ce groupe qui peuvent jouir de la propriété
voulue pour la résolubilité des équations.

Quel est d'abord le nombre total des substitutions linéaires?
Premièrement, il est clair que toute transformation de la forme
\[
k_{1},\ k_{2},\quad m_{1}k_{1} + n_{1}k_{2} + \alpha_{1},\ m_{2}k_{1} + n_{2}k_{2} + \alpha_{2}
\]
ne sera pas pour cela une substitution; car il faut, dans une substitution,
qu'à chaque lettre de la première permutation il ne réponde
qu'une seule lettre de la seconde, et réciproquement.

Si donc on prend une lettre quelconque $a_{l_{1},l_{2}}$ de la seconde permutation,
et que l'on remonte à la lettre correspondante dans la
première, on devra trouver une lettre $a_{k_{1},k_{2}}$ où les indices $k_{1}$,~$k_{2}$
seront parfaitement déterminés. Il faut donc que, quels que soient
$l_{1}$~et~$l_{2}$, on ait, par les deux équations
\[
m_{1}k_{1} + n_{1}k_{2} + \alpha_{1} = l_{1}, \quad
m_{2}k_{1} + n_{2}k_{2} + \alpha_{2} = l_{2},
\]
\NFolio{G}{57}des valeurs de $k_{1}$~et~$k_{2}$ finies et déterminées. Ainsi la condition
pour qu'une pareille transformation soit réellement une substitution
est que $m_{1}n_{2} - m_{2}n_{1}$ ne soit ni nul ni divisible par le module~$p$,
ce qui est la même chose.

Je dis maintenant que, bien que ce groupe à substitutions
linéaires n'appartienne pas toujours, comme on le verra, à des
équations solubles par radicaux, il jouira toutefois de cette propriété,
que, si dans une quelconque de ses substitutions il y a $n$~lettres
de fixes, $n$~divisera le nombre des lettres. Et, en effet, quel
que soit le nombre des lettres qui restent fixes, on pourra exprimer
cette circonstance par des équations linéaires qui donneront
tous les indices de l'une des lettres fixes, au moyen d'un certain
nombre d'entre eux. Donnant à chacun de ces indices, restés arbitraires,
$p$~valeurs, on aura $p^{m}$~systèmes de valeurs, $m$~étant un certain
nombre. Dans le cas qui nous occupe, $m$~est nécessairement
$< 2$ et se trouve par conséquent être $0$ ou~$1$. Donc le nombre des
substitutions ne saurait être plus grand que
\[
p^{2}(p^{2} - 1)(p^{2} - p).
\]

Ne considérons maintenant que les substitutions linéaires où la
lettre~$a_{0,0}$ ne varie pas; si, dans ce cas, nous trouvons le nombre
total des permutations du groupe qui contient toutes les substitutions
linéaires possibles, il nous suffira de multiplier ce nombre
par~$p^{2}$.

Or, premièrement, en substituant $p$\Sic{p57p} à l'indice~$k_{2}$, toutes les
substitutions de la forme
\[
(a_{k_{1}, k_{2}},\ a_{m_{1}k_{1}, k_{2}})
\]
donneront en tout $p - 1$ substitutions. On en aura $p^{2} - p$ en
ajoutant au terme~$k_{2}$ le terme~$m_{2}k_{1}$, ainsi qu'il suit:
\[
\tag{$m'$}
(k_{1},\ k_{2},\ m_{1}k_{1},\ m_{2}k_{1} + k_{2}).
\]

D'un autre côté, il est aisé de trouver un groupe linéaire
de $p^{2} - 1$ permutations, tel que, dans chacune de ses substitutions,
toutes les lettres, à l'exception de~$a_{0,0}$, varient. Car, en
remplaçant le double indice $k_{1}$,~$k_{2}$ par l'indice simple $k_{1} + ik_{2}$,
\NFolio{G}{58}$i$~étant une racine primitive de
\[
x^{p^{2}-1} - 1 = 0\quad(\mathrm{mod}\ p),
\]
il est clair que toute substitution de la forme
\[
[a_{k_{1}+k_{2} i},\ a_{(m_{1}+m_{2}i)(k_{1}+k_{2}i)}]
\]
sera une substitution linéaire; mais, dans ces substitutions, aucune
lettre ne reste à la même place, et elles sont au nombre
de~$p^{2} - 1$.

Nous avons donc un système de $p^{2} - 1$ permutations tel que,
dans chacune de ses substitutions, toutes les lettres varient, à
l'exception de~$a_{0,0}$. Combinant ces substitutions avec les $p^{2} - p$
dont il est parlé plus haut, nous aurons
\[
(p^{2} - 1)(p^{2} - p) \text{ substitutions}.
\]

Or, nous avons vu \emph{a priori} que le nombre des substitutions
où $a_{0,0}$~reste fixe ne pouvait être plus grand que $(p^{2} - 1)(p^{2} - p)$.
Donc il est précisément égal à $(p^{2} - 1)(p^{2} - p)$, et le groupe
linéaire total aura en tout
\[
p^{2}(p^{2} - 1)(p^{2} - p) \text{ permutations}.
\]

Il reste à chercher les diviseurs de ce groupe, qui peuvent
jouir de la propriété d'être solubles par radicaux. Pour cela, nous
allons faire une transformation qui a pour but d'abaisser autant
que possible les équations générales de degré~$p^{2}$ dont le groupe
serait linéaire.

Premièrement, comme les substitutions circulaires d'un pareil
groupe sont telles, que toute autre substitution du groupe les
transforme les unes dans les autres, on pourra abaisser l'équation
d'un degré et considérer une équation de degré $p^{2} - 1$ dont le
groupe n'aurait que des substitutions de la forme
\[
(b_{k_{1}, k_{2}},\ b_{m_{1}k_{1}+n_{1}k_{2},\: m_{2}k_{1}+n_{2}k_{2}}),
\]
les $p^{2} - 1$ lettres étant
\[
\begin{array}{*{5}{l}}
         &b_{0,1}, &b_{0,2}, &b_{0,3}, &\ldots,\\
b_{1,0}, &b_{1,1}, &b_{1,2}, &b_{1,3}, &\ldots,\\
b_{2,0}, &b_{2,1}, &b_{2,2}, &b_{2,3}, &\ldots,\\
\ldots,  &\ldots,  &\ldots,  &\ldots,  &\ldots.
\end{array}
\]

\NFolio{G}{59}J'observe maintenant que ce groupe est non primitif, en sorte
que toutes les lettres où le rapport des deux indices est le même
sont des lettres conjointes. Si l'on remplace par une seule lettre
chaque système de lettres conjointes, on aura un groupe dont
toutes les substitutions seront de la forme
\[
\biggl(b_{\frac{k_{1}}{k_{2}}},\
      b_{\frac{m_{1} k_{1} + n_{1} k_{2}}{m_{2} k_{1} + n_{2} k_{2}}}\biggr),
\]
$\dfrac{k_{1}}{k_{2}}$ étant les nouveaux indices. En remplaçant ce rapport par un
seul indice~$k$, on voit que les $p + 1$~lettres seront
\[
b_{0}, \quad b_{1}, \quad b_{2}, \quad b_{3}, \quad \ldots, \quad b_{p-1}, \quad b_{\frac{1}{0}},
\]
et les substitutions seront de la forme
\[
\biggl(k,\ \frac{mk + n}{rk + s}\biggr).
\]

Cherchons combien de lettres, dans chacune de ces substitutions,
restent à la même place; il faut pour cela résoudre l'équation
\[
(rk + s)k - m(mk + n) = 0\Sic{p59m},
\]
qui aura deux, ou une, ou aucune racine, suivant que $(m - s)^{2} + 4nr$
sera résidu quadratique, nul ou non résidu quadratique. Suivant
ces trois cas, la substitution sera de l'ordre $p - 1$, ou~$p$, ou~$p + 1$.

On peut prendre pour type des deux premiers cas les substitutions
de la forme
\[
(k,\ mk + n),
\]
où la seule lettre~$b_{\frac{1}{0}}$ ne varie pas, et de là on voit que le nombre
total des substitutions du groupe réduit est
\[
(p + 1)p(p - 1).
\]

C'est après avoir ainsi réduit ce groupe que nous allons le
traiter généralement. Nous chercherons d'abord dans quel cas un
diviseur de ce groupe, qui contiendrait des substitutions de
l'ordre~$p$, pourrait appartenir à une équation soluble par radicaux.

Dans ce cas, l'équation serait primitive et elle ne pourrait être
\NFolio{G}{60}soluble par radicaux, à moins que l'on n'eût $p + 1 = 2^{n}$, $n$~étant
un certain nombre.

Nous pouvons supposer que le groupe ne contienne que des
substitutions de l'ordre~$p$ et de l'ordre~$p + 1$. Toutes les substitutions
de l'ordre~$p + 1$ seront \Example{62}par conséquent semblables, et leur
période sera de deux termes.

Prenons donc l'expression
\[
\biggl(k,\ \frac{mk + n}{rk + s}\biggr),
\]
et voyons dans quel cas cette substitution peut avoir une période
de deux termes. Il faut pour cela que la substitution inverse se
confonde avec elle. La substitution inverse est
\[
\biggl(k,\ \frac{-sk + n}{rk - m}\biggr).
\]

Donc on doit avoir $m = -s$, et toutes les substitutions en
question seront
\[
\biggl(k,\ \frac{mk + n}{k - m}\biggr),
\]
ou encore
\[
k,\ m + \frac{N}{k - m},
\]
$N$~étant un certain nombre qui est le même pour toutes les substitutions,
puisque ces substitutions doivent être transformées les
unes dans les autres par toutes les substitutions de l'ordre~$p$,
$(k, k+m)$; or ces substitutions doivent, de plus, être conjuguées
les unes des autres. Si donc
\[
\biggl(k,\ m + \frac{N}{k - m}\biggr), \qquad
\biggl(k,\ n + \frac{N}{k - n}\biggr)
\]
sont deux pareilles substitutions, il faut que l'on ait
\[
n + \frac{N}{\dfrac{N}{k-m} + m - n} =
m + \frac{N}{\dfrac{N}{k-n} + n - m},
\]
savoir
\[
(m - n)^{2} = 2N.
\]

Donc la différence entre deux valeurs de~$m$ ne peut acquérir
\NFolio{G}{61}que deux valeurs différentes; donc $m$ ne peut avoir plus de trois
valeurs; donc enfin $p = 3$. Ainsi, c'est seulement dans ce cas
que le groupe réduit pourra contenir des substitutions de l'ordre~$p$.

Et, en effet, la réduite sera alors du quatrième degré, et, par
conséquent, soluble par radicaux.

Nous savons par là qu'en général, parmi les substitutions de notre
groupe réduit, il ne devra pas se trouver de substitutions de
l'ordre~$p$. Peut-il y en avoir de l'ordre~$p - 1$? C'est ce que je vais
rechercher\Fn{J'ai cherché inutilement dans les papiers de Galois la continuation de ce
qu'on vient de lire. \textsc{(A.~Ch.)}}.

\Dotted

\Fine{Fin.}

\PaperStart{11}{1}{Table des matières (1897)}
\NFolio{G}{63}\TocHead{Table des matières.}{Pages.}
\TocEntry{2}{v}{\textsc{Introduction.}}{1\Sic{intro1}}
\TocDivision{1}{I. --- Articles publiés par Galois.}
\TocEntry{3}{1}{Démonstration d'un théorème sur les fractions continues périodiques}{1}
\TocEntry{4}{9}{Notes sur quelques points d'Analyse}{9}
\TocEntry{5}{11}{Analyse d'un Mémoire sur la résolution algébrique des équations}{11}
\TocEntry{6}{13}{Note sur la résolution des équations numériques}{13}
\TocEntry{7}{15}{Sur la théorie des nombres}{15}
\TocDivision{2}{II. --- Œuvres posthumes.}
\TocEntry{8}{25}{Lettre à Auguste Chevalier}{25}
\TocEntry{9}{33}{Mémoire sur les conditions de résolubilité des équations par radicaux}{33}
\TocEntry{10}{51}{Des équations primitives qui sont solubles par radicaux (fragment)}{51}
\TocPlate{\emph{Planche.} --- Portrait de Galois}{(en frontispice).}
\Fine{Fin de la Table des matières.}

\NFolio{G}{64}\PrinterLine{24572}{Paris. --- Imprimerie GAUTHIER-VILLARS ET FILS,}{quai des Grands-Augustins, 55.}

\PaperStart{12}{1}{Manuscrits de Évariste Galois (1908)}
\NFolio{M}{i}\HalfTitle{MANUSCRITS}{DE}{ÉVARISTE GALOIS.}
\NFolio{M}{ii}\PrinterLine{}{Extrait du \emph{Bulletin des Sciences mathématiques},}{2\textsuperscript{e} série, t.~XXX et XXXI; 1906-1907.}
\NFolio{M}{iii}\MTitlePage
{MANUSCRITS}
{DE}
{ÉVARISTE GALOIS}
{PUBLIÉS}
{Par \textsc{Jules} TANNERY,\\[3pt] {\small SOUS-DIRECTEUR DE L'ÉCOLE NORMALE.}}
{PARIS,\\ {\small GAUTHIER-VILLARS, IMPRIMEUR-LIBRAIRE\\ DU BUREAU DES LONGITUDES, DE L'ÉCOLE POLYTECHNIQUE,\\ Quai des Grands-Augustins, 55.}}
{1908}
\Fine{{\small\NFolio{M}{iv}Tous droits de traduction et de reproduction réservés.}}

\WorkHead{\NFolio{M}{1}}{Manuscrits}{de}{Évariste Galois.}
\PaperStart{13}{2}{Introduction}
\PTitle{INTRODUCTION}{}{}

Les manuscrits de Galois ont été remis à Joseph Liouville par Auguste Chevalier: Liouville a légué sa bibliothèque et ses papiers à l'un de ses gendres, M. de Blignières\Fn{Célestin de Blignières (1823--1905), ancien Élève de l'École Polytechnique, a été l'un des disciples directs d'Auguste Comte, l'un des plus distingués sans doute et vraiment capable, par l'étendue de son esprit et de son savoir, de comprendre pleinement la doctrine du maître. Mais l'indépendance de son caractère et l'originalité de son esprit l'ont empêché de s'enrôler dans l'un ou l'autre des partis du Positivisme. Il plaisantait parfois de son isolement et se qualifiait de \emph{bligniériste}: on lui doit une intéressante \emph{Exposition de la Philosophie et de la Religion positives} (Paris, Chamerot, 1857).\par Pendant neuf ans (1874--1882), un commerce de pensée, très actif, s'établit entre Liouville et M. de Blignières. De ce commerce, dont l'un et l'autre ont beaucoup joui, M. de Blignières a gardé jusqu'à sa mort un souvenir singulièrement vif et présent.}. M\textsuperscript{me} de Blignières s'occupe pieusement de classer les innombrables papiers de son mari et de son illustre père. Elle a recherché et su retrouver (non sans peine) les manuscrits de Galois: ceux-ci, ainsi que d'autres papiers importants, seront donnés à l'Académie des Sciences: M\textsuperscript{me} de Blignières a bien voulu, en attendant, m'autoriser à examiner les manuscrits de Galois et à en publier des extraits: je lui exprime ici ma profonde reconnaissance.

Je dois aussi des remercîments à M. Paul Dupuy, dont tous les géomètres connaissent la belle Notice sur la vie d'Évariste Galois, publiée dans les \emph{Annales scientifiques de l'École Normale}\Fn{Tome XIII (1896) de la 3\textsuperscript{e} série. Cette Notice a été reproduite, avec le portrait de Galois, dans les \emph{Cahiers de la quinzaine} [2\textsuperscript{e} cahier de la 5\textsuperscript{e} série (1903)].}. \NFolio{M}{2}M. Dupuy a bien voulu procéder à un premier classement des manuscrits qui m'avaient été remis et en séparer ceux qui appartiennent incontestablement à Galois, dont il connaît bien l'écriture.

Les lignes qui suivront, les quelques fragments ou notes que je pourrai publier n'ajouteront rien à la gloire de Galois: elles ne sont qu'un hommage rendu à cette gloire dont l'éclat n'a fait que grandir depuis la publication de Liouville.

Cette publication a été faite de la façon la plus judicieuse; mais, soixante ans plus tard, on est tenu à moins de réserve. Les mathématiciens s'intéresseront toujours à Galois, à l'homme et à ses écrits: il est de ceux dont on voudrait tout savoir.

Je m'occuperai tout d'abord des œuvres posthumes et des papiers qui s'y rapportent. Pour la plupart de ces papiers, on possède la copie de Chevalier; d'ailleurs l'écriture de Galois est, d'ordinaire, parfaitement lisible et même assez élégante; mais elle est parfois abrégée, hâtive; les ratures et les surcharges abondent; j'aurai à signaler quelques mots et quelques phrases illisibles.

L'importance de l'œuvre de Galois sera mon excuse pour la minutie de certains détails, où j'ai cru devoir entrer, et qui va jusqu'au relevé de fautes d'impression, dont le lecteur attentif ne peut manquer de s'apercevoir. Je ne me dissimule pas ce que cette minutie, en elle-même, a de puéril.

Les œuvres posthumes occupent les pages 408--444 du Tome XI (1846) du \emph{Journal de Mathématiques pures et appliquées} et les pages \RefP{25}{25}--\RefP{61}{61} des \emph{Œuvres mathématiques d'Évariste Galois publiées sous les auspices de la Société mathématique de France}\Fn{Paris, Gauthier-Villars, 1897.}. C'est, sauf avis contraire, à ce dernier Ouvrage que se rapportent tous les renvois.

\PaperStart{14}{2}{La Lettre à Auguste Chevalier}
\PTitle{Lettre à Auguste Chevalier}{}{(pages \RefP{25}{25}--\RefP{32}{32}).}

Dimensions du papier: $31\times20$. La lettre, datée deux fois, au commencement et à la fin (29 mai 1832), contient sept pages: le \NFolio{M}{3}bas de la septième, au-dessous de la signature, a été coupé sur une longueur d'environ 8\textsuperscript{cm}.

Le verso de la dernière page contient le brouillon de deux lettres, d'ailleurs biffées, dont l'une porte une date, biffée aussi; on lit 14 mai 83; il est vraisemblable que Galois a écrit sa lettre à Chevalier sur la première feuille venue, une feuille sur laquelle il avait griffonné une quinzaine de jours auparavant.

Ces brouillons sont disposés d'une façon assez singulière: ils comportent des phrases entières, puis des lignes, blanches au milieu avec un mot au commencement et un mot à la fin: ces mots sont souvent illisibles, tant parce qu'il est impossible de leur attribuer un sens que par suite des ratures: celles-ci vont de haut en bas; il en est ainsi dans plusieurs des manuscrits de Galois; ici, elles semblent faites avec une barbe de plume, ou un bout de bois, qu'il aurait trempé dans l'encre; le premier brouillon de lettre est à gauche, le second à droite et se continue dans une autre direction; Galois a fait tourner son papier d'un angle droit. Voici ce que j'ai pu lire:

\begin{MQuote}
\MLine{brisons là sur cette affaire je vous prie}{}
\MLine{Je n'ai pas assez d'esprit pour suivre}{}
\MLine{une conversation de ce genre}{}
\MLine{mais je tâcherai d'en avoir assez pour}{}
\MLine{converser avec vous comme je le faisais}{}
\MLine{avant que rien soit arrivé. Voilà}{}
\MLine{M\textsuperscript{r} le}{(\emph{illis.})}
\MLine{en a}{qui}
\MLine{doit vous}{qu'à}
\MLine{moi et ne plus penser à des choses}{}
\MLine{qui ne (\emph{illis.}) exister et qui}{}
\MLine{n'existeront jamais}{}

\MCenter{14 mai 83}

\MLine{J'ai suivi votre conseil et j'ai réfléchi}{}
\MLine{à}{qui s'est}
\MLine{passé}{sous quelque}
\MLine{dénomination que ce puisse\Fn{La lecture des quatre premiers mots de cette ligne est douteuse.} être (\emph{illis.}) par s'établir}{}
\MLine{entre nous. Au reste M\textsuperscript{r}}{soyez (?)}
\MLine{persuadé qu'il n'en aurait sans doute}{}
\MLine{\NFolio{M}{4}jamais été davantage; vous supposez}{}
\MLine{mal et vos regrets sont mal fondés.}{}
\MLine{La vraie amitié n'existe guère}{}
\MLine{qu'entre des personnes de même sexe}{}
\MLine{Surtout}{des}
\MLine{amis.}{Sans doute}
\MLine{le \emph{vide} qu}{l'absence}
\MLine{de tout sentiment de ce genre\MDots{4}}{}
\MLine{(\emph{illis.}) confiance\ldots{} mais elle a été}{}
\MLine{très (\emph{illis.})\Fn{Il y a une tache d'encre sur le mot; on distingue nettement les deux dernières lettres \emph{ée}.}\MDots{5}}{vous m'avez}
\MLine{vu triste}{z demandé}
\MLine{le motif; je vous ai répondu que}{}
\MLine{j'avais des peines; qu'on m'avait fait}{}
\MLine{éprouver. J'ai pensé que vous prendriez}{}
\MLine{celà comme toute personne devant}{}
\MLine{laquelle on laisse tomber une parole}{}
\MLine{pour (\emph{illis.})}{on n'est}
\MLine{pas}{}
\MLine{le calme de mes idées me laisse}{}
\MLine{la liberté de juger avec beaucoup}{}
\MLine{de reflexion les personnes que je vois}{}
\MLine{habituellement; c'est ce qui fait que}{}
\MLine{j'ai rarement le regret de m'être}{}
\MLine{\emph{trompé} ou laissé influencer à leur égard.}{}
\MLine{Je ne suis pas de votre avis pour}{}
\MLine{les (\emph{illis.})}{plus que}
\MLine{les (?)}{exiger}
\MLine{ni se}{vous remercie}
\MLine{sincèrement de tous \emph{ceux} ou vous}{}
\MLine{voudrez bien descendre en ma}{}
\MLine{faveur.}{}
\end{MQuote}

J'ai collationné le manuscrit avec le texte imprimé: il n'est guère utile de parler de quelques changements de notation, sans aucune importance, qui remontent à Liouville, de dire que Galois a écrit \emph{bulletin ferussac} et non Bulletin de Férussac, ou encore de signaler, page \RefP{29}{29} des \emph{Œuvres}, ligne 24, la substitution du mot «~équation~» au mot «~réduction~» que le sens indique suffisamment et qu'on lit dans le manuscrit et dans le texte de Liouville. Le point le plus intéressant est que le théorème de Legendre \NFolio{M}{5}(page \RefP{30}{30}, ligne 31),
\[FE'+EF'-FF'=\frac{\pi}{2},\]
est écrit par Galois non sous la forme qui précède, mais comme il suit:
\[E'F''-E''F'=\frac{\pi}{2}\sqrt{-1}.\]

\PaperStart{15}{2}{Le Mémoire sur les conditions de résolubilité par radicaux}
\PTitle{Mémoire sur les conditions de résolubilité par radicaux}{}{(pages \RefP{33}{33}--\RefP{50}{50})\Fn{J'ai eu à ma disposition le manuscrit de Galois, la copie de Chevalier et une épreuve, corrigée de la main de Liouville, mais où ne figurent pas toutes les modifications apportées aux notes; j'aurai l'occasion de parler plusieurs fois de cette épreuve.}.}

Dans les quelques lignes d'introduction au Mémoire sur les conditions de résolubilité des équations par radicaux que Galois avait biffées (d'ailleurs très légèrement) et que Chevalier a conservées avec raison, Galois dit que le Mémoire est \emph{extrait} d'un Ouvrage qu'il a présenté à l'Académie il y a \emph{un an}. Le manuscrit de Galois n'est pas un \emph{extrait}, c'est le texte même qui a été remis à l'Académie. Qu'il en soit ainsi, c'est ce que Chevalier avait signalé dans une note (page \RefP{33}{33} des \emph{Œuvres}, note 2) ainsi conçue:

\begin{MQuote}
J'ai jugé convenable de placer en tête de ce Mémoire la préface qu'on va lire, bien que je l'aie trouvée biffée dans le manuscrit. Ce manuscrit est précisément celui que l'auteur présenta à l'Académie.
\end{MQuote}

La dernière phrase de cette note, qui figure dans la copie de Chevalier et sur l'épreuve dont j'ai parlé, a disparu du texte définitif. Liouville a-t-il voulu effacer la légère contradiction entre le texte et la note, a-t-il cru devoir se conformer au désir de Galois, qui semble avoir souhaité qu'on ignorât que ce Mémoire était celui-là même qu'il avait présenté à l'Académie; a-t-il jugé lui-même que, pour des raisons de convenance envers l'Académie, \NFolio{M}{6}cette ignorance était préférable? C'est là, en vérité, des questions dont la réponse importe bien peu, non plus que la petite inexactitude du mot \emph{extrait}. Il importe beaucoup plus que le texte du Mémoire de Galois ne se soit pas égaré, comme le précédent, et qu'il ait pu être remis à l'auteur, qui y a fait plusieurs remaniements: ceux-ci, le plus souvent, peuvent se distinguer par l'écriture. La conjecture de Chevalier, à savoir que «~Galois a relu son Mémoire pour le corriger avant d'aller sur le terrain~» (note de la page \RefP{40}{40}), est tout à fait vraisemblable.

La première page de la couverture, qui subsiste, est fort sale, tachée d'encre, couverte de gribouillages, de bouts de calcul, à l'encre ou au crayon, au recto et au verso, dans tous les sens; quelques-unes des formules laissent supposer que Galois, en les traçant, pensait à quelque point de la théorie des fonctions elliptiques; d'autres se rapportent à une suite récurrente.

En haut et à droite du recto on lit (écriture de Liouville) «~Rapport du 4 juillet 1831~»; puis, en titre, d'une écriture qu'il serait probablement possible d'identifier:

\begin{MQuote}
\MLine{MM. Lacroix}{}
\MLine{\hspace*{2.2em}Poisson}{}
\MLine{commissaires}{}
\MLine{\hspace*{2.2em}le 17 j\textsuperscript{er} 1831}{}
\end{MQuote}

\noindent le tout suivi d'un paraphe; en face du nom de Poisson, il y a le mot \emph{vu}, d'une grosse écriture, celle de Poisson sans doute.

Au verso, entre des taches et des calculs, Galois a écrit

\begin{MQuote}
Oh! chérubins.
\end{MQuote}

On peut bien supposer que cette apostrophe s'adresse à MM. Lacroix et Poisson.

Le manuscrit contient onze pages ($38\times25$); la marge occupe la moitié de chaque page; elle contient plusieurs notes et additions, dont les unes remontent peut-être à la première rédaction, dont les autres ont été sans doute ajoutées par Galois, lorsqu'il a revu son travail pour la dernière fois: telle est assurément celle qu'a signalée Chevalier, le tragique «~je n'ai pas le tems~».

\NFolio{M}{7}En marge de la seconde page, on trouve ces quatre noms:

\begin{MQuote}
\MLine{V. Delaunay}{}
\MLine{N. Lebon}{}
\MLine{$\left\{\begin{aligned}&\text{F. Gervais}\\&\text{A. Chevalier}\end{aligned}\right.$}{}
\end{MQuote}

\noindent et une liste de onze noms, soigneusement biffés.

Je dois, en passant, signaler, page \RefP{34}{34} des \emph{Œuvres}, l'omission de deux lignes, qui figurent dans le manuscrit et dans le texte de Liouville; elles devraient terminer l'avant-dernier alinéa:

\begin{MQuote}
\noindent \ldots{}, en général par quantité rationnelle une quantité qui s'exprime en fonction rationnelle des coefficients de la proposée.
\end{MQuote}

Dans la marge de la troisième page du manuscrit, en face du lemme III (page \RefP{36}{36}), se trouve la note au crayon que voici:

\begin{MQuote}
La démonstration de ce lemme n'est pas suffisante; mais il est vrai, d'après le n\textsuperscript{o} 100 du Mémoire de Lagrange, Berlin, 1775.
\end{MQuote}

Au-dessous, Galois a écrit:

\begin{MQuote}
Nous avons transcrit textuellement la démonstration que nous avons donnée de ce lemme dans un Mémoire présenté en 1830. Nous y joignons comme document historique la note suivante qu'a cru devoir y apposer M. Poisson.

On jugera.
\end{MQuote}

Puis, plus bas:

\begin{MQuote}
Note de l'auteur.
\end{MQuote}

Galois voulait évidemment que la note de Poisson\Fn{Grâce à l'obligeance de M\textsuperscript{me} de Blignières, j'ai pu comparer l'écriture de cette note avec celle de Poisson, dans une lettre à Liouville; aucun doute ne peut subsister.} et son propre commentaire fussent publiés. Au surplus, les notes de Poisson et de Galois figurent dans la copie de Chevalier et dans l'épreuve. Liouville les a supprimées finalement, pour des raisons évidentes.

La note de la page \RefP{37}{37} des \emph{Œuvres} est en face du lemme IV et semble d'une encre différente de celle du texte; mais il ne me paraît nullement certain que ce soit une addition de la dernière \NFolio{M}{8}heure: je crois que Galois a dû, à cette dernière heure, remanier et développer hâtivement la démonstration de ce lemme IV; elle ne comportait probablement, dans le texte primitif, que quatre ou cinq lignes; elle est maintenant écrite, partie dans la marge, partie dans le blanc qui restait au bas de la page, d'une écriture serrée, nerveuse: au reste, un mot injurieux, biffé, et qui est de la même encre que le «~chérubins~» de la couverture ne laisse guère de doute sur l'impatience que ce passage a fait éprouver à l'auteur.

La note de la page \RefP{38}{38} des \emph{Œuvres} est en marge, en face de la proposition I. A la suite de cette note, avec l'indication «~à reporter dans les définitions~», se trouve ce qui est imprimé pages \RefP{35}{35} et \RefP{36}{36}, à partir de la ligne 22 (Les substitutions sont\ldots{}) jusqu'à la ligne 3 (la substitution $ST$); ce passage est en face du texte imprimé du milieu de la page \RefP{38}{38} au milieu de la page \RefP{39}{39}.

En marge de la page suivante (cinquième) du manuscrit, le scholie II\Fn{Les numéros I, II des scholies (p. \RefP{39}{39} et \RefP{40}{40}) ne sont pas dans le manuscrit.} (page \RefP{40}{40}) est immédiatement précédé de ces indications, qui sont biffées:

\begin{MQuote}
Ce qui caractérise un groupe. On peut partir d'une des permutations quelconques du groupe.
\end{MQuote}

Vraisemblablement, c'est après avoir écrit et biffé ces lignes que Galois s'est décidé à écrire le passage «~à reporter dans les définitions~». Un peu plus bas est la note «~\ldots{} je n'ai pas le tems~», puis cinq lignes biffées, mais qui sont d'une écriture calme et remontent peut-être à la première rédaction, les voici:

\begin{MQuote}
Car si l'on élimine $r$ entre $f(V,r)=0$ et $Fr=0$ $F(r)$ étant de degré premier $p$, il ne peut arriver que de deux choses l'une: ou le résultat de l'élimination sera de même degré en $V$ que $f(V,r)$ ou il sera d'un degré $p$ fois plus grand.
\end{MQuote}

Ce passage biffé doit évidemment être rapproché des indications données dans le premier alinéa de la note de la page \RefP{40}{40}. Ces indications sont de Liouville; la note de Chevalier était ainsi conçue:

\begin{MQuote}
Vis-à-vis la démonstration de ce théorème, dans le manuscrit j'ai trouvé ceci

«~Il y a quelque chose\ldots{}~»
\end{MQuote}

\NFolio{M}{9}C'est ainsi qu'elle figure dans l'épreuve. Les six premières lignes de la note de la page \RefP{40}{40} sont donc de Liouville.

Au reste, Liouville a été visiblement préoccupé de cet endroit (proposition II) du texte de Galois: il a jugé un moment convenable de reprendre l'hypothèse primitive de Galois ($p$ premier) et d'éclaircir complètement la démonstration dans ce cas, par une note que je crois devoir transcrire, non pas qu'elle puisse apprendre quelque chose au lecteur, mais parce qu'elle me semble une trace touchante des soins et des scrupules que Liouville apportait dans sa publication; le renvoi correspondrait à la ligne 20 de la page \RefP{40}{40} des \emph{Œuvres}:

\begin{MQuote}
Ceci mérite d'être expliqué avec quelque détail.

Désignons par $\psi(V)=0$ l'équation dont l'auteur parle, et soient $f(V,r)$, $f_1(V,r)$, \ldots, $f_{i-1}(V,r)$ les facteurs irréductibles dans lesquels $\psi(V)$ devient décomposable par l'adjonction de $r$, en sorte que
\[\psi(V)=f(V,r)f_1(V,r)\ldots f_{i-1}(V,r).\]

Comme $r$ est racine d'une équation irréductible, on pourra dans le second membre remplacer $r$ par $r'$, $r''$, \ldots, $r^{(p-1)}$. Ainsi $\psi(V)^p$ est le produit des $i$ quantités suivantes
\[\begin{array}{lll}f(V,r)&f(V,r')\ldots&f(V,r^{(p-1)})\\f_1(V,r)&f_1(V,r')\ldots&f_1(V,r^{(p-1)})\\f_{i-1}(V,r)&f_{i-1}(V,r')\ldots&f_{i-1}(V,r^{(p-1)}),\end{array}\]
dont chacune, symétrique en $r$, $r'$, \ldots, $r^{(p-1)}$ et par suite exprimable en fonction rationnelle de $V$ indépendamment de toute adjonction, doit diviser $\psi(V)^p$ et se réduire en conséquence à une simple puissance du polynome $\psi(V)$ qui cesse de se résoudre en facteurs lorsqu'on n'adjoint pas les auxiliaires $r$, $r'$, etc. J'ajoute que le degré de la puissance est le même pour toutes. En effet, les équations $f(V,r)=0$, $f_1(V,r)=0$, \ldots, $f_{i-1}(V,r)=0$ qui dérivent de $\psi(V)=0$ et dont les racines sont fonctions rationnelles les unes des autres ne peuvent manquer d'être du même degré. En faisant donc
\[f(V,r)f(V,r')\ldots f(V,r^{(p-1)})=\psi(V)^\mu,\]
on en conclura $p=i\mu$. Mais $p$ est premier et $i>1$; donc on a $i=p$, d'où $\mu=1$, et enfin
\[\psi(V)=f(V,r)f(V,r')\ldots f(V,r^{(p-1)}).\]
Ce qu'il fallait démontrer.

\MRight{(J. \textsc{Liouville}.)}
\end{MQuote}

\NFolio{M}{10}Assurément, en rédigeant cette note, Liouville se conformait au précepte d'être «~transcendantalement clair~» qu'il a rappelé dans l'avertissement aux \emph{Œuvres mathématiques} de Galois. Il s'est aperçu ensuite, en réfléchissant davantage, que la proposition II n'impliquait pas que le nombre $p$ fût premier et il a soigneusement noté les différences essentielles entre les deux rédactions successives de l'auteur. Qu'il ait reculé devant les explications nécessaires pour donner à la pensée de Galois toute la clarté qu'il faudrait, cela, aujourd'hui, n'a aucun inconvénient.

Page \RefP{41}{41} des \emph{Œuvres}, les lettres $\mu$, $\nu$ remplacent les lettres $p$, $n$ dont s'est servi Galois; pareil changement a été fait dans la lettre à Chevalier; ces petites modifications, destinées à éviter des confusions possibles, sont de Liouville: les lettres $p$, $n$ figurent encore dans l'épreuve.

Les lignes 7, 8, 9 de la même page sont une addition marginale, mais qui ne semble pas de la dernière heure. Cette addition est suivie de la nouvelle rédaction de la proposition III, datée de 1832, sur laquelle l'attention est appelée dans la note qui est au bas de la page qui nous occupe. Ici encore, Liouville est intervenu; la note de Chevalier était ainsi conçue:

\begin{MQuote}
Dans le manuscrit de Galois l'énoncé du théorème qu'on vient de lire se trouve en marge et vis-à-vis de la démonstration qu'il en avait écrite d'abord. Celle-ci est effacée avec soin; l'énoncé précédent porte la date 1832 et montre par la manière dont il est écrit que l'auteur était extrêmement pressé: ce qui confirme l'assertion que j'ai avancée dans la note précédente.
\end{MQuote}

C'est donc Liouville qui a déchiffré et intercalé le texte primitif de la proposition III.

La phrase (il suffit \ldots{} substitutions), placée entre parenthèses au bas de la page \RefP{43}{43} des \emph{Œuvres} et en haut de la page \RefP{44}{44}, est une note marginale.

Page \RefP{46}{46}, ligne 24, Galois a simplement écrit «~\emph{Journal de l'École}, XVII~».

Il y a dans les manuscrits de Galois une feuille (double) qui est une sorte de brouillon de la proposition V; ce brouillon a passé en grande partie dans la rédaction du Mémoire\Fn{Je ne pense pas qu'il y ait intérêt à publier ce brouillon.}.

\NFolio{M}{11}Avant de parler du manuscrit contenant le fragment imprimé dans les dernières pages des \emph{Œuvres}, je dois dire un mot d'une feuille détachée\Fn{C'est M. P. Dupuy qui a appelé mon attention sur cette feuille. Quelques autres débris apportent un peu de lueur sur la suite des idées de Galois: ils seront publiés dans un second article.} en partie déchirée, qui, par le format du papier, la couleur de l'encre et la forme de l'écriture, paraît avoir appartenu au cahier dont ce manuscrit faisait partie. Elle contient une rédaction antérieure de la proposition I et de sa démonstration, rédaction qui semble avoir été écrite au moment même où Galois venait de trouver cette démonstration: l'énoncé de la proposition fondamentale est, presque textuellement, le même que dans le Mémoire sur les conditions de résolubilité, puis viennent seize lignes barrées que je reproduis:

\begin{MQuote}
Considérons d'abord un cas particulier. Supposons que l'équation donnée n'ait aucun diviseur rationnel et que toutes ses racines se déduisent rationnellement de l'une quelconque d'entre elles. La proposition sera facile à démontrer.

En effet, dans notre hypothèse, toute fonction des racines s'exprimera en fonction d'une seule racine et sera de la forme $\varphi x$, $x$ étant une racine. Soient
\[x\quad x_1=f_1x\quad x_2=f_2x\quad\ldots,\quad x_{m-1}=f_{m-1}x\]
les $m$ racines. Écrivons les $m$ permutations
\[\begin{array}{lllll}x&f_1x&f_2x&\ldots&f_{m-1}x\\x_1&f_1x_1&f_2x_1&\ldots&f_{m-1}x_1\\x_2&f_1x_2&f_2x_2&\ldots&f_{m-1}x_2\\\ldots&\ldots&\ldots&\ldots&\ldots\\x_{m-1}&f_1x_{m-1}&f_2x_{m-2}\Sic{m11}&\ldots&f_{m-1}x_{m-1}\end{array}\]
\end{MQuote}

Le reste de la démonstration suivait, contenu dans une douzaine de lignes qui sont devenues les lignes 13--26 de la page \RefP{39}{39} des \emph{Œuvres}: on distingue assez bien les $x$ surchargés des $V$ de la rédaction définitive; ces douze lignes sont d'ailleurs réunies en marge par un trait, avec l'indication: \emph{à reporter plus loin}. Galois a changé d'idée; il trouve \emph{maintenant} inutile de s'arrêter au cas particulier; mais il semble que ce cas particulier lui ait été d'abord \NFolio{M}{12}nécessaire, car les douze lignes que je viens de dire sont suivies de celles-ci:

\begin{MQuote}
Le théorème est donc démontré dans l'hypothèse particulière que nous avons établie.

Revenons au cas général.
\end{MQuote}

Ces trois lignes sont biffées avec un soin particulier, Galois est en possession de la démonstration générale, sous la forme simple et définitive; il est joyeux; il couvre de hachures les seize lignes puis les trois lignes dont il n'a plus besoin. Vient ensuite la vraie démonstration, les deux dernières lignes de la page \RefP{38}{38} des \emph{Œuvres} et le commencement de la page \RefP{39}{39}, jusqu'à: «~je dis que ce groupe de permutations jouit de la propriété énoncée~». Puis l'indication, en marge, à demi déchirée: \emph{mettre ici la partie sautée}, et les lignes 24, 25 de la page \RefP{39}{39} des \emph{Œuvres}.

Ne semble-t-il pas qu'on assiste à un moment essentiel dans le développement de la pensée de Galois? L'émotion s'accroît encore à la lecture des lignes du bas de la feuille, couvertes de ratures et de surcharges, et où le nom propre a disparu dans un trou, produit d'une tache et de l'usure:

\begin{MQuote}
Je dois observer que j'avais d'abord démontré le théorème autrement, sans penser à me servir de cette propriété très simple des équations, propriété que je regardais comme une conséquence du théorème. C'est la lecture d'un Mémoire \hspace{4em} qui m'a suggéré
\end{MQuote}

La fin de la ligne est indéchiffrable: après \emph{suggéré}, il y a des mots, l'un au-dessus de l'autre, qui sont biffés, peut-être \emph{cette} surmonté de \emph{la pensée}, puis, dans la partie la plus usée du papier, \emph{assertion} ou \emph{analyse}, ou autre chose, et enfin, plus bas, je crois lire \emph{que je dois}. Quant au nom propre, les quelques traits qui subsistent, à côté du trou, ne confirment pas la supposition qui vient de suite à l'esprit (page \RefP{37}{37}, ligne 11), que ce nom est celui d'Abel.

Sur la marge de cette curieuse feuille, se trouvent encore quelques formules, à demi effacées, qui correspondent visiblement aux lemmes II et III.

\PaperStart{16}{2}{Le fragment «~Des équations primitives qui sont résolubles par radicaux~»}
\NFolio{M}{13}\PTitle{Des équations primitives qui sont solubles par radicaux}{On a le manuscrit et la copie par Chevalier de ce fragment.}{(pages \RefP{51}{51}--\RefP{61}{61}).}

Le manuscrit du «~Mémoire sur les conditions de résolubilité des équations par radicaux~», après la petite introduction biffée par Galois et reproduite par Chevalier, porte l'indication «~1\textsuperscript{er} Mémoire~»; le fragment «~Des équations primitives qui sont solubles par radicaux~», écrit sur du papier plus petit ($35\times22$), commence au milieu d'une page. La moitié supérieure de cette page contient vingt lignes de Galois, qui sont biffées et que je reproduis plus loin; dans la marge, en face de la dernière ligne, suivie d'un grand trait horizontal, se trouvent les mots «~fin du Mémoire~», écrits par Galois lui-même, si je ne me trompe; au-dessous du trait est le titre du fragment et, en face, les mots «~Second Mémoire~»: ce fragment ou second Mémoire commence par les mots:

\begin{MQuote}
Revenons maintenant à notre objet et
\end{MQuote}

\noindent que Chevalier a supprimés. Voici le commencement de la page qui, je le répète, est biffé dans le manuscrit:

\begin{MQuote}
\noindent soient représentés par
\[\varphi_1x,\quad\varphi_2(x),\quad\varphi_3(x)\quad\ldots\quad\varphi_{n-1}(x)\]
je dis que, $P$ et $p$ étant des nombres quelconques, on aura
\[\begin{gathered}(P-p)(P-\varphi_1p)(P-\varphi_2p)(P-\varphi_3p)\ldots(P-\varphi_{n-1}p)\equiv F(P)\\\pmod{Fp}.\end{gathered}\]

Démonstration: Il suit de l'hypothèse que l'on pourra par des opérations entières et rationnelles déduire de l'équation
\[Fx=0\]
celle-ci
\[(P-x)(P-\varphi_1x)(P-\varphi_2x)\ldots(P-\varphi_{n-1}x)=F(P)\]
quel que soit $P$.

\NFolio{M}{14}Or on a évidemment
\[Fp=0\pmod{Fp}.\]

Donc, en substituant les congruences aux égalités, on aura le théorème énoncé.

\textsc{Corollaire}: \emph{Soit $Fx=\frac{x^\nu-1}{x-1}$, $v$\Sic{m14a} étant premier nous aurons $\varphi_1x=x^2$ $\varphi_2x=x^3$ \ldots{} Donc on aura en général, si $\nu$ est un nombre premier,}
\[(P-p)(P-p^2)(P-p^3)\ldots(P-p^{\nu-1})=\frac{P^\nu-1}{P-1}\quad\left(\text{mod.}\ \frac{p^\nu-1}{p-1}\right).\]

Si enfin l'on fait $P=p^\nu$ on aura le théorème suivant
\[(p^\nu-p)(p^\nu-p^2)(p^\nu-p^3)\ldots(p^\nu-p^{\nu-1})=v\Sic{m14b}\quad\left(\text{mod}\ \frac{p^\nu-1}{p-1}\right),\]
$\nu$ étant premier.
\end{MQuote}

Quelques fragments, qui seront publiés ultérieurement, paraissent se rapporter au même ordre d'idées.

Le manuscrit du fragment sur \emph{Les équations primitives}\ldots{} contient dix pages. On n'a pas ici de raisons de penser que les additions qui sont en marge ne soient pas à peu près contemporaines de la rédaction; je les note cependant:

Page \RefP{53}{53} des \emph{Œuvres}, lignes 19 et 20: «~en remplaçant\ldots{} indices~».

Page \RefP{57}{57}: de la ligne 5 à la ligne 18.

Page \RefP{59}{59}, ligne 21, à partir de: «~et de là\ldots{}~» et les lignes 22 et 23.

Voici maintenant les observations qui résultent de la comparaison du texte imprimé et des manuscrits de Galois et de Chevalier.

Liouville a imprimé les indices comme Galois les disposait, par exemple,
\[a_{\substack{k\\1}.\substack{k\\2}},\]
pour désigner une lettre $a$ dont les indices sont
\[\begin{matrix}k\\1\end{matrix}\quad\text{et}\quad\begin{matrix}k\\2\end{matrix};\]
\NFolio{M}{15}dans les \emph{Œuvres}, on a adopté la notation, plus conforme aux habitudes actuelles,
\[a_{k_1,k_2}.\]

Page \RefP{52}{52} des \emph{Œuvres}, ligne 4: à la place de «~en premier lieu~» il y a 1\textsuperscript{o} dans le manuscrit; la correction est de Liouville.

Page \RefP{53}{53}, ligne 9, on doit lire
\[a_{k_1,k_2,\ldots,k_\mu}\quad\text{et non}\quad a_{k_1,k_1,\ldots,k_\mu}.\Sic{m15}\]

Page \RefP{53}{53}, ligne 14, on doit lire
\[a_{\varphi(k_1),\psi(k_2),\chi(k_3),\ldots,\sigma(k_\mu)}\quad\text{et non}\quad a_{\varphi(k_1),\psi(k)_2,\chi(k_3),\ldots,\sigma(k_\mu)}.\]

Page \RefP{54}{54}, ligne 12, on doit lire
\[a_{mk_1+n,k_2}\quad\text{et non}\quad a_{mk_1+nk_2}.\]

Page \RefP{55}{55}, ligne 3, on a imprimé à tort
\[a_{m_1k_1+n_1k+\alpha_1m_2k_1+n_2k_2+\alpha_2};\]
d'après le texte de Galois, de Chevalier et de Liouville, il faudrait
\[a_{m_1k_1+n_1k_2+\alpha_1,m_2k_1+n_2k_1+\alpha_2};\]
si je ne me trompe, on doit lire
\[a_{m_1k_1+n_1k_2+\alpha_1,m_2k_1+n_2k_2+\alpha_2}\]
(\emph{voir} page \RefP{56}{56}, ligne 25).

Page \RefP{57}{57}, ligne 3: le mot «~est~» manque dans le texte de Galois.

Page \RefP{57}{57}, ligne 16: Galois a écrit
\[<2\text{ et est par conséquent }0\text{ ou }1\]
et non
\[<2\text{ et se trouve par conséquent être }0\text{ ou }1.\]

Cette correction et la précédente sont de Chevalier.

Page \RefP{58}{58}, ligne 28; on a imprimé correctement
\[b_{m_1k_1+n_1k_2,m_2k_1+n_2k_2},\]
en corrigeant une faute commise par Chevalier et répétée par Liouville; Chevalier a écrit $m_1$ à la place de $n_1$; il y a d'ailleurs une surcharge dans le manuscrit de Galois, mais la lecture n'est pas douteuse.

\PaperStart{17}{2}{Les fragments A, B, C, D, E, F, G}
\NFolio{M}{16}Voici maintenant quelques observations concernant les pièces A, B, C, D, E que le lecteur trouvera plus loin.

A. Le fragment du \emph{Discours préliminaire} est écrit sur les deux faces d'une même feuille: l'écriture est ferme, rapide, presque joyeuse; les ratures abondent; c'est un premier jet. Dans la marge, deux taches d'encre que Galois a sûrement faites en effaçant le mot Evariste, qu'il venait d'écrire sur un prénom féminin. Un monogramme formé des lettres E S, entrelacées d'une façon assez élégante, est répété deux fois. Au reste, Galois écrivait volontiers son prénom et son nom, sans doute en suivant quelque pensée: à la fin de la pièce E, j'ai compté une douzaine d'\emph{Evariste} écrits dans tous les sens; il y avait, en outre, \emph{Eva}, \emph{Evar}\ldots{}, plusieurs \emph{E}, trois \emph{Galois}\ldots{}

Le fragment a été copié par Chevalier; outre la note qu'on lira plus loin, sa copie contient, en haut et à gauche, l'indication que voici et qu'il a biffée:

\begin{MQuote}
Discours préliminaire fait en 7\textsuperscript{bre} 1830.
\end{MQuote}

B. La pièce B, qui est d'ailleurs en deux morceaux, est le haut d'une feuille (double) qui, si l'on en juge par la largeur, est à peu près du même format que le papier sur lequel est écrite la lettre à Chevalier. Le bas est déchiré. Les mots \emph{note de l'éditeur} sont de la main de Galois. La note se trouve sur un morceau détaché, qui contient une partie des trois dernières lignes du passage biffé que j'ai reproduit; il se raccorde parfaitement avec la dernière page. Cette pièce ne porte pas de date; je pense, d'après l'avis de M. Dupuy, qu'elle a été écrite à la prison de Sainte-Pélagie.

Il convient de rapprocher, des indications qu'elle fournit, celles-ci que je trouve sur une feuille déchirée:

\begin{MQuote}
1\textsuperscript{er} Mémoire sur les conditions de résolubilité des équations par radicaux

\MCenter{(Janvier 1830)}

2\textsuperscript{e} Mémoire sur le même sujet

\MCenter{(Juin 1830)}

Mémoire sur les Equations modulaires des fonctions elliptiques

\MCenter{(Février 1832)}

\NFolio{M}{17}Mémoire sur les fonctions de la forme $\int X\,dx$, $X$ étant une fonction quelconque algébrique

\MCenter{(Septembre 1831).}
\end{MQuote}

Sur la même feuille, de l'autre côté, se trouvent les phrases suivantes:

\begin{MQuote}
C'est aujourd'hui une vérité vulgaire que les équations générales de degré supérieur au 4\textsuperscript{e} ne peuvent se résoudre par radicaux, c'est-à-dire que leurs racines ne peuvent s'exprimer par des fonctions des coefficients qui ne contiendraient pas d'autres irrationnelles que des radicaux.

Cette vérité est devenue vulgaire, en quelque sorte par ouï-dire et quoique la plupart des géomètres en ignorent les démonstrations présentées par Ruffini, Abel, etc., démonstration fondée sur ce qu'une telle solution est déjà impossible au cinquième degré.

Il paraît, au premier abord, que là se termine la \hspace{4em} de la résolution par radicaux.
\end{MQuote}

Ce qui suivait a été déchiré.

Le reste de cette feuille contient des calculs, en partie numériques, d'autres qui se rapportent à l'équation modulaire pour $n=3$, à des essais de développements en fraction continue, etc.

C. La pièce C existe en entier, en double, de la main de Galois et de celle de Chevalier. Après l'avoir lue et relue, je me suis décidé à n'en publier qu'un extrait, la fin, un peu moins de la moitié; c'est que je suis arrivé à cette conviction qu'en écrivant les premières pages, Galois n'était pas en possession de lui-même: le malheureux enfant était en prison, il avait la fièvre, ou il était encore sous l'influence des boissons que ses compagnons de captivité le forçaient parfois d'avaler. Dans ces pages, sans intérêt scientifique, la continuelle ironie fatigue par sa tristesse; les injures à Poisson, aux examinateurs de l'École polytechnique, à tout l'Institut sont directes et atroces; certaines allusions sont obscures et veulent être perfides; les plaisanteries, assez lourdes, se prolongent d'une façon fastidieuse et maladive; il y a tel passage où l'écriture est si désordonnée, si surchargée, que Chevalier lui-même n'a pu, à ce qu'il semble, le lire complètement; telles notes qu'il n'a pas voulu reproduire dans sa copie. On est moins devant la souffrance morale que devant la souffrance physique qui la \NFolio{M}{18}double; je crois que la curiosité qui s'adresse au génie n'exclut pas toute pudeur, et je n'ai pas voulu imposer au lecteur la vue de cette douleur exaspérée: celui-ci connaît, par le travail de M. Dupuy, la vie, l'exaltation, les tortures de Galois, et ne s'étonnera pas qu'il se soit plaint. Vers le milieu de la préface, la pensée se calme; c'est de mathématiques qu'il s'agit; la sérénité revient.

D. E. F. Bien que les trois morceaux ne se relient que d'une façon assez lâche au sujet traité dans ce qui précède, je les publie ici.

Les fragments D, E sont écrits sur une seule feuille ($31,5\times20$), du même format, à peu près, que la lettre à Chevalier: dans la copie qu'a faite ce dernier, ils se suivent, séparés par plusieurs lignes de points. Ils devaient évidemment faire partie d'un même ensemble et Chevalier a mis au commencement la note suivante:

\begin{MQuote}
Je place ici quelques notes recueillies dans les papiers de Galois. Elles sont relatives à une série d'articles, sur les progrès de l'analyse pure, qu'il voulait publier dans un journal scientifique.

\MRight{(A. \textsc{Ch}.)}
\end{MQuote}

Dans le manuscrit de Galois, la pièce D occupe une grande page; puis, la feuille étant pliée, la pièce E tient une (petite) page et demie. Le manuscrit est plein de ratures, de surcharges, de dessins à la plume, de taches d'encre; quelques passages, comme on s'en assurera à la lecture, auraient besoin d'être retouchés ou complétés; la difficulté même de la lecture m'a amené à dater approximativement le manuscrit; en l'examinant à la loupe, j'ai aperçu quelques mots écrits à l'envers, et en le retournant j'ai pu distinguer ces mots, dont la disposition semble indiquer que Galois n'avait pas de goût pour le calcul mental:

\MLine[5.4em]{jeudi}{29 mars}
\MLine[5.4em]{dimanche}{1}
\MLine[5.4em]{lundi}{2 avril}
\MLine[5.4em]{mardi}{3}
\MLine[5.4em]{jeudi}{}
\MLine[5.4em]{vendredi.}{}

Le premier avril de l'année 1832 étant un dimanche, le doute n'est pas possible, puisque Galois est mort le 30 mai 1832.

\NFolio{M}{19}Le fragment F se trouve en tête d'une feuille couverte de calculs et de dessins à la plume; par la pensée, il se rattache aux pièces D, E.

G. Enfin le bizarre fragment G se trouve sur une feuille déchirée; aucun indice ne me permet de lui donner une date approximative.

\MRight{\textsc{J. Tannery}.}

\Division{PAPIERS INÉDITS\\[3pt] {\small DE}\\[3pt] ÉVARISTE GALOIS.}{\NFolio{M}{21}}
\PaperStart{18}{2}{A. Discours préliminaire}
\MMark{}{A}{}

\PTitle{Discours préliminaire}{Ce qui suit est un fragment du discours préliminaire destiné par Galois à être placé en tête du Mémoire sur la théorie des équations qu'il avait résolu de publier. Ce projet formé en septembre 1830 n'a pas [eu] de suite; des obstacles de tout genre s'y sont opposés.\par{\raggedleft (\emph{Note d'Auguste Chevalier.})\hspace*{9mm}\par}}{}

Le mémoire qui suit a été adressé il y a environ sept mois à l'Académie des sciences de Paris, et égaré par les commissaires qui devaient l'examiner. Cet ouvrage n'a donc, pour se faire lire, acquis aucune autorité et cette raison n'était pas la dernière qui retenait l'auteur dans sa publication. S'il s'y décide, c'est par crainte que des géomètres plus habiles, en s'emparant du même champ, ne lui fassent perdre les fruits d'un long travail.

Le but que l'on s'est proposé est de déterminer des caractères pour la résolubilité des équations par radicaux. Nous pouvons affirmer qu'il n'existe pas dans l'analyse pure de matière plus obscure et peut-être plus isolée de tout le reste. La nouveauté de cette matière a exigé l'emploi de nouvelles dénominations, de nouveaux caractères. Nous ne doutons pas que cet inconvénient ne rebûte des les premiers pas le lecteur qui pardonne à peine aux auteurs qui ont tout son credit, de lui parler un nouveau langage. Mais enfin, force nous a été de nous conformer à la nécessité du sujet dont l'importance mérite sans doute quelque attention.

\NFolio{M}{22}Etant donnée une équation algebrique, à coefficients quelconques, numeriques ou litteraux, reconnaître si ses racines peuvent s'exprimer en radicaux, telle est la question dont nous offrons une solution complète.

Si maintenant vous me donnez une équation que vous aurez choisie à votre gré et que vous desiriez connaitre si elle est ou non soluble par radicaux, je n'aurai rien à y faire que de vous indiquer le moyen de répondre à votre question, sans vouloir charger ni moi ni personne de le faire. En un mot les calculs sont impraticables.

Il paraitrait d'après celà qu'il n'y a aucun fruit à tirer de la solution que nous proposons.

En effet, il en serait ainsi si la question se présentait ordinairement sous ce point de vue. Mais, la plupart du tems, dans les applications de l'analyse algébrique, ont\Sic{m22} est conduit à des équations dont on connait d'avance toutes les propriétés: propriétés au moyen desquelles il sera toujours aisé de répondre à la question par les règles que nous exposerons. Il existe, en effet, pour ces sortes d'équations, un certain ordre de considérations Métaphysiques qui planent sur tous les calculs, et qui souvent les rendent inutiles. Je citerai, par exemple, les équations qui donnent la division des fonctions Elliptiques et que le célèbre Abel a résolues. Ce n'est certainement pas d'après leur forme numérique que ce géomètre y est parvenu. Tout ce qui fait la beauté et à la fois la difficulté de cette théorie, c'est qu'on a sans cesse à indiquer la marche des calculs et à prévoir les résultats sans jamais pouvoir les effectuer. Je citerai encore les équations modulaires.

\PaperStart{19}{2}{B. Deux Mémoires d'Analyse pure suivis d'une dissertation sur la classification des problèmes, par Évariste Galois}
\MMark{\NFolio{M}{23}}{B}{}

\MCenter{[Première page.]}

\PTitle{Deux Mémoires d'Analyse pure suivis d'une dissertation sur la classification des problèmes par Évariste Galois}{}{}

\MCenter{[Deuxième page.]}

\MCenter{\emph{Table des matières.}}

\begin{MQuote}
Mémoire sur les conditions pour qu'une équation soit soluble par radicaux.

Mémoire sur les fonctions de la forme $\int X\,dx$, $X$ étant une fonction de $x$.

Dissertation sur la classification des problèmes de Mathématiques et sur la nature des quantités et des fonctions transcendantes.
\end{MQuote}

\MCenter{[Troisième page\Fn{Cette liste se trouve à droite; à gauche est une autre liste de noms, à peu près les mêmes: tous ces noms sont biffés, sauf ceux de Sturm, de Richard et un autre que je n'ai pu déchiffrer. Parmi les noms de cette première liste, qui ne figurent pas dans la seconde, je distingue ceux de:\par{\centering Blanchet, Leroy, Poullet de l'Isle, Francœur.\par}}.]}

\begin{MQuote}
\MLine{Ampère}{}
\MLine{Cauchy}{}
\MLine{Gauss}{}
\MLine{Hachette}{}
\MLine{Jacobi}{}
\MLine{Lacroix}{}
\MLine{Legendre}{}
\MLine{Poinsot}{}
\MLine{Poisson}{}
\MLine{Sturm}{}
\MLine{Vernier}{}
\MLine{Richard}{}
\MLine{Bulletin des Sciences}{}
\MLine{École normale}{}
\MLine{École Polytechnique}{}
\MLine{Institut.}{}
\end{MQuote}

\MCenter{\NFolio{M}{24}[Quatrième page.]}

\textsc{Abel} paraît être l'auteur qui s'est le plus occupé de cette théorie. On sait qu'après avoir cru trouver la résolution des équations (générales) du cinquième degré\Fn{Même erreur est arrivée en 1828 à l'auteur (il avait seize ans). Ce n'est pas la seule analogie frappante entre le géomètre norvégien mort de faim, et le géomètre français condamné à vivre ou à mourir, comme on voudra, sous les verrous d'une prison.\par{\raggedleft (\emph{Note de l'éditeur.})\hspace*{9mm}\par}}, ce géomètre a démontré l'impossibilité de cette résolution. Mais, dans le mémoire allemand publié à cet effet, l'impossibilité en question n'est prouvée que par des raisonnements relatifs au degré des équations auxiliaires et à l'époque de cette publication, il est certain qu'Abel ignorait les circonstances particulières de la résolution par radicaux. Je n'ai donc parlé de ce mémoire qu'afin de déclarer qu'il n'a aucun rapport avec ma théorie.

[\emph{Passage biffé}: Depuis, une lettre particulière adressée par Abel à M. Legendre annonçait qu'il avait eu le bonheur de découvrir une règle pour reconnaître si une équation est [ou était] résoluble par radicaux; mais la mort anticipée de ce géomètre ayant privé la science de ses recherches, promises dans cette lettre, il n'en était pas moins nécessaire de donner une solution de ce problème qu'il m'est bien pénible de posséder, puisque je dois cette possession à une des plus grandes pertes qu'aura (?) faites la science.

Dans tous les cas, il me serait aisé de prouver que j'ignorais même le nom d'Abel, quand j'ai présenté à l'Institut mes premières recherches sur la théorie des équations et que la solution d'Abel n'aurait pu paraître avant la mienne.]

\PaperStart{20}{2}{C. Deux Mémoires d'Analyse pure, par E. Galois}
\MMark{\NFolio{M}{25}}{C}{}

\PTitle{Deux Mémoires d'Analyse pure par E. Galois}{}{}

\MHead{\emph{Préface.}}

\MRight{Cecy est un livre de bonne foy.}

\MRight{\textsc{Montaigne}.}

\Dotted

\Dotted

Les calculs algébriques ont d'abord été peu nécessaires au progrès des Mathématiques, les théorèmes fort simples gagnaient à peine à être traduits dans la langue de l'analyse. Ce n'est guère que depuis Euler que cette langue plus brève est devenue indispensable à la nouvelle extension que ce grand géomètre a donnée à la Science. Depuis Euler les calculs sont devenus de plus en plus nécessaires et aussi\Fn{Je suis le texte de Chevalier; il y a dans le manuscrit de Galois un mot illisible.} de plus en plus difficiles à mesure qu'ils s'appliquaient à des objets de science plus avancés. Dès le commencement de ce siècle, l'algorithme avait atteint un degré de complication tel que tout progrès était devenu impossible par ce moyen, sans l'élégance que les géomètres modernes ont dû imprimer à leurs recherches et au moyen de laquelle l'esprit saisit promptement et d'un seul coup un grand nombre d'opérations.

Il est évident que l'élégance si vantée et à si juste titre n'a pas d'autre but.

Du fait bien constaté que les efforts des géomètres les plus avancés ont pour objet l'élégance on peut donc conclure avec certitude qu'il devient de plus en plus nécessaire d'embrasser plusieurs opérations à la fois, parce que l'esprit n'a plus le tems de s'arrêter aux détails.

Or je crois que les simplifications produites par l'élégance des calculs (simplifications intellectuelles, s'entend; de matérielles il n'y en a pas) ont leur limite; je crois que le moment arrivera où \NFolio{M}{26}les transformations algébriques prévues par les spéculations des analystes ne trouveront plus ni le tems ni la place de se reproduire; à tel point qu'il faudra se contenter de les avoir prévues; je ne veux pas dire qu'il n'y a plus rien de nouveau pour l'analyse sans ce secours: mais je crois qu'un jour sans cela tout serait épuisé.

Sauter à pieds joints sur les calculs; grouper les opérations, les classer suivant leurs difficultés et non suivant leurs formes; telle est, suivant moi, la mission des géomètres futurs; telle est la voie où je suis entré dans cet ouvrage.

Il ne faut pas confondre l'opinion que j'emets ici, avec l'affectation que certaines personnes ont d'éviter en apparence toute espèce de calcul, en traduisant par des phrases fort longues ce qui s'exprime très brièvement par l'algèbre, et ajoutant ainsi à la longueur des opérations, les longueurs d'un langage qui n'est pas fait pour les exprimer. Ces personnes sont en arrière de cent ans.

Ici rien de semblable\Fn{Chevalier, dans sa copie, a supprimé cette phrase: «~Ici rien de semblable~» et a placé cet alinéa avant le précédent. C'est ainsi qu'il est, en effet, placé dans le texte de Galois; mais, d'une part, les mots «~Ici rien de semblable~» ne sont nullement biffés dans le manuscrit; ils ont, au contraire, été ajoutés en interligne; d'autre part, ils sont précédés d'un astérisque suivi d'un trait (assez peu distinct) dont l'extrémité indique sans doute la place où l'alinéa doit être placé; à cette place, les mots supprimés par Chevalier ont un sens très clair; ils n'en ont pas quand on laisse le second alinéa avant le premier: c'est évidemment la raison pour laquelle Chevalier les a supprimés.}; ici l'on fait l'analyse de l'analyse: ici les calculs les plus élevés [les fonctions elliptiques\Fn{On sait assez que le second Mémoire est perdu: toutefois, il subsiste un morceau (non daté) où Galois traite de la division de l'argument dans les fonctions elliptiques et dont le contenu correspond assez bien à l'indication du texte; on peut donc supposer que ce morceau pouvait rentrer dans l'ensemble que Galois voulait publier. Il sera publié dans un second article.}] exécutés jusqu'à présent sont considérés comme des cas particuliers, qu'il a été utile, indispensable de traiter, mais qu'il serait funeste de ne pas abandonner pour des recherches plus larges. Il sera tems d'effectuer des calculs prévus par cette haute analyse et classés suivant leurs difficultés, mais non spécifiés dans leur forme, quand la spécialité d'une question les réclamera.

La thése générale que j'avance ne pourra être bien comprise \NFolio{M}{27}que quand on lira attentivement mon ouvrage qui en est une application, non que le point de vue théorique ait précédé l'application; mais je me suis demandé, mon livre terminé, ce qui le rendait si étrange à la plupart des lecteurs, et rentrant en moi-même, j'ai cru observer cette tendance de mon esprit à éviter les calculs dans les sujets que je traitais, et qui plus est, j'ai reconnu une difficulté insurmontable à qui voudrait les effectuer généralement dans les matières que j'ai traitées.

On doit prévoir que, traitant des sujets aussi nouveaux, hasardé dans une voie aussi insolite, bien souvent des difficultés se sont présentées que je n'ai pu vaincre. Aussi, dans ces deux mémoires et surtout dans le second qui est le plus récent, trouvera-t-on souvent la formule «~je ne sais pas~». La classe des lecteurs dont j'ai parlé au commencement\Fn{Voici la phrase à laquelle Galois fait allusion:\par «~Tout ce qui précède, je l'ai dit pour prouver que c'est sciemment que je m'expose à la risée des sots.~»}, ne manquera pas d'y trouver à rire. C'est que, malheureusement, on ne se doute pas que le livre le plus précieux du plus savant serait celui où il dirait tout ce qu'il ne sait pas, c'est qu'on ne se doute pas qu'un auteur ne nuit\Fn{Texte de Chevalier; on ne distingue que la lettre $n$; le reste du mot est un trou.} jamais tant à ses lecteurs que quand il dissimule une difficulté. Quand la concurrence c'est-à-dire l'égoïsme ne règnera plus dans les sciences, quand on s'associera pour étudier, au lieu d'envoyer aux académies des paquets cachetés, on s'empressera de publier les moindres observations, pour peu qu'elles soient nouvelles, et en ajoutant «~je ne sais pas le reste~».

\MRight{De S\textsuperscript{te} Pélagie X\textsuperscript{bre} 1831}

\MRight{\textsc{Evariste Galois}.}

\PaperStart{21}{2}{D. Sciences mathématiques. Discussions sur les progrès de l'Analyse pure}
\MMark{\NFolio{M}{28}}{D}{}

\PTitle{Sciences mathématiques. Discussions sur les progrès de l'analyse pure}{}{}

De toutes les connaissances humaines, on sait que l'Analyse pure est la plus immatérielle, la plus éminemment logique, la seule qui n'emprunte rien aux manifestations des sens. Beaucoup en concluent qu'elle est, dans son ensemble, la plus méthodique et la mieux coordonnée. Mais c'est erreur. Prenez un livre d'Algèbre, soit didactique, soit d'invention, et vous n'y verrez qu'un amas confus de propositions dont la régularité contraste bizarrement avec le désordre du tout. Il semble que les idées coûtent déjà trop à l'auteur pour qu'il se donne la peine de les lier et que son esprit épuisé par les conceptions qui sont la base de son ouvrage, ne puisse enfanter une même pensée qui préside à leur ensemble.

Que si vous rencontrez une méthode, une liaison, une coordination, tout cela est faux et artificiel. Ce sont des divisions sans fondement, des rapprochements arbitraires, un arrangement tout de convention. Ce défaut pire que l'absence de toute méthode arrive surtout dans les ouvrages didactiques, la plupart composés par des hommes qui n'ont pas l'intelligence de la science qu'ils professent.

Tout celà étonnera fort les gens du monde, qui en général ont pris le mot Mathématique pour synonyme de régulier.

Toutefois, on sera étonné si l'on réfléchit qu'ici comme ailleurs la science est l'œuvre de l'esprit humain\Fn{Mot peu lisible, omis par Chevalier.}, qui est plutôt destiné à étudier qu'à connaître, à chercher qu'à trouver la vérité. En effet on conçoit qu'un esprit qui aurait puissance pour percevoir d'un seul coup l'ensemble des vérités mathématiques non pas à nous connues, mais toutes les vérités possibles, pourrait les\Fn{Un mot illisible, je suis le texte de Chevalier.} déduire régulièrement et comme machinalement de quelques \NFolio{M}{29}principes combinés par des méthodes uniformes; alors plus d'obstacles, plus de ces difficultés que le savant [rencontre dans ses explorations\Fn{C'est le texte de Chevalier. Le passage est illisible; je ne puis lire «~rencontre~»; après explorations~»\Sic{m29a} qui est douteux, il y a les mots, douteux aussi: «~et qui souvent sont imaginaires~» et ceux-ci, bien nets: «~Mais aussi plus de rôle au savant~». Chevalier a supprimé ce qui ne s'accordait pas avec son texte.}]. Mais il n'en est pas ainsi; si\Fn{Chevalier a écrit: «~et la\ldots{}~».} la tâche du savant est plus pénible et partant plus belle, la marche de la science est moins régulière [:] la science progresse par une série de combinaisons où le hazard ne joue pas le moindre rôle; sa vie est brute et ressemble à celle des minéraux qui croissent par juxtà position. Celà s'applique non seulement à la science telle qu'elle résulte des travaux d'une série de savants, mais aussi aux recherches particulières à chacun d'eux. En vain les analystes voudraient-ils se le dissimuler\Fn{Je suis le texte de Chevalier; il y a ici, en interligne, une phrase dont le copiste n'a pas tenu compte, malgré son intérêt; malheureusement, elle est en partie illisible: j'y distingue à peu près ce qui suit:\par «~toute immatérielle qu'elle [\emph{illis.}] l'analyse n'est pas plus en notre pouvoir que d'autre [\emph{illis.}].~»}: ils ne déduisent pas, ils combinent, ils comparent\Fn{Autre addition, en interligne, supprimée par Chevalier: «~il faut l'épier, la sonder, la solliciter [la vérité]~».}; quand ils arrivent à la vérité, c'est en heurtant de côté et d'autre qu'il\Sic{m29b} y sont tombés.

Les ouvrages didactiques doivent partager avec les ouvrages d'invention ce défaut d'une marche sûre toutes les fois que le sujet qu'ils traitent\Fn{Dans le manuscrit: «~qu'il traite~».} n'est pas autrement soumis à nos lumières. Ils ne pourraient donc prendre une forme vraiment méthodique que sur un bien petit nombre de matières. Pour la leur donner, il faudrait une profonde intelligence de l'analyse et l'inutilité de l'entreprise dégoûte ceux qui pourraient en supporter la difficulté.

\PaperStart{22}{2}{E. Il serait en dehors de la gravité}
\MMark{\NFolio{M}{30}}{E}{}

Il serait en dehors de la gravité de cet écrit d'entrer dans une pareile lutte avec des sentiments personnels d'indulgence ou d'animosité à l'égard des savants. L'auteur des articles évitera également ces deux écueils. Si un passé pénible le garantit du premier, un amour profond de la science, qui la lui fait respecter dans ceux qui la cultivent, assurera contre le second son impartialité.

Il est pénible dans les sciences de se borner au rôle de critique: nous ne le ferons que contraint et forcé. Quand nos forces nous le permettront, après avoir blamé, nous indiquerons ce qui à nos yeux sera mieux. Nous aurons souvent ainsi l'occasion d'appeler l'attention du lecteur sur les idées nouvelles qui nous ont conduit dans l'étude de l'analyse. Nous nous permettrons donc de l'occuper de ces idées, dans nos premiers articles, afin de n'avoir point à y revenir.

Dans des sujets moins abstraits, dans les objets d'art, il y aurait un profond ridicule à faire précéder un ouvrage de critique par ses propres œuvres: ce serait avouer par trop naïvement ce qui est presque toujours vrai au fond, que l'on se prend pour le type auquel on rapporte les objets pour les juger: mais ici, il ne s'agit pas d'exécution, il s'agit des idées les plus abstraites qu'il soit donné à l'homme de concevoir; ici critique et discussion deviennent synonymes, et discuter, c'est mettre aux prises ses idées avec celles des autres.

Nous exposerons donc, dans quelques articles, ce qu'il y a de plus général, de plus philosophique, dans des recherches que mille circonstances ont empêché de publier plus tôt. Nous les présenterons seules, sans complications d'exemples et de hors-d'œuvre, qui chez les analystes noyent d'ordinaire les conceptions générales. Nous les exposerons surtout avec bonne foi, indiquant sans détour la voie qui nous y a conduit, et les obstacles qui nous ont arrêté. Car nous voulons que le lecteur soit aussi instruit que nous des matières que nous aurons traitées. Quand ce but aura été rempli, nous aurons conscience d'avoir bien fait, sinon par le profit qu'en retirera directement la science, du moins par l'exemple donné, d'une bonne foi qu'on n'a pas trouvé jusqu'à ce jour.

\PaperStart{23}{2}{F. Ici comme dans toutes les sciences}
\MMark{\NFolio{M}{31}}{F}{}

Ici comme dans toutes les sciences chaque époque a en quelque sorte ses questions du moment: il y a des questions vivantes qui fixent à la fois les esprits les plus éclairés comme malgré eux et sans que [\emph{illis.}] ait présidé à ce concours. Il semble souvent que les mêmes idées apparaissent à plusieurs comme une révélation. Si l'on en cherche la cause il est aisé de la trouver dans les ouvrages de ceux qui nous ont précédés où ces idées sont présentes à l'insu de leurs auteurs.

La science n'a pas tiré, jusqu'à ce jour, grand parti de cette coïncidence observée si souvent dans les recherches des savants. Une concurrence fâcheuse, une rivalité dégradante en ont été les principaux fruits. Il n'est pourtant pas difficile de reconnaître dans ce fait la preuve que les savants ne sont pas plus que d'autres faits pour l'isolement, qu'eux aussi appartiennent à leur époque et que tôt ou tard ils décupleront leurs forces par l'association. Alors que de temps épargné pour la science!

Beaucoup de questions d'un genre nouveau occupent maintenant les analystes. C'est à découvrir [un lien entre ces questions que nous\Fn{Passage biffé.}] attacherons

\PaperStart{24}{2}{G. Sciences; Hiérarchie; Écoles}
\MMark{\NFolio{M}{32}}{G}{}

\begin{MQuote}
\MRight{Tout voir, tout entendre, ne perdre aucune idée.}

\MRight{29 7\textsuperscript{bre} 1831}
\end{MQuote}

\MHead{\textsc{Sciences.}}

\MHead{\textsc{Hiérarchie. Écoles}}

La hiérarchie est un moyen même pour l'inférieur.

Quiconque n'est pas envieux ou a de l'ambition a besoin d'une hiérarchie factice pour vaincre l'envie ou les obstacles.

Jusqu'à ce qu'un homme ait dit: la science c'est moi, il doit avoir un nom à opposer à ceux qu'il combat. Si non, son ambition passera pour de l'envie.

Avant d'être roi il faut être aristocrate. Machiavel.

L'intrigue est un jeu. Si l'on mérite ce qu'on brigue, on y gagne tout. Si non, on perd la partie.

On combat les professeurs par l'institut, l'institut par le passé, un passé par un autre passé.

Voici la [\emph{illis.}] de Victor Hugo. Renaissance, moyen âge, enfin, moi.

C'est à ce besoin de combattre un homme par un autre homme, un siècle par un autre siècle, qu'on doit attribuer les réactions littéraires ou scientifiques, qui ne sont pas de longue durée, Aristote, Ptolémée, Descartes, Laplace.

[\emph{Une ligne illisible.}]

Ce jeu use celui qui s'en sert. Un homme qui n'est pas dévoué se fait éclectique.

Un homme qui a une idée peut choisir entre, avoir, sa vie durant, une réputation colossale d'homme savant, ou bien se faire une école, se taire et laisser un grand nom dans l'avenir. Le premier cas a lieu s'il pratique son idée sans l'émettre, le second s'il la publie. Il y a un troisième moyen juste milieu entre les deux autres. C'est de publier et de pratiquer, alors on est ridicule.

\Division{ÉCRITS MATHÉMATIQUES INÉDITS.}{\NFolio{M}{33}}
\PaperStart{25}{2}{Description des écrits mathématiques inédits de Galois}
En dehors des quelques fragments que l'on trouvera plus loin, les écrits mathématiques de Galois que Liouville n'a pas publiés contiennent une cinquantaine de feuilles détachées\Fn{Trois de ces feuilles comportent du texte; une se rapporte à la théorie de la transformation, une autre au \Example{65}théorème d'addition pour la fonction sin am, déduit de la formule fondamentale de trigonométrie sphérique, la troisième au théorème d'addition pour la fonction $\Pi(u, a)$.} pleines de calculs qui, pour la plupart, concernent la théorie des fonctions elliptiques et remontent sans doute à un moment où Galois étudiait les Mémoires de Jacobi\Fn{Les papiers que m'a remis M\textsuperscript{me} de Blignières contiennent un brouillon, couvert de ratures et de corrections, qui est de la main de Liouville, et qui porte en tête: Lettre d'Alfred Galois à M. Jacobi, 17 novembre 1847. Voici cette lettre:\par \textsc{Monsieur},\par J'ai l'honneur de vous envoyer, en vous priant d'en agréer l'hommage, un exemplaire de la première Partie des Œuvres mathématiques de mon frère.\par Il y a près d'un an qu'elle a paru dans le Journal de M. Liouville, et, si je ne vous l'ai pas adressée plus tôt, c'est que, sans cesse, j'espérais pouvoir vous faire remettre d'un jour à l'autre l'Ouvrage complet, dont la publication s'est trouvée retardée par diverses circonstances. Au reste, cette première Partie renferme ce que mon pauvre Évariste a laissé de plus important et nous n'avons guère à y ajouter que quelques fragments arrachés au désordre de ses papiers. Ainsi on n'a rien retrouvé concernant la théorie des fonctions elliptiques et abéliennes; on voit seulement qu'il s'était livré la plume à la main à une étude approfondie de vos Ouvrages. Quant à la théorie des équations, M. Liouville et d'autres géomètres que j'ai consultés affirment que son Mémoire, si durement repoussé par M. Poisson, contient les bases d'une doctrine très féconde et une première application importante de cette doctrine. «~Ce travail, me disent-ils, assure pour toujours une place à votre frère dans l'histoire des Mathématiques.~» Malheureusement étranger à ces matières, j'écoute avec plaisir de telles paroles: si votre précieux suffrage, qu'Évariste aurait ambitionné par-dessus tout, venait les confirmer, ce serait pour ma mère et pour moi une bien grande consolation; il deviendrait pour notre Évariste un gage d'immortalité, et je croirais que mon frère n'est pas entré tout entier dans la tombe. Etc., etc.}, quatre pages sur les équations aux \NFolio{M}{34}dérivées partielles du premier ordre, quelques calculs, avec un commencement de rédaction, sur les intégrales eulériennes\Fn{En posant
\[[m, n] = \int_0^1 (1-x)^{m-1} x^{n-1}\,dx,\]
Galois part de la relation
\[[m+1, n] = \frac{m}{m+n}\,[m, n];\]
il en déduit, en désignant par $p$ un nombre entier positif quelconque,
\[[m, n] = \frac{[p, m]}{[p, m+n]}\,[m+p, n],\]
puis
\[[m, n] = \lim_{p=\infty} \frac{[p, m]\times[p, n]}{[p, m+n]};\]
en remplaçant $[p, n]$ par $\frac{1}{p^n}\int_0^p \left(1-\frac{x}{p}\right)^{p-1} x^{n-1}\,dx$, et en passant à la limite, il obtient
\[[m, n] = \frac{\Gamma m\,\Gamma n}{\Gamma(m+n)}.\]
\par Il établit ensuite la relation
\[\int_0^1 \frac{x^{n-1}-1}{x-1}\,dx = \varphi(n)-\varphi(1),\]
où
\[\varphi(n) = \frac{d\log\Gamma(n)}{dn},\]
en partant de ce que l'on a, pour $m=1$,
\[\frac{d\log[m, n]}{dm} = \frac{\int_0^1 \log(1-x)\,x^{n-1}\,dx}{\int_0^1 x^{n-1}\,dx} = \int_0^1 \log(1-x)\,n\,x^{n-1}\,dx,\]
d'où, en intégrant le dernier membre par parties,
\[\varphi(1)-\varphi(n+1) = -\int_0^1 \frac{x^n-1}{x-1}\,dx.\]
}, huit lignes, dont plusieurs mots sont déchirés, qui paraissent se rapporter au groupe alterné et n'avoir pas grand intérêt, un cahier dont la plupart des pages sont blanches et dont je dirai tout à l'heure deux mots, enfin une vingtaine de lignes sur le théorème d'Abel.

\NFolio{M}{35}Ces vingt lignes peuvent être regardées comme un résumé de la célèbre «~Démonstration d'une propriété générale d'une certaine classe de fonctions transcendantes~»\Fn{\emph{Œuvres d'Abel,} édition Sylow, t. I, p. 515.}, qui est datée de 1829; elles occupent les deux tiers de la première page d'une feuille double de même format ($30\times15$)\Sic{m35a} que la lettre à Chevalier. On lit en haut de la page:

\begin{MQuote}
Théorie des fonctions de la forme $\int X\,dx$, $X$ étant une fonction algébrique de $x$.
\end{MQuote}

Les mots «~fonctions de la\ldots{}~», jusqu'à la fin, sont biffés et Galois a écrit au-dessus

\begin{MQuote}
\MCenter{intégrales dont les différentielles est\Sic{m35} algébrique.}
\end{MQuote}

Le premier titre est presque identique à ceux qui ont été signalés précédemment (p. \RefM{17}{17} et p. \RefM{23}{23}), dont l'un porte la mention «~septembre 1831~». L'énoncé du théorème d'Abel (qui n'est pas nommé) est précédé des mots «~Lemme fondamental~». Après la démonstration on lit

\begin{MQuote}
Remarque. Dans le cas où
\end{MQuote}

Le reste de la page, les deux pages qui suivent sont en blanc\Fn{La feuille a été pliée; sur la moitié de la quatrième page, on trouve quelques calculs relatifs à l'intégrale
\[\int \frac{dx}{\sqrt{x(x^2-2\alpha x+\gamma^2)(x^2-2\beta x+\gamma^2)}},\]
où Galois fait la substitution
\[x+\frac{\gamma^2}{x} = 2z.\]
}. Ces quelques lignes sont-elles tout ce qui reste du \emph{troisième Mémoire qui concerne les intégrales}, que Galois résume dans la lettre à Chevalier? Ce troisième Mémoire a-t-il été rédigé? Je rappelle quelques termes de la lettre

\begin{MQuote}
On pourra faire avec tout cela trois Mémoires.

Le premier est écrit, et\ldots{} je le maintiens\ldots{}

\noindent \ldots{} tout ce que j'ai écrit là est depuis bientôt un an dans ma tête.
\end{MQuote}

\NFolio{M}{36}\emph{Le premier est écrit} semble indiquer que les autres ne sont pas rédigés. \emph{On pourra faire avec tout cela trois Mémoires} porte à penser que Galois laissait des notes, dont on ne peut plus espérer aujourd'hui qu'elles soient retrouvées. Une seule chose est certaine, c'est que, la veille de sa mort, \emph{il avait tout cela dans sa tête}.

Le cahier est du format $20\times15$; on lit sur la couverture: Notes de mathématiques, quatorze pages, seulement, sont utilisées. On trouve dans ce cahier et, parfois, sur la même page, deux sortes d'écriture: pour l'une, il n'y a pas de doute, c'est bien celle de Galois, avec son allure habituelle. L'autre, beaucoup moins lisible, est droite. Je me suis demandé si Galois ne s'était pas amusé à déformer son écriture; mais M. Paul Dupuy, après un examen attentif des deux écritures, a constaté qu'elles révélaient des habitudes très différentes: elles ne sont pas de la même personne.

Au reste, ce cahier, par son contenu, n'offre qu'un intérêt médiocre. Les pages qui sont de Galois contiennent quelques remarques sur les asymptotes des courbes algébriques et un court essai sur les principes de l'Analyse, dont je citerai quelques lignes; elles caractérisent un état d'esprit qui résultait sans doute de l'enseignement que Galois avait reçu; on n'oubliera pas qu'il n'était sans doute alors qu'un écolier, un écolier qui, peut-être, avait approfondi déjà des problèmes singulièrement difficiles.

Après avoir expliqué comment il juge la méthode de Lagrange, où le développement de Taylor tient le rôle essentiel, préférable à la méthode qui consiste à partir de la notion de dérivée considérée comme la limite de l'expression
\[\frac{f(X)-f(x)}{X-x},\]
limite qui ne peut être constamment nulle ou infinie, et comment le raisonnement de Lagrange ne tient pas debout, il propose de lui substituer le suivant:

\begin{MQuote}
Considérons d'abord une fonction $\varphi(z)$ qui devienne nulle pour la valeur $0$ de la variable. Je dis que l'on pourra toujours déterminer un seul nombre positif et fini $n$ de manière que $\frac{\varphi(z)}{z^n}$ ne soit ni nulle ni infinie, à moins que $\frac{\varphi(z)}{z^n}$ ne soit nul quand $z=0$ pour toute valeur finie de $n$.

\NFolio{M}{37}Car si $\frac{\varphi(z)}{z^n}$ n'est pas nul quand $z=0$ pour toute valeur finie de $n$, soit $m$ une valeur telle que $\frac{\varphi(z)}{z^m}$ ne soit pas nul quand $z=0$. Si $\frac{\varphi(z)}{z^m}$ acquiert alors une valeur finie, la proposition est démontrée. Si non $\frac{\varphi(z)}{z^m}$ étant infini et $\varphi(z)$ nul pour $z=0$, en faisant croître $n$ depuis $n=0$ jusqu'à $n=m$, les valeurs de $\frac{\varphi(z)}{z^n}$ pour $z=0$ devront être infinies à partir d'une certaine limite. Soit $p$ cette limite. $\frac{\varphi(z)}{z^p}$ ne sera pas infini pour $z=0$ mais $\frac{\varphi(z)}{z^{p+\mu}}$ le sera, quelque petite que soit la quantité $\mu$. Donc $\frac{\varphi(z)}{z^p}$ ne saurait être nul pour $z=0$. La proposition est donc démontrée.
\end{MQuote}

De cette proposition ainsi «~démontrée~», Galois conclut qu'une fonction $\varphi(z)$, qui ne devient pas infinie pour $z=0$, peut se mettre sous la forme
\[\varphi(z) = A+Bz^n+Cz^m+\ldots+Pz^p+z^k\Psi(z),\]
où les exposants positifs $n$, $m$, $\ldots$, $p$, $k$ vont en croissant, l'exposant $k$ étant aussi grand qu'on veut et la fonction $\Psi(z)$ n'étant ni nulle ni infinie pour $z=0$.

De la formule du binome il déduit ensuite le développement de Taylor.

Quant aux fragments qui suivent, j'ai cru devoir les reproduire tels quels, avec une exactitude minutieuse, en conservant l'orthographe, la ponctuation ou l'absence de ponctuation, sans les quelques corrections qui se présentent naturellement à l'esprit. Cette minutie m'était imposée pour les quelques passages où la pensée de Galois n'était pas claire pour moi; sur cette pensée, les fragments informes que je publie jetteront peut-être quelque lueur. Je me suis efforcé de donner au lecteur une photographie sans retouche.

\MRight{J. T.}

\PaperStart{26}{2}{H. Permutations}
\MMark{\NFolio{M}{39}}{H}{}

\MCenter{[Première feuille]\Fn{Ce fragment occupe deux feuilles, écrites sur les deux faces, du format $23\times18$.}.}

Permutations. Nombres de lettres $m$.

Substitutions. Notation.

Période. Substitutions inverses. Substitutions semblables. Substitutions circulaires. Ordre. Autres substitutions.

Groupes. \Example{31}Groupes semblables. Notation.

Théorème I. Les Permutations communes à deux groupes forment un groupe.

Théorème II. Si un groupe est contenu dans un autre, celui-ci sera la somme d'un certain nombre de groupes semblables au premier, qui en sera dit un \emph{diviseur}.

Théorème III. Si le nombre des permutations d'un groupe est divisible par $p$ ($p$ étant premier), ce groupe contiendra une substitution dont la période sera de $p$ termes.

Réduction des groupes, dépendants ou indépendants. Groupes irréductibles.

\MCenter{\Example{26}Des groupes irréductibles en général.}

Théorème. Parmi les permutations d'un groupe, il y en a toujours une où une lettre donnée occupe une place donnée, et, si l'on ne considère dans un groupe irréductible que les permutations où une même lettre occupe une même place et qu'on fasse abstraction de cette lettre, les permutations qu'on obtiendra ainsi formeront un groupe. Soit $n$ le nombre des permutations de ce dernier $mn$\Fn{Cette phrase elliptique a été ajoutée dans une fin de ligne et dans l'interligne au-dessous.}.

Nouvelle démonstration du théorème relatif aux \Example{22}groupes alternes.

Théorème. Si un groupe contient une \Example{59}substitution complète de l'ordre $m$ et une de l'ordre $m-1$, il sera irréductible.

\NFolio{M}{40}Discussion des groupes irréductibles. Groupes, primitif et non primitif. Propriété des racines\Fn{La première page finit ici; les six lignes qui suivent sont au verso.}.

On peut supposer que le groupe ne contienne que des \Example{61}substitutions paires.

Il y aura toujours un \Example{64}système conjugué complet de $m$ permutations quand $m=4n$ et $4n+1$, un système conjugué complet de $\frac{m}{2}$ permutations quand $m=4n+2$.

Donc $t=m-2$ dans le premier cas, $t=\frac{m-2}{2}$ dans le second\Fn{Un peu plus bas, on lit: Discussion des groupes irréductibles; le texte de la page est couvert de calculs, écrits en renversant la page de haut en bas.}.

\MCenter{[Deuxième feuille.]}

Application à la théorie des fonctions et des équations algébriques. Fonctions semblables. Combien il peut y avoir de fonctions semblables entre elles. M\textsuperscript{r} Cauchy. Groupes appartenant aux fonctions. Théorème plus général, quand $m>4$. Quelles sont les fonctions qui n'ont que $m$ valeurs, ou qui ne contenant que des substitutions paires, n'ont que $2m$ valeurs.

Théorème. Si une fonction de $m$ indéterminées est donnée par une équation de degré inférieur à $m$ dont tous les coéfficients soient des fonctions symmetriques permanentes ou alternées de ces indéterminées, cette fonction sera elle meme symmetrique, quand $m>4$.

Théorème. Si une fonction de $m$ indéterminées est donnée par une équation de degré $m$ dont tous les coéfficients, etc.; cette fonction sera symmetrique permanente ou alternée par rapport à toutes les lettres ou du moins par rapport à $m-1$ d'entre elles.

Théorème. Aucune équation algebrique de degré superieur à $4$ ne saurait se résoudre ni s'abaisser.

Du cas ou une fonction des racines de l'équation dont le groupe est $G$ est connu [\emph{e}].

Théorème. Soit $H$ le groupe d'une fonction $\varphi$ des racines, $G$ est \NFolio{M}{41}un diviseur de $H$, $\varphi$ ne dépendra [plus que d'une]\Fn{Les mots mis ici entre crochets sont barrés; au reste tout ce passage, à partir de «~Du cas ou~» jusqu'à «~plusieurs fonctions connues~» est couvert de ratures et de surcharges; on lit, par exemple, sous une rature: «~Si $D$ est le commun diviseur à ce groupe et à celui de la fonction supposée~»; tout ce passage est un renvoi placé au bas de la page, de façon à être substitué à trois lignes qui sont barrées, et dont voici le texte:\par Du cas où une fonction des racines est censée connue.\par Remarque. On peut réduire à ce cas celui où on supposerait plusieurs connues.} équation du $n$\textsuperscript{ième} degré.

On peut ramener à ce cas celui où on supposerait plusieurs fonctions connues.

Premier cas. Quand le groupe appartenant à la fonction connue est réductible. Cas où une seule permutation lui appartient.

2\textsuperscript{e} cas. Quand le groupe appartenant à la fonction est irréductible non primitif.

3\textsuperscript{e} cas. Quand le groupe appartenant à la fonction est primitif $m$ étant premier\Fn{Au-dessous en interligne:\par{\centering Jusqu'ici on avait cru\par}}.

4\textsuperscript{e} cas. Quand le groupe appartenant à la fonction est primitif et que $m=p^2$.

5\textsuperscript{e} cas. Quand le groupe est primitif $m-1$ étant premier ou le carré d'un nombre premier\Fn{Les deux fragments qui suivent sont sur l'autre face de la feuille; ils sont séparés par un blanc laissé au milieu de la page; au-dessus de l'avant-dernière ligne du premier passage et dans le blanc, on trouve les mots suivants dont le premier est couvert d'une rature et dont les autres sont bâtonnés; la lecture du mot \emph{Présenté} est douteuse.\par{\centering Mémoire\par}\par{\centering sur la théorie des fonctions et sur celle\par}\par{\centering des équations littérales.\par}\par{\centering Présenté à l'Institut par\par}\par{\centering E. Galois.\par}Octobre 1829.}.

\MCenter{Note sur les équations numériques.}

Ce qu'on entend par l'ensemble des permutations d'une équation.

\NFolio{M}{42}Du cas où cet ensemble constitue un groupe.

Il n'y a qu'une circonstance où nous ayons reconnu que celà doit nécessairement avoir lieu. C'est celui où toutes les racines sont des fonctions rationnelles d'une quelconque d'entre elles. Démonstration.

C'est improprement, etc. Du reste, tout ce que nous avons dit est applicable à ce changement près. 1\textsuperscript{o}. théorème. Si une équation jouit de la propriété énoncée, toute fonction des racines invariable par les $m-1$ substitutions conjuguées sera connue, et réciproquement. 2\textsuperscript{o} Théorème découlant de la réciproque précédente\Fn{Mots placés en interligne et presque illisibles; on pourrait aussi bien lire \emph{remarque} que \emph{réciproque}.}. Toute équation dont les racines seront des fonctions rationnelles de la première; jouira de la même propriété. 3\textsuperscript{o} Corollaire. Si $a$ est une racine imaginaire d'une pareille équation et que $fa$ en soit la conjuguée, $fx$ sera en general la conjuguée d'une racine quelconque imaginaire, $x$.

On peut passer aisément de ce cas à celui où une racine étant connue, quelques unes en dépendent par des fonctions rationnelles. Car soient
\[x,\quad \varphi_1x,\quad \varphi_2(x),\quad \ldots\]

Ces racines, si l'on prend, etc.

Il est aisé de voir que la même méthode de décomposition s'applique au cas où dans l'ensemble des permutations d'une équation, $n$ memes lettres occupent toujours $n$ mêmes places (abstraction faite de l'ordre) quand une seule de ces lettres occupe une de ces places, et il n'est pas nécessaire pour celà que l'ensemble de ces permutations constitue un groupe.

\PaperStart{27}{2}{I. On appelle groupe}
\MMark{\NFolio{M}{43}}{I}{Une feuille du format $23\times17$, écrite sur les deux faces.}

On appele groupe un système de permutations tel que etc. Nous representerons cet ensemble par $G$.

$GS$ est le groupe engendré lorsqu'on opère sur tout le groupe $G$ la substitution $S$. Il sera dit semblable;

Un groupe peut être fort different d'un autre et avoir les mêmes substitutions. Ce groupe en général ne sera pas $GS$.

\Example{29}Groupe réductible est un groupe dans les permutations duquel $n$ lettres ne sortent pas de $n$ places fixes. Tel est le groupe
\[\begin{array}{ccc} abcde & abdec & abecd \\ bacde & badec & baecd \end{array}\]

Un groupe irréductible, etc.

Un groupe irréductible est tel qu'une lettre donnée occupe une place donnée. Car, supposons qu'une place ne puisse appartenir qu'à $n$ lettres. Alors toute place occupée par l'une de ces lettres jouira de la même propriété. Donc etc.

\Example{27}Groupe irréductible non-primitif est celui où l'on a $n$ places et $n$ lettres telles que une des lettres ne puisse occuper une de ces places, sans que les $n$ lettres n'occupent les $n$ places.

On voit que les lettres se partageront en classes de $n$ lettres telles que les $n$ places en question ne puissent etre occupees à la fois que par l'une de ces places [classes]\Fn{En renversant la page, on trouve quelques lignes relatives à la décomposition d'un groupe, que l'absence de contexte rend inintelligibles, puis le commencement d'une question, qu'on retrouve en entier sur un petit fragment de papier, comme il suit:\par Étant donnée une substitution $S$ et deux permutations $A$ et $A'$ on demande une substitution $S'$ telle que la lettre située au $k$\textsuperscript{ième} rang dans $A$ prennant le $\varphi k$\textsuperscript{ième} rang dans $AS$, la lettre située au $k$\textsuperscript{eme} rang dans $A'$ prenne le $\varphi k$\textsuperscript{ième} dans $A'S'$.\par Supposons le problème résolu. Soit $A'=AT$, on aura évidemment
\[A'S' = AST\]
\NFolio{M}{44}d'où
\[\begin{gathered} TS' = ST \\ S' = T^{-1}ST \end{gathered}\]
\par Sur l'autre face du même fragment, on lit:\par Si l'on représente les $n$ lettres par $n$ indices
\[1.2.3.\ldots n\]
toute permutation pourra être représentée
\[\varphi1\quad \varphi2\quad \varphi3\quad \ldots\quad \varphi n\]
$\varphi$ étant une fonction convenablement choisie la substitution par laquelle on passe de la première perm. à l'autre sera $(k, \varphi k)$, $k$ désignant un indice quelconque.\par Au lieu de représenter les lettres par des nombres on pourrait représenter les places par des nombres.}.

\PaperStart{28}{2}{J. Équations. Nous nous contenterons}
\MMark{\NFolio{M}{45}}{J}{}

\Dotted

\noindent équations\Fn{Ce fragment comporte trois feuilles du format $20\times15$, du même papier que le fragment M; la troisième feuille, dont il est question dans une note ultérieure, est intacte; les deux autres sont déchirées, à droite, de haut en bas; il manque quelques lettres et, parfois, des mots entiers; d'où les crochets que l'on trouvera dans le texte imprimé. La déchirure a pu se faire en détachant les trois feuilles d'un cahier pareil à celui qui porte le titre «~Notes de mathématiques~» et dont j'ai parlé plus haut.\par Cet essai est sans doute antérieur à la rédaction du Mémoire sur les conditions de résolubilité des équations par radicaux, et de la feuille relative à la proposition I de ce Mémoire, dont j'ai parlé précédemment (p. \RefM{11}{11}); les deux rédactions sont interrompues; pour l'une et l'autre, la fin de la page reste blanche; l'essai n'a pas été achevé.}. Nous nous contenterons donc d'avoir exposé les définitions indispensables pour l'intelligence de la suite et nous allons montrer la liaison qui existe entre les deux théories.

\MHead{§ 2. \emph{Comment la théorie des Equations dépend de celle des Permutations.}}

6. Considérons une équation à coëfficients quelconques et regardons comme rationnelle toute quantité qui s'exprime rationnellement au moyen des coëfficients de l'équation, et même au moyen d'un certain nombre d'autres quantités irrationnelles \emph{adjointes} que l'on peut supposer connues à priori.

Lorsqu'une fonction des racines ne change pas de valeur numériques\Sic{m45} par une certaine substitution opérée entre les racines, elle est dite invariable par cette substitution. On voit qu'une fonction peut très bien être invariable par telle ou telle substitution entre les racines, sans que sa forme l'indique. Ainsi, si $F(x)=0$ est l'équation proposée, la fonction $\varphi[F(a), F(b), F(c), \ldots]$, ($\varphi$ étant une fonction quelconque, et $a$, $b$, $c\ldots$ les racines) sera une fonction de ces racines invariable par toute substitution entre les racines, sans que sa forme l'indique généralement.

Or c'est une Question dont il ne paraît pas qu'on ait encore la solution, de savoir si, étant donnée une fonction de plusieurs \NFolio{M}{46}quantités numériques, on peut trouver un groupe qui contienne toutes les substitutions par lesquelles cette fonction est invariable, et qui n'en contienne pas d'autres.

Il est certain que celà a lieu pour des quantités littérales, puisqu'une fonction de plusieurs lettres invariables\Sic{m46} par deux substitutions est invariable par leur produit. Mais rien n'annonce que la même chose ait toujours lieu quand aux lettres on substitue des nombres.

On ne peut donc point traiter toutes les équations \Example{12}comme les équations littérales. Il faut avoir recours à des considérations fondées sur les propriétés particulières de chaque équation numérique. C'est ce que je vais tacher de faire

\noindent Des cas particuliers des équations\Fn{Ces mots sont mis en marge.}

7 Remarquons que tout ce qu'une équation numérique peut avoir de particulier, doit provenir de certai[nes] relations entre les racines. Ces relations seront ratio[nnelles] dans le sens que nous l'avons entendu, c'est à dir[e] qu'elles ne contiendront d'irrationnelles que les coëffici[ents] de l'équation et les quantités adjointes. De plus [ces] relations ne devront pas être invariables par to[ute] substitution opérée sur les racines, sans quoi on [n'aurait] rien de plus que dans les équations littérales.

Ce qu'il importe donc de connaitre, c'est par quelles substitutions peuvent être invari[ables] des relations entre les racines, ou ce qui revient a[u même,] des fonctions des racines dont la valeur numéri[que] est déterminable rationnellement.

A ce sujet, nous allons démontrer un théorème de la dernière importance dans cette matière et dont l'énoncé suit: «~\emph{Etant donnée une équation avec un certain nombre de quantités adjointes, il existe toujours un certain groupe de permutations dont les substitutions sont telles}\Fn{La page se termine au mot «~telles~», le reste se continue sur deux feuilles distinctes; l'une de ces deux feuilles est écrite sur le recto et le verso, c'est celle dont le texte est imprimé ci-dessus; l'autre feuille n'est écrite que sur le recto, jusqu'au milieu de la page: le verso contient quelques calculs relatifs à la résolution algébrique de l'équation du troisième degré. Les deux feuilles contiennent le même texte jusqu'à la fin de l'alinéa «~\ldots{} sont seules connues~». A partir de ces mots, on lit dans la seconde feuille:\par Mais, avant de développer la démonstration complète de cette proposition, nous ferons voir qu'il suffit de la donner dans le cas où l'équation proposée ne se décompose pas en facteurs dont les coëfficients se déduisent rationnellement de ses coëfficients et des quantités qui lui sont adjointes, plus brièvement, dans le cas où l'équation n'a pas de diviseurs rationnels. Admettons en effet que la chose ait été démontrée dans ce cas, et supposons qu'une équation se décompose en deux facteurs qui n'aient eux-mêmes aucun diviseur rationnel.} \emph{que toute fonction des ra\NFolio{M}{47}cines invariable par ces substitutions est rationnellement connue, et telle réciproquement qu'une fonction ne peut être rationnellement déterminable, à moins d'être invariable par ces substitutions que nous nommerons substitutions de l'équation.}~» (Dans le cas des équations littérales, ce groupe n'est autre chose que l'ensemble de toutes les permutations des racines, puisque les fonctions symmétriques sont seules connues).

Pour plus de simplicité, nous supposerons dans la démonstration de notre théorème, qu'il ait été reconnu pour toutes les équations de degrés inférieurs; ce qu'on peut toujours admettre puisqu'il est évident pour les équations du second degré.

Admettons donc la chose pour tous les degrés inférieurs à $m$; pour la démontrer dans le $m$\textsuperscript{ième}, nous distinguerons quatre cas:

1\textsuperscript{er} Cas. L'équation se décomposant en deux ou en un plus grand nombre de facteurs.

Soit $U=0$ l'équation, $U=VT$, $V$ et $T$ étant des fonctions dont les coëfficients se déterminent rationnellement au moyen des coëfficients de la proposée et des quantités adjointes.

Je vais faire voir que, dans l'hypothèse, on pourra trouver un groupe qui satisfasse à la condition énoncée.

Remarquons ici que dans ces sortes de questions, comme il ne s'agit que des substitutions par les quelles des fonctions sont invariables, si un groupe satisfait à la condition, tout groupe qui aurait les mêmes substitutions y satisfera aussi. Il convient donc de partir toujours d'une permutation arbitraire, mais fixe, afin de déterminer les groupes que l'on aura à considérer. De cette maniére, on évitera toute ambiguité.

Celà posé, dans le cas actuel, il est clair que si l'on adjoignait à l'équation $U=0$, toutes les racines de l'équation $V=0$, l'équation $U=0$ se décomposerait en facteurs dont l'un serait $T=0$, et les autres seraient les facteurs simples de $V$.

Soit $H$ le groupe que l'on obtient en opérant [sur] une \NFolio{M}{48}permutation arbitraire $A$ des racines de l'équati[on] $U=0$, toutes les substitutions qui sont relatives à l'équation $T=0$ quand on [lui] adjoint les racines de $V=0$.

Soit $K$ le groupe que l'obtient\Sic{m48} en opérant sur [toutes] les substitutions qui sont relatives à $V=0$ q[uand on] ne lui adjoint que les quantités [adjoin]tes primitivement à la proposée.

Combinez en tous sens toutes les substitutions du groupe $H$ avec [celles] du groupe $K$. Vous obtiendrez un groupe réductible [que] je dis jouir de la condition éxigée relativement [à la] question proposée.

En effet toute fonction invariable par les substi[tutions] du groupe\Fn{Un fragment qui semble un morceau déchiré (hauteur, 9\textsuperscript{cm}) d'une feuille de papier du même format contient le texte suivant, d'un côté:\par Soit $G$ un groupe correspondant à l'équation $\psi=0$ et $A$, $B$, $C\ldots$ les permutations du groupe $G$. Pour obtenir un pareil groupe, il faut opérer sur une permutation $A$ toutes les substitutions de l'équation $\psi$. Nous supposons que la permutation $A$ contienne toutes [les] racines de $F(x)=0$.\par Prennons une fonction $\Phi(A\Sigma)$ invariable par les substitutions $\Sigma$ relatives aux racines de $\varphi$,\par et de l'autre côté:\par qui correspondent aux substitutions indiquées quand aux racines de l'équation $\varphi$ on substitue leurs expressions en fonction de celles de $\psi$. Je dis qu'il viendra un groupe de Permutations qui relativement à la proposée $F(x)=0$ satisfera à la condition exigée. En effet, toute fonction des racines invariable par les substitutions de ce groupe pourra d'abord s'exprimer en fonction des seules racines de l'équation $\psi$. De plus, comme cette fonction transformée sera encore invariable par les substitutions de l'équation $\psi$ on voit que sa valeur numérique}

\PaperStart{29}{2}{K. Soit donc \texorpdfstring{$\varphi(H)$}{\GrPhi(H)} une certaine fonction}
\MMark{\NFolio{M}{49}}{K}{Feuille déchirée ($18\times17$), écrite sur les deux faces.}

Soit donc $\varphi(H)$ une certaine fonction invariable par les substitutions du groupe $H$ et non par celles du groupe $G$. On aura donc
\[\varphi(H) = f(r)\]
la fonction $f$ ne contenant dans son expression que les quantités antérieurement connues.

Eliminons algébriquement $r$ entre les équations
\[r^p = A\quad f(r) = z\]
On aura une équation irréductible du $p$\textsuperscript{ième} degré en $z$. (Si non $z$ serait fonction de $r^p$: ce qui est contre l'hypothèse). Maintenant soit $S$ une des substitutions du groupe $G$ qui ne lui soient pas communes à $H$. On voit que $\varphi(HS)$ sera encore racine de l'équation ci-dessus en $z$, puisque les coëfficients de cette équation sont invariables par la substitution $S$.

On aura donc
\[\varphi(HS) = f(\alpha r)\]
$\alpha$ étant une des racines de l'unité.

Ces deux équations
\[\varphi(H) = f(r)\quad \varphi(HS) = f(\alpha r)\]
Donneront par l'élimination de $r$ une relation entre
\[\varphi(H)\quad \varphi(HS)\quad \text{et}\quad \alpha\]
indépendante de $r$, et la même relation aura par conséquent lieu entre
\[\varphi(H)\quad \text{et}\quad \varphi(HS^2)\]
Donc: comme
\[\varphi(HS) = f(\alpha r)\]
on en déduit
\[\varphi(HS^2) = f(\alpha^2 r)\]
\NFolio{M}{50}et ainsi de suite, jusqu'à
\[\varphi(HS^p) = f(r) = \varphi(H)\]

Ainsi la connaissance de la seule quantité $r$, donne à la fois toutes les fonctions correspondantes aux groupes
\[H,\quad HS,\quad HS^2,\quad \ldots\]
la somme de ces groupes est évidemment $G$, puisque toute

\PaperStart{30}{2}{L. Étant donnée une équation}
\MMark{\NFolio{M}{51}}{L}{}

Etant donnée\Fn{Cet énoncé est écrit sur un morceau de papier ($10\times18$); l'écriture, parfois malaisée à déchiffrer en raison des ratures et des surcharges, trahit une certaine nervosité; au-dessous, Galois a mis son nom, écrit à main posée, avec une certaine complaisance.} une équation avec tant de quantités adjointes que l'on voudra, on peut toujours trouver quelque fonction des racines qui soit numériquement invariable par toutes les substitutions d'un groupe donné et ne le soit pas par d'autres substitutions.

Si le groupe d'une équation se décompose en $n$ groupes semblables $H$, $HS$, $HS$\Fn{Il n'est guère utile de dire qu'il faut lire $HS^2$; ce passage est à demi effacé.}, et qu'une fonction $\varphi(H)$ soit invariable par toutes les substitutions du groupe $H$\Sic{m51} par aucune autre substitution du groupe $G$, cette fonction est racine d'une équation irréductible du $n$\textsuperscript{ième} degré dont les autres racines sont $\varphi(HS)$, $\ldots$

\PaperStart{31}{2}{M. Note}
\MMark{\NFolio{M}{52}}{M}{}

\PTitle{Note}{Une seule page de format $20\times15$. Ce fragment et le suivant doivent être rapprochés de l'\emph{Analyse d'un Mémoire sur la résolution algébrique des équations}, qui a été publiée dans le \emph{Bulletin de Férussac} (\emph{Œuvres}, p. \RefP{11}{11}), et dont les premières lignes sont identiques à celles du fragment M.}{}

On appèle équations non-primitives les équations qui, étant, par exemple du degré $mn$ se décomposent en $m$ facteurs du degré $n$ au moyen d'une seule équation du degré $m$. Ce sont les Equations de M\textsuperscript{r} Gauss. Les équations primitives sont celles qui ne jouissent pas d'une pareille simplification. Je suis, à l'égard des Equations primitives, parvenu aux résultats suivants:

1\textsuperscript{o} Pour qu'une équation primitive de degré $m$ soit résoluble par radicaux, il faut que $m=p^\nu$, $p$ étant un nombre premier

2\textsuperscript{o} Si l'on excepte le cas de $m=9$ et $m=p^p$, l'équation devra être telle que deux quelconques de ses racines étant connues, les autres s'en déduisent rationnellement.

3\textsuperscript{o} Dans le cas de $m=p^p$, deux des racines étant connues, les autres doivent s'en déduire du moins par un seul radical du degré $p$.

4\textsuperscript{o} Enfin dans le cas de $m=9$, l'équation doit être du genre de celles qui déterminent la trisection des fonctions Elliptiques.

La démonstration de ces propositions est fondée sur la théorie des permutations.

\PaperStart{32}{2}{N. Addition au Mémoire sur la résolution des équations}
\MMark{\NFolio{M}{53}}{N}{Une feuille ($18\times15$), écrite des deux côtés.}

\PTitle{Addition au mémoire sur la résolution des équations}{}{}

Lemme I. Soit un groupe $G$ de $mt.n$ permutations, qui se décompose en $n$ groupes semblables à $H$. Supposons que le groupe $H$ se décompose en $t$ groupes de $m$ permutations, et semblables à $K$.

Si, parmi toutes les substitutions du groupe $G$, celles du groupe $H$ sont les seules qui puissent transformer l'une dans l'autre quelques substitutions du groupe $K$, on aura $n\equiv1\pmod{m}$ ou $tn\equiv t\pmod{m}$.

Lemme II. Si $\mu$ est un nombre premier, et $p$ un entier quelconque on aura
\[(x-p)(x-p^2)(x-p^3)\ldots(x-p^{\mu-1}) \equiv \frac{x^\mu-1}{x-1}\ \left(\text{mod.}\ \frac{p^\mu-1}{p-1}\right).\]

Ces deux lemmes permettent de voir dans quel cas un groupe primitif de degré $p^\nu$ (où $p$ est premier) peut appartenir à une équation résoluble par radicaux.

En effet, appelons $G$ un groupe qui contient toutes les substitutions linéaires possibles par les $\frac{p^\nu-1}{p-1}$ lettres. (Voyez le mémoire cité.) Soit, s'il est possible, $L$ un groupe qui divise $G$ et qui se partage lui-même en $p$ groupes semblables à $K$, $K$ ne comprennant pas deux permutations où une lettre occupe la même place. On peut prouver 1\textsuperscript{o} que s'il y a dans le groupe $G$ et hors du groupe $L$, quelque substitution $S$ qui transforme l'une dans l'autre quelques substitutions du groupe $K$, cette substitution sera de $r$ termes, $r$ étant un diviseur de $p-1$.

D'après celà, comme le nombre de permutations du groupe $G$ est
\[\frac{p^\nu-1}{p-1}\cdot(p^\nu-p^{\nu-1})(p^\nu-p^{\nu-2})\ldots(p^\nu-p^2)(p^\nu-p)\]
d'après le lemme I, on devra avoir\Fn{Relativement au premier membre de la congruence qui suit, je dois signaler l'énoncé que voici, écrit sur la première page d'une feuille double ($22\times18$):\par Le produit
\[(p^\nu-p)(p^\nu-p^2)(p^\nu-p^3)\ldots(p^\nu-p^{\nu-1})\]
n'admet point de facteur premier $>\frac{p^\nu-1}{\partial(p-1)}$, $\partial$ étant le plus grand commun diviseur entre $\nu$ et $p-1$, à moins que $\nu=2$.\par Cet énoncé est placé au milieu de calculs dont quelques-uns concernent la transformation des fonctions elliptiques. Sur les autres pages, d'autres formules se rapportent à l'équation $\frac{du}{dx}=\frac{d^2u}{dt^2}$, aux fonctions trigonométriques, à la résolution des équations binomes, à la décomposition des fonctions trigonométriques en produits ou en fractions simples, etc.}
\[(p^\nu-p^{\nu-1})(p^\nu-p^{\nu-2})\ldots(p^\nu-p^2)(p^\nu-p) \equiv p^kr\Sic{m53}\ \left(\text{mod.}\ \frac{p^\nu-1}{p-1}\right)\]
\NFolio{M}{54}D'où L'on voit que $\nu$ doit être un nombre premier\Fn{Dans la ligne qui suit et, un peu plus loin, dans l'égalité $p=\nu$, la lettre $\nu$ a été mise en surcharge sur la lettre $\mu$; ensuite, la correction n'a pas été faite. Au reste, la lecture de ce fragment est, par endroits, assez difficile.}. (Lemme II)
\[pr \equiv \nu\ \left(\text{mod}\ \frac{p^\nu-1}{p-1}\right)\]
On en déduit quand $\nu>2$ $pr=\mu$, savoir $p=\nu$, puisque $p$ et $\mu$ sont premiers.

Ainsi, le théorème que j'avais énoncé dans mon mémoire sera vrai dans tout autre cas que dans celui où $p$ serait élevé à la puissance $p$.

Toujours devra-t-on avoir $r=1$, et $L=H$. Ainsi même dans le $p^p$\textsuperscript{ème} degré le groupe de l'équation réduite du degré $\frac{p^p-1}{p-1}$ devra être de $\frac{p^p-1}{p-1}p$ permutations. La règle est donc encore fort simple dans ce cas.

il faut comme on voit 1\textsuperscript{o} que $\nu=1$\Sic{m54}; 2\textsuperscript{o} que le groupe de la réduite soit de $\frac{p^p-1}{p-1}p$ permutations

\PaperStart{33}{2}{O. Sur la division des fonctions elliptiques}
\MMark{\NFolio{M}{55}}{O}{Trois feuilles ($20\times15$) écrites sur les deux faces.}

Dans un mémoire sur la théorie des Equations, j'ai fait voir comment on peut résoudre une équation algébrique de degré premier $m$, dont les racines sont $x_0$, $x_1$, $x_2$, $\ldots$, $x_{m-1}$, quand on suppose connue la valeur d'une fonction des racines qui ne demeure invariable que par les substitutions de la forme $(x_k, x_{ak+b})$. Or il arrive, par un hasard que nous n'avions pas prévu, que la Méthode proposée dans ce mémoire s'applique avec succès à la division d'une fonction elliptique de première classe en un nombre premier de parties égales. Nous pourrions, à la rigueur, nous contenter de donner cette division, et le problème de la section des fonctions de première classe pourrait être considéré comme résolu.

Mais, afin de rendre cette solution plus générale, nous nous proposerons de diviser une fonction elliptique de première classe en $m$ parties égales, $m$ étant $=p^n$ et $p$ premier.

Pour celà nous étendons d'abord la méthode exposée dans le mémoire cité, au cas où le degré de l'équation serait une puissance de nombre premier. Nous supposerons toujours que les racines soient $x_0$, $x_1$, $x_2$, $\ldots$ $x_{m-1}$, et que l'on connaisse la valeur d'une fonction de ces racines qui ne demeure invariable que pour des substitutions de la forme $(k, ak+b)$.

Dans cette expression, $k$ et $ak+b$ signifieront les \Example{54}restes minima de ces quantités par rapport à $m$. Parmi les substitutions de cette forme, que, pour abréger, nous appelerons substitutions linéaires, il est clair que l'on ne peut admettre que celles où $a$ est premier avec $m$, sans quoi une même $ak+b$ remplacerait à la fois plusieurs $k$.

Celà posé, passons à la resolution de la classe d'équations indiquée.

\MHead{§ 1. \emph{Résolution de l'équation algébrique de degré $p^n$ en y supposant connue la valeur d'une fonction qui n'est invariable que par des substitutions linéaires.}}

La congruence $k=ak+b$ n'étant pas soluble pour plus d'une \NFolio{M}{56}seule valeur, on voit clairement que la fonction qu'on suppose connue n'est invariable par aucune substitution dans laquelle deux lettres garderaient un même rang.

Si donc, mutatis mutandis, on applique à ce cas les raisonnements employés dans le mémoire cité, on vérifiera l'énoncé de la proposition qui suit:

«~Etant supposée connue la valeur de la fonction en question, une racine s'exprimera toujours au moyen de deux autres, et l'égalité qu'on obtiendra ainsi sera invariable par les substitutions telles que $(k, ak+b)$.~»

Soit donc $x_2=f(x_1, x_0)$, on en déduira en général,
\[x_{2a+b} = f(x_{a+b}, x_b),\]
équation qui, appliquée de toutes manières, donnera l'expression d'une quelconque des racines de deux autres quelconques, si l'on a soin d'y substituer successivement les expressions des racines qui entrent dans cette équation.

Celà posé, prennons une fonction symmétrique $\Phi$ des racines $x_0$, $x_p$, $x_{2p}$, $x_{3p}$, $\ldots$, $x_{(p^{n-1}-1)p}$; il vient
\[\begin{array}{l} \Phi(x_0, x_p, x_{2p}, \ldots) = \Phi_0 \\ \Phi(x_1, x_{p+1}, x_{2p+1}, \ldots) = \Phi_1 \\ \Phi(x_2, x_{p+2}, x_{2p+2}, \ldots) = \Phi_2 \\ \qquad\ldots \\ \Phi(x_{p-1}, x_{2p-1}, \ldots) = \Phi_{p-1} \end{array}\]
et supposons qu'en général $\Phi_{k+p}=\Phi_k$. Toute fonction des quantités $\Phi$, qui sera invariable par les substitutions linéaires de ces quantités, sera évidemment une fonction invariable par les substitutions linéaires de $x_0$, $x_1$, $x_2$, $\ldots$, $x_{m-1}$. Ainsi l'on connaitra à priori toute fonction des quantités, $\Phi_0$, $\Phi_1$, $\ldots$, $\Phi_{p-1}$, invariable par les substitutions linéaires de ces quantités. On pourra donc 1\textsuperscript{o} former l'équation dont ces quantités sont racines (puisque toute fonction symmétrique est à plus forte raison invariable par les substitutions); 2\textsuperscript{o} résoudre cette équation.

Il suit de là, qu'on pourra toujours, au moyen d'une équation de degré $p$, algébriquement soluble, diviser l'équation proposée \NFolio{M}{57}en facteurs dont les racines seront respectivement
\[\begin{array}{lllll} x_0 & x_p & x_{2p} & x_{3p} & \ldots \\ x_1 & x_{p+1} & x_{2p+1} & x_{3p+1}, & \ldots \\ \multicolumn{5}{l}{\ldots} \end{array}\]
Comme dans chaque facteur on aura l'expression d'une racine au moyen de deux autres, par éxemple, dans le premier,
\[f(x_p, x_0) = x_{2p}\]
et que cette expression sera invariable par toute substitution linéaire, on voit que chaque facteur pourra se traiter comme l'équation donnée, et que le problème, s'abaissant successivement, sera enfin résolu.

On peut en conséquence regarder comme solubles les équations dans les quelles on connaitrait la valeur d'une fonction des racines qui ne serait invariable que par des substitutions linéaires, quand le degré de l'équation est une puissance de nombre premier.

Nous pouvons donc passer à la solution du problème général de la section des \Example{67}transcendantes de première classe, puisque, toute fraction étant la somme de fractions dont les dénominateurs sont des puissances de nombres premiers, il suffit d'apprendre à diviser ces transcendantes en $p^n$ parties égales.

\MHead{§ 2. \emph{Division des transcendantes de première espèce en $m=p^n$ parties égales.}}

Nous déterminerons chaque transcendante par le \Example{3}sinus de son amplitude. On pourrait de la même manière prendre le cosinus ou la tangente, et il n'y aurait rien à changer à ce que nous allons dire.

Nous désignerons par $(x, y)$ le sinus de la transcendante somme des transcendantes dont les sinus sont $x$ et $y$. Si $x$ est le sinus d'une transcendante, $(x)^k$ désignera celui d'une transcendante $k$ fois plus grande.

Il est clair que $(x, -y)$ sera le sinus de la différence des transcendantes qui ont pour sinus\Sic{m57}, d'après la notation indiquée pour les sommes.

\NFolio{M}{58}Celà posé, nous commencerons par une remarque sur la nature des quantités qui satisfont à l'équation $(x)^m=0$.

Si l'on désigne par $p$ l'une de ses racines, il est clair que $(p)^k$ en sera une autre. L'on aura donc une suite de racines exprimée par $p$, $(p)^2$, $(p)^3$, $\ldots$, $(p)^{m-1}$. Le nombre des racines étant $>m$, soit $q$ une des racines qui ne sont pas comprises dans cette suite, $(q)^l$ sera une autre racine différente de $q$ et des premières. Car, si l'on avait $(p)^k=(q)^l$ on en déduirait $q=(p)^g$, $g$ étant un nombre entier.

Prennant donc les deux suites $p$, $(p)^2$, $\ldots$ et $q$, $(q)^2$, $\ldots$ on trouvera pour la formule générale des racines de l'équation $(x)^m=0$, cette expression
\[((p)^k, (q)^l)\]
Celà posé, supposons que l'on donne à résoudre l'équation $(x)^m=\sin A$, $m$ étant impair et toujours de la forme $p^n$. Si $x$ est une des racines, il est clair que toutes les autres seront
\[(x, (p)^k, (q)^l)\]
Posons donc en général
\[(x, (p)^k, (q)^l) = x_{k.l}\]
en faisant $x=x_{00}$, nous en déduirons généralement
\[(x_{2a+b.2c+d}, -x_{a+b.c+d}) = (x_{a+b.c+d}, -x_{b.d})\]
d'où
\[(x_{2a+b.2c+d}) = ((x_{a+b.c+d})^2, -x_{b.d})\]
Or il est aisé de tirer de cette égalité une expression rationnelle de $x_{2a+b.2c+d}$ en fonction de $x_{a+b.c+d}$ et de $x_{b.d}$. Car si $\varphi$ est l'arc correspondant à l'un quelconque des sinus qui satisfont à l'équation $(x)^m=\sin A$ pour avoir $\cos\varphi$ en fonction de $\sin\varphi$, il suffit de chercher le plus grand commun diviseur entre les équations $x^2+y^2=1$ et $f(y)=\cos A$, $f(y)$ étant le cosinus de la transcendante $m$ fois plus grande que celle dont le cosinus est $y$. On trouverait de même $\Delta\varphi$ en fonction rationnelle de $\sin\varphi$.

On pourra donc, par les formules connues, exprimer
\[x_{2a+b.2c+d} = f(x_{a+b.c+d}, x_{b.d})\]
en fonction rationnelle de $x_{a+b.c+d}$ et de $x_{b.d}$.

\NFolio{M}{59}Ce principe posé, démontrons la proposition suivante:

«~Toute fonction rationnelle de $x_{0.0}$ $x_{1.0}$ $x_{0.1}$ $\ldots$ invariable par les substitutions de la forme $(x_{k.l}, x_{ak+b.cl+d})$ est immédiatement connue.~»

En effet, on pourra d'abord rendre cette fonction fonction de $x_{0.0}$, $x_{0.1}$, $x_{1.0}$ seuls, par l'élimination des autres racines. Cette fonction ne changerait pas de valeur si à la place de $x_{0.0}$, $x_{0.1}$, $x_{1.0}$ on mettait $x_{0.0}$, $x_{0.1}$, $x_{k.l}$, $k$ n'étant pas nul.

Or, comme toute racine de la forme $x_{0.l}$ s'exprime en fonction rationnelle de $x_{0.0}$ et $x_{0.1}$, il s'ensuit que toute fonction symmetrique des racines dans les quelles le premier indice n'est pas nul sera connue en fonction rationnelle et entière de $x_{0.0}$ et de $x_{0.1}$. Donc la fonction que nous considérions tout à l'heure ne variant pas quand on met pour $x_{1.0}$ l'une quelconque des racines dont le premier indice n'est pas nul, cette fonction sera une fonction de $x_{0.0}$ et de $x_{0.1}$ seuls. On éliminera encore $x_{0.1}$ de cette fonction qui deviendra fonction de $x_{0.0}$ et enfin une quantité connue.

Le principe est donc démontré.

Celà posé soit $F$ une fonction symmétrique de certaines racines de l'équation proposée. Posons
\[\begin{aligned} F(x_{0.0}, x_{0.1}, x_{0.2}, \ldots) &= y_0 \\ F(x_{1.0}, x_{1.1}, x_{1.2}, \ldots) &= y_1 \\ F(x_{2.0}, x_{2.1}, x_{2.2}, \ldots) &= y_2 \end{aligned}\]
Prennons une fonction de $y_0$ $y_1$ $y_2\ldots$ invariable par les substitutions linéaires de ces quantités. Il est clair que cette fonction sera une fonction des racines $x$ invariable par toute substitution telle que\Fn{Il faut lire sans doute
\[(x_{k.l,\,ak+b.cl+d}).\]
} $(x_{k.l,\,ak+b.ck+d})$. Cette fonction sera donc connue. On pourra donc, par la méthode que j'ai indiquée, trouver les valeurs de $y_0$ $y_1$ $y_2$ $\ldots$ et par conséquent décomposer l'équation proposée en facteurs dont l'un ait pour racines $x_{0.0}$ $x_{0.1}$ $x_{0.2}$ $\ldots$

On trouverait de même un facteur de la même équation dont les racines seraient $x_{0.0}$ $x_{1.0}$ $x_{2.0}$ $\ldots$ On pourra donc en cherchant le plus grand commun diviseur de ces deux facteurs avoir $x_{0.0}$ qui est l'une des solutions cherchées. Il en serait de même des autres racines.

\PaperStart{34}{2}{P. Sur l'intégration des équations linéaires}
\MMark{\NFolio{M}{60}}{P}{Deux pages et demie d'une feuille double ($23\times18$).}

\PTitle{Note I. sur l'intégration des équations linéaires}{}{}

Soit l'équation linéaire à coefficients variables
\[\frac{d^ny}{dx^n}+P\frac{d^{n-1}y}{dx^{n-1}}+Q\frac{d^{n-2}y}{dx^{n-2}}+\ldots+S\frac{dy}{dx}+Ty = V\]

Pour l'intégrer supposons que nous connaissions $n$ solutions
\[y=u_1,\quad =u_2,\quad =u_3,\quad \ldots,\quad =u_n\]
de cette équation privée de second membre. La solution complète
\[y = \alpha_1u_1+\alpha_2u_2+\alpha_3u_3+\ldots+\alpha_nu_n\]
qui convient à l'équation privée de second membre, satisfera encore quand on supposera ce second membre, si au lieu de regarder $\alpha_1$ $\alpha_2$ $\alpha_3$ $\ldots$ $\alpha_n$ comme constantes, on les considère comme déterminés\Sic{m60} par les équations suivantes en $\frac{d\alpha_1}{dx}$ $\frac{d\alpha_2}{dx}\ldots\frac{d\alpha_n}{dx}$
\[\left\{\begin{gathered} u_1\frac{d\alpha_1}{dx}+u_2\frac{d\alpha_2}{dx}+u_3\frac{d\alpha_3}{dx}+\ldots+u_n\frac{d\alpha_n}{dx} = 0 \\ \frac{du_1}{dx}\cdot\frac{d\alpha_1}{dx}+\frac{du_2}{dx}\cdot\frac{d\alpha_2}{dx}+\frac{du_3}{dx}\frac{d\alpha_3}{dx}+\ldots+\frac{du_n}{dx}\frac{d\alpha_n}{dx} = 0 \\ \frac{d^2u_1}{dx^2}\cdot\frac{d\alpha_1}{dx}+\frac{d^2u_2}{dx^2}\frac{d\alpha_2}{dx}+\frac{d^2u_3}{dx^2}\frac{d\alpha_3}{dx}+\ldots+\frac{d^2u_n}{dx^2}\frac{d\alpha_n}{dx} = 0 \\ \ldots \\ \frac{d^{n-1}u_1}{dx^{n-1}}\cdot\frac{d\alpha_1}{dx}+\frac{d^{n-1}u_2}{dx^{n-1}}\frac{d\alpha_2}{dx}+\frac{d^{n-1}u_3}{dx^{n-1}}\frac{d\alpha_3}{dx}+\ldots+\frac{d^{n-1}u_n}{dx^{n-1}}\frac{d\alpha_n}{dx} = V \end{gathered}\right. \tag{1}\]

Il importe d'abord de reconnaître si le dénominateur commun aux valeurs tirées de ces équations peut ou non être nul.

Pour celà j'observe que ce dénominateur est le même que celui \NFolio{M}{61}des $n$ équations suivantes résolues par rapport à $P$ $Q$ $\ldots$ $S$ $T$
\[\left\{\begin{gathered} \frac{d^nu_1}{dx^n}+P\frac{d^{n-1}u_1}{dx^{n-1}}+Q\frac{d^{n-2}u_1}{dx^{n-2}}+\ldots+S\frac{du_1}{dx}+Tu_1 = 0 \\ \frac{d^nu_2}{dx^n}+P\frac{d^{n-1}u_2}{dx^{n-1}}+Q\frac{d^{n-2}u_2}{dx^{n-2}}+\ldots+S\frac{du_2}{dx}+Tu_2 = 0 \\ \frac{d^nu_3}{dx^n}+P\frac{d^{n-1}u_3}{dx^{n-1}}+Q\frac{d^{n-2}u_3}{dx^{n-2}}+\ldots+S\frac{du_3}{dx}+Tu_3 = 0 \\ \ldots \\ \frac{d^nu_n}{dx^n}+P\frac{d^{n-1}u_n}{dx^{n-1}}+Q\frac{d^{n-2}u_n}{dx^{n-2}}+\ldots+S\frac{du_n}{dx}+Tu_n = 0 \end{gathered}\right. \tag{2}\]

Or ces équations doivent être parfaitement déterminées, puisque la forme d'une équation différentielle dépend uniquement de celle de \Example{10}l'équation intégrale.

Donc le dénominateur en question n'est jamais nul.

Mais on peut de plus le calculer d'avance. Soit $D$ le dénominateur. Il est aisé de voir que l'on aura
\[\frac{dD}{dx} = D_n+D_{n-1}+D_{n-2}+D_{n-3}+\ldots+D_1\]
$D_1$\Sic{m61} étant ce que devient $D$ quand on y substitue partout $\frac{d^nu}{dx^n}$ à la place de $\frac{d^{n-1}u}{dx^{n-1}}$,

\noindent $D_{n-1}$ ce que devient $D$ quand on y met $\frac{d^{n-1}u}{dx^{n-1}}$ au lieu de $\frac{d^{n-2}u}{dx^{n-2}}$ et ainsi de suite

\noindent enfin $D_1$ ce que devient $D$ par la substitution de $\frac{du}{dx}$ à la place de $u$

\noindent Et comme toutes les parties sont nulles excepté $D_n$, il reste
\[\frac{dD}{dx} = D_n\]
Mais on a d'ailleurs
\[P = -\frac{D_n}{D}\]
Puisque $-D_n$ est le numérateur de l'expression de $P$ tirée de (2). Donc $D=e^{-\int P\,dx}$ valeur cherchée du dénominateur.

On pourrait de cette dernière formule déduire celle que nous avons trouvée plus haut, en considérant une équation linéaire de \NFolio{M}{62}l'ordre $n$, comme remplaçant $n$ équations simultanées seulement du premier ordre. Quant à la détermination des numérateurs des quantités inconnues, et à l'examen du cas où l'on n'aurait qu'une partie des solutions de la question, nous n'entrerons pas dans ces détails aux quels le lecteur suppléera au moyen des principes émis plus haut.

\PaperStart{35}{2}{Q. Recherches sur les surfaces du 2\textsuperscript{d} degré}
\MMark{\NFolio{M}{63}}{Q}{}

\PTitle{Recherche sur les surfaces du 2\textsuperscript{d} degré}{Malgré son caractère élémentaire, j'ai cru devoir publier cette note, qui n'est pas sans intérêt pour l'histoire de la Géométrie analytique et de la théorie des invariants. En raison de son contenu, on peut supposer qu'elle remonte au temps où Galois était élève de M. Richard, dans la classe de Mathématiques spéciales, ou au moment où il sortait de cette classe pour entrer à l'École Normale. Toutefois, la première supposition semble devoir être écartée: s'il en avait eu connaissance, M. Richard aurait sans doute fait pénétrer dans son enseignement les idées de son élève, qui se seraient diffusées immédiatement. Quoi qu'il en soit, cette note a, comme le morceau précédent, l'aspect d'une copie d'écolier, avec la signature en haut et à gauche; elle ressemble tout à fait à quelques-unes des copies de Galois, que M. Richard avait conservées et données à Hermite. M. Émile Picard a retrouvé ces copies de Galois dans les papiers d'Hermite; il a bien voulu me les remettre pour qu'elles soient jointes au précieux trésor que M\textsuperscript{me} de Blignières donne à l'Académie des Sciences. L'une de ces copies contient un petit travail, que Galois a sans doute fait librement et remis à son maître, et où son esprit philosophique se manifeste déjà; j'en extrais cette curieuse réflexion:\par Un auteur me dit: «~l'arithmétique est la base de toutes les parties des Mathématiques, puisque c'est toujours aux nombres qu'il faut ramener les résultats des calculs.~» D'après la dernière phrase de l'auteur, il serait plus naturel de croire que l'arithmétique est le terme et le complément de l'Analyse; et c'est ce qui a lieu.\par Toutes ces copies, comme la présente note, sont sur du papier de format $23\times18$.}{}

Problème\Fn{Il y a une figure en marge, dans le texte de Galois.}. Étant données dans un parallélépipède les trois arêtes $m$, $m'$, $m''$, et les angles $\theta$, $\theta'$, $\theta''$, que font entre elles respectivement $m'$ et $m''$, $m$ et $m''$, $m$ et $m'$, trouver l'expression des angles de la diagonale avec les arêtes.

Soit $m=OM$, $m'=OM'$, $m''=OM''$. Si l'on cherche l'angle $POM$ que la diagonale $OP$ forme avec $OM$, on aura dans le triangle $OPM$
\[\cos POM = \frac{m^2+OP^2-\overline{PM}^2}{2m.OP}\]

Mais on a par la géométrie
\[\begin{aligned} \overline{OP}^2 &= m^2+m'^2+m''^2+2m'm''\cos\theta+2mm''\cos\theta'+2mm'\cos\theta'' \\ \overline{PM}^2 &= m'^2+m''^2+2m'm''\cos\theta \end{aligned}\]
d'où l'on tire
\[m^2+\overline{OP}^2-\overline{PM}^2 = 2m(m+m''\cos\theta'+m'\cos\theta'')\]
\NFolio{M}{64}et enfin
\[\cos POM = \frac{m+m''\cos\theta'+m'\cos\theta''}{OP}\]

On trouvera de même pour les cosinus des angles $M'OP$ et $M''OP$
\[\frac{m'+m''\cos\theta+m\cos\theta''}{OP}\quad \text{et}\quad \frac{m''+m'\cos\theta+m\cos\theta'}{OP}\]

Le problème est donc résolu.

Problème. Trouver pour des axes quelconques la condition de perpendicularité d'une droite et d'un plan.

Prennons à partir de l'origine et suivant certaine direction $OP=1$. Appelons $m$, $m'$, $m''$ les coordonnées du point $P$. Les équations de toute droite parallèle à $OP$, seront de la forme
\[\frac{x-a}{m} = \frac{y-b}{m'} = \frac{z-c}{m''}\]

Les quantités $m$, $m'$, $m''$ étant liées par la relation
\[1 = m^2+m'^2+m''^2+2m'm''\cos\theta+2mm''\cos\theta'+2mm'\cos\theta''\]

Cherchons de même l'équation d'un plan perpendiculaire à $OP$.

Il est evident que si on appele $x$, $y$, $z$ les coordonnées de ce plan, et que l'on projette orthogonalement sur $OP$ ces coordonnées la somme des projections devra être constante. Or on connait, par le problème précédent, les cosinus des angles de la droite $OP$ avec les axes. L'équation du plan sera donc.
\[\begin{aligned} (m+m'\cos\theta''+m''\cos\theta')x&+(m'+m\cos\theta''+m''\cos\theta)y \\ &+(m''+m\cos\theta'+m'\cos\theta)z+p = 0 \end{aligned}\]
Et il est remarquable que le premier membre de cette équation exprime aussi la distance à ce plan d'un point quelconque dont les coordonnées sont $x$, $y$, $z$. Ce qui est evident puisque ce premier membre n'est autre chose que la somme des projections des coordonnées d'un point sur la droite $OP$, augmentée de la distance du plan à l'origine.

Celà posé, soit l'équation d'une \Example{63}surface du second degré rapportée à des axes obliques
\[\begin{aligned} Ax^2+A'y^2+A''z^2&+2Byz+2B'xz+2B''xy \\ &+2Cx+2C'y+2C''z+D = \varphi(x, y, z) = 0 \end{aligned}\]

\NFolio{M}{65}Lorsqu'on cherche l'équation du plan qui divise également toutes les cordes parallèles à une droite donnée, on substitue\Sic{m65a} l'équation $\varphi(x, y, z)=0$, à la place de $x$, $y$, $z$,
\[x+\rho m\quad y+\rho m'\quad z+\rho m''\]
et les racines de l'équation en $\rho$ qu'on obtient ainsi, expriment les distances du point $(x, y, z)$ aux deux points où une corde parallèle à la droite $\frac{x}{m}=\frac{y}{m'}=\frac{z}{m''}$ menée par le point $(x, y, z)$ coupe la surface du second degré. Ces deux distances devant être égales et de signe contraire, il suffira de faire dans l'équation en $\rho$ le second terme nul pour avoir l'équation du \Example{46}plan diamétral.

Or l'équation en $\rho$ est en faisant
\[\begin{gathered} M = \varphi(m, m', m'') \\ \begin{aligned} MP = {}&(Am+B''m'+B'm'')x+(A'm'+B''m+Bm'')y \\ &+(A''m''+B'm+Bm')z+Cm+C'm'+C''m'' \end{aligned} \end{gathered}\]
de la forme
\[\rho^2+2P\rho+Q = 0\]

Si l'on cherche l'équation d'un \Example{47}plan principal, il faudra de plus que le plan représenté par $P=0$ soit perpendiculaire à la droite $\frac{x}{m}=\frac{y}{m'}=\frac{z}{m''}$ et par conséquent que son équation soit de la forme
\[\begin{aligned} (m+m'\cos\theta''+m''\cos\theta')x&+(m'+m\cos\theta''+m''\cos\theta)y \\ &+(m''+m\cos\theta'+m''\Sic{m65b}\cos\theta)z+p = S = 0 \end{aligned}\]

Il faudra donc que les coefficients de $MP$ et ceux de $S$ soient proportionnels et que l'on ait
\[\frac{MP}{S} = \text{const} = s\]

La quantité\Sic{m65c} étant telle que l'on ait
\[\begin{aligned} (A-s)m+(B''-s\cos\theta'')m'+(B'-s\cos\theta')m'' &= 0 \\ (A'-s)m'+(B''-s\cos\theta'')m+(B-s\cos\theta)m'' &= 0 \\ (A''-s)m''+(B'-s\cos\theta')m+(B-s\cos\theta)m' &= 0 \end{aligned}\]

\NFolio{M}{66}On en déduit l'équation en $s$,
\[\begin{aligned} 0 = {}&(A-s)(B-s\cos\theta)^2+(A'-s)(B'-s\cos\theta')^2+(A''-s)(B''-s\cos\theta'')^2 \\ &-(A-s)(A'-s)(A''-s)-2(B-s\cos\theta)(B'-s\cos\theta')(B''-s\cos\theta'') \end{aligned}\]
qui est du troisieme degré parce qu'en effet il existe trois plans principaux.

Mais la quantité $s$ et l'équation qui la détermine jouissent d'une propriété fort remarquable que personne jusqu'ici ne parait avoir observée.

Supposons que l'on transforme les coordonnées en exprimant les anciennes coordonnées d'un point en fonction des nouvelles. Si on substitue les valeurs de $x$, $y$, $z$ en $x'$, $y'$, $z'$ dans la fonction $\varphi(x, y, z)$ on obtient une fonction $\varphi'(x', y', z')$ d'une autre forme, et qui est telle que\Sic{m66a} dans la fonction $\varphi$ on substitue les anciennes coordonnées d'un point déterminé, et dans la fonction $\varphi'$ les nouvelles, les deux résultats ainsi obtenus sont égaux.

Celà posé reprennons l'expression de $s$, $s=\frac{MP}{S}$, la quantité $M$ étant le resultat de la substitution des coordonnées du point pris sur une droite fixe à une distance $=1$ de l'origine c'est à dire d'un point fixe, dans l'équation de la surface, ne variera\Sic{m66b} quand on transformera les coordonnées.

La quantité $P$ exprimant la demi-somme des distances d'un point $(x, y, z)$ à la surface distances comptées suivant une droite fixe, est aussi invariable par la transformation des coordonnées. Enfin la quantité $S$ exprimant la distance d'un point à un plan déterminé, ne saurait non plus varier.

La quantité $s$ est donc elle même invariable pour un même plan principal, et l'équation qui donne ses trois valeurs aura des coëfficients invariables. Or en la développant, on a
\[\begin{aligned} &(1-\cos^2\theta-\cos^2\theta'-\cos^2\theta''+2\cos\theta\cos\theta'\cos\theta'')s^3 \\ &-s^2[A\sin^2\theta+A'\sin^2\theta'+A''\sin^2\theta''+2B(\cos\theta'\cos\theta''-\cos\theta) \\ &\qquad+2B'(\cos\theta\cos\theta''-\cos\theta')+2B''(\cos\theta\cos\theta'-\cos\theta'')] \\ &+s(A'A''+AA''+AA'-2AB\cos\theta-2A'B'\cos\theta'-2A''B''\cos\theta''-B^2-B'^2-B''^2 \\ &\qquad+2B'B''\cos\theta+2BB''\cos\theta'+2BB'\cos\theta'') \\ &+AB^2+A'B'^2+A''B''^2-AA'A''-2BB'B'' = 0 \end{aligned}\]

Divisant tous les coefficients par le premier ou par le dernier on \NFolio{M}{67}aura trois fonctions des constantes qui entrent dans l'équation de la surface, invariables par la transformation des coordonnées. Si l'on suppose $\cos\theta$, $\cos\theta'$ et $\cos\theta''$ nuls on aura pour tous les systèmes d'axes où celà peut être c'est à dire d'axes rectangulaires, les équations
\[\begin{aligned} &A+A'+A'' = \text{const} \\ &B^2+B'^2+B''^2-A'A''-AA''AA'\Sic{m67a} = \text{const} \\ &AB^2+A'B'^2+A''B''^2-AA'A''-2BB'B'' = \text{const} \end{aligned}\]

Également si l'on suppose encore dans l'équation en $s$, $B$, $B'$, $B''$ nuls, c'est à dire qu'on suppose la surface rapportée à des \Example{6}diamètres conjugués, en divisant toute l'équation par le dernier terme, on trouvera pour tous les systèmes semblables
\[\begin{gathered} \frac{1-\cos^2\theta-\cos^2\theta'-\cos^2\theta''+2\cos\theta\cos\theta'\cos\theta''}{AA'A''} = \text{const} \\ \frac{\sin^2\theta}{A'A''}+\frac{\sin^2\theta'}{AA''}+\frac{\sin^2\theta}{AA'}\Sic{m67b} = \text{const} \\ \frac{1}{A}+\frac{1}{A'}+\frac{1}{A''} = \text{const} \end{gathered}\]

Et comme $\frac{1}{A}$, $\frac{1}{A'}$, $\frac{1}{A''}$ expriment dans ce cas les quarrés des diamétres, on retrouve ici les théorèmes connus.

\PaperStart{36}{1}{Table des matières (1908)}
\NFolio{M}{69}\TocHead{TABLE DES MATIÈRES.}{Pages.}
\TocTitle{\textsc{Introduction.}}
\TocEntryM{13}{1}{Description des manuscrits d'Évariste Galois qui ont été imprimés et de divers fragments}{1}
\TocEntryM{14}{2}{La Lettre à Auguste Chevalier}{2}
\TocEntryM{15}{5}{Le Mémoire sur les conditions de résolubilité par radicaux}{5}
\TocEntryM{16}{13}{Le fragment «~Des équations primitives qui sont résolubles par radicaux~»}{13}
\TocEntryM{17}{16}{Les fragments A, B, C, D, E, F, G}{16}
\TocTitle{\textsc{Papiers inédits de Galois.}}
\TocEntryM{18}{21}{A. Discours préliminaire}{21}
\TocEntryM{19}{23}{B. Deux Mémoires d'Analyse pure suivis d'une dissertation sur la classification des problèmes, par Évariste Galois}{23}
\TocEntryM{20}{25}{C. Deux Mémoires d'Analyse pure, par E. Galois}{25}
\TocEntryM{21}{28}{D. Sciences mathématiques. Discussions sur les progrès de l'Analyse pure}{28}
\TocEntryM{22}{30}{E. Il serait en dehors de la gravité}{30}
\TocEntryM{23}{31}{F. Ici comme dans toutes les sciences}{31}
\TocEntryM{24}{32}{G. Sciences; Hiérarchie; Écoles}{32}
\TocTitle{\textsc{Écrits mathématiques inédits de Galois.}}
\TocEntryM{25}{33}{Description des écrits mathématiques inédits de Galois}{33}
\TocEntryM{26}{39}{H. Permutations}{39}
\TocEntryM{27}{43}{I. On appelle groupe}{43}
\TocEntryM{28}{45}{J. Équations. Nous nous contenterons}{45}
\TocEntryM{29}{49}{K. Soit donc $\varphi(H)$ une certaine fonction}{49}
\TocEntryM{30}{51}{L. Étant donnée une équation}{51}
\TocEntryM{31}{52}{M. Note}{52}
\TocEntryM{32}{53}{N. Addition au Mémoire sur la résolution des équations}{53}
\TocEntryM{33}{55}{O. Sur la division des fonctions elliptiques}{55}
\TocEntryM{34}{60}{P. Sur l'intégration des équations linéaires}{60}
\TocEntryM{35}{63}{Q. Recherches sur les surfaces du 2\textsuperscript{d} degré}{63}
\PrinterLine{38518}{Paris. --- Imprimerie GAUTHIER-VILLARS,}{Quai des Grands-Augustins, 55.}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{fr}{English}{French}
\bookmark[dest=Galois-1897-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\PaperStart{1}{1}{Title and portrait}
\NFolio{G}{i}\HalfTitle{MATHEMATICAL}{WORKS}{OF ÉVARISTE GALOIS.}
\NFolio{G}{ii}\PrinterLine{}{Paris. --- Printing House of GAUTHIER-VILLARS ET FILS,}{55, quai des Grands-Augustins.}
\Portrait{Photogravure by Dujardin}{Printed by Ch.~Wittmann}{E. GALOIS}
\NFolio{G}{iii}\TitlePage
{MATHEMATICAL}
{WORKS}
{OF ÉVARISTE GALOIS,}
{PUBLISHED\\ UNDER THE AUSPICES OF THE MATHEMATICAL SOCIETY OF FRANCE,}
{WITH AN INTRODUCTION}
{BY}
{\textsc{M.~Émile} PICARD,\\ {\small MEMBER OF THE INSTITUTE.}}
{PARIS,\\ {\small GAUTHIER-VILLARS ET FILS, PRINTERS AND BOOKSELLERS\\ TO THE BUREAU DES LONGITUDES AND THE ÉCOLE POLYTECHNIQUE,\\ 55, Quai des Grands-Augustins.}}
{1897\\ {\small (All rights reserved.)}}

\PaperStart{2}{1}{Introduction}
\NFolio{G}{v}\PTitle{Introduction.}{}{}

Galois’s works, as is well known, were published by Liouville in 1846 in the \emph{Journal de Mathématiques}. It was a pity that the works of the great mathematician could not be had separately; the Mathematical Society has therefore decided to reprint Galois’s memoirs. This edition follows the previous one; the only thing omitted is the notice Liouville placed at the beginning of the publication.

A study of Galois’s life, which appears to be definitive, has just been published by Mr.~Paul Dupuy in the \emph{Annales de l'École Normale supérieure} (1896). Among the earlier documents on Galois’s life, we should mention the obituary notice his friend Auguste Chevalier devoted to him in the \emph{Revue encyclopédique} (September 1832), and an article that appeared in the \emph{Magasin pittoresque} in 1848. Évariste Galois was born in Bourg-la-Reine, near Paris, on October 25, 1811; he left his family home in 1823 to enter the fourth class at the Collège Louis-le-Grand. As early as fifteen, his extraordinary gifts for mathematics begin to show; elementary books on algebra do not satisfy him, and it is from Lagrange’s classic works that he learns his algebra. It seems that by seventeen Galois had already reached results of the highest importance in the theory of algebraic equations. We can only \NFolio{G}{vi}guess how his ideas developed, since the two memoirs he submitted to the Academy of Sciences have been lost; one thing, however, is certain: at the beginning of 1830 he already had his general principles, as we can see from the analysis of a memoir on the algebraic solution of equations in the \emph{Bulletin de Férussac}, which states a series of results that are plainly only applications of a general theory. This short article is the most important one Galois himself published; the fundamental memoir on algebra found among his papers was not printed until 1846.

Mr.~Dupuy’s article contains much of interest about Galois’s life. It is unlikely that any new documents will now be added to those we have. After two failed attempts to enter the École Polytechnique, Galois entered the École Normale in 1829 and was forced to leave the following year. In the last year of his life he gave himself entirely to politics, spent several months behind bars at Sainte-Pélagie, and, mortally wounded in a duel, died on May 31, 1832. Faced with so short and troubled a life, we admire all the more the prodigious genius who left so deep a mark on science; precocious work is not rare among great mathematicians, but Galois’s case stands out among them all. It seems, alas, that the unfortunate young man paid a bitter price for his genius. As his brilliant mathematical gifts develop, we see his once cheerful and open character darken, and the sense of his immense superiority breeds in him an excessive pride. This was the cause of the disappointments that had so much influence on his career, the first of them his failure at the École Polytechnique. Stories are still told about his examination at that \NFolio{G}{vii}school; without going as far as the legend would have us go, let us say only that Galois refused to answer a question, which he thought ridiculous, about the arithmetic theory of logarithms. There can be no doubt, either, that he was unwilling to give the mathematicians he dealt with the explanations of his work that they asked for, explanations made necessary by the haste with which he wrote his memoirs; it is easy to see, then, why his contemporaries failed to recognize his merit. It took Liouville some effort to follow the thread of Galois’s ideas, and it still took many commentators to fill the gaps that remained in more than one proof and to bring the great mathematician’s theories to the degree of simplicity they can have today.

The theory of equations owes considerable advances to Lagrange, Gauss, and Abel, but none of them managed to bring to light the fundamental element on which all the properties of the equation depend; that glory was reserved for Galois, who showed that to each algebraic equation there corresponds a group of substitutions in which its essential characteristics are reflected. In algebra the theory of groups had already been the subject of much research, most of it by Cauchy, who had introduced some elements of classification; Galois’s studies of the theory of equations showed him the importance of the notion of an \Example{56}invariant subgroup of a given group, and so led him to divide groups into \Example{30}simple groups and composite groups, a fundamental distinction that in fact goes far beyond algebra and extends to the concept of groups of operations in its broadest sense.

For general theories to earn a \NFolio{G}{viii}permanent place in science, they usually need particular applications to illustrate them. In several fields these are not always easy to find, and one could point to more than one theory in modern mathematics confined, if I may say so, within its own excessive generality; from the artistic point of view, which plays a central role in pure mathematics, nothing is more satisfying than the development of these great theories, yet some sound thinkers regret this tendency, which may have its dangers. We can voice no such regret about Galois; from the outset the algebraic solution of equations gave him a particular field of applications in which many mathematicians have since followed him, foremost among them Mr.~Camille Jordan.

Galois’s work on algebraic equations made his name famous, but it seems he made discoveries at least as important in analysis. In his letter to Auguste Chevalier, written on the eve of his death and a kind of scientific testament, Galois speaks of a memoir that might be put together from his investigations of integrals. All we know of these investigations is what he says in that letter; several points in some of Galois’s statements remain obscure, but we can still get a precise idea of some of the results he had reached in the theory of integrals of algebraic functions. We thus become convinced that he already had the most essential results on \Example{35}Abelian integrals that Riemann was to obtain twenty-five years later. It is not without surprise that we find Galois speaking of the \Example{44}periods of an Abelian integral associated with an arbitrary algebraic function; for hyperelliptic integrals we have no difficulty understanding what he means by \emph{period}, but it is otherwise in the general case, and \NFolio{G}{ix}we are almost tempted to suppose that Galois had at least had an inkling of certain notions about functions of a complex variable that were not to be developed until several years after his death. The statements are precise; the illustrious author classifies Abelian integrals into three kinds and asserts that, if $n$ denotes the number of linearly independent \Example{36}integrals of the first kind, there are $2n$ periods. The theorem on \Example{38}the interchange of parameter and argument in \Example{37}integrals of the third kind is clearly indicated, as are the relations between the periods of Abelian integrals; Galois also speaks of a generalization of Legendre’s classical equation, which involves the periods of elliptic integrals, a generalization that had probably led him to the important relations discovered since by Weierstrass and by Mr.~Fuchs. We have said enough to show the extent of Galois’s discoveries in analysis; had he been given a few more years to develop his ideas in this direction, he would have been Abel’s illustrious successor and would have built up, in its essential parts, the theory of algebraic functions of one variable as we know it today. Galois’s reflections went further still; he ends his letter by speaking of the application of the \Example{66}theory of ambiguity to transcendental analysis. We can more or less guess what he means by that, and on this ground, which, as he says, is immense, there are still many discoveries to be made today.

It is not without emotion that one comes to the end of this scientific testament of a young man of twenty, written on the eve of the day on which he was to vanish in an obscure quarrel. His death was an immense loss to science; had Galois lived, his influence would have greatly \NFolio{G}{x}changed the direction of mathematical research in our country. I will not venture on perilous comparisons: Galois no doubt has equals among the great mathematicians of this century; none surpasses him in the originality and depth of his conceptions.

\Signed{\textsc{Émile Picard,}\\ President of the Mathematical Society of France.}

\Orn

\WorkHead{\NFolio{G}{1}}{Mathematical}{works}{of Évariste Galois.}
\Division{I. --- Articles published by Galois.}{}
\PaperStart{3}{2}{Proof of a Theorem on Periodic Continued Fractions}
\PTitle{Proof of a Theorem on Periodic Continued Fractions}{Vol. XIX of Mr.~Gergonne’s \emph{Annales de Mathématiques}, page 294 (1828-1829). Galois was then a student at the Collège Louis-le-Grand. \textsc{(J.~Liouville.)}}{}

We know that if we use Lagrange’s method to expand one of the roots of a quadratic equation into a continued fraction, that \Example{21}continued fraction will be periodic. The same holds for one of the roots of an equation of any degree if that root is a root of a rational quadratic factor of the left-hand side of the given equation, in which case the equation will have at least one other root that is also periodic. In either case, the continued fraction may, of course, \Example{33}be immediately periodic or not \NFolio{G}{2}immediately periodic; but in the latter case there is at least one \Example{68}transformed equation that has an immediately periodic root.

Now, when an equation has two periodic roots belonging to the same rational quadratic factor, and one of them is immediately periodic, there is a rather curious relation between the two roots that seems not to have been noticed before and can be stated in the following theorem:

\textsc{Theorem.} — \emph{If one of the roots of an equation of any degree is an immediately periodic continued fraction, the equation necessarily has another root, also periodic, which we get by dividing negative one by that same periodic continued fraction written in reverse order.}

\emph{Proof.} — For definiteness, let us take only \Example{43}four-term periods; the uniform course of the calculation shows that the same thing would hold if we allowed more terms. Let one of the roots of an equation of any degree be expressed as follows:
\[ x=a+\Kp{b,c,d,a,b,c,d}{;} \]
the quadratic equation to which this root belongs, and which consequently contains its counterpart, is
\[ x=a+\Kf{b,c,d}{x}{;} \]
\NFolio{G}{3}now we get from this, in succession,
\begin{align*} a-x&=-\Kf{b,c,d}{x}{,}&\qquad\frac{1}{a-x}&=-\biggl(b+\Kf{c,d}{x}{}\biggr),\\ b+\frac{1}{a-x}&=-\Kf{c,d}{x}{,}&\Kf{b}{a-x}{}&=-\biggl(c+\Kf{d}{x}{}\biggr),\\ c+\Kf{b}{a-x}{}&=-\Kf{d}{x}{,}&\Kf{c,b}{a-x}{}&=-\Bigl(d+\frac{1}{x}\Bigr),\\ d+\Kf{c,b}{a-x}{}&=-\frac{1}{x};&\Kf{d,c,b}{a-x}{}&=-x, \end{align*}
that is,
\[ x=-\Kf{d,c,b}{a-x}{.} \]
This, then, is still the quadratic equation that gives the two roots in question; but if, on its right-hand side, we repeatedly substitute this same right-hand side for $x$, since it is indeed its value, the equation gives
\[ x=-\Kp{d,c,b,a,d,c,b,a}{;} \]
this, then, is the other value of $x$ given by the equation, a value which, as we see, is equal to $-1$ divided by the first written in reverse order.

\NFolio{G}{4}So far we have assumed that the given root was greater than one; but if we had
\[ x=\Kp{a,b,c,d,a,b,c,d}{,} \]
we would infer, for one of the values of $\dfrac{1}{x}$,
\[ \frac{1}{x}=a+\Kp{b,c,d,a,b,c,d}{;} \]
by what precedes, the other value of $\dfrac{1}{x}$ would therefore be
\[ \frac{1}{x}=-\Kp{d,c,b,a,d,c,b,a}{,} \]
from which we would infer, for the other value of $x$,
\[ x=-\biggl(d+\Kp{c,b,a,d,c,b,a}{}\biggr)\]
\NFolio{G}{5}or
\[ x=-1:\Kp{d,c,b,a,d,c,b,a}{;} \]
this falls exactly under our theorem.

Let $A$ be any immediately periodic continued fraction, and let $B$ be the continued fraction we get by reversing the period; we see that if one root of an equation is $x = A$, it necessarily has another root $x = -\dfrac{1}{B}$; now if $A$ is a positive number greater than one, $-\dfrac{1}{B}$ is negative and lies between $0$ and $-1$; and, conversely, if $A$ is a negative number between $0$ and $-1$, $-\dfrac{1}{B}$ is a positive number greater than one. Thus, when one root of a quadratic equation is an immediately periodic continued fraction greater than one, the other necessarily lies between $0$ and $-1$; and conversely, if one of them lies between $0$ and $-1$, the other is necessarily positive and greater than one.

We can prove that, conversely, if one of the two roots of a quadratic equation is positive and greater than one, and the other lies between $0$ and $-1$, these roots can be expressed as immediately periodic continued fractions. Indeed, let $A$, as before, be any immediately periodic continued fraction, positive and greater than one, and $B$ the immediately periodic continued fraction we get by reversing the period; it too is positive and greater than one. The first root of the given equation cannot be of the form
\[ x = p + \frac{1}{A}, \]
\NFolio{G}{6}for then, by our theorem, the second would have to be
\[ x = p + \frac{1}{-\dfrac{1}{B}} = p - B; \]
now $p - B$ cannot lie between $0$ and $-1$ unless the integer part of $B$ is equal to $p$, in which case the first value would be immediately periodic. Nor could we have, for the first value of $x$, $x= p + \dfrac{1}{q + \dfrac{1}{A}}$, for then the other would be
\[ x = p + \frac{1}{q - B} \qquad \text{or} \qquad x = p - \frac{1}{B - q}; \]
now, for this value to lie between $0$ and $-1$, $\dfrac{1}{B-q}$ would first have to equal $p$ plus a fraction. So $B-q$ would have to be less than one, which would require $B$ to equal $q$ plus a fraction; we see then that $q$ and $p$ would have to equal, in that order, the first and second terms of the period for $B$, or the last and next-to-last terms of the period for $A$; so that, contrary to the hypothesis, the value $x = p + \dfrac{1}{q + \dfrac{1}{A}}$ would be immediately periodic. A similar argument shows that the periods cannot be preceded by a greater number of terms that do not belong to them.

So when we treat a \Example{15}numerical equation by Lagrange’s method, we can be sure there are no periodic roots to hope for until we come to a transformed equation with at least one positive root greater than one and another between $0$ and $-1$; and if the root we are following is indeed to be periodic, the periods will start no later than with this transformed equation.

If one of the roots of a quadratic equation is not only immediately periodic but also symmetric, that is, if terms of the period at equal distances from the ends are equal, we have $B = A$; so the two roots \NFolio{G}{7}are $A$ and $-\dfrac{1}{A}$; the equation is therefore
\[ Ax^{2} - (A^{2}-1)x - A = 0. \]
Conversely, every quadratic equation of the form
\[ ax^{2} - bx - a = 0\]
has roots that are both immediately periodic and symmetric. Indeed, when we substitute in turn for $x$ infinity and $-1$, we get positive results, whereas setting $x=1$ and $x=0$ gives negative results; we see first that this equation has a positive root greater than one and a negative root between $0$ and $-1$, so that both roots are immediately periodic. Moreover, the equation is unchanged when we replace $x$ by $-\dfrac{1}{x}$; so if $A$ is one of its roots, the other is $-\dfrac{1}{A}$, and thus, in this case, $B=A$.

Let us apply these general results to the quadratic equation
\[ 3x^{2} - 16x + 18 = 0; \]
we first find a positive root between $3$ and $4$; setting
\[ x = 3 + \frac{1}{y}, \]
we get the transformed equation
\[ 3y^{2} - 2y - 3 = 0, \]
whose form tells us that the values of $y$ are both immediately periodic and symmetric; indeed, by setting in turn
\[ y = 1 + \frac{1}{z}, \qquad z = 2 + \frac{1}{t}, \qquad t = 1 + \frac{1}{u}, \]
we get the transformed equations
\[ 2z^{2} - 4z - 3 = 0, \qquad 3t^{2} - 4t - 2 = 0, \qquad 3u^{2} - 2u - 3 = 0. \]
The identity of the equations in $u$ and in $y$ proves that the \NFolio{G}{8}positive value of $y$ is
\[ y=1+\Kp{2,1,1,2,1}{;} \]
its negative value is therefore
\[ y=-\Kp{1,2,1,1,2,1}{;} \]
so the two values of $x$ are
\[ x=3+\Kp{1,2,1,1,2,1}{,}\qquad x=3-\biggl(1+\Kp{2,1,1,2,1}{}\biggr), \]
of which the last, by the known formula
\[ p-\frac{1}{q}=p-1+\Kf{1}{q-1}{,} \]
becomes
\[ x=1+\Kp{1,1,1,1,2,1,1,2,1}{.} \]
\Orn

\PaperStart{4}{2}{Notes on Some Points in Analysis}
\NFolio{G}{9}\PTitle{Notes on Some Points in Analysis}{Mr.~Gergonne’s \emph{Annales de Mathématiques}, vol. XXI, page 182 (1830-1831). It is through a misprint that it reads \emph{Galais, a student at the École normale}, instead of \emph{Galois}. \textsc{(J.~Liouville.)}}{}

\HEAD{§~I. — Proof of a theorem in analysis.}

\textsc{Theorem.} — \emph{Let $Fx$ and $\mathrm{f}x$ be any two given functions; then, whatever $x$ and $h$ may be, we have}
\[ \frac{F(x+h)-Fx}{\mathrm{f}(x+h)-\mathrm{f}x}=\varphi(k), \]
\emph{where $\varphi$ is a definite function and $k$ a quantity lying between $x$ and $x+h$.}

\emph{Proof.} — For let us set
\[ \frac{F(x+h)-Fx}{\mathrm{f}(x+h)-\mathrm{f}x}=P; \]
we then have
\[ F(x+h)-P\mathrm{f}(x+h)=Fx-P\mathrm{f}x; \]
this shows that the function $Fx-P\mathrm{f}x$ is unchanged when we replace $x$ by $x+h$; so, unless it remains constant between these limits, which could happen only in special cases, the function has one or more maxima or minima between $x$ and $x+h$. Let $k$ be the value of $x$ corresponding to one of them; clearly we have $k=\psi(P)$, where $\psi$ is a definite function; so we must also have $P=\varphi(k)$, where $\varphi$ is another definite function; this proves the theorem.

From this we can conclude, as a corollary, that the quantity
\[ \operatorname{lim.}\frac{F(x+h)-Fx}{\mathrm{f}(x+h)-\mathrm{f}x}=\varphi(x), \]
for $h=0$, is necessarily a function of $x$, which proves the existence of derivatives \emph{a priori}.

\HEAD{\NFolio{G}{10}§~II. — Radius of curvature of curves in space.}

The radius of curvature of a curve at any one of its points $M$ is the perpendicular dropped from that point to the intersection of the normal plane at the point $M$ with the next normal plane, as is easy to verify by geometric considerations.

Now let $(x,y,z)$ be a point on the curve; we know that the normal plane at this point has the equation
\[ \tag{N} (X-x)\dfrac{dx}{ds}+(Y-y)\dfrac{dy}{ds}+(Z-z)\dfrac{dz}{ds}=0, \]
where $X$, $Y$, $Z$ are the symbols for the variable coordinates. The intersection of this normal plane with the next normal plane is given by this equation together with the following one:
\[ \tag{I} (X-x)\dfrac{d.\left(\dfrac{dx}{ds}\right)}{ds} +(Y-y)\dfrac{d.\left(\dfrac{dy}{ds}\right)}{ds} +(Z-z)\dfrac{d.\left(\dfrac{dz}{ds}\right)}{ds}=1, \]
since
\[ \left(\frac{dx}{ds}\right)^2+ \left(\frac{dy}{ds}\right)^2+ \left(\frac{dz}{ds}\right)^2=1. \]
Now it is easy to see that plane (I) is perpendicular to plane (N), for we have
\[ \frac{dx}{ds}\,d.\left(\frac{dx}{ds}\right)+ \frac{dy}{ds}\,d.\left(\frac{dy}{ds}\right)+ \frac{dz}{ds}\,d.\left(\frac{dz}{ds}\right)=0; \]
so the perpendicular dropped from the point $(x,y,z)$ to the intersection of planes (N) and (I) is just the perpendicular dropped from the same point to plane (I). The radius of curvature is therefore the perpendicular dropped from the point $(x,y,z)$ to plane (I). This observation gives, very simply, the known theorems on radii of curvature of curves in space.

\Orn

\PaperStart{5}{2}{Analysis of a Memoir on the Algebraic Solution of Equations}
\NFolio{G}{11}\PTitle{Analysis of a Memoir on the Algebraic Solution of Equations}{Férussac’s \emph{Bulletin des Sciences mathématiques}, vol.~XIII, p.~271 (1830, April issue). \textsc{(J.~Liouville.)}}{}

We call \Example{14}equations nonprimitive if, being of degree $mn$, say, they split into $m$ factors of degree $n$ with the help of a single equation of degree $m$. These are Mr.~Gauss’s equations. Primitive equations are those that do not admit such a simplification. For primitive equations I have reached the following results:

\Ord{1} For an equation of prime degree \Example{55}to be solvable by radicals, it is necessary and sufficient that, when any two of its roots are known, the others can be deduced rationally from them.

\Ord{2} For \Example{16}a primitive equation of degree $m$ to be solvable by radicals, it is necessary that $m=p^{\nu}$, where $p$ is prime.

\Ord{3} Apart from the cases mentioned below, for a primitive equation of degree $p^{\nu}$ to be solvable by radicals, it is necessary that, when any two of its roots are known, the others can be deduced rationally from them.

The following very special cases are exceptions to the preceding rule:

\Ord{1} The case $m=p^{\nu}=9$, $=25$;

\Ord{2} The case $m=p^{\nu}=4$, and in general the case where, with $a^{\alpha}$ a divisor of $\dfrac{p^{\nu}-1}{p-1}$, $a$ is prime and
\[ \frac{p^{\nu}-1}{a^{\alpha}(p-1)}\,\nu=p\quad(\mathrm{mod.}\ a^{\alpha}). \]
These cases, however, depart very little from the general rule.

When $m=9$, $=25$, the equation must be of the same kind as those that determine the trisection and quintisection of elliptic functions.

\NFolio{G}{12}In the second case it is still necessary that, when two of the roots are known, the others can at least be deduced from them by means of as many radicals of degree $p$ as there are divisors $a^{\alpha}$ of $\dfrac{p^{\nu}-1}{p-1}$ such that
\[ \frac{p^{\nu}-1}{a^{\alpha}(p-1)}\,\nu=p\quad(\mathrm{mod.}\ a^{\alpha}),\qquad a\text{ prime}. \]

All these propositions were deduced from the theory of permutations.

Here are some other results that follow from my theory.

\Ord{1} Let $k$ be \Example{41}the modulus of an elliptic function and $p$ a given prime number $>3$; for the equation of degree $p+1$ that gives the various moduli of the transformed functions for the number $p$ to be solvable by radicals, one of two things \emph{must} hold: either one of the roots is \Example{50}rationally known, or all of them are rational functions of one another. Of course, we are speaking here only of particular values of the modulus $k$. It is obvious that this does not happen in general. This rule does not hold for $p=5$.

\Ord{2} It is remarkable that the general modular equation of the sixth degree corresponding to the number 5 can be lowered to one of the fifth degree, of which it is \Example{51}the reduced equation. By contrast, for higher degrees the modular equations cannot be lowered\Fn{This assertion is not quite correct, as Galois himself points out in his Letter to Mr.~Auguste Chevalier, which appears below. Of the article we reproduce here he says, in general: “The condition I gave in the \emph{Bulletin de Férussac} for solvability by radicals is too restrictive; there are few exceptions, but there are some.” As for modular equations in particular, he says that lowering the degree from $p+1$ to $p$ is possible not only for $p=5$ but also for $p=7$ and $p=11$; but he maintains that it is impossible for $p>11$. \textsc{(J.~Liouville.)}}.

\Orn

\PaperStart{6}{2}{Note on the Solution of Numerical Equations}
\NFolio{G}{13}\PTitle{Note on the Solution of Numerical Equations}{Férussac’s \emph{Bulletin des Sciences mathématiques}, vol.~XIII, p.~413 (1830, June issue). \textsc{(J.~Liouville.)}}{}

Mr.~Legendre was the first to notice that, when an algebraic equation was put in the form
\[ \varphi x=x, \]
where $\varphi x$ is a function of $x$ that always increases as $x$ increases, it was easy to find the root of the equation immediately below a given number $a$ if $\varphi a<a$, and the root immediately above $a$ if $\varphi a>a$.

To prove it, draw the curve $y=\varphi x$ and the line $y=x$. Take an abscissa $=a$, and suppose, for definiteness, that $\varphi a>a$; I say that it will be easy to find the root immediately above $a$. Indeed, the roots of the equation $\varphi x=x$ are just the abscissas of the points where the line and the curve intersect, and it is clear that we get closer to the nearest point of intersection by substituting the abscissa $\varphi a$ for the abscissa $a$. We get a still closer value by taking $\varphi\varphi a$, then $\varphi\varphi\varphi a$, and so on.

Let $Fx=0$ be a given equation of degree $n$, and $Fx=X-Y$, with $X$ and $Y$ having only positive terms. Legendre puts the equation in these two forms in turn:
\[ x=\varphi x=\sqrt[n]{\frac{X}{\left(\dfrac{Y}{x^n}\right)}}, \qquad x=\psi x=\sqrt[n]{\frac{Y}{\left(\dfrac{X}{x^n}\right)}}; \]
of the two functions $\varphi x$ and $\psi x$, as we see, one is always greater than $x$ and the other less. So with these two functions we can find the two roots of the equation nearest to a given number $a$, one above it and the other below it.

\NFolio{G}{14}But this method has the drawback that at every operation we have to extract an $n$th root. Here are two more convenient forms. Let us look for a number $k$ such that the function
\[ x+\frac{Fx}{kx^n}\]
increases with $x$ when $x>1$. (It is enough, in fact, to know how to find the roots of an equation that are greater than one.)

The condition we want is thus
\[ 1+\frac{d\,\dfrac{X-Y}{kx^n}}{dx}>0, \qquad\text{or}\qquad 1-\frac{nX-xX'}{kx^{n+1}}+\frac{nY-xY'}{kx^{n+1}}>0; \]
now we have identically
\[ nX-xX'>0,\qquad nY-xY'>0; \]
so it is enough to require
\[ \frac{nX-xX'}{kx^{n+1}}<1\qquad\text{for}\qquad x>1, \]
and for that it is enough to take for $k$ the value of the function $nX-xX'$ at $x=1$.

In the same way, by replacing $Y$ with $X$, we find a number $h$ such that the function
\[ x-\frac{Fx}{hx^n}\]
increases with $x$ when $x$ is $>1$.

So the given equation can be put in either of the forms
\[ x=x+\frac{Fx}{kx^n}, \qquad x=x-\frac{Fx}{hx^n}, \]
both of which are rational and give an easy method of solving it.

\Orn

\PaperStart{7}{2}{On the Theory of Numbers}
\NFolio{G}{15}\PTitle{On the Theory of Numbers}{Férussac’s \emph{Bulletin des Sciences mathématiques}, vol.~XIII, p.~428 (1830, June issue), with the following note: “This memoir is part of Mr.~Galois’s investigations into the theory of permutations and algebraic equations.” \textsc{(J.~Liouville.)}}{}

When we agree to count as zero every quantity that is multiplied by a given prime number $p$ in algebraic calculations, and look under this convention for the solutions of an algebraic equation $Fx=0$, which Mr.~Gauss denotes by $Fx\equiv0$, it is customary to consider only integer solutions to questions of this kind. Having been led by particular investigations to consider \Example{34}incommensurable solutions, I have reached some results that I believe are new.

Let $Fx=0$ be such an equation or congruence, and let $p$ \Example{40}be the modulus. For simplicity, suppose first that the congruence in question admits no commensurable factor, that is, that we cannot find three functions $\varphi x$, $\psi x$, $\chi x$ such that
\[ \varphi x.\psi x=Fx+p.\chi x. \]
So in this case the congruence admits no integer root, nor even any incommensurable root of lower degree. We must therefore look on the roots of this congruence as a kind of imaginary symbol, since they do not solve problems about integers, symbols that will often be as useful in calculation as the imaginary $\sqrt{-1}$ in ordinary analysis.

We will be concerned with \Example{32}classifying these imaginaries and reducing them to the smallest possible number.

Let $i$ be one of the roots of the congruence $Fx=0$, which we take to be of degree $\nu$.

Consider the general expression
\[ \tag{A} a+a_1i+a_2i^2+\ldots+a_{\nu-1}i^{\nu-1}, \]
\NFolio{G}{16}where $a$, $a_1$, $a_2$, \ldots, $a_{\nu-1}$ stand for integers. As we give these numbers all their values, expression (A) takes on $p^\nu$ values that have, as I am about to show, the same properties as the natural numbers in the \emph{\Example{53}theory of power residues}.

From the expressions (A) let us take only the $p^\nu-1$ values for which $a$, $a_1$, $a_2$, \ldots, $a_{\nu-1}$ are not all zero: let $\alpha$ be one of these expressions.

If we raise $\alpha$ successively to the 2nd, 3rd, \ldots, powers, we get a sequence of quantities of the same form [because any function of $i$ can be reduced to the $(\nu-1)$th degree]. So we must have $\alpha^n=1$, where $n$ is some number; let $n$ be the least number such that $\alpha^n=1$. We have a set of $n$ expressions, all distinct:
\[ 1,\ \alpha,\ \alpha^2,\ \alpha^3,\ \ldots,\ \alpha^{n-1}. \]
Multiply these $n$ quantities by another expression $\beta$ of the same form. We get a new group of quantities, all distinct from the first ones and from one another. If the quantities (A) are not exhausted, we multiply the powers of $\alpha$ again by a new expression $\gamma$, and so on. So we see that the number $n$ necessarily divides the total number of quantities (A). Since this number is $p^\nu-1$, we see that $n$ divides $p^\nu-1$. It follows also that
\[ \alpha^{p^\nu-1}=1,\qquad\text{or}\qquad \alpha^{p^\nu}=\alpha. \]

Next we can prove, as in number theory, that there are \Example{49}primitive roots $\alpha$ for which we have exactly $p^\nu-1=n$ and which consequently reproduce the whole sequence of the other roots when raised to powers.

And any one of these primitive roots depends only on a congruence of degree $\nu$, \Example{4}an \emph{irreducible} congruence; otherwise the equation in $i$ would not be irreducible either, since the roots of the congruence in $i$ are all powers of the primitive root.

Here we see the remarkable consequence that all the algebraic quantities that can arise in the theory are roots of equations of the form
\[ x^{p^\nu}=x. \]

\NFolio{G}{17}Stated algebraically, the proposition is this: Given a function $Fx$ and a prime number $p$, we can write
\[ fx.Fx=x^{p^\nu}-x+p\varphi x, \]
with $fx$ and $\varphi x$ \Example{17}rational integral functions, whenever the congruence $Fx=0\ (\mathrm{mod.}\ p)$ is irreducible.

If we want to find all the roots of such a congruence from just one, we need only observe that, in general,
\[ (Fx)^{p^n}=F\bigl(x^{p^n}\bigr),\]
and that consequently, if one root is $x$, the others are
\[ x^p,\ x^{p^2},\ \ldots,\ x^{p^{\nu-1}}\Fm. \]
\Ft{It would be a mistake to infer from the fact that the roots of the irreducible congruence of degree $\nu$
\[ Fx=0\]
are expressed by the sequence
\[ x,\ x^p,\ x^{p^2},\ \ldots,\ x^{p^{\nu-1}} \]
that these roots are always quantities expressible by radicals. Here is an example to the contrary:

The irreducible congruence
\[ x^2+x+1=0\pmod 2\]
gives
\[ x=\frac{-1+\sqrt{-3}}{2}, \]
which reduces to
\[ \frac{0}{0}\pmod 2, \]
a formula that tells us nothing.}

We must now show the converse of what we have just said: the roots of the equation or congruence $x^{p^\nu}=x$ all depend on a single congruence of degree $\nu$.

Indeed, let $i$ be a root of an irreducible congruence such that all the roots of the congruence $x^{p^\nu}=x$ are rational functions of $i$ (It is clear that this property holds here, as in ordinary equations)\Fn{The general proposition at issue can be stated as follows: Given an algebraic equation, we can find a rational function $\theta$ of all its roots such that, conversely, each root can be expressed rationally in terms of $\theta$. This theorem was known to Abel, as can be seen from the first part of the memoir this famous mathematician left on elliptic functions.}.

\NFolio{G}{18}First, it is obvious that the degree $\mu$ of the congruence in $i$ cannot be less than $\nu$, for then the congruence
\[ \tag{$\nu$} x^{p^\nu-1}-1=0\]
would have all its roots in common with the congruence
\[ x^{p^\mu-1}-1=0, \]
which is absurd, since the congruence $(\nu)$ has no repeated roots, as we see by taking the derivative of the left-hand side. I say now that $\mu$ cannot be $>\nu$ either.

Indeed, if it were, all the roots of the congruence
\[ x^{p^\mu}=x\]
would have to depend rationally on those of the congruence
\[ x^{p^\nu}=x. \]
But it is easy to see that if
\[ i^{p^\nu}=i, \]
any rational function $h=fi$ also gives
\[ (fi)^{p^\nu}=f\bigl(i^{p^\nu}\bigr)=fi,\qquad\text{so}\qquad h^{p^\nu}=h. \]

So all the roots of the congruence $x^{p^\mu}=x$ would be shared with the equation $x^{p^\nu}=x$, which is absurd.

So we know at last that all the roots of the equation or congruence $x^{p^\nu}=x$ necessarily depend on a \emph{single} \emph{irreducible} congruence of degree $\nu$.

Now, to find this irreducible congruence on which the roots of the congruence $x^{p^\nu}=x$ depend, the most general method is first to strip this congruence of all the factors it might have in common with congruences of lower degree and of the form
\[ x^{p^\mu}=x. \]

We thus get a congruence that must split into irreducible congruences of degree $\nu$. And since we know how to express all the roots of each of these irreducible congruences from just \NFolio{G}{19}one of them, it is easy to find them all by Mr.~Gauss’s method.

Most often, though, it is easy to find by trial an irreducible congruence of a given degree $\nu$, and we must deduce all the others from it.

Take, for example, $p=7$, $\nu=3$. Let us find the roots of the congruence
\[ \tag{1} x^{7^3}=x\pmod 7. \]
I observe that, since the congruence
\[ \tag{2} i^3=2\pmod 7\]
is irreducible and of degree $3$, all the roots of congruence (1) depend rationally on those of congruence (2), so that all the roots of (1) are of the form
\[ \tag{3} a+a_1i+a_2i^2\qquad\text{or}\qquad a+a_1\sqrt[3]{2}+a_2\sqrt[3]{4}. \]

Now we have to find a primitive root, that is, an expression of the form (3) that, raised to all powers, gives all the roots of the congruence
\[ x^{7^3-1}=1,\qquad\text{namely}\qquad x^{2^1.3^2.19}=1\pmod 7; \]
and for that we need only have a primitive root of each of the congruences
\[ x^2=1,\qquad x^{3^2}=1,\qquad x^{19}=1. \]

The primitive root of the first is $-1$; those of $x^{3^2}-1=0$ are given by the equations
\[ x^3=2,\qquad x^3=4, \]
so that $i$ is a primitive root of $x^{3^2}=1$.

It remains only to find a root of $x^{19}-1=0$, or rather of
\[ \frac{x^{19}-1}{x-1}=0, \]
and for this let us see \NFolio{G}{20}whether we can meet the requirement by setting simply $x=a+a_1i$, rather than $a+a_1i+a_2i^2$; we must have
\[ (a+a_1i)^{19}=1, \]
which, when expanded by Newton’s formula and simplified by reducing the powers of $a$, $a_1$, and $i$ by the formulas
\[ a^{m(p-1)}=1,\qquad a_1^{m(p-1)}=1, \qquad i^3=2, \]
reduces to
\[ 3\bigl[a-a^4a_1^3+(a^5a_1^2+a^2a_1^5)i^2\bigr]=1; \]
separating the terms, we get
\[ 3a-3a^4a_1^3=1,\qquad a^5a_1^2+a^2a_1^5=0. \]

These last two equations are satisfied by setting $a=-1$, $a_1=1$. So
\[ -1+i\]
is a primitive root of $x^{19}=1$. Above we found, as primitive roots of $x^2=1$ and $x^{3^2}=1$, the values $-1$ and $i$; all that is left is to multiply the three quantities
\[ -1,\qquad i,\qquad -1+i, \]
and the product $i-i^2$ is a primitive root of the congruence
\[ x^{7^3-1}=1. \]

So here the expression $i-i^2$ has the property that, by raising it to all powers, we get $7^3-1$ distinct expressions of the form
\[ a+a_1i+a_2i^2. \]

If we want the congruence of least degree on which our primitive root depends, we have to eliminate $i$ between the two equations
\[ i^3=2,\qquad \alpha=i-i^2. \]
This gives
\[ \alpha^3-\alpha+2=0. \]

It is convenient to take the root of this equation as the basis for the imaginaries and denote it by $i$, so that
\[ \tag{$i$} i^3-i+2=0, \]
\NFolio{G}{21}and we get all the imaginaries of the form
\[ a+a_1i+a_2i^2 \]
by raising $i$ to all powers and reducing by equation $(i)$.

The chief advantage of the new theory we have just set out is that it restores to congruences the property (so useful in ordinary equations) of having precisely as many roots as there are units in their degree.

The method for finding all these roots is very simple. First, we can always prepare the given congruence $Fx=0$ so that it no longer has repeated roots, or, in other words, no longer has a factor in common with $F'x=0$, and how to do this is obviously the same as for ordinary equations.

Next, to find the integer solutions, it is enough, as Mr.~Libri seems to have been the first to notice, to look for the greatest common factor of $Fx=0$ and $x^{p-1}=1$.

If we now want the imaginary solutions of the second degree, we look for the greatest common factor of $Fx=0$ and $x^{p^2-1}=1$, and, in general, the solutions of order $\nu$ are given by the greatest common divisor of $Fx=0$ and $x^{p^\nu-1}=1$.

It is above all in the theory of permutations, where we constantly need to vary the form of the indices, that considering the imaginary roots of congruences seems indispensable. It gives a simple and easy way to recognize when a primitive equation is solvable by radicals, as I will try to give some idea of in a few words.

Let $fx=0$ be an algebraic equation of degree $p^\nu$; suppose the $p^\nu$ roots are denoted by $x_k$, with the index $k$ taking the $p^\nu$ values determined by the congruence $k^{p^\nu}=k\pmod p$.

Take any rational function $V$ of the $p^\nu$ roots $x_k$. Transform this function by substituting everywhere for the index $k$ the index $(ak+b)^{p^r}$, where $a$, $b$, $r$ are arbitrary constants subject to the conditions that $a^{p^\nu-1}=1$, $b^{p^\nu}=b\pmod p$, and $r$ is an integer.

Giving the constants $a$, $b$, $r$ every value they can take, we get in all $p^\nu(p^\nu-1)\nu$ ways of \NFolio{G}{22}permuting the roots among themselves by substitutions of the form $[x_k,x_{(ak+b)^{p^r}}]$, and the function $V$ will in general take $p^\nu(p^\nu-1)\nu$ different forms under these substitutions.

Now suppose the given equation $fx=0$ is such that every function of the roots \Example{19}invariant under the $p^\nu(p^\nu-1)\nu$ permutations we have just constructed has, for that very reason, a rational numerical value.

Notice that in these circumstances the equation $fx=0$ is solvable by radicals, and to reach this conclusion we need only observe that the value substituted for $k$ in each index can be put in the following three forms:
\[ (ak+b)^{p^r} =\bigl[a(k+b')\bigr]^{p^r} =a'k^{p^r}+b'' =a'(k+b')^{p^r}. \]

Those familiar with the theory of equations will see this without difficulty.

This remark would be of little importance if I had not managed to prove the converse: a primitive equation cannot be solvable by radicals unless it satisfies the conditions I have just stated. (I make an exception for equations of the ninth and twenty-fifth degrees.)

Thus, for each number of the form $p^\nu$, we can form a group of permutations such that any function of the roots invariant under these permutations must have a rational value when the equation of degree $p^\nu$ is primitive and solvable by radicals.

Besides, it is only equations of such a degree $p^\nu$ that are both primitive and solvable by radicals.

The general theorem I have just stated makes more precise and develops the conditions I gave in the April issue of the \emph{Bulletin}. It shows how to form a function of the roots whose value will be rational whenever the primitive equation of degree $p^\nu$ is solvable by radicals, and so it leads to tests for the solvability of these equations by calculations that, if not practicable, are at least possible in theory.

Notice that in the case where $\nu=1$, the various values of $k$ are nothing but the sequence of integers. The \NFolio{G}{23}substitutions of the form $(x_k,x_{ak+b})$ number $p(p-1)$.

The function that must have a rational value when the equation is solvable by radicals depends, in general, on an equation of degree $1.2.3\ldots(p-2)$, to which we must therefore apply the method of rational roots.

\Orn

\Division{II. --- Posthumous works.}{\NFolio{G}{25}}
\PaperStart{8}{2}{Letter to Auguste Chevalier}
\PTitle{Letter to Auguste Chevalier}{Written on the eve of the author’s death. (Printed in 1832 in the \emph{Revue encyclopédique}, September issue, page 568.) \textsc{(J.~Liouville.)}}{}

My dear friend,

I have done several new things in analysis.

Some concern the theory of equations; the others, \Example{18}functions defined by integrals.

In the theory of equations, I investigated when equations are solvable by radicals, which gave me the chance to go deeper into the theory and describe every possible transformation of an equation, even when it is not solvable by radicals.

We can make three memoirs out of all this.

The first is written, and despite what Poisson said about it, I stand by it, with the corrections I have made to it.

The second contains some rather curious applications of the theory of equations. Here is a summary of the most important points:

\Ord{1} Propositions II and III of the first memoir show a great difference between adjoining one of the roots of an auxiliary equation to an equation and adjoining them all.

In both cases the \Example{24}group of the equation is split \Example{2}by the adjunction into groups such that the same substitution takes us from one to another; but only in the second case are we sure that these groups have the same substitutions. This is called \emph{\Example{5}proper decomposition}.

In other words, when a group $G$ contains another group $H$, \NFolio{G}{26}the group $G$ can be split into groups, each of which we get by applying one and the same substitution to the permutations of $H$, so that
\[ G=H+HS+HS'+\ldots. \]
And it can also be split into groups that all have the same substitutions, so that
\[ G=H+TH+T'H+\ldots. \]

These two kinds of decomposition do not ordinarily coincide. When they do, the decomposition is called \emph{proper}.

It is easy to see that when the group of an equation admits no proper decomposition, however much we transform the equation, the groups of the transformed equations always have the same number of permutations.

On the other hand, when the group of an equation admits a proper decomposition, so that it splits into $M$ groups of $N$ permutations, we can solve the given equation by means of two equations: one has a group of $M$ permutations, the other a group of $N$ permutations.

So once we have carried out every possible proper decomposition on the group of an equation, we arrive at groups that we can transform, but whose permutations will always remain the same in number.

If these groups each have a prime number of permutations, the equation is solvable by radicals; otherwise not.

The smallest number of permutations an \Example{25}indecomposable group can have, when that number is not prime, is $5.4.3$.

\Ord{2} The simplest decompositions are those we get by Mr.~Gauss’s method.

Since these decompositions are obvious even in the present form of the group of the equation, there is no need to linger over this subject.

What decompositions can we carry out on an equation that does not simplify by Mr.~Gauss’s method?

I have given the name \emph{primitive} to equations that cannot be simplified by Mr.~Gauss’s method; not that these equations are \NFolio{G}{27}really indecomposable, since they may even be solvable by radicals.

As a lemma for the theory of primitive equations solvable by radicals, I put an account of the imaginaries of number theory in the \emph{Bulletin de Férussac} in June 1830.

You will find enclosed\Fn{Galois is referring to the manuscripts, unpublished until now, that we are printing here. \textsc{(J.~Liouville.)}} the proof of the following theorems:

\Ord{1} For a primitive equation to be solvable by radicals, it must be of degree $p^{\nu}$, where $p$ is prime.

\Ord{2} All the permutations of such an equation are of the form
\[ x_{k,l,m,\ldots}\ \big|\ x_{ak+bl+cm+\ldots+h,\;a'k+b'l+c'm+\ldots+h',\;a''k+\ldots,\ldots}, \]
where $k$, $l$, $m$, \ldots are $\nu$ indices that, by taking $p$ values each, designate all the roots. The indices are taken modulo $p$; in other words, a root remains the same when we add a multiple of $p$ to one of its indices.

The group we get by carrying out all the substitutions of this linear form contains in all
\[ p^{\nu}(p^{\nu}-1)(p^{\nu}-p)\ldots(p^{\nu}-p^{\nu-1})\text{ permutations.}\]

The equations that correspond to it in this generality are by no means all solvable by radicals.

The condition I gave in the \emph{Bulletin de Férussac} for the equation to be solvable by radicals is too restrictive; there are few exceptions, but there are some.

The last application of the theory of equations concerns the \Example{13}modular equations of elliptic functions.

We know that the group of the equation whose roots are the sines of the amplitude for the $p^2-1$ divisions of a period is this:
\[ x_{k,l},\qquad x_{ak+bl,\;ck+dl}; \]
consequently the corresponding modular equation has the group
\[ x_{\frac{k}{l}},\qquad x_{\frac{ak+bl}{ck+dl}}, \]
\NFolio{G}{28}in which $\dfrac{k}{l}$ can take the $p+1$ values
\[ \infty,\ 0,\ 1,\ 2,\ \ldots,\ p-1. \]
Thus, if we allow $k$ to be infinite, we can simply write
\[ x_k,\qquad x_{\frac{ak+b}{ck+d}}. \]

By giving $a$, $b$, $c$, $d$ all their values, we get
\[ (p+1)p(p-1)\text{ permutations.}\]

Now this group decomposes \emph{properly} into two groups, whose substitutions are
\[ x_k,\qquad x_{\frac{ak+b}{ck+d}}, \]
with $ad-bc$ a \Example{52}quadratic residue modulo $p$.

The group thus simplified has
\[ (p+1)p\frac{p-1}{2}\text{ permutations.}\]

But it is easy to see that it admits no further proper decomposition unless $p=2$, or $p=3$.

Thus, however we transform the equation, its group always has the same number of permutations.

But it is a curious question whether the degree can be lowered.

First of all, it cannot be lowered below $p$, since an equation of degree less than $p$ cannot have $p$ as a factor in the number of permutations in its group.

Let us see, then, whether the equation of degree $p+1$, whose roots $x_k$ are designated by giving $k$ every value, including infinity, and whose group has the substitutions
\[ x_k,\qquad x_{\frac{ak+b}{ck+d}}, \]
with $ad-bc$ a square, can be lowered to degree $p$.

Now for this the group has to decompose (improperly, of course) into $p$ groups of $(p+1)\dfrac{p-1}{2}$ permutations each.

\NFolio{G}{29}Let $0$ and $\infty$ be \Example{39}two associated letters in one of these groups. The substitutions that leave $0$ and $\infty$ in place are of the form
\[ x_k,\qquad x_{m^2k}. \]

So if $M$ is the letter associated with $1$, the letter associated with $m^2$ is $m^2M$. When $M$ is a square, we therefore have $M^2=1$. But this simplification can occur only for $p=5$.

For $p=7$ we find a group of $(p+1)\dfrac{p-1}{2}$ permutations in which
\[ \infty,\ 1,\ 2,\ 4\]
have, in that order, the associated letters
\[ 0,\ 3,\ 6,\ 5. \]
The substitutions of this group are of the form
\[ x_k,\qquad x_{a\frac{k-b}{k-c}}, \]
where $b$ is the letter associated with $c$, and $a$ is a letter that is a residue or a nonresidue according as $c$ is.

For $p=11$, the same substitutions hold with the same notation, and
\[ \infty,\ 1,\ 3,\ 4,\ 5,\ 9\]
have, in that order, the associated letters
\[ 0,\ 2,\ 6,\ 8,\ 10,\ 7. \]

Thus, in the cases $p=5$, $7$, $11$, the modular equation can be lowered to degree $p$.

In full rigor, this reduction is not possible in the higher cases.

The third memoir concerns integrals.

We know that a sum of terms of the same elliptic function always reduces to a single term, plus algebraic or logarithmic quantities.

There are no other functions for which this property holds.

But exactly similar properties take its place in all integrals of algebraic functions.

\NFolio{G}{30}We treat together all the integrals whose differential is a function of the variable and of one and the same irrational function of the variable, whether or not this irrational function is a radical, whether or not it can be expressed by radicals.

We find that the number of distinct periods of the most general integral associated with a given irrational function is always even.

Let $2n$ be this number; we then have the following theorem:

Any sum of terms reduces to $n$ terms, plus algebraic and logarithmic quantities.

Functions of the first kind are those for which the algebraic and logarithmic part is zero.

There are $n$ distinct ones.

Functions of the second kind are those for which the complementary part is purely algebraic.

There are $n$ distinct ones.

We can suppose that the differentials of the other functions become infinite only once, at $x=a$, and, further, that their complementary part reduces to a single logarithm, $\log P$, where $P$ is an algebraic quantity. Denoting these functions by $\Pi(x,a)$, we have the theorem
\[ \Pi(x,a)-\Pi(a,x)=\sum \varphi a.\psi x, \]
where $\varphi a$ and $\psi x$ are functions of the first and second kinds.

From this we deduce, by calling $\Pi(a)$ and $\psi$ the periods of $\Pi(x,a)$ and $\psi x$ for one and the same circuit of $x$,
\[ \Pi(a)=\sum\psi\times\varphi a. \]
Thus the periods of functions of the third kind are always expressed in terms of functions of the first and second kinds.

We can also deduce from it theorems analogous to Legendre’s theorem
\[ FE'+EF'-FF'=\frac{\pi}{2}. \]

The reduction of functions of the third kind to definite integrals, Mr.~Jacobi’s finest discovery, cannot be carried out except in the case of elliptic functions.

Functions defined by integrals can always be multiplied by an integer, \NFolio{G}{31}just as they can be added, by means of an equation of degree $n$ whose roots are the values to substitute in the integral to get the reduced terms.

The equation for dividing the periods into $p$ equal parts is of degree $p^{2n}-1$. Its group has in all
\[ (p^{2n}-1)(p^{2n}-p)\ldots(p^{2n}-p^{2n-1})\text{ permutations.}\]

The equation that gives the division of a sum of $n$ terms into $p$ equal parts is of degree $p^{2n}$. It is solvable by radicals.

\emph{On transformation.} — First, by arguments like those Abel set out in his last memoir, we can prove that if, in one and the same relation between integrals, we have the two functions
\[ \int \Phi(x,X)\,dx,\qquad \int \Psi(y,Y)\,dy, \]
the latter integral having $2n$ periods, we may suppose that $y$ and $Y$ can be expressed in terms of $x$ and $X$ by a single equation of degree $n$.

On this basis we may suppose that transformations always take place between just two integrals, since, by taking any rational function of $y$ and $Y$, we plainly have
\[ \sum\!\int f(y,Y)\,dy=\int F(x,X)\,dx+\text{ an alg. and log. quant.}\]

There would be obvious reductions to make in this equation if the integrals on the left- and right-hand sides did not both have the same number of periods.

So we need only compare integrals that both have the same number of periods.

We will prove that the least degree of irrationality of two such integrals cannot be greater for one than for the other.

Next we will show that we can always transform a given integral into another in which one period of the first is divided by the prime number $p$ and the $2n-1$ others stay the same.

\NFolio{G}{32}It remains, then, only to compare integrals whose periods are the same on both sides, and such that, consequently, $n$ terms of one are expressed in terms of those of the other, and conversely, with no equation beyond a single one of degree $n$. Here we know nothing.

You know, my dear Auguste, that these subjects are not the only ones I have explored. For some time I have been thinking chiefly about applying the theory of ambiguity to transcendental analysis. The point was to see \emph{a priori}, in a relation between transcendental quantities or functions, what exchanges we could make, what quantities we could put in place of the given ones, without any possibility of the relation ceasing to hold. This shows at once that many expressions we might look for are impossible. But I have no time, and my ideas are not yet well worked out on this ground, which is immense.

You will have this Letter printed in the \emph{Revue encyclopédique}.

I have often ventured in my life to put forward propositions I was not sure of; but everything I have written here has been in my head for nearly a year, and I have too much to lose by being wrong for anyone to suspect me of stating theorems I have not proved in full.

You will ask Jacobi or Gauss publicly to give their opinion, not on the truth, but on the importance of the theorems.

After that there will be people, I hope, who find it worth their while to decipher all this mess.

I embrace you with all my heart.

\Signed{\textsc{E.~Galois.}}

\Dated{29 May 1832.}

\Orn

\PaperStart{9}{2}{Memoir on the Conditions for the Solvability of Equations by Radicals}
\NFolio{G}{33}\PTitle{Memoir on the Conditions for the Solvability of Equations by Radicals}{This memoir and the one that follows were found among Galois’s papers and first published in 1846 by Liouville, who prefaced them with the following note:

“In printing in their journal the letter you have just read, the editors of the \emph{Revue encyclopédique} announced that they would soon publish the manuscripts Galois left behind. But that promise was not kept. Mr.~Auguste Chevalier had, however, prepared the work. He has handed it to us, and in the pages that follow you will find:

“\Ord{1} A complete memoir on the conditions for the solvability of equations by radicals, with the application to equations of prime degree;

“\Ord{2} A fragment of a second memoir in which Galois treats the general theory of the equations he calls \emph{primitive}.

“We have kept most of the notes that Mr.~Auguste Chevalier had added to the memoirs we have just mentioned. All these notes are marked with the initials A.~Ch. The unsigned notes are by Galois himself.

“We shall round out this publication with a few other pieces from Galois’s papers, which, though of no great importance, mathematicians may still read with interest.”

The excerpts Liouville mentions in the last sentence of this note were never published.}{}

The accompanying memoir\Fn{I thought it best to put the preface that follows at the head of this memoir, although I found it crossed out in the manuscript. \textsc{(A.~Ch.)}} is an extract from a work I had the honor of presenting to the Academy a year ago. As that work was not understood and the propositions it contains were called into question, I had to content myself with giving, in synthetic form, the general principles and a \emph{single} application of my theory. I beg my judges at least to read these few pages carefully.

You will find here a general \emph{condition} that \emph{every equation solvable by radicals satisfies} and that, conversely, ensures their solvability. We apply it only to \NFolio{G}{34}equations whose degree is a prime number. Here is the theorem our analysis gives:

\emph{For an equation of prime degree that has no commensurable divisors to be solvable by radicals, it is \emph{necessary} and \emph{sufficient} that all its roots be rational functions of any two of them.}

Each of the other applications of the theory is a theory in its own right. Besides, they require the use of number theory and a special algorithm: we leave them for another occasion. They concern in part the modular equations of the theory of elliptic functions, which we prove cannot be solved by radicals.

\Dated{16 January 1831.}

\Signed{\textsc{E.~Galois.}}

\HEAD{Principles.}

I shall begin by setting out a few definitions and a series of lemmas, all of them well known.

\emph{Definitions.} — An equation is called \emph{reducible} if it has rational divisors, and \emph{irreducible} otherwise.

Here we must explain what we mean by the word \emph{rational}, since it will come up often.

When the coefficients of the equation are \emph{all} numerical and rational, this simply means that the equation can be split into factors with numerical and rational coefficients.

But when the coefficients of an equation are \emph{not all} numerical and rational, by a rational divisor we shall mean a divisor whose coefficients can be expressed as rational functions of the coefficients of the given equation, and in general by a rational quantity, one that can be expressed as a rational function of the coefficients of the given equation.

There is more: we may agree to count as rational any rational function of a certain number of specified quantities, assumed known \emph{a priori}. For example, we may \NFolio{G}{35}choose a particular root of an integer and count any rational function of this radical as rational.

When we agree to take certain quantities as known in this way, we say that \Example{1}we \emph{adjoin} them to the equation to be solved. We say that these quantities are \emph{adjoined} to the equation.

With this understood, we shall call \emph{rational} any quantity that can be expressed as a rational function of the coefficients of the equation and of a certain number of quantities \emph{adjoined} to the equation and freely agreed upon.

When we use \Example{8}auxiliary equations, they will be rational if their coefficients are rational in our sense.

We can see, moreover, that the properties and difficulties of an equation may be quite different depending on the quantities adjoined to it. For example, adjoining a quantity can make an irreducible equation reducible.

Thus, when we adjoin to the equation
\[ \frac{x^{n}-1}{x-1}=0, \]
where $n$ is prime, a root of one of Mr.~Gauss’s auxiliary equations, this equation splits into factors and so becomes reducible.

\Example{57}A substitution is a \Example{45}passage from one permutation to another.

When we are dealing with functions, the permutation we start from to specify the substitutions is entirely arbitrary; for in a function of several letters there is no reason for a letter to occupy one position rather than another.

But since we can hardly form an idea of a substitution without forming one of a permutation, we shall often speak in terms of permutations, and think of substitutions only as passages from one permutation to another.

When we want to group substitutions, we shall make them all start from the same permutation.

Since we are always dealing with questions in which the initial arrangement of the letters makes no difference to the groups we consider, we must have the same substitutions whatever \NFolio{G}{36}permutation we start from. So if we have the substitutions $S$ and $T$ in such a group, we are sure to have the substitution $ST$.

Those are the definitions we thought we should recall.

\textsc{Lemma I.} — \emph{\Example{11}An irreducible equation cannot have a root in common with a rational equation without dividing it.}

For the greatest common divisor of the irreducible equation and the other equation is still rational; so, etc.

\textsc{Lemma II.} — \emph{Given any equation with no equal roots, whose roots are $a,b,c,\ldots$, we can always form a function $V$ of the roots such that no two of the values we get by permuting the roots in this function in all possible ways are equal.}

For example, we can take
\[ V=Aa+Bb+Cc+\ldots, \]
where $A,B,C$ are suitably chosen integers.

\textsc{Lemma III.} — \emph{If we choose the function $V$ as indicated in the preceding article, it has the property that all the roots of the given equation can be expressed rationally as functions of $V$.}

Indeed, let
\[ V=\varphi(a,b,c,d,\ldots), \]
or
\[ V-\varphi(a,b,c,d,\ldots)=0. \]
Multiply together all the similar equations we get by permuting all the letters in them, keeping only the first fixed; we get the following expression:
\[ \begin{split} &[V-\varphi(a,b,c,d,\ldots)] [V-\varphi(a,c,b,d,\ldots)]\\ &\qquad [V-\varphi(a,b,d,c,\ldots)]\ldots, \end{split} \]
symmetric in $b,c,d,\ldots$, which can therefore be written as a function of $a$. So we have an equation of the form
\[ F(V,a)=0. \]
\NFolio{G}{37}Now I say that we can get the value of $a$ from this. We need only look for the solution common to this equation and the given equation. This is the only solution they have in common, for we cannot have, for example,
\[ F(V,b)=0, \]
with this equation sharing a factor with the similar equation; otherwise one of the functions $\varphi(a,\ldots)$ would be equal to one of the functions $\varphi(b,\ldots)$, which is contrary to the hypothesis.

It follows that $a$ can be expressed as a rational function of $V$, and the same holds for the other roots.

This proposition\Fn{It is remarkable that from this proposition we can conclude that every equation depends on an auxiliary equation such that all the roots of this new equation are rational functions of one another; for the auxiliary equation in $V$ is of this kind.

This remark, moreover, is a mere curiosity. For an equation with this property is in general no easier to solve than another.} is cited without proof by Abel in the posthumous memoir on elliptic functions.

\textsc{Lemma IV.} — \emph{Suppose that we have formed the equation in $V$ and taken one of its irreducible factors, so that $V$ is a root of an irreducible equation. Let $V,V',V'',\ldots$ be the roots of this irreducible equation. If $a=f(V)$ is one of the roots of the given equation, then $f(V')$ is likewise a root of the given equation.}

Indeed, multiplying together all the factors of the form $V-\varphi(a,b,c,\ldots,d)$, with all possible permutations of the letters, gives a rational equation in $V$, which must be divisible by the equation in question. So $V'$ must be obtained by exchanging the letters in the function $V$. Let $F(V,a)=0$ be the equation we get by permuting all but the first letter in $V$. Then we have $F(V',b)=0$, where $b$ may be equal to $a$ but is certainly one of the roots of the given equation. Consequently, just as we got $a=f(V)$ from the given equation and $F(V,a)=0$, so from the given equation and $F(V',b)=0$ taken together we get the following: $b=f(V')$.

\HEAD{\NFolio{G}{38}Proposition I.}

\textsc{Theorem.} — \ItEmph{Let an equation be given, whose $m$ roots are $a,b,c,\ldots$. There is always a group of permutations of the letters $a,b,c,\ldots$ with the following property:\par

\Ord{1} Every function of the roots that is invariant\Fn{Here we call invariant not only a function whose form is invariant under substitutions of the roots for one another, but also one whose numerical value would not change under these substitutions. For example, if $Fx=0$ is an equation, $Fx$ is a function of the roots that does not change under any permutation.

When we say that a function is rationally known, we mean that its numerical value can be expressed as a rational function of the coefficients of the equation and of the adjoined quantities.} under the substitutions of this group is rationally known;\par

\Ord{2} Conversely, every function of the roots that can be determined rationally is invariant under the substitutions.\par}

(In the case of algebraic equations, this group is nothing other than the set of all $1.2.3\ldots m$ possible permutations of the $m$ letters, since in this case only \Example{20}symmetric functions can be determined rationally.)

(In the case of the equation $\dfrac{x^{n}-1}{x-1}=0$, if we set $a=r$, $b=r^{g}$, $c=r^{g^{2}},\ldots$, with $g$ a primitive root, the group of permutations is simply this:
\[ \begin{array}{c} abcd\ldots k,\\ bcd\ldots ka,\\ cd\ldots kab,\\ \ldots\ldots\ldots\\ kabc\ldots i; \end{array} \]
in this particular case the number of permutations equals the degree of the equation, and the same would hold for equations in which all the roots were rational functions of one another.)

\emph{Proof.} — Whatever the given equation, we can find a rational function $V$ of the roots such that all \NFolio{G}{39}the roots are rational functions of $V$. With this in hand, consider the irreducible equation of which $V$ is a root (Lemmas III and IV). Let $V,V',V'',\ldots,V^{(n-1)}$ be the roots of this equation.

Let $\varphi V,\varphi_{1}V,\varphi_{2}V,\ldots,\varphi_{m-1}V$ be the roots of the given equation.

Write the following $n$ permutations of the roots:
\[ \begin{array}{c@{\quad}ccccc} (V)&\varphi V&\varphi_{1}V&\varphi_{2}V&\ldots&\varphi_{m-1}V,\\ (V')&\varphi V'&\varphi_{1}V'&\varphi_{2}V'&\ldots&\varphi_{m-1}V',\\ (V'')&\varphi V''&\varphi_{1}V''&\varphi_{2}V''&\ldots&\varphi_{m-1}V'',\\ \ldots&\ldots&\ldots&\ldots&\ldots&\ldots,\\ (V^{(n-1)})&\varphi V^{(n-1)}&\varphi_{1}V^{(n-1)}&\varphi_{2}V^{(n-1)}&\ldots&\varphi_{m-1}V^{(n-1)}. \end{array} \]
I say that this group of permutations has the stated property.

Indeed:

\Ord{1} Every function $F$ of the roots that is invariant under the substitutions of this group can be written as $F=\psi V$, and we have
\[ \psi V=\psi V'=\psi V''=\ldots=\psi V^{(n-1)}. \]
So the value of $F$ can be determined rationally.

\Ord{2} Conversely, if a function $F$ can be determined rationally, and we put $F=\psi V$, we must have
\[ \psi V=\psi V'=\psi V''=\ldots=\psi V^{(n-1)}, \]
since the equation in $V$ has no commensurable divisor and $V$ satisfies the equation $F=\psi V$, with $F$ a rational quantity. So the function $F$ is necessarily invariant under the substitutions of the group written above.

Thus this group has the twofold property in the theorem we stated. The theorem is therefore proved.

We shall call this group the \emph{group of the equation}.

\emph{Scholium I.} — It is obvious that, in the group of permutations at issue here, it is not the arrangement of the letters that matters, but only the substitutions of letters by which we pass from one permutation to another.

So we can choose a first permutation arbitrarily, provided the others are always derived from it by the same substitutions of letters. The new group so formed obviously has the same properties as the first, \NFolio{G}{40}since all that matters in the preceding theorem is what substitutions can be made in the functions.

\emph{Scholium II.} — The substitutions are independent even of the number of roots.

\HEAD{Proposition II.}

\textsc{Theorem}\Fn{In the statement of the theorem, after the words \emph{the root $r$ of an irreducible auxiliary equation}, Galois had at first put the words \emph{of prime degree $p$}, which he later crossed out. Likewise, in the proof, in place of $r,r',r'',\ldots$ \emph{being other values of} $r$, the original wording was $r,r',r'',\ldots$ \emph{being the various values of} $r$. Finally, in the margin of the manuscript we find the following note by the author:

“There is something to complete in this proof. I have no time.”

This line was put down on paper in great haste; that, together with the words “I have no time,” makes me think that Galois reread his memoir to correct it before going to the dueling ground. \textsc{(A.~Ch.)}}. — \emph{If we adjoin to a given equation the root $r$ of an irreducible auxiliary equation, \Ord{1} one of two things happens: either the group of the equation is unchanged, or it splits into $p$ groups, each belonging to the given equation when we adjoin to it the corresponding root of the auxiliary equation; \Ord{2} these groups have the remarkable property that we pass from one to another by making the same substitution of letters in all the permutations of the first.}

\Ord{1} If, after we adjoin $r$, the equation in $V$ discussed above remains irreducible, it is clear that the group of the equation is unchanged. If instead it becomes reducible, then the equation in $V$ splits into $p$ factors, all of the same degree and of the form
\[ f(V,r)\times f(V,r')\times f(V,r'')\times\ldots, \]
with $r,r',r'',\ldots$ being other values of $r$. So the group of the given equation also splits into groups, each with the same number of permutations, since to each value of $V$ there corresponds a permutation. These groups are, \NFolio{G}{41}in order, those of the given equation when we adjoin $r,r',r'',\ldots$ to it in turn.

\Ord{2} We saw above that all the values of $V$ are rational functions of one another. With that in mind, suppose that $V$ is a root of $f(V,r)=0$ and $F(V)$ is another; it is clear that likewise, if $V'$ is a root of $f(V,r')=0$, then $F(V')$ is another, for we have
\[ f[F(V),r]=\text{a function divisible by }f(V,r). \]

So (\emph{lemma}~1)
\[ f[F(V'),r']=\text{a function divisible by }f(V',r'). \]

With this in hand, I say that we get the group for $r'$ by making the same substitution of letters throughout the group for $r$.

Indeed, if, for example, we have
\[ \varphi_{\mu}F(V)=\varphi_{\nu}(V), \]
we also have (\emph{lemma I})
\[ \varphi_{\mu}F(V')=\varphi_{\nu}(V'). \]
So to pass from the permutation $[F(V)]$ to the permutation $[F(V')]$, we must make the same substitution as when we pass from the permutation $(V)$ to the permutation $(V')$.

So the theorem is proved.

\HEAD{Proposition III.}

\textsc{Theorem.} — \emph{If we adjoin to an equation \emph{all} the roots of an auxiliary equation, the groups in Theorem II have the further property that the substitutions are the same in each group.}

The reader will find the proof\Fn{In the manuscript, the statement of the theorem we have just read is in the margin and replaces another that Galois had written with its proof under the same heading, \emph{Proposition III}. Here is the original text: \textsc{Theorem.} — \emph{If the equation in $r$ is of the form $r^{p}=A$, and the $p$th roots of unity are among the quantities already adjoined, the $p$ groups in Theorem II have the further property that the substitutions of letters by which we pass from one permutation to another within each group are the same for all the groups.} For in this case it makes no difference whether we adjoin one value of $r$ or another to the equation. Consequently, its properties must be the same after we adjoin one value or another. So its group must be the same in its substitutions (Proposition I, scholium). So, etc.

All this is carefully crossed out; the new statement bears the date 1832, and the way it is written shows that the author was in a great hurry, which confirms what I said in the preceding note. \textsc{(A.~Ch.)}}. \NFolio{G}{42}

\HEAD{Proposition IV.}

\textsc{Theorem.} — \emph{If we adjoin to an equation the \emph{numerical} value of a certain function of its roots, the group of the equation is reduced so that the only permutations left are those under which this function is invariant.}

Indeed, by Proposition I, every known function must be invariant under the permutations of the group of the equation.

\HEAD{Proposition V.}

\textsc{Problem.} — \emph{When is an equation solvable by simple radicals?}

I shall first point out that to solve an equation we have to reduce its group step by step until it contains only one permutation. For when an equation is solved, any function of its roots is known, even when it is not invariant under any permutation.

With this understood, let us look for the condition the group of an equation must satisfy if it is to be reduced in this way by adjoining radical quantities.

Let us follow the course of the operations that can be used in this solution, taking each extraction of a root of prime degree as a separate operation.

\NFolio{G}{43}Let us adjoin to the equation the first radical extracted in the solution. There are two possibilities: either adjoining this radical reduces the group of permutations of the equation, or this root extraction is only a preparation and the group stays the same.

In any case, after a \emph{finite} number of root extractions the group must have been reduced; otherwise the equation would not be solvable.

If, at this point, there were several ways to reduce the group of the given equation by a single root extraction, then for what we are about to say we would have to consider only a radical of the lowest possible degree among all the simple radicals that, once known, reduce the group of the equation.

So let $p$ be the prime number that gives this minimum degree, so that extracting a root of degree $p$ reduces the group of the equation.

We can always suppose, at least as far as the group of the equation is concerned, that among the quantities already adjoined to the equation there is a $p$th \Example{48}root of unity, $\alpha$. For this expression can be found by extracting roots of degree less than $p$, so knowing it does not alter the group of the equation at all.

Consequently, by Theorems II and III, the group of the equation must split into $p$ groups with these two properties in relation to one another: \Ord{1} we pass from one to another by one and the same substitution; \Ord{2} they all contain the same substitutions.

Conversely, I say that if the group of the equation can be split into $p$ groups with these two properties, then by a single extraction of a $p$th root and by adjoining this $p$th root, we can reduce the group of the equation to one of these \Example{28}partial groups.

Take, in fact, a function of the roots that is invariant under all the substitutions of one of the partial groups and changes under every other substitution. (For this it is enough to choose a symmetric function of the various values that a function invariant under no substitution takes under all the \NFolio{G}{44}permutations of one of the partial groups.)

Let $\theta$ be this function of the roots.

Apply to the function $\theta$ one of the substitutions that belong to the whole group but not to the partial groups. Let $\theta_{1}$ be the result. Apply the same substitution to the function $\theta_{1}$, and let $\theta_{2}$ be the result, and so on.

Since $p$ is a prime number, this sequence cannot stop until it reaches the term $\theta_{p-1}$; then we have $\theta_{p}=\theta$, $\theta_{p+1}=\theta_{1}$, and so on.

With this understood, it is clear that the function

\[ \bigl(\theta+\alpha\theta_{1} +\alpha^{2}\theta_{2}+\ldots +\alpha^{p-1}\theta_{p-1}\bigr)^{p}\]
is invariant under all the permutations of the whole group and is therefore known at present.

If we extract the $p$th root of this function and adjoin it to the equation, then by Proposition IV the group of the equation contains no substitutions other than those of the partial groups.

Thus, for the group of an equation to be reduced by a single root extraction, the above condition is necessary and sufficient.

Adjoin the radical in question to the equation; we can now reason about the new group just as we did about the preceding one, and it too must split in the way indicated, and so on until we reach a group that contains only one permutation.

\emph{Scholium.} — It is easy to see this course of operations in the known solution of general equations of the fourth degree. Indeed, these equations can be solved by means of an equation of the third degree, which itself requires extracting a square root. In the natural order of ideas, then, we have to begin with this square root. Now, when we adjoin this square root to the equation of the fourth degree, the group of the equation, which contained twenty-four substitutions in all, splits into two that contain only twelve each. If we call the roots $a,b,c,d$, \NFolio{G}{45}here is one of these groups:
\[ \begin{array}{ccc} abcd, & acdb, & adbc, \\ badc, & cabd, & dacb, \\ cdab, & dbac, & bcad, \\ dcba, & bdca, & cbda. \end{array} \]
Now this group itself splits into three groups, as indicated in Theorems II and III. So after extracting a single radical of the third degree, only the following group remains:
\[ \begin{array}{l} abcd, \\ badc, \\ cdab, \\ dcba. \end{array} \]
This group splits again into two groups:
\[ \begin{array}{ll} abcd, & cdab, \\ badc, & dcba. \end{array} \]
So after a single extraction of a square root, what remains is
\[ \begin{array}{l} abcd, \\ badc; \end{array} \]
and this is finally solved by a single extraction of a square root.

This gives either Descartes’s solution or Euler’s; for although the latter extracts three square roots after solving the auxiliary equation of the third degree, we know that two suffice, since the third can be deduced rationally from them.

We now apply this condition to irreducible equations whose degree is prime.

\HEAD{\NFolio{G}{46}Application to irreducible equations of prime degree.}

\HEAD{Proposition VI.}

\textsc{Lemma.} — \ItEmph{An irreducible equation of prime degree cannot become reducible by adjoining a radical whose index differs from the degree of the equation itself.}

For if $r,r',r'',\ldots$ are the various values of the radical, and $Fx=0$ is the given equation, $Fx$ would have to split into factors
\[ f(x,r)\times f(x,r')\times\ldots, \]
all of the same degree, which is impossible unless $f(x,r)$ is of the first degree in $x$.

Thus an irreducible equation of prime degree cannot become reducible unless its group is reduced to a single permutation.

\HEAD{Proposition VII.}

\textsc{Problem.} — \ItEmph{What is the group of an irreducible equation of prime degree $n$ that is solvable by radicals?}

By the preceding proposition, the smallest possible group before the one that has only one permutation contains $n$ permutations. Now, a group of permutations of a prime number $n$ of letters cannot be reduced to $n$ permutations unless one of them can be deduced from another by a \Example{42}\Example{58}cyclic substitution of order $n$. (\emph{See} Mr.~Cauchy’s memoir, \emph{Journal de l'École Polytechnique}, issue XVII.) So the next-to-last group is
\[ \tag{G} \left\{ \begin{array}{cccccccc} x_{0}, &x_{1}, &x_{2}, &x_{3}, &\ldots, &x_{n-3}, &x_{n-2}, &x_{n-1}, \\ x_{1}, &x_{2}, &x_{3}, &x_{4}, &\ldots, &x_{n-2}, &x_{n-1}, &x_{0}, \\ x_{2}, &x_{3}, &\ldots, &\ldots, &\ldots, &x_{n-1}, &x_{0}, &x_{1}, \\ \ldots, &\ldots, &\ldots, &\ldots, &\ldots, &\ldots, &\ldots, &\ldots, \\ x_{n-1}, &x_{0}, &x_{1}, &\ldots, &\ldots, &x_{n-4}, &x_{n-3}, &x_{n-2}, \end{array} \right. \]
with $x_{0},x_{1},x_{2},\ldots,x_{n-1}$ the roots.

\NFolio{G}{47}Now the group immediately preceding this one in the sequence of decompositions must consist of a certain number of groups that all have the same substitutions as this one. I observe that these substitutions can be expressed as follows (in general, set $x_{n}=x_{0}$, $x_{n+1}=x_{1}$, $\ldots$; clearly, each of the substitutions of group (G) is obtained by replacing $x_{k}$ everywhere with $x_{k+c}$, where $c$ is a constant).

Consider any one of the groups similar to group (G). By Theorem II, it must be obtained by making the same substitution throughout this group; for example, by replacing $x_{k}$ everywhere in group (G) with $x_{f(k)}$, where $f$ is a certain function.

Since the substitutions within these new groups must be the same as those of group (G), we must have
\[ f(k+c)=f(k)+C, \]
with $C$ independent of $k$.

So
\[ \begin{aligned} f(k+2c)&=f(k)+2C,\\ &\hspace{-4.4em}\RowDots{9.6em},\\ f(k+mc)&=f(k)+mC. \end{aligned} \]
If $c=1$, $k=0$, we find
\[ f(m)=am+b, \]
or
\[ f(k)=ak+b, \]
where $a$ and $b$ are constants.

So the group immediately preceding group (G) can contain only substitutions such as
\[ x_{k},\qquad x_{ak+b}, \]
and consequently contains no cyclic substitution other than that of group (G).

\NFolio{G}{48}We reason about this group as we did about the preceding one, and it follows that the first group in the sequence of decompositions, that is, the \emph{present} group of the equation, can contain only substitutions of the form
\[ x_{k},\qquad x_{ak+b}. \]

So \ItEmph{if an irreducible equation of prime degree is solvable by radicals, the group of this equation can contain only substitutions of the form
\[ x_{k},\qquad x_{ak+b}, \]
with $a$ and $b$ constants.}

Conversely, if this condition holds, I say that the equation is solvable by radicals. Consider, in fact, the functions
\[ \begin{aligned} &(x_{0}+\alpha x_{1}+\alpha^{2}x_{2}+\ldots+\alpha^{n-1}x_{n-1})^{n}=X_{1},\\ &(x_{0}+\alpha x_{a}+\alpha^{2}x_{2a}+\ldots+\alpha^{n-1}x_{(n-1)a})^{n}=X_{a},\\ &(x_{0}+\alpha x_{a^{2}}+\alpha^{2}x_{2a^{2}}+\ldots+\alpha^{n-1}x_{(n-1)a^{2}})^{n}=X_{a^{2}},\\ &\RowDots{24em}, \end{aligned} \]
where $\alpha$ is an $n$th root of unity and $a$ is a primitive root of $n$.

It is clear that every function invariant under the cyclic substitutions of the quantities $X_{1},X_{a},X_{a^{2}},\ldots$ is, in this case, known at once. So we can find $X_{1},X_{a},X_{a^{2}},\ldots$ by Mr.~Gauss’s method for \Example{9}binomial equations. So, etc.

Thus, for an irreducible equation of prime degree to be solvable by radicals, it is \emph{necessary} and \emph{sufficient} that every function invariant under the substitutions
\[ x_{k},\qquad x_{ak+b}\]
be rationally known.

Thus the function
\[ (X_{1}-X)(X_{a}-X)(X_{a^{2}}-X)\ldots\]
must be known, whatever $X$ may be.

\NFolio{G}{49}So it is \emph{necessary} and \emph{sufficient} that the equation giving this function of the roots admit a rational value, whatever $X$ may be.

If all the coefficients of the given equation are rational, all those of the auxiliary equation that gives this function are rational too, and it is enough to decide whether or not this auxiliary equation of degree $1.2.3\ldots(n-2)$ has a rational root, which we know how to do.

That is the method we should use in practice. But we are going to present the theorem in another form.

\HEAD{Proposition VIII.}

\textsc{Theorem.} — \ItEmph{For an irreducible equation of prime degree to be solvable by radicals, it is \emph{necessary} and \emph{sufficient} that, when any two of its roots are known, the others can be deduced rationally from them.}

First, it is necessary, for since the substitution
\[ x_{k},\qquad x_{ak+b}\]
never leaves two letters in place, it is clear that adjoining two roots to the equation must, by Proposition IV, reduce its group to a single permutation.

Second, it is sufficient; for in this case no substitution of the group leaves two letters in their places. Consequently, the group contains at most $n(n-1)$ permutations. So it contains only one cyclic substitution (otherwise there would be at least $n^{2}$ permutations). So every substitution of the group, $x_{k}$, $x_{fk}$, must satisfy the condition
\[ f(k+c)=f(k)+C. \]
So, etc.

So the theorem is proved.

\HEAD{\NFolio{G}{50}Example of Theorem~VII.}

Let $n=5$; the group is as follows:
\[ \begin{array}{l} abcde \\ bcdea \\ cdeab \\ deabc \\ eabcd \\[1.2ex] acebd \\ cebda \\ ebdac \\ bdace \\ daceb \\[1.2ex] aedcb \\ edcba \\ dcbae \\ cbaed \\ baedc \\[1.2ex] adbec \\ dbeca \\ becad \\ ecadb \\ cadbe.\end{array} \]

\Orn

\PaperStart{10}{2}{On Primitive Equations That Are Solvable by Radicals}
\NFolio{G}{51}\PTitle{On Primitive Equations That Are Solvable by Radicals}{\emph{See} \RefP{33}{Note 1 on page 33}.}{(Fragment.)}

Let us look, in general, for the cases in which a primitive equation is solvable by radicals. Now we can at once establish a general criterion based on the degree itself of these equations. The criterion is this: \ItEmph{For a primitive equation to be solvable by radicals, its degree must have the form~$p^{\nu}$, with $p$~prime.} It follows at once that when we have to solve by radicals an irreducible equation whose degree has unequal prime factors, we can do so only by Mr.~Gauss’s method of decomposition; otherwise the equation is unsolvable.

To establish the general property we have just stated for primitive equations that can be solved by radicals, we may suppose that the equation we want to solve is primitive but ceases to be so when we adjoin a simple radical. In other words, we may suppose that, with $n$ prime, the group of the equation splits into $n$ \Example{23}conjugate irreducible groups that are not primitive. For unless the degree of the equation is prime, such a group always occurs in the sequence of decompositions.

Let $N$ be the degree of the equation, and suppose that after a root extraction of prime degree~$n$ it becomes nonprimitive and splits into $Q$~primitive equations of degree~$P$ by means of just one equation of degree~$Q$.

If we call the group of the equation $G$, this group must split into $n$~nonprimitive conjugate groups in which the letters fall into systems each made up of $P$~associated letters. Let us see how many ways this can happen.

Let $H$ be one of the nonprimitive conjugate groups. It is easy to \NFolio{G}{52}see that in this group any two letters chosen at will belong to some system of $P$~associated letters, and belong to only one.

For, first, if there were two letters that could not belong to the same system of $P$~associated letters, the group~$G$, which is such that each of its substitutions transforms all the substitutions of the group~$H$ into one another, would be nonprimitive, contrary to the hypothesis.

Second, if two letters belonged to several different systems, it would follow that the groups corresponding to the various systems of $P$~associated letters were not primitive, which is again contrary to the hypothesis.

With this understood, let
\[ \begin{array}{*{5}{l}} a_{0}, & a_{1}, & a_{2}, & \ldots, & a_{P-1}, \\ b_{0}, & b_{1}, & b_{2}, & \ldots, & b_{P-1}, \\ c_{0}, & c_{1}, & c_{2}, & \ldots, & c_{P-1}\end{array} \]
be the $N$~letters. Suppose that each horizontal row represents a system of associated letters. Let
\[ a_{0,0},\quad a_{0,1}, \quad a_{0,2}, \ \ldots, \quad a_{0,P-1}\]
be $P$~associated letters all lying in the first vertical column. (Clearly we can arrange this by changing the order of the horizontal rows.)

Likewise, let
\[ a_{1,0}, \quad a_{1,1}, \quad a_{1,2}, \quad a_{1,3}, \ \ldots, \quad a_{1,P-1}\]
be $P$~associated letters all lying in the second vertical column, so that
\[ a_{1,0}, \quad a_{1,1}, \quad a_{1,2}, \quad a_{1,3}, \ \ldots, \quad a_{1,P-1}\]
lie, in order, in the same horizontal rows as
\[ a_{0,0}, \quad a_{0,1}, \quad a_{0,2}, \quad a_{0,3}, \ \ldots, \quad a_{0,P-1}; \]
and likewise let the following be systems of associated letters:
\[ \begin{array}{*{6}{l}} a_{2,0}, &a_{2,1}, &a_{2,2}, &a_{2,3}, & \ldots, &a_{2,P-1}, \\ a_{3,0}, &a_{3,1}, &a_{3,2}, &a_{3,3}, & \ldots, &a_{3,P-1}, \\ \ldots, & \ldots, & \ldots, & \ldots, & \ldots, & \dotfill. \end{array} \]
\NFolio{G}{53}This gives us $P^{2}$~letters in all. If this does not exhaust the total number of letters, we take a third index, so that in general
\[ a_{m,n,0}, \quad a_{m,n,1}, \quad a_{m,n,2}, \quad a_{m,n,3},\ \ldots, \quad a_{m,n,P-1}\]
is a system of associated letters; and so we reach the conclusion that $N = P^{\mu}$, with $\mu$~a certain number equal to the number of distinct indices we need. The general form of the letters is
\[ a_{k_{1}, k_{2}, k_{3}, \ldots, k_{\mu}}, \]
where $k_{1}$,~$k_{2}$, $k_{3}$,~\ldots, $k_{\mu}$ are indices that can each take the $P$~values $0$,~$1$, $2$, $3$,~\ldots, $P - 1$.

We also see from the way we have proceeded that in the group~$H$ all substitutions have the form
\[ \bigl[a_{k_{1}, k_{2}, k_{3} \ldots k_{\mu}}, \quad a_{\varphi(k_{1}), \psi(k_{2}), \chi(k_{3}) \ldots, \sigma(k_{\mu})} \bigr], \]
since each index corresponds to a system of associated letters.

If $P$ is not a prime number, we reason about the group of permutations of any one of the systems of associated letters as we did about the group~$G$, replacing each index with a certain number of new indices, and we find $P = R^{\alpha}$, and so on. So in the end $N = p^{\nu}$, with $p$~prime.

\HEAD{On primitive equations of degree $p^{2}$.}

Let us stop for a moment to deal at once with primitive equations of degree~$p^{2}$, with $p$~an odd prime. (The case of $p = 2$ has been examined.) If an equation of degree~$p^{2}$ is solvable by radicals, let us first suppose it is such that it becomes nonprimitive on extracting a radical.

So let $G$ be a primitive group on $p^{2}$~letters that splits into $n$~nonprimitive groups conjugate to~$H$.

In the group~$H$, the letters must necessarily be arranged \NFolio{G}{54}as follows:
\[ \begin{array}{*{6}{l}} a_{0,0}, & a_{0,1}, & a_{0,2}, & a_{0,3}, & \ldots, & a_{0,p-1},\\ a_{1,0}, & a_{1,1}, & a_{1,2}, & a_{1,3}, & \ldots, & a_{1,p-1},\\ a_{2,0}, & a_{2,1}, & a_{2,2}, & a_{2,3}, & \ldots, & a_{2,p-1},\\ \ldots, & \ldots, & \ldots, & \ldots, & \ldots, & \dotfill, \\ a_{p-1,0}, & a_{p-1,1}, & a_{p-1,2}, & a_{p-1,3}, & \ldots, & \rlap{$a_{p-1,p-1},$},\end{array} \]
each horizontal row and each vertical column being a system of associated letters.

If we permute the horizontal rows among themselves, the group we get, being primitive and of prime degree, can contain only substitutions of the form
\[ (a_{k_{1},k_{2}},\ a_{mk_{1}+n, k_{2}}), \]
with the indices taken relative to the modulus~$p$.

The same holds for the vertical columns, which can give only substitutions of the form
\[ (a_{k_{1},k_{2}},\ a_{k_{1}, qk_{2}+r}). \]
So in the end all the substitutions of the group~$H$ are of the form
\[ (a_{k_{1},k_{2}},\ a_{m_{1} k_{1}+n_{1}, m_{2} k_{2}+n_{2}}). \]
If a group~$G$ splits into $n$~groups conjugate to the one we have just described, all the substitutions of the group~$G$ must transform the cyclic substitutions of the group~$H$ into one another. These can all be written as follows:
\[ \tag{$a$} (a_{k_{1},k_{2}},\ \ldots,\ a_{k_{1}+\alpha_{1}, k_{2}+\alpha_{2}},\ \dots). \]
Suppose, then, that one of the substitutions of the group~$G$ is made by the following replacements:
\[ \begin{array}{c} k_{1}\quad\text{by}\quad \varphi_{1} (k_{1}, k_{2}),\\ k_{2}\quad\text{by}\quad \varphi_{2} (k_{1}, k_{2}). \end{array} \]
If in the functions $\varphi_{1}$,~$\varphi_{2}$ we replace $k_{1}$~and~$k_{2}$ with the values $k_{1} + \alpha_{1}$, $k_{2} + \alpha_{2}$, we must get results of the form
\[ \varphi_{1} + \beta_{1},\quad \varphi_{2} + \beta_{2}, \]
\NFolio{G}{55}and from this it is easy to conclude at once that the substitutions of the group~$G$ must all fit the formula
\[ \tag{A} (a_{k_{1}, k_{2}},\ a_{m_{1} k_{1} + n_{1} k_{2} + \alpha_{1}, m_{2} k_{1} + n_{2} k_{2} + \alpha_{2}}). \]
Now we know from No. \Fn{As this memoir follows on from a work by Galois that I do not have, I cannot identify the memoir cited here and below. \textsc{(A.~Ch.)}}, that the substitutions of the group~$G$ can move only $p^{2} - 1$ or $p^{2} - p$ letters. It is not $p^{2} - p$, for in that case the group~$G$ would be nonprimitive. So if, in the group~$G$, we consider only the permutations in which, for example, the letter~$a_{0,0}$ always stays in the same place, we have only substitutions of order $p^{2} - 1$ among the other $p^{2} - 1$ letters.

But let us recall here that it was simply for the proof that we supposed the primitive group~$G$ to split into conjugate nonprimitive groups. Since this condition is by no means necessary, the groups will often be much more complicated.

So we have to find out in what cases these groups can admit substitutions in which only $p^{2} - p$ letters move, and this inquiry will occupy us for some time.

Let $G$, then, be a group that contains some substitution of order $p^{2} - p$. I say first that all the substitutions of \Example{60}this group are linear, that is, of the form~(A).

This is known to be true for substitutions of order $p^{2} - 1$; we need only prove it for those of order $p^{2} - p$. So consider only a group in which all the substitutions are of order~$p^{2}$ or of order $p^{2} - p$. (\emph{See} the passage cited.)

Then the $p$~letters that do not move in a substitution of order $p^{2} - p$ must be associated letters.

Suppose that these associated letters are
\[ a_{0,0},\quad a_{0,1},\quad a_{0,2},\quad \ldots, \quad a_{0,p-1}. \]
All the substitutions in which these $p$~letters do not change place can be derived from substitutions \NFolio{G}{56}of the form
\[ (a_{k_{1},k_{2}},\ a_{k_{1},\varphi k_{2}})\]
and from substitutions of order $p^{2} - p$ whose period has $p$~terms. (\emph{See} again the passage cited.)

The former, if the group is to have the required property, must necessarily reduce to the form
\[ (a_{k_{1},k_{2}},\ a_{k_{1},m k_{2}}), \]
by what we saw for equations of degree~$p$.

As for the substitutions whose period has $p$~terms, since they are conjugate to the preceding ones, we can suppose a group that contains them without containing the others. So they must transform the cyclic substitutions~($a$) into one another; so they too are linear.

So we have reached the conclusion that the primitive group of permutations on $p^{2}$~letters can contain only substitutions of the form~(A).

Now take the whole group we get by applying all possible linear substitutions to the expression
\[ a_{k_{1},k_{2}},\]
and let us find \Example{7}which divisors of this group can have the property required for an equation to be solvable.

First, what is the total number of linear substitutions? To begin with, it is clear that a transformation of the form
\[ k_{1},\ k_{2},\quad m_{1}k_{1} + n_{1}k_{2} + \alpha_{1},\ m_{2}k_{1} + n_{2}k_{2} + \alpha_{2}\]
is not necessarily a substitution; for in a substitution, each letter of the first permutation must correspond to one letter only in the second, and conversely.

So if we take any letter $a_{l_{1},l_{2}}$ in the second permutation and go back to the corresponding letter in the first, we must find a letter $a_{k_{1},k_{2}}$ whose indices $k_{1}$,~$k_{2}$ are completely determined. Thus, whatever $l_{1}$ and~$l_{2}$ may be, we must get from the two equations
\[ m_{1}k_{1} + n_{1}k_{2} + \alpha_{1} = l_{1}, \quad m_{2}k_{1} + n_{2}k_{2} + \alpha_{2} = l_{2} \]
\NFolio{G}{57}finite and determinate values of $k_{1}$~and~$k_{2}$. So for such a transformation really to be a substitution, the condition is that $m_{1}n_{2} - m_{2}n_{1}$ be neither zero nor divisible by the modulus~$p$, which is the same thing.

I say now that, although this group of linear substitutions does not always belong to equations solvable by radicals, as we shall see, it does have the property that if there are $n$~fixed letters in any of its substitutions, $n$~divides the number of letters. Indeed, whatever the number of letters left fixed, we can express this by linear equations that give all the indices of one of the fixed letters in terms of a certain number of them. By giving each of the indices still arbitrary $p$~values, we get $p^{m}$~sets of values, with $m$~a certain number. In the case at hand, $m$~is necessarily $< 2$ and therefore turns out to be $0$ or~$1$. So the number of substitutions cannot exceed
\[ p^{2}(p^{2} - 1)(p^{2} - p). \]

Now consider only the linear substitutions in which the letter~$a_{0,0}$ does not move. If we find how many permutations of the group of all possible linear substitutions there are in this case, we need only multiply that number by~$p^{2}$.

Now first, on substituting $p$ for the index~$k_{2}$, all substitutions of the form
\[ (a_{k_{1}, k_{2}},\ a_{m_{1}k_{1}, k_{2}})\]
give $p - 1$ substitutions in all. We get $p^{2} - p$ if to the term~$k_{2}$ we add the term~$m_{2}k_{1}$, as follows:
\[ \tag{$m'$} (k_{1},\ k_{2},\ m_{1}k_{1},\ m_{2}k_{1} + k_{2}). \]

On the other hand, it is easy to find a linear group of $p^{2} - 1$ permutations such that in each of its substitutions all the letters except~$a_{0,0}$ move. For if we replace the double index $k_{1}$,~$k_{2}$ by the single index $k_{1} + ik_{2}$, \NFolio{G}{58}where $i$~is a primitive root of
\[ x^{p^{2}-1} - 1 = 0\quad(\mathrm{mod}\ p), \]
it is clear that every substitution of the form
\[ [a_{k_{1}+k_{2} i},\ a_{(m_{1}+m_{2}i)(k_{1}+k_{2}i)}]\]
is a linear substitution; but in these substitutions no letter stays in the same place, and there are~$p^{2} - 1$ of them.

So we have a system of $p^{2} - 1$ permutations such that in each of its substitutions all the letters move except~$a_{0,0}$. Combining these substitutions with the $p^{2} - p$ mentioned above gives us
\[ (p^{2} - 1)(p^{2} - p) \text{ substitutions}. \]

Now we saw \emph{a priori} that the number of substitutions in which $a_{0,0}$~stays fixed cannot exceed $(p^{2} - 1)(p^{2} - p)$. So it is exactly $(p^{2} - 1)(p^{2} - p)$, and the whole linear group has in all
\[ p^{2}(p^{2} - 1)(p^{2} - p) \text{ permutations}. \]

It remains to find the divisors of this group that can have the property of being solvable by radicals. For this we are going to make a transformation designed to reduce as far as possible the general equations of degree~$p^{2}$ whose group is linear.

First, since the cyclic substitutions of such a group are transformed into one another by every other substitution in the group, we can lower the degree of the equation by one and consider an equation of degree $p^{2} - 1$ whose group has only substitutions of the form
\[ (b_{k_{1}, k_{2}},\ b_{m_{1}k_{1}+n_{1}k_{2},\: m_{2}k_{1}+n_{2}k_{2}}), \]
the $p^{2} - 1$ letters being
\[ \begin{array}{*{5}{l}} &b_{0,1}, &b_{0,2}, &b_{0,3}, &\ldots,\\ b_{1,0}, &b_{1,1}, &b_{1,2}, &b_{1,3}, &\ldots,\\ b_{2,0}, &b_{2,1}, &b_{2,2}, &b_{2,3}, &\ldots,\\ \ldots, &\ldots, &\ldots, &\ldots, &\ldots. \end{array} \]

\NFolio{G}{59}I now observe that this group is nonprimitive, in that all the letters whose indices have the same ratio are associated letters. If we replace each system of associated letters with a single letter, we get a group all of whose substitutions are of the form
\[ \biggl(b_{\frac{k_{1}}{k_{2}}},\ b_{\frac{m_{1} k_{1} + n_{1} k_{2}}{m_{2} k_{1} + n_{2} k_{2}}}\biggr), \]
where $\dfrac{k_{1}}{k_{2}}$ gives the new indices. Replacing this ratio with a single index~$k$, we see that the $p + 1$~letters are
\[ b_{0}, \quad b_{1}, \quad b_{2}, \quad b_{3}, \quad \ldots, \quad b_{p-1}, \quad b_{\frac{1}{0}}, \]
and that the substitutions are of the form
\[ \biggl(k,\ \frac{mk + n}{rk + s}\biggr). \]

Let us see how many letters stay in the same place in each of these substitutions. To do so we must solve the equation
\[ (rk + s)k - (mk + n) = 0, \]
which has two, one, or no roots depending on whether $(m - s)^{2} + 4nr$ is a quadratic residue, zero, or a quadratic nonresidue. In these three cases the substitution is of order $p - 1$, $p$, or~$p + 1$, respectively.

We can take as a type for the first two cases the substitutions of the form
\[ (k,\ mk + n), \]
in which only the letter~$b_{\frac{1}{0}}$ stays fixed throughout, and from this we see that the total number of substitutions in the reduced group is
\[ (p + 1)p(p - 1). \]

It is after reducing the group in this way that we are going to treat it in general. Let us first look for the cases in which a divisor of this group containing substitutions of order~$p$ could belong to an equation solvable by radicals.

In this case, the equation would be primitive, and it could not be \NFolio{G}{60}solvable by radicals unless we had $p + 1 = 2^{n}$, with $n$~a certain number.

We may suppose that the group contains only substitutions of order~$p$ and of order~$p + 1$. So all the substitutions of order~$p + 1$ \Example{62}are similar, and their period has two terms.

So take the expression
\[ \biggl(k,\ \frac{mk + n}{rk + s}\biggr), \]
and let us see in what case this substitution can have a period of two terms. For this the inverse substitution must coincide with it. The inverse substitution is
\[ \biggl(k,\ \frac{-sk + n}{rk - m}\biggr). \]

So we must have $m = -s$, and all the substitutions in question are
\[ \biggl(k,\ \frac{mk + n}{k - m}\biggr), \]
or again
\[ k,\ m + \frac{N}{k - m}, \]
with $N$~a certain number, the same for all the substitutions, since these substitutions must be transformed into one another by all the substitutions of order~$p$, $(k, k+m)$; now these substitutions must also be conjugate to one another. So if
\[ \biggl(k,\ m + \frac{N}{k - m}\biggr), \qquad \biggl(k,\ n + \frac{N}{k - n}\biggr)\]
are two such substitutions, we must have
\[ n + \frac{N}{\dfrac{N}{k-m} + m - n} = m + \frac{N}{\dfrac{N}{k-n} + n - m}, \]
namely
\[ (m - n)^{2} = 2N. \]

So the difference between two values of~$m$ can take \NFolio{G}{61}only two different values; so $m$ can have no more than three values; so finally $p = 3$. Thus only in this case can the reduced group contain substitutions of order~$p$.

And indeed, the reduced equation is then of the fourth degree and consequently solvable by radicals.

So we know that in general no substitutions of order~$p$ are to be found among the substitutions of our reduced group. Can there be any of order~$p - 1$? That is what I shall look into\Fn{I have looked in vain in Galois’s papers for the continuation of what we have just read. \textsc{(A.~Ch.)}}.

\Dotted

\Fine{End.}

\PaperStart{11}{1}{Table of contents (1897)}
\NFolio{G}{63}\TocHead{Table of contents.}{Pages.}
\TocEntry{2}{v}{\textsc{Introduction.}}{1\Sic{intro1}}
\TocDivision{1}{I. --- Articles published by Galois.}
\TocEntry{3}{1}{Proof of a Theorem on Periodic Continued Fractions}{1}
\TocEntry{4}{9}{Notes on Some Points in Analysis}{9}
\TocEntry{5}{11}{Analysis of a Memoir on the Algebraic Solution of Equations}{11}
\TocEntry{6}{13}{Note on the Solution of Numerical Equations}{13}
\TocEntry{7}{15}{On the Theory of Numbers}{15}
\TocDivision{2}{II. --- Posthumous works.}
\TocEntry{8}{25}{Letter to Auguste Chevalier}{25}
\TocEntry{9}{33}{Memoir on the Conditions for the Solvability of Equations by Radicals}{33}
\TocEntry{10}{51}{On Primitive Equations That Are Solvable by Radicals (fragment)}{51}
\TocPlate{\emph{Plate.} --- Portrait of Galois}{(frontispiece).}
\Fine{End of the Table of contents.}

\NFolio{G}{64}\PrinterLine{24572}{Paris. --- Printing House of GAUTHIER-VILLARS ET FILS,}{55, quai des Grands-Augustins.}

\PaperStart{12}{1}{Manuscripts of Évariste Galois (1908)}
\NFolio{M}{i}\HalfTitle{MANUSCRIPTS}{OF}{ÉVARISTE GALOIS.}
\NFolio{M}{ii}\PrinterLine{}{From the \emph{Bulletin des Sciences mathématiques},}{2nd series, vols.~XXX and XXXI, 1906--1907.}
\NFolio{M}{iii}\MTitlePage
{MANUSCRIPTS}
{OF}
{ÉVARISTE GALOIS}
{PUBLISHED}
{By \textsc{Jules} TANNERY,\\[3pt] {\small ASSISTANT DIRECTOR OF THE ÉCOLE NORMALE.}}
{PARIS,\\ {\small GAUTHIER-VILLARS, PRINTER AND BOOKSELLER\\ TO THE BUREAU DES LONGITUDES AND THE ÉCOLE POLYTECHNIQUE,\\ 55, Quai des Grands-Augustins.}}
{1908}
\Fine{{\small\NFolio{M}{iv}All rights of translation and reproduction reserved.}}

\WorkHead{\NFolio{M}{1}}{Manuscripts}{of}{Évariste Galois.}
\PaperStart{13}{2}{Introduction}
\PTitle{INTRODUCTION}{}{}

Auguste Chevalier handed Galois’s manuscripts over to Joseph Liouville; Liouville left his library and papers to one of his sons-in-law, Mr. de Blignières\Fn{Célestin de Blignières (1823–1905), a former student at the École Polytechnique, was one of Auguste Comte’s direct disciples, no doubt one of the most distinguished, and truly capable, by the breadth of his mind and learning, of fully understanding his master’s doctrine. But his independence of character and originality of mind kept him from joining either of the Positivist camps. He sometimes joked about his isolation and called himself a \emph{Bligniérist}; we owe him an interesting \emph{Exposition de la Philosophie et de la Religion positives} (Paris, Chamerot, 1857).\par For nine years (1874–1882), Liouville and Mr. de Blignières maintained a lively exchange of ideas. Both took great pleasure in this exchange, and Mr. de Blignières kept a singularly vivid and immediate memory of it until his death.}. Mme de Blignières is sorting the countless papers of her husband and her illustrious father with devoted care. She searched for Galois’s manuscripts and managed to find them (not without difficulty); these, along with other important papers, will be given to the Academy of Sciences. In the meantime Mme de Blignières has kindly allowed me to examine Galois’s manuscripts and publish extracts from them; I express my deep gratitude to her here.

I must also thank Mr. Paul Dupuy, whose fine account of the life of Évariste Galois, published in the \emph{Annales scientifiques de l'École Normale}\Fn{Vol. XIII (1896) of the 3rd series. This account was reprinted, with Galois’s portrait, in the \emph{Cahiers de la quinzaine} [2nd number of the 5th series (1903)].}, is known to every mathematician. \NFolio{M}{2}Mr. Dupuy kindly undertook a first sorting of the manuscripts that had been given to me and set apart those that are unquestionably Galois’s, whose handwriting he knows well.

The lines that follow, the few fragments or notes I may be able to publish, will add nothing to Galois’s glory; they are only a tribute to that glory, which has shone ever brighter since Liouville’s edition.

That edition was prepared with the greatest judgment; but sixty years later we need not be so reserved. Mathematicians will always take an interest in Galois, in the man and in his writings: he is someone we would like to know everything about.

I shall deal first with the posthumous works and the papers that go with them. For most of these papers we have Chevalier’s copy; Galois’s own handwriting, for that matter, is usually perfectly legible and even rather elegant. But it is sometimes abbreviated and hurried; crossings-out and overwriting abound, and I shall have to point out a few illegible words and sentences.

The importance of Galois’s work will be my excuse for the minute detail I thought I should go into, down to listing misprints that an attentive reader cannot fail to notice. I know very well how childish this fussiness is in itself.

The posthumous works occupy pages 408–444 of vol. XI (1846) of the \emph{Journal de Mathématiques pures et appliquées} and pages \RefP{25}{25}–61 of the \emph{Œuvres mathématiques d'Évariste Galois publiées sous les auspices de la Société mathématique de France}\Fn{Paris, Gauthier-Villars, 1897.}. Unless otherwise stated, all references are to the latter work.

\PaperStart{14}{2}{The letter to Auguste Chevalier}
\PTitle{Letter to Auguste Chevalier}{}{(pages \RefP{25}{25}–32).}

Paper dimensions: $31\times20$. The letter, dated twice, at the beginning and at the end (May 29, 1832), runs to seven pages; the \NFolio{M}{3}bottom of the seventh, below the signature, has been cut away over a length of about 8\textsuperscript{cm}.

The back of the last page contains drafts of two letters, both crossed out; one of them bears a date, also crossed out, which reads May 14, 83. Galois probably wrote his letter to Chevalier on the first sheet that came to hand, a sheet he had scribbled on some two weeks earlier.

These drafts are laid out in a rather curious way: there are whole sentences, then lines left blank in the middle, with a word at the beginning and a word at the end. These words are often illegible, both because it is impossible to make sense of them and because of the crossings-out. The strokes run from top to bottom, as they do in several of Galois’s manuscripts; here they seem to have been made with a barb of a quill, or with a bit of wood he had dipped in ink. The first draft is on the left; the second is on the right and continues in another direction: Galois turned his paper through a right angle. Here is what I could read:

\begin{MQuote}
\MLine[5.4em]{let us leave this matter there, please}{}
\MLine[5.4em]{I do not have enough wit to follow}{}
\MLine[5.4em]{a conversation of this kind}{}
\MLine[5.4em]{but I will try to have enough to}{}
\MLine[5.4em]{talk with you as I did}{}
\MLine[5.4em]{before anything happened. There}{}
\MLine[5.4em]{Mr. the}{(\emph{illegible})}
\MLine[5.4em]{has some}{who}
\MLine[5.4em]{must you}{but to}
\MLine[5.4em]{me and think no more about things}{}
\MLine[5.4em]{that (\emph{illegible}) not exist and that}{}
\MLine[5.4em]{will never exist}{}

\MCenter{May 14, 83}

\MLine{I followed your advice and thought}{}
\MLine{about}{that has}
\MLine{happened}{under whatever}
\MLine{name that it might\Fn{The reading of the first four words of this line is doubtful.} be (\emph{illegible}) by taking shape}{}
\MLine{between us. Besides, Mr.}{be (?)}
\MLine{assured that it would in all likelihood}{}
\MLine{\NFolio{M}{4}never have gone any further; you are}{}
\MLine{mistaken and your regrets are unfounded.}{}
\MLine{True friendship hardly exists}{}
\MLine{except between people of the same sex}{}
\MLine{Above all}{some}
\MLine{friends.}{No doubt}
\MLine{the \emph{void} that}{the absence}
\MLine{of any feeling of this kind\MDots{4}}{}
\MLine{(\emph{illegible}) trust\ldots{} but it was}{}
\MLine{very (\emph{illegible})\Fn{There is an inkblot on the word; the last two letters, \emph{ée}, are clearly visible.}\MDots{5}}{you}
\MLine{saw me looking sad}{z asked}
\MLine{why; I told you that}{}
\MLine{I had troubles; that I had been made to}{}
\MLine{feel them. I thought you would take}{}
\MLine{it as anyone would in whose}{}
\MLine{hearing one lets a word drop}{}
\MLine{to (\emph{illegible})}{one is}
\MLine{not}{}
\MLine{the calm of my thoughts leaves me}{}
\MLine{free to judge with a good deal}{}
\MLine{of thought the people I see}{}
\MLine{regularly; that is why}{}
\MLine{I rarely regret having been}{}
\MLine{\emph{mistaken} or having let myself be influenced about them.}{}
\MLine{I do not agree with you about}{}
\MLine{the (\emph{illegible})}{more than}
\MLine{the (?)}{demand}
\MLine{nor oneself}{thank you}
\MLine{sincerely for all \emph{those} to which you}{}
\MLine{may be kind enough to stoop for my}{}
\MLine{sake.}{}
\end{MQuote}

I have collated the manuscript with the printed text: there is hardly any point in mentioning a few quite insignificant changes in notation that go back to Liouville, or in saying that Galois wrote \emph{bulletin ferussac} and not Bulletin de Férussac, or again in pointing out that on page \RefP{29}{29} of the \emph{Œuvres}, line 24, “equation” has been substituted for “reduction,” the word the sense plainly calls for and the one we read in the manuscript and in Liouville’s text. The most interesting point is that Galois writes Legendre’s theorem \NFolio{M}{5}(page \RefP{30}{30}, line 31),
\[FE'+EF'-FF'=\frac{\pi}{2},\]
not in the form just given but as follows:
\[E'F''-E''F'=\frac{\pi}{2}\sqrt{-1}.\]

\PaperStart{15}{2}{The memoir on the conditions for solvability by radicals}
\PTitle{Memoir on the Conditions for Solvability by Radicals}{}{(pages \RefP{33}{33}–50)\Fn{I had at my disposal Galois’s manuscript, Chevalier’s copy, and a printer’s proof corrected in Liouville’s hand, though it does not show all the changes made to the notes; I shall have occasion to speak of this printer’s proof several times.}.}

In the few introductory lines of the Memoir on the Conditions for the Solvability of Equations by Radicals, which Galois had crossed out (very lightly, in fact) and Chevalier rightly kept, Galois says the memoir is an \emph{extract} from a work he had submitted to the Academy \emph{a year} earlier. Galois’s manuscript is not an \emph{extract}; it is the very text that was submitted to the Academy. Chevalier had pointed this out in a note (page \RefP{33}{33} of the \emph{Œuvres}, note 2) that read as follows:

\begin{MQuote}
I thought it best to put the preface that follows at the head of this memoir, although I found it crossed out in the manuscript. This manuscript is the very one the author submitted to the Academy.
\end{MQuote}

The last sentence of this note, which appears in Chevalier’s copy and in the printer’s proof I mentioned, disappeared from the final text. Did Liouville mean to remove the slight contradiction between the text and the note? Did he think he should defer to Galois’s wishes, since Galois seems to have wanted it kept quiet that this memoir was the very one he had submitted to the Academy? Or did he himself think that, out of consideration for the Academy, \NFolio{M}{6}it was better that this should not be known? In truth, the answers to these questions matter very little, no more than the slight inaccuracy of the word \emph{extract}. What matters much more is that the text of Galois’s memoir was not lost, as the preceding one had been, and that it could be returned to the author, who made several revisions; these can usually be distinguished by the handwriting. Chevalier’s conjecture that “Galois reread his memoir to correct it before going to the dueling ground” (note on page \RefP{40}{40}) is quite plausible.

The first page of the cover, which survives, is very dirty, ink-stained, and covered on recto and verso, in every direction, with scribbles and bits of calculation in ink or pencil. Some of the formulas suggest that Galois had some point in the theory of elliptic functions in mind when he wrote them down; others concern a recurrent sequence.

At the top right of the recto we read (in Liouville’s hand) “Report of July 4, 1831”; then, as a heading, in a hand that could probably be identified:

\begin{MQuote}
\MLine{Messrs. Lacroix}{}
\MLine{\hspace*{2.2em}Poisson}{}
\MLine{commissioners}{}
\MLine{\hspace*{2.2em}January 17, 1831}{}
\end{MQuote}

\noindent All of this is followed by a signature flourish; opposite Poisson’s name is the word \emph{seen}, in large handwriting, no doubt Poisson’s.

On the verso, among stains and calculations, Galois wrote

\begin{MQuote}
Oh! cherubs.
\end{MQuote}

We may well suppose that it is Messrs. Lacroix and Poisson he is addressing here.

The manuscript runs to eleven pages ($38\times25$); the margin takes up half of each page. It contains several notes and additions, some of which may go back to the first draft, while others were no doubt added by Galois when he went over his work for the last time. The one Chevalier pointed out certainly belongs to the latter: the tragic “I have no time.”

\NFolio{M}{7}In the margin of the second page we find these four names:

\begin{MQuote}
\MLine{V. Delaunay}{}
\MLine{N. Lebon}{}
\MLine{$\left\{\begin{aligned}&\text{F. Gervais}\\&\text{A. Chevalier}\end{aligned}\right.$}{}
\end{MQuote}

\noindent and a list of eleven names, carefully crossed out.

I must point out in passing the omission, on page \RefP{34}{34} of the \emph{Œuvres}, of two lines that appear in the manuscript and in Liouville’s text; they should end the next-to-last paragraph:

\begin{MQuote}
\noindent \ldots{}, in general, by a rational quantity, one that can be expressed as a rational function of the coefficients of the given equation.
\end{MQuote}

In the margin of the third page of the manuscript, opposite Lemma III (page \RefP{36}{36}), is the following note in pencil:

\begin{MQuote}
The proof of this lemma is not sufficient; but the lemma is true, by no. 100 of Lagrange’s memoir, Berlin, 1775.
\end{MQuote}

Below it, Galois wrote:

\begin{MQuote}
We have transcribed word for word the proof we gave of this lemma in a memoir submitted in 1830. As a historical document we append the following note, which Mr. Poisson thought fit to attach to it.

Let the reader judge.
\end{MQuote}

Then, farther down:

\begin{MQuote}
Author’s note.
\end{MQuote}

Galois evidently wanted Poisson’s note\Fn{Thanks to the kindness of Mme de Blignières, I was able to compare the handwriting of this note with Poisson’s in a letter to Liouville; no doubt can remain.} and his own comment to be published. Indeed, both Poisson’s and Galois’s notes appear in Chevalier’s copy and in the printer’s proof. Liouville omitted them in the end, for obvious reasons.

The note on page \RefP{37}{37} of the \emph{Œuvres} is opposite Lemma IV and seems to be in a different ink from the text; but I am by no means certain it was added at the last \NFolio{M}{8}minute. I believe Galois must have hurriedly revised and expanded the proof of Lemma IV at that last moment. It probably ran to only four or five lines in the original text; it is now written partly in the margin, partly in the blank space left at the foot of the page, in a cramped, nervous hand. In any case, a crossed-out insult in the same ink as the “cherubs” on the cover leaves little doubt how impatient this passage made its author.

The note on page \RefP{38}{38} of the \emph{Œuvres} is in the margin, opposite Proposition I. It is followed, with the instruction “move to the definitions,” by the passage printed on pages \RefP{35}{35} and \RefP{36}{36}, from line 22 (A substitution is\ldots{}) to line 3 (the substitution $ST$); this passage is opposite the text printed from the middle of page \RefP{38}{38} to the middle of page \RefP{39}{39}.

In the margin of the next (fifth) page of the manuscript, Scholium II\Fn{The numbers I and II of the scholia (pp. \RefP{39}{39} and \RefP{40}{40}) are not in the manuscript.} (page \RefP{40}{40}) is immediately preceded by these remarks, which are crossed out:

\begin{MQuote}
What characterizes a group. We can start from any one of the permutations of the group.
\end{MQuote}

It was probably after writing and crossing out these lines that Galois decided to write the passage marked “move to the definitions.” A little farther down is the note “\ldots{} I have no time,” then five crossed-out lines, which, however, are in a calm hand and may go back to the first draft. Here they are:

\begin{MQuote}
For if we eliminate $r$ from $f(V,r)=0$ and $Fr=0$, $F(r)$ being of prime degree $p$, only one of two things can happen: either the result of the elimination is of the same degree in $V$ as $f(V,r)$, or its degree is $p$ times as great.
\end{MQuote}

This crossed-out passage must obviously be read alongside the remarks in the first paragraph of the note on page \RefP{40}{40}. These remarks are Liouville’s; Chevalier’s note read as follows:

\begin{MQuote}
Opposite the proof of this theorem I found the following in the manuscript

“There is something\ldots{}”
\end{MQuote}

\NFolio{M}{9}That is how it appears in the printer’s proof. The first six lines of the note on page \RefP{40}{40} are therefore Liouville’s.

In any case, this part (Proposition II) of Galois’s text plainly troubled Liouville: at one point he thought it best to return to Galois’s original hypothesis ($p$ prime) and clear up the proof completely in that case, in a note that I think I should transcribe, not because it can teach the reader anything, but because it seems to me a touching trace of the care and scruples Liouville brought to his edition. The reference to it would be at line 20 of page \RefP{40}{40} of the \emph{Œuvres}:

\begin{MQuote}
This deserves to be explained in some detail.

Let $\psi(V)=0$ denote the equation the author speaks of, and let $f(V,r)$, $f_1(V,r)$, \ldots, $f_{i-1}(V,r)$ be the irreducible factors into which $\psi(V)$ can be decomposed by adjoining $r$, so that
\[\psi(V)=f(V,r)f_1(V,r)\ldots f_{i-1}(V,r).\]

Since $r$ is a root of an irreducible equation, we may replace $r$ on the right-hand side by $r'$, $r''$, \ldots, $r^{(p-1)}$. Thus $\psi(V)^p$ is the product of the following $i$ quantities,
\[\begin{array}{lll}f(V,r)&f(V,r')\ldots&f(V,r^{(p-1)})\\f_1(V,r)&f_1(V,r')\ldots&f_1(V,r^{(p-1)})\\f_{i-1}(V,r)&f_{i-1}(V,r')\ldots&f_{i-1}(V,r^{(p-1)}),\end{array}\]
each of which, being symmetric in $r$, $r'$, \ldots, $r^{(p-1)}$ and therefore expressible as a rational function of $V$ without any adjunction, must divide $\psi(V)^p$ and so reduce to a power of the polynomial $\psi(V)$, which no longer factors when the auxiliary quantities $r$, $r'$, etc., are not adjoined. I add that the degree of the power is the same in every case. For the equations $f(V,r)=0$, $f_1(V,r)=0$, \ldots, $f_{i-1}(V,r)=0$, which are derived from $\psi(V)=0$ and whose roots are rational functions of one another, must be of the same degree. So, setting
\[f(V,r)f(V,r')\ldots f(V,r^{(p-1)})=\psi(V)^\mu,\]
we conclude that $p=i\mu$. But $p$ is prime and $i>1$; so $i=p$, hence $\mu=1$, and finally
\[\psi(V)=f(V,r)f(V,r')\ldots f(V,r^{(p-1)}).\]
That is what we had to prove.

\MRight{(J. \textsc{Liouville}.)}
\end{MQuote}

\NFolio{M}{10}In writing this note Liouville was surely following the precept of being “transcendentally clear” that he recalled in the prefatory notice to Galois’s \emph{Œuvres mathématiques}. After thinking it over further, he saw that Proposition II did not require the number $p$ to be prime, and he carefully recorded the essential differences between the author’s two successive versions. That he drew back from the explanations needed to give Galois’s thought all the clarity it called for does no harm today.

On page \RefP{41}{41} of the \emph{Œuvres}, the letters $\mu$, $\nu$ replace the letters $p$, $n$ that Galois used; a similar change was made in the letter to Chevalier. These small changes, meant to prevent possible confusion, are Liouville’s: the letters $p$, $n$ are still in the printer’s proof.

Lines 7, 8, and 9 of the same page are a marginal addition, though it does not seem to have been made at the last minute. This addition is followed by the new version of Proposition III, dated 1832, to which attention is drawn in the note at the foot of the page we are discussing. Here too Liouville intervened; Chevalier’s note read as follows:

\begin{MQuote}
In Galois’s manuscript the statement of the theorem we have just read is in the margin, opposite the proof he had written at first. That proof has been carefully erased; the statement above bears the date 1832, and the way it is written shows that the author was in a great hurry. This confirms what I asserted in the preceding note.
\end{MQuote}

It was Liouville, then, who deciphered and inserted the original text of Proposition III.

The sentence (For this it is enough \ldots{} partial groups), placed in parentheses at the bottom of page \RefP{43}{43} of the \emph{Œuvres} and at the top of page \RefP{44}{44}, is a marginal note.

On page \RefP{46}{46}, line 24, Galois simply wrote “\emph{Journal de l'École}, XVII”.

Among Galois’s manuscripts is a (double) sheet that is a sort of draft of Proposition V; much of this draft made its way into the memoir\Fn{I do not think publishing this draft would be of any interest.}.

\NFolio{M}{11}Before discussing the manuscript that contains the fragment printed in the last pages of the \emph{Œuvres}, I must say a word about a loose sheet\Fn{It was Mr. P. Dupuy who drew my attention to this sheet. A few other scraps shed a little light on the course of Galois’s ideas; they will be published in a second article.}, partly torn, which, judging by the size of the paper, the color of the ink, and the form of the handwriting, appears to have belonged to the notebook of which this manuscript was a part. It contains an earlier version of Proposition I and its proof, which seems to have been written at the very moment when Galois found the proof. The statement of the fundamental proposition is almost word for word the same as in the Memoir on the Conditions for Solvability; then come sixteen crossed-out lines, which I reproduce:

\begin{MQuote}
Let us first consider a special case. Suppose that the given equation has no rational divisor and that all its roots can be deduced rationally from any one of them. The proposition is then easy to prove.

For under our hypothesis every function of the roots can be expressed in terms of a single root and is of the form $\varphi x$, where $x$ is a root. Let
\[x\quad x_1=f_1x\quad x_2=f_2x\quad\ldots,\quad x_{m-1}=f_{m-1}x\]
be the $m$ roots. Let us write down the $m$ permutations:
\[\begin{array}{lllll}x&f_1x&f_2x&\ldots&f_{m-1}x\\x_1&f_1x_1&f_2x_1&\ldots&f_{m-1}x_1\\x_2&f_1x_2&f_2x_2&\ldots&f_{m-1}x_2\\\ldots&\ldots&\ldots&\ldots&\ldots\\x_{m-1}&f_1x_{m-1}&f_2x_{m-1}&\ldots&f_{m-1}x_{m-1}.\end{array}\]
\end{MQuote}

The rest of the proof followed, in some twelve lines that became lines 13–26 on page \RefP{39}{39} of the \emph{Œuvres}. You can make out quite clearly the $x$’s with the $V$’s of the final version written over them. These twelve lines, moreover, are marked off together by a stroke in the margin with the instruction \emph{move farther on}. Galois has changed his mind; he \emph{now} finds it unnecessary to stop at the special case. But it seems this special case was at first \NFolio{M}{12}necessary to him, for the twelve lines I have just mentioned are followed by these:

\begin{MQuote}
The theorem is therefore proved under the special hypothesis we laid down.

Let us return to the general case.
\end{MQuote}

These three lines are crossed out with special care; Galois has the general proof, in its simple and final form; he is happy; he hatches over the sixteen lines and then the three lines that he no longer needs. Then comes the proof proper, the last two lines of page \RefP{38}{38} of the \emph{Œuvres} and the beginning of page \RefP{39}{39}, as far as “I say that this group of permutations has the stated property”. Then the half-torn instruction in the margin, \emph{put the part left out here}, and lines 24 and 25 of page \RefP{39}{39} of the \emph{Œuvres}.

Does it not seem as though we are witnessing a decisive moment in the development of Galois’s thought? It is more moving still to read the lines at the bottom of the sheet, covered with crossings-out and overwriting, where the proper name has vanished into a hole made by a stain and by wear:

\begin{MQuote}
I should point out that I first proved the theorem in another way, without thinking of using this very simple property of equations, a property I regarded as a consequence of the theorem. It was reading a memoir \hspace{4em} that suggested to me
\end{MQuote}

The end of the line cannot be made out. After \emph{suggested} there are crossed-out words one above the other, perhaps \emph{this} with \emph{the thought} above it; then, in the most worn part of the paper, \emph{assertion} or \emph{analysis}, or something else; and finally, farther down, I think I read \emph{that I must}. As for the proper name, the few strokes left beside the hole do not bear out the supposition that comes to mind at once (page \RefP{37}{37}, line 11), that the name is Abel’s.

In the margin of this curious sheet there are also a few half-erased formulas that plainly correspond to Lemmas II and III.

\PaperStart{16}{2}{The fragment “On primitive equations that are solvable by radicals”}
\NFolio{M}{13}\PTitle{On Primitive Equations That Are Solvable by Radicals}{We have the manuscript of this fragment and Chevalier’s copy.}{(pages \RefP{51}{51}–61).}

After the short introduction crossed out by Galois and reproduced by Chevalier, the manuscript of the “Memoir on the Conditions for the Solvability of Equations by Radicals” bears the words “1st Memoir”; the fragment “On Primitive Equations That Are Solvable by Radicals,” written on smaller paper ($35\times22$), starts halfway down a page. The top half of this page contains twenty lines by Galois that are crossed out and that I reproduce below; in the margin, opposite the last line, which is followed by a long horizontal stroke, stand the words “end of the Memoir,” written by Galois himself, if I am not mistaken. Below the stroke is the title of the fragment, and opposite it the words “Second Memoir”: this fragment, or second memoir, opens with the words:

\begin{MQuote}
Let us now return to our subject and
\end{MQuote}

\noindent which Chevalier omitted. Here is the beginning of the page, which, I repeat, is crossed out in the manuscript:

\begin{MQuote}
\noindent be represented by
\[\varphi_1x,\quad\varphi_2(x),\quad\varphi_3(x)\quad\ldots\quad\varphi_{n-1}(x),\]
I say that, $P$ and $p$ being arbitrary numbers, we have
\[\begin{gathered}(P-p)(P-\varphi_1p)(P-\varphi_2p)(P-\varphi_3p)\ldots(P-\varphi_{n-1}p)\equiv F(P)\\\pmod{Fp}.\end{gathered}\]

Proof: It follows from the hypothesis that by integral and rational operations we can deduce from the equation
\[Fx=0\]
this one:
\[(P-x)(P-\varphi_1x)(P-\varphi_2x)\ldots(P-\varphi_{n-1}x)=F(P),\]
whatever $P$ may be.

\NFolio{M}{14}Now obviously we have
\[Fp=0\pmod{Fp}.\]

So, substituting congruences for equalities, we get the stated theorem.

\textsc{Corollary}: \emph{Let $Fx=\frac{x^\nu-1}{x-1}$, with $\nu$ prime. Then we have $\varphi_1x=x^2$, $\varphi_2x=x^3$, \ldots{} So in general, if $\nu$ is a prime number, we have}
\[(P-p)(P-p^2)(P-p^3)\ldots(P-p^{\nu-1})=\frac{P^\nu-1}{P-1}\quad\left(\text{mod.}\ \frac{p^\nu-1}{p-1}\right).\]

Finally, if we set $P=p^\nu$, we have the following theorem:
\[(p^\nu-p)(p^\nu-p^2)(p^\nu-p^3)\ldots(p^\nu-p^{\nu-1})=\nu\quad\left(\text{mod}\ \frac{p^\nu-1}{p-1}\right),\]
with $\nu$ prime.
\end{MQuote}

A few fragments to be published later seem to belong to the same line of thought.

The manuscript of the fragment on \emph{Primitive Equations}\ldots{} runs to ten pages. There is no reason here to think the marginal additions were not made at about the same time as the text; I list them nonetheless:

Page \RefP{53}{53} of the \emph{Œuvres}, lines 19 and 20: “replacing\ldots{} indices”.

Page \RefP{57}{57}: from line 5 to line 18.

Page \RefP{59}{59}, line 21, from “and from this\ldots{}” onward, and lines 22 and 23.

Here are the observations that come from comparing the printed text with Galois’s and Chevalier’s manuscripts.

Liouville printed the indices as Galois had set them out, for example,
\[a_{\substack{k\\1}.\substack{k\\2}},\]
to denote a letter $a$ whose indices are
\[\begin{matrix}k\\1\end{matrix}\quad\text{and}\quad\begin{matrix}k\\2\end{matrix};\]
and \NFolio{M}{15}in the \emph{Œuvres} the notation adopted is more in keeping with current usage:
\[a_{k_1,k_2}.\]

Page \RefP{52}{52} of the \emph{Œuvres}, line 4: in place of “first” the manuscript has 1\textsuperscript{o}; the correction is Liouville’s.

Page \RefP{53}{53}, line 9, read
\[a_{k_1,k_2,\ldots,k_\mu}\quad\text{and not}\quad a_{k_1,k_3,k_3,\ldots,k_\mu}.\]

Page \RefP{53}{53}, line 14, read
\[a_{\varphi(k_1),\psi(k_2),\chi(k_3),\ldots,\sigma(k_\mu)}\quad\text{and not}\quad a_{\varphi(k_1),\psi(k)_2,\chi(k_3),\ldots,\sigma(k_\mu)}.\]

Page \RefP{54}{54}, line 12, read
\[a_{mk_1+n,k_2}\quad\text{and not}\quad a_{mk_1+nk_2}.\]

On page \RefP{55}{55}, line 3, the misprint is
\[a_{m_1k_1+n_1k+\alpha_1m_2k_1+n_2k_2+\alpha_2};\]
according to the text of Galois, Chevalier, and Liouville it should be
\[a_{m_1k_1+n_1k_2+\alpha_1,m_2k_1+n_2k_1+\alpha_2};\]
if I am not mistaken, it should read
\[a_{m_1k_1+n_1k_2+\alpha_1,m_2k_1+n_2k_2+\alpha_2}\]
(\emph{see} page \RefP{56}{56}, line 25).

Page \RefP{57}{57}, line 3: the word “is” is missing from Galois’s text.

Page \RefP{57}{57}, line 16: Galois wrote
\[<2\text{ and is therefore }0\text{ or }1\]
and not
\[<2\text{ and therefore turns out to be }0\text{ or }1.\]

Chevalier made this correction and the preceding one.

Page \RefP{58}{58}, line 28: the printed text correctly gives
\[b_{m_1k_1+n_1k_2,m_2k_1+n_2k_2},\]
fixing a mistake made by Chevalier and repeated by Liouville. Chevalier wrote $m_1$ in place of $n_1$. There is some overwriting in Galois’s manuscript, to be sure, but the reading is not in doubt.

\PaperStart{17}{2}{The fragments A, B, C, D, E, F, G}
\NFolio{M}{16}Here are some remarks on pieces A, B, C, D, and E, which the reader will find below.

A. The fragment of the \emph{Preliminary Discourse} is written on both sides of a single sheet. The hand is firm, swift, almost joyful; crossings-out abound; it is a first draft. In the margin, two inkblots that Galois surely made when he blotted out the word Evariste, which he had just written over a woman’s given name. A monogram made up of the letters E S, rather elegantly intertwined, occurs twice. In fact, Galois liked to write his first and last names, no doubt following some train of thought: at the end of piece E I counted a dozen \emph{Evariste}s written in every direction. There were also \emph{Eva}, \emph{Evar}\ldots{}, several \emph{E}s, three \emph{Galois}\ldots{}

Chevalier copied the fragment. In addition to the note we shall read farther on, his copy has the following entry at the top left, which he crossed out:

\begin{MQuote}
Preliminary discourse written in September 1830.
\end{MQuote}

B. Piece B, which is in two pieces, is the top of a (double) sheet that, judging by its width, is about the same size as the paper on which the letter to Chevalier is written. The bottom is torn away. The words \emph{editor’s note} are in Galois’s hand. The note is on a detached piece that contains part of the last three lines of the crossed-out passage I reproduced; it fits the last page perfectly. The piece bears no date; I think, as Mr. Dupuy suggests, that it was written in Sainte-Pélagie prison.

The information it gives should be set beside the following, which I find on a torn sheet:

\begin{MQuote}
1st Memoir on the conditions for equations to be solvable by radicals

\MCenter{(January 1830)}

2nd Memoir on the same subject

\MCenter{(June 1830)}

Memoir on the modular equations of elliptic functions

\MCenter{(February 1832)}

\NFolio{M}{17}Memoir on functions of the form $\int X\,dx$, where $X$ is any algebraic function

\MCenter{(September 1831).}
\end{MQuote}

On the other side of the same sheet are these sentences:

\begin{MQuote}
It is now a commonplace truth that general equations of degree higher than the 4th cannot be solved by radicals, that is, their roots cannot be expressed by functions of the coefficients containing no irrational quantities other than radicals.

This truth has become common knowledge, in a sense by hearsay, though most mathematicians do not know the proofs presented by Ruffini, Abel, etc., a proof based on the fact that such a solution is already impossible in the fifth degree.

At first sight it seems that this is where the \hspace{4em} of solving by radicals ends.
\end{MQuote}

What followed has been torn away.

The rest of this sheet contains calculations, some of them numerical, others relating to the modular equation for $n=3$, to attempts at continued fraction expansions, and so on.

C. Piece C survives complete, in two copies, in Galois’s hand and in Chevalier’s. After reading and rereading it, I decided to publish only an extract, the end, a little less than half. I became convinced that when Galois wrote the first pages he was not himself: the poor boy was in prison; he had a fever, or was still under the influence of the drinks his fellow prisoners sometimes forced him to swallow. In these pages, which are of no scientific interest, the continual irony wearies by its sadness; the insults to Poisson, to the examiners at the École Polytechnique, and to the entire Institute are direct and atrocious. Some of the allusions are obscure and meant to wound; the rather heavy jokes go on in a wearisome, morbid way. In places the handwriting is so disordered, so heavily overwritten, that even Chevalier himself seems not to have been able to read all of it; there are notes he chose not to reproduce in his copy. What we see is less the mental suffering than the physical suffering that \NFolio{M}{18}compounds it. I believe that our curiosity about genius does not excuse us from all delicacy, and I did not want to force on the reader the sight of this pain driven beyond endurance. They know from Mr. Dupuy’s work about Galois’s life, his fervor, his torments, and will not be surprised that he complained. Toward the middle of the preface the thought grows calmer; it is mathematics now; serenity returns.

D. E. F. Although these three pieces are only loosely connected with the subject of the preceding pages, I publish them here.

Fragments D and E are written on a single sheet ($31,5\times20$), roughly the same size as the paper of the letter to Chevalier; in Chevalier’s copy they follow each other, separated by several lines of dots. They must clearly have belonged to a single whole, and Chevalier put the following note at the beginning:

\begin{MQuote}
I put here a few notes collected from Galois’s papers. They concern a series of articles on the progress of pure analysis that he wanted to publish in a scientific journal.

\MRight{(A. \textsc{Ch}.)}
\end{MQuote}

In Galois’s manuscript, piece D takes up a large page; then, with the sheet folded, piece E takes up a (small) page and a half. The manuscript is full of crossings-out, overwriting, pen drawings, and inkblots; some passages, as the reader will see, would need touching up or finishing. The very difficulty of reading it led me to date the manuscript approximately. As I examined it through a magnifying glass, I caught sight of some words written upside down, and on turning the sheet around I could make out these words, whose arrangement seems to show that Galois had no taste for mental arithmetic:

\MLine[5.4em]{Thursday}{March 29}
\MLine[5.4em]{Sunday}{1}
\MLine[5.4em]{Monday}{April 2}
\MLine[5.4em]{Tuesday}{3}
\MLine[5.4em]{Thursday}{}
\MLine[5.4em]{Friday.}{}

April 1, 1832, fell on a Sunday, so there can be no doubt, since Galois died on May 30, 1832.

\NFolio{M}{19}Fragment F stands at the head of a sheet covered in calculations and pen drawings; in substance it belongs with pieces D and E.

G. Finally, the strange fragment G is on a torn sheet; there is nothing to give me even an approximate date for it.

\MRight{\textsc{J. Tannery}.}

\Division{UNPUBLISHED PAPERS\\[3pt] {\small OF}\\[3pt] ÉVARISTE GALOIS.}{\NFolio{M}{21}}
\PaperStart{18}{2}{A. Preliminary discourse}
\MMark{}{A}{}

\PTitle{Preliminary Discourse}{What follows is a fragment of the preliminary discourse Galois meant to put at the head of the memoir on the theory of equations he had decided to publish. This plan, formed in September 1830, was not [carried] through; obstacles of every kind stood in its way.\par{\raggedleft (\emph{Note by Auguste Chevalier.})\hspace*{9mm}\par}}{}

The memoir that follows was sent to the Academy of Sciences in Paris about seven months ago and misplaced by the commissioners who were to examine it. This work has therefore gained no authority that might get people to read it, and that was not the least of the reasons that held the author back from publishing it. If he has decided to do so, it is for fear that more skillful mathematicians, by taking over the same ground, might deprive him of the fruits of long labor.

The aim we set ourselves is to find criteria for the solvability of equations by radicals. We can say that no subject in pure analysis is more obscure, or perhaps more isolated from all the rest. The novelty of the subject has required us to use new terms, new symbols. We have no doubt that this inconvenience will put off the reader at the very first steps; they scarcely forgive even the authors they trust entirely for speaking to them in a new language. But in the end we had to do what the subject requires, and its importance surely merits some attention.

\NFolio{M}{22}Given an algebraic equation with arbitrary coefficients, numerical or literal, to tell whether its roots can be expressed in radicals: that is the question to which we offer a complete solution.

Now if you give me an equation you have chosen as you please and want to know whether or not it is solvable by radicals, there is nothing for me to do but show you how to answer your question, without wanting either to do it myself or to ask anyone else to do it. In a word, the calculations cannot be done.

It would seem from this that nothing is to be gained from the solution we propose.

And indeed it would be so if the question usually arose in this form. But most of the time, in applications of algebraic analysis, we are led to equations whose properties we know in advance: properties that will always make it easy to answer the question by the rules we shall set out. For with equations of this kind there is a certain order of metaphysical considerations that hover above all the calculations and often make them unnecessary. I will mention, for example, the equations that give the division of elliptic functions and that the celebrated Abel solved. It is certainly not from their numerical form that he got there. What makes this theory both beautiful and difficult is that we must constantly show how the calculations would go and foresee their results, without ever being able to carry them out. I will also mention the modular equations.

\PaperStart{19}{2}{B. Two memoirs on pure analysis, followed by a dissertation on the classification of problems, by Évariste Galois}
\MMark{\NFolio{M}{23}}{B}{}

\MCenter{[First page.]}

\PTitle{Two Memoirs on Pure Analysis Followed by a Dissertation on the Classification of Problems by Évariste Galois}{}{}

\MCenter{[Second page.]}

\MCenter{\emph{Table of contents.}}

\begin{MQuote}
Memoir on the conditions for an equation to be solvable by radicals.

Memoir on functions of the form $\int X\,dx$, where $X$ is a function of $x$.

Dissertation on the classification of mathematical problems and on the nature of transcendental quantities and functions.
\end{MQuote}

\MCenter{[Third page\Fn{This list is on the right; on the left is another list of much the same names. All those names are crossed out except Sturm, Richard, and one other I could not decipher. Among the names on this first list that do not appear on the second, I can make out:\par{\centering Blanchet, Leroy, Poullet de l'Isle, Francœur.\par}}.]}

\begin{MQuote}
\MLine{Ampère}{}
\MLine{Cauchy}{}
\MLine{Gauss}{}
\MLine{Hachette}{}
\MLine{Jacobi}{}
\MLine{Lacroix}{}
\MLine{Legendre}{}
\MLine{Poinsot}{}
\MLine{Poisson}{}
\MLine{Sturm}{}
\MLine{Vernier}{}
\MLine{Richard}{}
\MLine{Bulletin des Sciences}{}
\MLine{École normale}{}
\MLine{École Polytechnique}{}
\MLine{Institute.}{}
\end{MQuote}

\MCenter{\NFolio{M}{24}[Fourth page.]}

\textsc{Abel} seems to be the author who devoted the most attention to this theory. As we know, after thinking he had found how to solve (general) equations of the fifth degree\Fn{The author made the same mistake in 1828 (he was sixteen). It is not the only striking likeness between the Norwegian mathematician who died of hunger and the French mathematician condemned to live or die, whichever you like, behind prison bars.\par{\raggedleft (\emph{Editor’s note.})\hspace*{9mm}\par}}, this mathematician proved that no such solution is possible. But in the German memoir published for this purpose, the impossibility in question is proved only by reasoning about the degree of the auxiliary equations, and at the time of that publication Abel certainly did not know the particular circumstances of solution by radicals. I have mentioned this memoir, then, only to declare that it has nothing to do with my theory.

[\emph{Crossed-out passage}: Later, in a private letter to Mr. Legendre, Abel announced that he had had the good fortune to discover a rule for telling whether an equation is [or was] solvable by radicals; but his untimely death deprived science of the work he had promised in that letter, and it was no less necessary to give a solution to this problem, a solution it pains me very much to have, since I owe it to one of the greatest losses science will have (?) suffered.

In any case, I could easily prove that I did not even know Abel’s name when I presented my first investigations on the theory of equations to the Institute, and that Abel’s solution could not have appeared before mine.]

\PaperStart{20}{2}{C. Two memoirs on pure analysis, by E. Galois}
\MMark{\NFolio{M}{25}}{C}{}

\PTitle{Two Memoirs on Pure Analysis by E. Galois}{}{}

\MHead{\emph{Preface.}}

\MRight{This is a book written in good faith.}

\MRight{\textsc{Montaigne}.}

\Dotted

\Dotted

At first algebraic calculations were hardly necessary to the progress of mathematics; very simple theorems gained scarcely anything from being translated into the language of analysis. It was not really until Euler that this briefer language became indispensable to the new scope that great mathematician gave to science. Since Euler, calculations have become more and more necessary and also\Fn{I follow Chevalier’s text; there is an illegible word in Galois’s manuscript.} more and more difficult, as they have been applied to more advanced subjects of science. By the beginning of this century the algorithm had already grown so complicated that no further progress by this means was possible without the elegance modern mathematicians have had to bring to their investigations, and that lets the mind grasp a great number of operations quickly and at a single glance.

It is obvious that elegance, so praised and so rightly praised, has no other purpose.

So from the well-established fact that the efforts of the most advanced mathematicians are directed toward elegance, we can conclude with certainty that it is becoming more and more necessary to grasp several operations at once, because the mind no longer has time to stop over details.

Now I believe that the simplifications brought about by elegance in calculation (intellectual simplifications, of course; there are no material ones) have their limit. I believe the time will come when \NFolio{M}{26}the algebraic transformations foreseen in analysts’ speculations will no longer find either the time or the space to be carried out, to the point where we shall have to be content to have foreseen them. I do not mean that without this help there is nothing new left for analysis; but I believe that one day, without it, everything would be exhausted.

Jump over the calculations with both feet; group the operations, sort them by their difficulty and not by their form: that, as I see it, is the mission of the mathematicians to come; that is the road I have taken in this work.

The opinion I am putting forward here must not be confused with the way some people make a show of avoiding every kind of calculation, turning into very long sentences what algebra expresses very briefly, and so adding to the length of the operations the long-windedness of a language that was not made to express them. These people are a hundred years behind.

Nothing of the kind here\Fn{Chevalier omitted the sentence “Nothing of the kind here” in his copy and put this paragraph before the preceding one. That is in fact where it stands in Galois’s text; but for one thing the words “Nothing of the kind here” are not crossed out at all in the manuscript; on the contrary, they were added between the lines. For another, they are preceded by an asterisk followed by a stroke (rather faint) whose end no doubt shows where the paragraph is meant to go. In that place the words Chevalier omitted make perfect sense; they make none if the second paragraph is left before the first. That is evidently why Chevalier omitted them.}; here we do the analysis of analysis. Here the most advanced calculations [elliptic functions\Fn{It is well known that the second memoir is lost; there survives, however, a piece (undated) in which Galois deals with the division of the argument in elliptic functions, and whose contents fit what the text says rather well. So we may suppose that this piece could have fitted into the whole work Galois meant to publish. It will be published in a second article.}] carried out so far are considered as special cases, which it was useful, indispensable, to treat, but which it would be disastrous not to leave behind for broader investigations. It will be time to carry out the calculations foreseen by this higher analysis and classified according to their difficulty, but not specified in their form, when the particular nature of a question calls for them.

The general thesis I am putting forward cannot be properly understood \NFolio{M}{27}until you read my work attentively, for it is an application of that thesis: not that the theoretical point of view came before the application, but when my book was finished I asked myself what made it so strange to most readers, and looking inward I thought I saw this tendency of my mind to avoid calculations in the subjects I was dealing with, and what is more, I saw an insurmountable difficulty for anyone who might want to carry them out in general in the subjects I have treated.

You must expect that in treating such new subjects and venturing along so unusual a path I often met with difficulties I could not overcome. So in these two memoirs, especially the second, which is the more recent, you will often find the words “I do not know.” The class of readers I spoke of at the beginning\Fn{Here is the sentence Galois is referring to:\par “I have said all that precedes to prove that I knowingly expose myself to the mockery of fools.”} will be sure to find something to laugh at. The trouble is that, unfortunately, people have no idea that the most precious book by the most learned scholar would be the one that said everything its author does not know; people have no idea that an author never harms\Fn{Chevalier’s text; only the letter $n$ can be made out; the rest of the word is a hole.} readers so much as by hiding a difficulty. When competition, that is, selfishness, no longer reigns in the sciences, when people join together to study, then instead of sending sealed packets to the academies, they will hurry to publish the slightest observations, so long as they are new, and add “I do not know the rest.”

\MRight{From Sainte-Pélagie, December 1831}

\MRight{\textsc{Evariste Galois}.}

\PaperStart{21}{2}{D. Mathematical sciences. Discussions on the progress of pure analysis}
\MMark{\NFolio{M}{28}}{D}{}

\PTitle{Mathematical Sciences. Discussions on the Progress of Pure Analysis}{}{}

Of all human knowledge, pure analysis, as everyone knows, is the most immaterial, the most eminently logical, the only branch that draws nothing from what the senses reveal. Many conclude from this that taken as a whole it is the most methodical and the best ordered. But that is wrong. Take any book on algebra, whether a textbook or a work of discovery, and you will see nothing but a confused heap of propositions whose regularity contrasts oddly with the disorder of the whole. It seems the ideas have already cost their author too much for the further trouble of tying them together, and that a mind exhausted by the conceptions on which the work rests cannot give birth to a single thought to govern them all.

And if you do come across a method, a connection, some order, all of it is false and artificial. These are divisions without a foundation, arbitrary groupings, an arrangement entirely a matter of convention. This defect, worse than the absence of any method, occurs above all in textbooks, most of them written by men who have no understanding of the science they teach.

All this will greatly astonish people outside the subject, who have generally taken the word Mathematical as synonymous with regular.

Yet we will be astonished if we reflect that here as elsewhere science is the work of the human\Fn{A barely legible word, omitted by Chevalier.} mind, which is meant to study rather than to know, to seek the truth rather than to find it. Indeed, we can imagine that a mind with the power to see at a single glance the whole of mathematical truth, not just the truths we know but all possible truths, could deduce them\Fn{One illegible word; I follow Chevalier’s text.} regularly and almost mechanically from a few \NFolio{M}{29}principles combined by uniform methods; then no more obstacles, no more of those difficulties that the scholar [encounters in their explorations\Fn{This is Chevalier’s text. The passage is illegible; I cannot read “encounters”; after “explorations,” which is doubtful, there are the words, doubtful too, “and which are often imaginary,” and these quite clear ones: “But then there is no role left for the scholar either.” Chevalier omitted what did not fit his text.}]. But that is not how things are; while\Fn{Chevalier wrote: “and the\ldots{}”.} the scholar’s task is harder and therefore finer, the course of science is less regular [:] science progresses through a succession of combinations in which chance plays not the least part; its life is that of brute matter and resembles that of minerals, which grow by juxtaposition. This applies not only to science as it comes out of the work of a succession of scholars, but also to the investigations of each one. Analysts can try all they like to hide it from themselves\Fn{I follow Chevalier’s text. Here, between the lines, there is a sentence the copyist passed over, despite its interest; unfortunately it is partly illegible. I can make out roughly the following:\par “immaterial as it [\emph{illegible}] analysis is no more in our power than other [\emph{illegible}].”}: they do not deduce, they combine, they compare\Fn{Another addition between the lines, omitted by Chevalier: “we must watch for it, probe it, coax it [the truth]”.}; when they reach the truth, they have stumbled on it, bumping into things left and right.

Textbooks must share this lack of a sure course with works of discovery whenever we have no better grasp of the subject they deal with\Fn{In the manuscript: “that it deals with”.}. So they could take a truly methodical form in only a very few subjects. To give them that form would take a deep understanding of analysis, and the uselessness of the undertaking puts off those who could bear its difficulty.

\PaperStart{22}{2}{E. It would be out of keeping}
\MMark{\NFolio{M}{30}}{E}{}

It would be out of keeping with the seriousness of this work to enter into such a contest with personal feelings of indulgence or animosity toward scholars. The author of the articles will avoid both pitfalls alike. If a painful past guards him against the first, a deep love of science, which makes him respect it in those who practice it, will safeguard his impartiality against the second.

It is painful in the sciences to do no more than criticize; we shall do so only when we have no choice at all. When our strength permits, after finding fault we shall point out what in our eyes would be better. This will often give us occasion to call the reader’s attention to the new ideas that have guided us in the study of analysis. We shall therefore take the liberty of putting these ideas before the reader in our first articles, so that we need not return to them.

On less abstract subjects, when dealing with works of art, it would be profoundly ridiculous to place one’s own works before a work of criticism. It would be to admit all too naively what is almost always true at bottom: that one takes oneself as the standard against which to judge the objects. But here it is not a question of execution; it is a question of the most abstract ideas that man can conceive. Here criticism and discussion become synonymous, and to discuss is to pit one’s ideas against those of others.

So in a few articles we shall set out the most general, the most philosophical part of investigations that a thousand circumstances have kept us from publishing sooner. We shall present these ideas on their own, without the clutter of examples and digressions in which analysts ordinarily drown their general conceptions. Above all we shall present them in good faith, pointing out plainly the road that brought us to them and the obstacles that stopped us. For we want the reader to know as much as we do about the subjects we shall have dealt with. When we have achieved that aim, we shall know we have done well, if not for the direct benefit to science, at least for the example we have set of a good faith not seen to this day.

\PaperStart{23}{2}{F. Here as in all the sciences}
\MMark{\NFolio{M}{31}}{F}{}

Here as in all the sciences, each age has, so to speak, its questions of the moment. There are live questions that hold the attention of the clearest minds at the same time, almost in spite of themselves and without [\emph{illegible}] having presided over this convergence. Often it seems that the same ideas come as a revelation to several people. If we look for the cause, it is easy to find it in the works of our predecessors, where these ideas are present without their authors knowing it.

Science has so far gained little from this coincidence so often observed in scholars’ investigations. Regrettable competition and degrading rivalry have been its chief fruits. Yet it is not hard to see in this fact the proof that scholars are no more made for isolation than anyone else, that they too belong to their age, and that sooner or later they will increase their strength tenfold by joining together. How much time would then be saved for science!

Many questions of a new kind are now occupying analysts. It is to discovering [a link between these questions that we\Fn{Crossed-out passage.}] shall apply ourselves

\PaperStart{24}{2}{G. Sciences; Hierarchy; Schools}
\MMark{\NFolio{M}{32}}{G}{}

\begin{MQuote}
\MRight{See everything, hear everything, let no idea slip.}

\MRight{September 29, 1831}
\end{MQuote}

\MHead{\textsc{Sciences.}}

\MHead{\textsc{Hierarchy. Schools}}

Hierarchy is a means even for those lower down.

Anyone who is not envious or who has ambition needs an artificial hierarchy to overcome envy or obstacles.

Until a man has said “Science is me,” he must have a name to set against those he is fighting. Otherwise his ambition will pass for envy.

Before you can be king, you must be an aristocrat. Machiavelli.

Intrigue is a game. If you deserve what you are after, you win everything. Otherwise you lose the game.

You fight the professors with the Institute, the Institute with the past, one past with another.

Here is Victor Hugo’s [\emph{illegible}]. Renaissance, Middle Ages, finally, me.

It is to this need to fight one man with another, one century with another, that we must attribute the literary or scientific reactions, which do not last long: Aristotle, Ptolemy, Descartes, Laplace.

[\emph{One illegible line.}]

This game wears out whoever plays it. A man with no devotion becomes an eclectic.

A man with an idea can choose between having, all his life, a colossal reputation as a learned man, or founding a school, keeping silent, and leaving a great name for posterity. The first happens if he puts his idea into practice without stating it, the second if he publishes it. There is a third way, a happy medium between the other two. It is to publish and to practice; then you are ridiculous.

\Division{UNPUBLISHED MATHEMATICAL WRITINGS.}{\NFolio{M}{33}}
\PaperStart{25}{2}{Description of the unpublished mathematical writings of Galois}
Apart from the few fragments to be found further on, Galois’s mathematical writings that Liouville did not publish include some fifty loose sheets\Fn{Three of these sheets contain text: one concerns the theory of transformation, another the \Example{65}addition theorem for the function sin am, deduced from the fundamental formula of spherical trigonometry, and the third the addition theorem for the function $\Pi(u, a)$.} full of calculations, most of them concerning the theory of elliptic functions and no doubt dating from a time when Galois was studying Jacobi’s memoirs\Fn{The papers Mme de Blignières gave me contain a draft in Liouville’s hand, covered with deletions and corrections, headed: Letter from Alfred Galois to Mr. Jacobi, November 17, 1847. Here is the letter:\par \textsc{Sir},\par I have the honor of sending you a copy of the first part of my brother’s Œuvres mathématiques and asking you to accept it as a mark of my respect.\par It appeared in Mr. Liouville’s journal almost a year ago, and if I did not send it to you sooner, it is because I kept hoping that any day I would be able to have the complete work delivered to you, though various circumstances have delayed its publication. At any rate, this first part contains the most important work my poor Évariste left, and we have hardly anything to add but a few fragments rescued from the disorder of his papers. Thus nothing has been found on the theory of elliptic and Abelian functions; all we can see is that he had studied your works thoroughly, pen in hand. As for the theory of equations, Mr. Liouville and other mathematicians I have consulted assure me that his memoir, so harshly rejected by Mr. Poisson, lays the foundations of a very fruitful doctrine and gives a first important application of it. “This work,” they tell me, “secures your brother a place forever in the history of mathematics.” Unfortunately, I know nothing of these matters, and I take pleasure in hearing such words: if your precious approval, which Évariste would have coveted above all else, were to confirm them, it would be a very great consolation to my mother and me; it would be a pledge of immortality for our Évariste, and I would believe that not all of my brother had gone into the grave. Etc., etc.}, four pages on first-order \NFolio{M}{34}partial differential equations, some calculations on Eulerian integrals, with the beginnings of a write-up\Fn{Putting
\[[m, n] = \int_0^1 (1-x)^{m-1} x^{n-1}\,dx,\]
Galois starts from the relation
\[[m+1, n] = \frac{m}{m+n}\,[m, n];\]
from it, writing $p$ for any positive integer, he deduces
\[[m, n] = \frac{[p, m]}{[p, m+n]}\,[m+p, n],\]
then
\[[m, n] = \lim_{p=\infty} \frac{[p, m]\times[p, n]}{[p, m+n]};\]
replacing $[p, n]$ by $\frac{1}{p^n}\int_0^p \left(1-\frac{x}{p}\right)^{p-1} x^{n-1}\,dx$ and passing to the limit, he gets
\[[m, n] = \frac{\Gamma m\,\Gamma n}{\Gamma(m+n)}.\]
\par He then establishes the relation
\[\int_0^1 \frac{x^{n-1}-1}{x-1}\,dx = \varphi(n)-\varphi(1),\]
where
\[\varphi(n) = \frac{d\log\Gamma(n)}{dn},\]
starting from the fact that, for $m=1$,
\[\frac{d\log[m, n]}{dm} = \frac{\int_0^1 \log(1-x)\,x^{n-1}\,dx}{\int_0^1 x^{n-1}\,dx} = \int_0^1 \log(1-x)\,n\,x^{n-1}\,dx,\]
and so, integrating the last expression by parts,
\[\varphi(1)-\varphi(n+1) = -\int_0^1 \frac{x^n-1}{x-1}\,dx.\]
}, eight lines, with several words torn away, that seem to concern the alternating group and to be of no great interest, a notebook with most of its pages blank, about which I will say a word or two in a moment, and finally some twenty lines on Abel’s theorem.

\NFolio{M}{35}These twenty lines can be read as a summary of the famous “Démonstration d'une propriété générale d'une certaine classe de fonctions transcendantes”\Fn{\emph{Œuvres d'Abel,} Sylow edition, vol. I, p. 515.}, which is dated 1829; they fill two thirds of the first page of a double sheet in the same format ($30\times15$) as the letter to Chevalier. At the top of the page we read:

\begin{MQuote}
Theory of functions of the form $\int X\,dx$, with $X$ an algebraic function of $x$.
\end{MQuote}

The words “functions of the\ldots{}” through to the end are crossed out, and above them Galois has written

\begin{MQuote}
\MCenter{integrals whose differential is algebraic.}
\end{MQuote}

The first title is almost identical to those mentioned earlier (p. \RefM{17}{17} and p. \RefM{23}{23}), one of which bears the words “September 1831.” The statement of Abel’s theorem (Abel is not named) is preceded by the words “Fundamental Lemma.” After the proof we read

\begin{MQuote}
Remark. In the case where
\end{MQuote}

The rest of the page and the next two pages are blank\Fn{The sheet has been folded; on one half of the fourth page there are a few calculations concerning the integral
\[\int \frac{dx}{\sqrt{x(x^2-2\alpha x+\gamma^2)(x^2-2\beta x+\gamma^2)}},\]
in which Galois makes the substitution
\[x+\frac{\gamma^2}{x} = 2z.\]
}. Are these few lines all that is left of the \emph{third memoir on integrals} that Galois summarizes in the letter to Chevalier? Was that third memoir written? Let me recall a few words from the letter

\begin{MQuote}
We can make three memoirs out of all this.

The first is written, and\ldots{} I stand by it\ldots{}

\noindent \ldots{} everything I have written here has been in my head for nearly a year.
\end{MQuote}

\NFolio{M}{36}\emph{The first is written} seems to indicate that the others were not written. \emph{We can make three memoirs out of all this} suggests that Galois left notes we can no longer hope to find today. Only one thing is certain: on the eve of his death, \emph{he had all this in his head}.

The notebook measures $20\times15$; on the cover we read: Notes on Mathematics; only fourteen pages are used. In this notebook, sometimes on the same page, we find two kinds of handwriting: there is no doubt about one of them; it is Galois’s, with its usual look. The other, much less legible, is upright. I wondered whether Galois had amused himself by disguising his handwriting; but Mr. Paul Dupuy, after looking carefully at the two hands, found that they showed very different habits: they are not by the same person.

As for its contents, the notebook is of only modest interest. The pages in Galois’s hand contain a few remarks on the asymptotes of algebraic curves and a short essay on the principles of analysis, from which I will quote a few lines; they show a cast of mind that no doubt came from the teaching Galois had received. We should not forget that he was probably still only a schoolboy, a schoolboy who might already have gone deeply into some singularly difficult problems.

After explaining why he thinks Lagrange’s method, in which Taylor’s expansion plays the main part, is preferable to starting from the notion of the derivative as the limit of the expression
\[\frac{f(X)-f(x)}{X-x},\]
a limit that cannot be identically zero or infinite, and why Lagrange’s reasoning does not hold up, he proposes to replace it with the following:

\begin{MQuote}
Consider first a function $\varphi(z)$ that becomes zero at the value $0$ of the variable. I say that we can always find one and only one positive finite number $n$ such that $\frac{\varphi(z)}{z^n}$ is neither zero nor infinite, unless $\frac{\varphi(z)}{z^n}$ is zero when $z=0$ for every finite value of $n$.

\NFolio{M}{37}For unless $\frac{\varphi(z)}{z^n}$ is zero when $z=0$ for every finite value of $n$, we can let $m$ be a value such that $\frac{\varphi(z)}{z^m}$ is not zero when $z=0$. If $\frac{\varphi(z)}{z^m}$ then takes a finite value, the proposition is proved. If not, since $\frac{\varphi(z)}{z^m}$ is infinite and $\varphi(z)$ is zero when $z=0$, as $n$ increases from $n=0$ to $n=m$, the values of $\frac{\varphi(z)}{z^n}$ at $z=0$ must be infinite from a certain point on. Let $p$ be that point. $\frac{\varphi(z)}{z^p}$ is not infinite at $z=0$, but $\frac{\varphi(z)}{z^{p+\mu}}$ is, however small the quantity $\mu$ may be. So $\frac{\varphi(z)}{z^p}$ cannot be zero at $z=0$. The proposition is therefore proved.
\end{MQuote}

From the proposition thus “proved,” Galois concludes that a function $\varphi(z)$ that does not become infinite at $z=0$ can be put in the form
\[\varphi(z) = A+Bz^n+Cz^m+\ldots+Pz^p+z^k\Psi(z),\]
where the positive exponents $n$, $m$, $\ldots$, $p$, $k$ increase, the exponent $k$ being as large as we wish and the function $\Psi(z)$ being neither zero nor infinite at $z=0$.

He then deduces Taylor’s expansion from the binomial formula.

As for the fragments that follow, I thought I should reproduce them just as they are, with meticulous accuracy, keeping the spelling, the punctuation or lack of punctuation, without making the few corrections that naturally come to mind. I had to be this meticulous for the sake of the few passages in which Galois’s thought was not clear to me; the shapeless fragments I am publishing may shed some light on that thought. I have tried to give the reader an unretouched photograph.

\MRight{J. T.}

\PaperStart{26}{2}{H. Permutations}
\MMark{\NFolio{M}{39}}{H}{}

\MCenter{[First sheet]\Fn{This fragment takes up two sheets measuring $23\times18$, written on both sides.}.}

Permutations. Number of letters $m$.

Substitutions. Notation.

Period. Inverse substitutions. Similar substitutions. Cyclic substitutions. Order. Other substitutions.

Groups. \Example{31}Similar groups. Notation.

Theorem I. The permutations common to two groups form a group.

Theorem II. If a group is contained in another, the latter is the sum of a certain number of groups similar to the former, which is then called a \emph{divisor} of the latter.

Theorem III. If the number of permutations of a group is divisible by $p$ ($p$ being prime), the group contains a substitution with a period of $p$ terms.

Reduction of groups, dependent or independent. Irreducible groups.

\MCenter{\Example{26}On irreducible groups in general.}

Theorem. Among the permutations of a group there is always one in which a given letter occupies a given place, and if, in an irreducible group, we consider only the permutations in which the same letter occupies the same place and disregard that letter, the permutations we get form a group. Let $n$ be the number of permutations in the latter $mn$\Fn{This elliptical phrase was added at the end of a line and in the space between it and the line below.}.

New proof of the theorem on \Example{22}alternating groups.

Theorem. If a group contains a \Example{59}complete substitution of order $m$ and one of order $m-1$, it is irreducible.

\NFolio{M}{40}Discussion of irreducible groups. Groups, primitive and nonprimitive. Property of the roots\Fn{The first page ends here; the next six lines are on the back.}.

We can suppose that the group contains only \Example{61}even substitutions.

There is always a \Example{64}complete conjugate system of $m$ permutations in the cases $m=4n$ and $4n+1$, a complete conjugate system of $\frac{m}{2}$ permutations when $m=4n+2$.

So $t=m-2$ in the first case, $t=\frac{m-2}{2}$ in the second\Fn{A little lower down we read: Discussion of irreducible groups; the text on the page is covered with calculations written with the page turned upside down.}.

\MCenter{[Second sheet.]}

Application to the theory of functions and algebraic equations. Similar functions. How many functions can be similar to one another. Mr. Cauchy. Groups belonging to functions. More general theorem, when $m>4$. Which functions have only $m$ values, or have only $2m$ values when they contain only even substitutions.

Theorem. If a function of $m$ indeterminates is given by an equation of degree less than $m$ whose coefficients are all permanent or alternating symmetric functions of those indeterminates, the function is itself symmetric when $m>4$.

Theorem. If a function of $m$ indeterminates is given by an equation of degree $m$ whose coefficients all, etc.; the function is symmetric, permanently or alternately, in all the letters, or at least in $m-1$ of them.

Theorem. No algebraic equation of degree greater than $4$ can be solved or reduced in degree.

The case where a function of the roots of the equation whose group is $G$ is known.

Theorem. Let $H$ be the group of a function $\varphi$ of the roots, $G$ is \NFolio{M}{41}a divisor of $H$, $\varphi$ will depend [now only on an]\Fn{The words put in brackets here are crossed out; in fact, the whole passage from “The case where” to “several functions known” is covered with deletions and overwriting; under one deletion, for example, we read: “If $D$ is the common divisor of this group and that of the assumed function”; the whole passage is an insertion keyed at the foot of the page, meant to replace three crossed-out lines that read as follows:\par The case where a function of the roots is taken as known.\par Remark. We can reduce to this case the one in which we suppose several known.} equation of the $n$th degree.

We can reduce to this case the one in which we suppose several functions known.

First case. When the group belonging to the known function is reducible. The case where only one permutation belongs to it.

2nd case. When the group belonging to the function is irreducible and nonprimitive.

3rd case. When the group belonging to the function is primitive, with $m$ prime\Fn{Between the lines below:\par{\centering Until now it was believed\par}}.

4th case. When the group belonging to the function is primitive and $m=p^2$.

5th case. When the group is primitive, with $m-1$ prime or the square of a prime number\Fn{The two fragments that follow are on the other side of the sheet; they are separated by a blank space left in the middle of the page; above the next-to-last line of the first passage and in the blank space we find the following words, the first blotted out and the others struck through; the reading of the word \emph{Submitted} is doubtful.\par{\centering Memoir\par}\par{\centering on the theory of functions and the theory\par}\par{\centering of literal equations.\par}\par{\centering Submitted to the Institute by\par}\par{\centering E. Galois.\par}October 1829.}.

\MCenter{Note on numerical equations.}

What is meant by the set of permutations of an equation.

\NFolio{M}{42}The case where this set forms a group.

There is only one circumstance in which we have found that this must hold. It is the one in which all the roots are rational functions of any one of them. Proof.

It is improperly, etc. Apart from that, everything we have said applies with this one change. 1°. Theorem. If an equation has the stated property, any function of the roots invariant under the $m-1$ conjugate substitutions is known, and conversely. 2° Theorem following from the preceding converse\Fn{Words written between the lines and almost illegible; one could just as well read \emph{remark} as \emph{converse}.}. Any equation whose roots are rational functions of the first; has the same property. 3° Corollary. If $a$ is an imaginary root of such an equation and $fa$ is its conjugate, $fx$ is in general the conjugate of any imaginary root, $x$.

We can easily pass from this case to the one in which a root is known and some others depend on it by rational functions. For let
\[x,\quad \varphi_1x,\quad \varphi_2(x),\quad \ldots\]

These roots, if we take, etc.

It is easy to see that the same method of decomposition applies when, in the set of permutations of an equation, the same $n$ letters always occupy the same $n$ places (regardless of order) whenever a single one of those letters occupies one of those places, and there is no need for the set of those permutations to form a group.

\PaperStart{27}{2}{I. A group is a system}
\MMark{\NFolio{M}{43}}{I}{A sheet measuring $23\times17$, written on both sides.}

A group is a system of permutations such that etc. We will represent this set by $G$.

$GS$ is the group produced by applying the substitution $S$ to the whole group $G$. It will be called similar;

A group can be very different from another and have the same substitutions. In general this group will not be $GS$.

\Example{29}A reducible group is one in whose permutations $n$ letters never leave $n$ fixed places. Such is the group
\[\begin{array}{ccc} abcde & abdec & abecd \\ bacde & badec & baecd.\end{array}\]

An irreducible group, etc.

An irreducible group is such that a given letter occupies a given place. For suppose only $n$ letters can occupy one place. Then every place occupied by any one of those letters has the same property. So etc.

A \Example{27}nonprimitive irreducible group is one in which there are $n$ places and $n$ letters such that none of the letters can occupy one of those places unless the $n$ letters occupy the $n$ places.

We see that the letters divide into classes of $n$ letters such that the $n$ places in question can be occupied all at once only by one of these places [classes]\Fn{If we turn the page upside down, we find a few lines on the decomposition of a group, made unintelligible by the lack of context, then the beginning of a question that we find in full on a small scrap of paper, as follows:\par Given a substitution $S$ and two permutations $A$ and $A'$, find a substitution $S'$ such that, if the letter in the $k$th place in $A$ takes the $\varphi k$th place in $AS$, the letter in the $k$th place in $A'$ takes the $\varphi k$th place in $A'S'$.\par Suppose the problem solved. Let $A'=AT$; we obviously have
\[A'S' = AST,\]
\NFolio{M}{44}hence
\[\begin{gathered} TS' = ST \\ S' = T^{-1}ST.\end{gathered}\]
\par On the other side of the same scrap we read:\par If we represent the $n$ letters by $n$ indices
\[1.2.3.\ldots n,\]
any permutation can be represented as
\[\varphi1\quad \varphi2\quad \varphi3\quad \ldots\quad \varphi n,\]
with $\varphi$ a suitably chosen function; the substitution that takes us from the first perm. to the other is $(k, \varphi k)$, with $k$ denoting any index.\par Instead of representing the letters by numbers, we could represent the places by numbers.}.

\PaperStart{28}{2}{J. Equations. We will therefore be content}
\MMark{\NFolio{M}{45}}{J}{}

\Dotted

\noindent equations\Fn{This fragment consists of three sheets measuring $20\times15$, of the same paper as fragment M; the third sheet, mentioned in a later note, is intact; the other two are torn down the right side from top to bottom; a few letters are missing, sometimes whole words; hence the brackets in the printed text. The three sheets may have torn when they were detached from a notebook like the one titled “Notes on Mathematics,” which I spoke of above.\par This essay no doubt predates the writing of the Memoir on the Conditions for the Solvability of Equations by Radicals and of the sheet on proposition I of that memoir, which I spoke of earlier (p. \RefM{11}{11}); both drafts break off; in both cases the end of the page is blank; the essay was not finished.}. We will therefore be content to have set out the definitions needed to understand what follows, and we will show the connection between the two theories.

\MHead{§ 2. \emph{How the theory of equations depends on that of permutations.}}

6. Consider an equation with arbitrary coefficients, and count as rational any quantity that can be expressed rationally in terms of the coefficients of the equation, and even in terms of a certain number of other, irrational quantities \emph{adjoined} to it, which we may suppose known in advance.

When a function of the roots does not change in numerical value under a certain substitution among the roots, it is said to be invariant under that substitution. We see that a function can very well be invariant under this or that substitution among the roots without its form showing it. Thus, if $F(x)=0$ is the given equation, the function $\varphi[F(a), F(b), F(c), \ldots]$ (where $\varphi$ is any function and $a$, $b$, $c\ldots$ are the roots) is a function of these roots invariant under every substitution among them, though its form does not generally show it.

Now it seems no one has yet answered the question whether, given a function of several \NFolio{M}{46}numerical quantities, we can find a group that contains all the substitutions under which the function is invariant and no others.

It certainly holds for literal quantities, since a function of several letters that is invariant under two substitutions is invariant under their product. But nothing suggests that the same always holds when numbers replace letters.

So we cannot treat all equations \Example{12}like literal equations. We have to reason from the properties peculiar to each numerical equation. That is what I will try to do

\noindent Special cases of equations\Fn{These words are written in the margin.}

7 Notice that anything peculiar to a numerical equation must come from cer[tain] relations between the roots. These relations are ratio[nal] in the sense in which we have used the word, that is to sa[y] that they contain no irrational quantities except the coeffici[ents] of the equation and the adjoined quantities. In addition, [these] relations must not be invariant under ev[ery] substitution performed on the roots, or we [would not have] anything more than in literal equations.

What matters, then, is to know under which substitutions there can be invari[ant] relations between the roots, or, what comes t[o the same thing,] functions of the roots whose numeri[cal] value can be determined rationally.

On this point, we are going to prove a theorem of the greatest importance in this subject, stated as follows: “\emph{Given an equation with a certain number of adjoined quantities, there is always a certain group of permutations whose substitutions are such}\Fn{The page ends with the word “such”; the rest continues on two separate sheets; one of the two sheets is written on both sides, and it is the one whose text is printed above; the other has writing only on the front, as far as the middle of the page: the back contains some calculations on the algebraic solution of the equation of the third degree. Both sheets have the same text through the end of the paragraph “\ldots{} are the only ones known.” After these words, the second sheet reads:\par But before we give the full proof of this proposition, we will show that it is enough to give it for the case in which the given equation does not split into factors whose coefficients can be deduced rationally from its coefficients and the quantities adjoined to it, or, more briefly, in which the equation has no rational divisors. Let us, in fact, suppose it has been proved in this case, and suppose that an equation splits into two factors that themselves have no rational divisor.} \emph{that any function of the \NFolio{M}{47}roots invariant under these substitutions is rationally known, and conversely such that a function cannot be determined rationally unless it is invariant under these substitutions, which we will call substitutions of the equation.}” (In the case of literal equations this group is nothing other than the set of all permutations of the roots, since symmetric functions are the only ones known).

For simplicity, in proving our theorem we will assume that it has been established for all equations of lower degree; we can always make that assumption, since it is obvious for equations of the second degree.

Let us, then, grant it for all degrees less than $m$; to prove it for the $m$th, we will distinguish four cases:

1st Case. The equation splits into two or more factors.

Let $U=0$ be the equation and $U=VT$, with $V$ and $T$ functions whose coefficients can be determined rationally from the coefficients of the given equation and the adjoined quantities.

I will show that with this assumption we can find a group that satisfies the stated condition.

Notice that in questions of this kind we are concerned only with the substitutions under which functions are invariant, so if one group satisfies the condition, any group with the same substitutions does too. We should therefore always start with an arbitrary but fixed permutation to determine the groups we will have to consider. This avoids any ambiguity.

With this settled, in the present case it is clear that if we adjoined to the equation $U=0$ all the roots of the equation $V=0$, the equation $U=0$ would split into factors, one of which would be $T=0$ and the others the simple factors of $V$.

Let $H$ be the group we get by carrying out [on] an \NFolio{M}{48}arbitrary permutation $A$ of the roots of the equati[on] $U=0$ all the substitutions for the equation $T=0$ when we adjoin [to it] the roots of $V=0$.

Let $K$ be the group we get by carrying out [all] the substitutions for $V=0$ w[hen we] adjoin to it only the quantities originally [adjoin]ed to the given equation.

Combine in every way all the substitutions of the group $H$ with [those] of the group $K$. You get a reducible group [that] I say satisfies the required condition for [the] question at hand.

For any function invariant under the substi[tutions] of the group\Fn{A fragment that looks like a piece torn from a sheet of the same size (height, 9 cm) contains the following text, on one side:\par Let $G$ be a group corresponding to the equation $\psi=0$, and $A$, $B$, $C\ldots$ the permutations of the group $G$. To get such a group, we must apply to a permutation $A$ all the substitutions of the equation $\psi$. We suppose that the permutation $A$ contains all [the] roots of $F(x)=0$.\par Take a function $\Phi(A\Sigma)$ invariant under the substitutions $\Sigma$ for the roots of $\varphi$,\par and on the other side:\par that correspond to the indicated substitutions when the roots of the equation $\varphi$ are replaced by their expressions in terms of those of $\psi$. I say that this gives a group of permutations that satisfies the required condition for the given equation $F(x)=0$. For any function of the roots invariant under the substitutions of this group can first be expressed in terms of just the roots of the equation $\psi$. What is more, since the transformed function is still invariant under the substitutions of the equation $\psi$ we see that its numerical value}

\PaperStart{29}{2}{K. So let \texorpdfstring{$\varphi(H)$}{\GrPhi(H)} be a certain function}
\MMark{\NFolio{M}{49}}{K}{Torn sheet ($18\times17$), written on both sides.}

So let $\varphi(H)$ be a certain function invariant under the substitutions of the group $H$ but not under those of the group $G$. Then we have
\[\varphi(H) = f(r),\]
where the expression for the function $f$ contains only the quantities known before.

Eliminate $r$ algebraically between the equations
\[r^p = A\quad f(r) = z.\]
We get an irreducible equation of the $p$th degree in $z$. (Otherwise $z$ would be a function of $r^p$, which is contrary to the hypothesis). Now let $S$ be one of the substitutions of the group $G$ that it does not have in common with $H$. We see that $\varphi(HS)$ is also a root of the equation above in $z$, since the coefficients of that equation are invariant under the substitution $S$.

So we have
\[\varphi(HS) = f(\alpha r),\]
with $\alpha$ one of the roots of unity.

These two equations
\[\varphi(H) = f(r)\quad \varphi(HS) = f(\alpha r)\]
give, when we eliminate $r$, a relation between
\[\varphi(H)\quad \varphi(HS)\quad \text{and}\quad \alpha\]
that is independent of $r$, and the same relation therefore holds between
\[\varphi(H)\quad \text{and}\quad \varphi(HS^2).\]
So: since
\[\varphi(HS) = f(\alpha r),\]
we deduce
\[\varphi(HS^2) = f(\alpha^2 r),\]
\NFolio{M}{50}and so on, up to
\[\varphi(HS^p) = f(r) = \varphi(H).\]

Thus knowing the single quantity $r$ gives at once all the functions corresponding to the groups
\[H,\quad HS,\quad HS^2,\quad \ldots.\]
The sum of these groups is obviously $G$, since every

\PaperStart{30}{2}{L. Given an equation}
\MMark{\NFolio{M}{51}}{L}{}

Given\Fn{This statement is written on a scrap of paper ($10\times18$); the handwriting, at times hard to make out because of the deletions and overwriting, betrays a certain nervousness; below it, Galois has put his name, written with a steady hand and with a certain satisfaction.} an equation with as many adjoined quantities as we like, we can always find some function of the roots that is numerically invariant under all the substitutions of a given group and not under any other substitutions.

If the group of an equation splits into $n$ similar groups $H$, $HS$, $HS$\Fn{It hardly needs saying that this should read $HS^2$; the passage is half erased.}, and a function $\varphi(H)$ is invariant under all the substitutions of the group $H$ and under no other substitution of the group $G$, then this function is a root of an irreducible equation of the $n$th degree whose other roots are $\varphi(HS)$, $\ldots$

\PaperStart{31}{2}{M. Note}
\MMark{\NFolio{M}{52}}{M}{}

\PTitle{Note}{A single page measuring $20\times15$. This fragment and the next should be read alongside the \emph{Analysis of a Memoir on the Algebraic Solution of Equations}, which appeared in the \emph{Bulletin de Férussac} (\emph{Œuvres}, p. \RefP{11}{11}) and whose opening lines are identical to those of fragment M.}{}

We call equations nonprimitive if, being of degree $mn$, say, they split into $m$ factors of degree $n$ with the help of a single equation of degree $m$. These are Mr. Gauss’s equations. Primitive equations are those that do not admit such a simplification. For primitive equations I have reached the following results:

1° For a primitive equation of degree $m$ to be solvable by radicals, it is necessary that $m=p^\nu$, with $p$ a prime number

2° Except in the cases $m=9$ and $m=p^p$, the equation must be such that, given any two of its roots, the others can be deduced from them rationally.

3° In the case $m=p^p$, given two of the roots, the others must at least be deducible from them by a single radical of degree $p$.

4° Finally, in the case $m=9$, the equation must be of the kind that determines the trisection of elliptic functions.

The proof of these propositions rests on the theory of permutations.

\PaperStart{32}{2}{N. Addition to the memoir on the solution of equations}
\MMark{\NFolio{M}{53}}{N}{One sheet ($18\times15$), written on both sides.}

\PTitle{Addition to the Memoir on the Solution of Equations}{}{}

Lemma I. Let $G$ be a group of $mt.n$ permutations that splits into $n$ groups similar to $H$. Suppose that the group $H$ splits into $t$ groups, each with $m$ permutations and similar to $K$.

If, among all the substitutions of the group $G$, those of the group $H$ are the only ones that can transform some substitutions of the group $K$ into one another, then $n\equiv1\pmod{m}$ or $tn\equiv t\pmod{m}$.

Lemma II. If $\mu$ is a prime number and $p$ is any integer, then we have
\[(x-p)(x-p^2)(x-p^3)\ldots(x-p^{\mu-1}) \equiv \frac{x^\mu-1}{x-1}\ \left(\text{mod.}\ \frac{p^\mu-1}{p-1}\right).\]

These two lemmas let us see in what case a primitive group of degree $p^\nu$ (where $p$ is prime) can belong to an equation solvable by radicals.

Now call $G$ a group that contains all possible linear substitutions on the $\frac{p^\nu-1}{p-1}$ letters. (See the memoir cited.) Let $L$, if possible, be a group that divides $G$ and itself splits into $p$ groups similar to $K$, with $K$ not containing two permutations in which a letter occupies the same place. We can prove 1° that if there is in the group $G$ and outside the group $L$ some substitution $S$ that transforms some substitutions of the group $K$ into one another, this substitution has $r$ terms, with $r$ a divisor of $p-1$.

From this, since the number of permutations of the group $G$ is
\[\frac{p^\nu-1}{p-1}\cdot(p^\nu-p^{\nu-1})(p^\nu-p^{\nu-2})\ldots(p^\nu-p^2)(p^\nu-p),\]
by Lemma I we must have\Fn{On the left-hand side of the congruence that follows, I should point out this statement, written on the first page of a double sheet ($22\times18$):\par The product
\[(p^\nu-p)(p^\nu-p^2)(p^\nu-p^3)\ldots(p^\nu-p^{\nu-1})\]
has no prime factor $>\frac{p^\nu-1}{\partial(p-1)}$, with $\partial$ the greatest common divisor of $\nu$ and $p-1$, unless $\nu=2$.\par This statement is set among calculations, some of them concerning the transformation of elliptic functions. On the other pages, other formulas concern the equation $\frac{du}{dx}=\frac{d^2u}{dt^2}$, trigonometric functions, the solution of binomial equations, the decomposition of trigonometric functions into products or partial fractions, etc.}
\[(p^\nu-p^{\nu-1})(p^\nu-p^{\nu-2})\ldots(p^\nu-p^2)(p^\nu-p) \equiv p^kr\ \left(\text{mod.}\ \frac{p^\nu-1}{p-1}\right).\]
\NFolio{M}{54}From this we see that $\nu$ must be a prime number\Fn{In the following line and, a little farther down, in the equality $p=\nu$, the letter $\nu$ has been written over the letter $\mu$; after that, the correction was not made. The fragment is, in any case, rather hard to read in places.}. (Lemma II)
\[pr \equiv \nu\ \left(\text{mod}\ \frac{p^\nu-1}{p-1}\right).\]
We deduce from this, when $\nu>2$, that $pr=\mu$, that is, $p=\nu$, since $p$ and $\mu$ are prime.

Thus the theorem I stated in my memoir holds in every case except the one in which $p$ is raised to the power $p$.

We must always have $r=1$, and $L=H$. Thus even in the $p^p$th degree the group of the reduced equation of degree $\frac{p^p-1}{p-1}$ must consist of $\frac{p^p-1}{p-1}p$ permutations. So the rule is still very simple in this case.

we need, as we see, 1° to have $\nu=1$; 2° for the group of the reduced equation to consist of $\frac{p^p-1}{p-1}p$ permutations

\PaperStart{33}{2}{O. On the division of the elliptic functions}
\MMark{\NFolio{M}{55}}{O}{Three sheets ($20\times15$), written on both sides.}

In a memoir on the theory of equations, I showed how we can solve an algebraic equation of prime degree $m$, whose roots are $x_0$, $x_1$, $x_2$, $\ldots$, $x_{m-1}$, when we assume known the value of a function of the roots invariant only under substitutions of the form $(x_k, x_{ak+b})$. Now it turns out, by a coincidence we had not foreseen, that the method proposed in that memoir works for dividing an elliptic function of the first class into a prime number of equal parts. Strictly speaking, we could be content to give this division, and the problem of the section of functions of the first class could be considered solved.

But to make the solution more general, we will set out to divide an elliptic function of the first class into $m$ equal parts, with $m$ $=p^n$ and $p$ prime.

For this we first extend the method set out in the memoir cited to the case where the degree of the equation is a power of a prime number. We still suppose that the roots are $x_0$, $x_1$, $x_2$, $\ldots$ $x_{m-1}$, and that we know the value of a function of those roots invariant only under substitutions of the form $(k, ak+b)$.

In this expression, $k$ and $ak+b$ stand for the \Example{54}least residues of these quantities modulo $m$. Among the substitutions of this form, which for short we call linear substitutions, it is clear that we can allow only those in which $a$ is relatively prime to $m$; otherwise the same $ak+b$ would replace several $k$ at once.

With this settled, let us go on to solve the class of equations just described.

\MHead{§ 1. \emph{Solution of the algebraic equation of degree $p^n$ when the value of a function invariant only under linear substitutions is assumed known.}}

Since the congruence $k=ak+b$ is not solvable for more than one \NFolio{M}{56}value, we clearly see that the function we assume known is not invariant under any substitution in which two letters keep their places.

So if, mutatis mutandis, we apply the reasoning used in the memoir cited to this case, we verify the statement of the following proposition:

“Assuming the value of the function in question is known, we can always express one root in terms of two others, and the equality we get in this way is invariant under substitutions such as $(k, ak+b)$.”

So let $x_2=f(x_1, x_0)$. Then in general we deduce
\[x_{2a+b} = f(x_{a+b}, x_b),\]
an equation that, applied in every way, gives the expression for any root in terms of any other two, provided we take care to substitute in turn the expressions for the roots that occur in this equation.

With this settled, take a symmetric function $\Phi$ of the roots $x_0$, $x_p$, $x_{2p}$, $x_{3p}$, $\ldots$, $x_{(p^{n-1}-1)p}$; we have
\[\begin{array}{l} \Phi(x_0, x_p, x_{2p}, \ldots) = \Phi_0 \\ \Phi(x_1, x_{p+1}, x_{2p+1}, \ldots) = \Phi_1 \\ \Phi(x_2, x_{p+2}, x_{2p+2}, \ldots) = \Phi_2 \\ \qquad\ldots \\ \Phi(x_{p-1}, x_{2p-1}, \ldots) = \Phi_{p-1},\end{array}\]
and suppose that in general $\Phi_{k+p}=\Phi_k$. Any function of the quantities $\Phi$ invariant under linear substitutions of those quantities is obviously a function invariant under the linear substitutions of $x_0$, $x_1$, $x_2$, $\ldots$, $x_{m-1}$. So we know in advance any function of the quantities $\Phi_0$, $\Phi_1$, $\ldots$, $\Phi_{p-1}$ invariant under the linear substitutions of those quantities. We can therefore 1° form the equation whose roots are these quantities (since any symmetric function is in particular invariant under the substitutions); 2° solve that equation.

It follows that we can always use an algebraically solvable equation of degree $p$ to split the given equation \NFolio{M}{57}into factors whose roots are, respectively,
\[\begin{array}{lllll} x_0 & x_p & x_{2p} & x_{3p} & \ldots \\ x_1 & x_{p+1} & x_{2p+1} & x_{3p+1}, & \ldots \\ \multicolumn{5}{l}{\ldots}\end{array}\]
Since in each factor we have an expression for one root in terms of two others, for example, in the first,
\[f(x_p, x_0) = x_{2p},\]
and since this expression is invariant under every linear substitution, we see that each factor can be treated like the given equation, and the problem, lowered in degree step by step, is at last solved.

We can therefore regard as solvable those equations for which we know the value of a function of the roots invariant only under linear substitutions, when the degree of the equation is a power of a prime number.

We can therefore go on to solve the general problem of the section of \Example{67}transcendental functions of the first class: since every fraction is a sum of fractions whose denominators are powers of prime numbers, it is enough to learn to divide these transcendental functions into $p^n$ equal parts.

\MHead{§ 2. \emph{Division of transcendental functions of the first kind into $m=p^n$ equal parts.}}

We specify each transcendental function by the \Example{3}sine of its amplitude. We could just as well take the cosine or the tangent, and nothing in what follows would have to change.

We denote by $(x, y)$ the sine of the transcendental function that is the sum of the transcendental functions whose sines are $x$ and $y$. If $x$ is the sine of a transcendental function, $(x)^k$ denotes the sine of a transcendental function $k$ times as large.

It is clear that $(x, -y)$, in the notation given for sums, is the sine of the difference of the transcendental functions with the sines in question.

\NFolio{M}{58}With this settled, we begin with a remark about the nature of the quantities that satisfy the equation $(x)^m=0$.

If we denote one of its roots by $p$, it is clear that $(p)^k$ is another. We thus have a sequence of roots given by $p$, $(p)^2$, $(p)^3$, $\ldots$, $(p)^{m-1}$. Since the number of roots is $>m$, let $q$ be a root not in this sequence; $(q)^l$ is another root, distinct from $q$ and from the earlier ones. For if we had $(p)^k=(q)^l$, we would deduce $q=(p)^g$, with $g$ an integer.

Taking, then, the two sequences $p$, $(p)^2$, $\ldots$ and $q$, $(q)^2$, $\ldots$, we find as the general formula for the roots of the equation $(x)^m=0$ the expression
\[((p)^k, (q)^l).\]
With this settled, suppose we are given the equation $(x)^m=\sin A$ to solve, with $m$ odd and still of the form $p^n$. If $x$ is one of the roots, it is clear that all the others are
\[(x, (p)^k, (q)^l).\]
Set, then, in general
\[(x, (p)^k, (q)^l) = x_{k.l}.\]
On setting $x=x_{00}$, we deduce in general
\[(x_{2a+b.2c+d}, -x_{a+b.c+d}) = (x_{a+b.c+d}, -x_{b.d}),\]
hence
\[(x_{2a+b.2c+d}) = ((x_{a+b.c+d})^2, -x_{b.d}).\]
Now it is easy to draw from this equality a rational expression for $x_{2a+b.2c+d}$ in terms of $x_{a+b.c+d}$ and $x_{b.d}$. For if $\varphi$ is the arc corresponding to any one of the sines satisfying the equation $(x)^m=\sin A$, then to find $\cos\varphi$ as a function of $\sin\varphi$ we need only find the greatest common divisor of the equations $x^2+y^2=1$ and $f(y)=\cos A$, with $f(y)$ the cosine of the transcendental function $m$ times as large as the one whose cosine is $y$. In the same way we can find $\Delta\varphi$ as a rational function of $\sin\varphi$.

By the known formulas we can therefore express
\[x_{2a+b.2c+d} = f(x_{a+b.c+d}, x_{b.d})\]
rationally in terms of $x_{a+b.c+d}$ and $x_{b.d}$.

\NFolio{M}{59}With this principle in place, let us prove the following proposition:

“Any rational function of $x_{0.0}$ $x_{1.0}$ $x_{0.1}$ $\ldots$ invariant under substitutions of the form $(x_{k.l}, x_{ak+b.cl+d})$ is known at once.”

For we can first make this function a function of $x_{0.0}$, $x_{0.1}$, $x_{1.0}$ alone by eliminating the other roots. This function would not change in value if we replaced $x_{0.0}$, $x_{0.1}$, $x_{1.0}$ with $x_{0.0}$, $x_{0.1}$, $x_{k.l}$, with $k$ nonzero.

Now, since every root of the form $x_{0.l}$ can be expressed as a rational function of $x_{0.0}$ and $x_{0.1}$, it follows that any symmetric function of the roots whose first index is nonzero is known as a rational integral function of $x_{0.0}$ and $x_{0.1}$. So the function we were just considering does not vary when we put any root whose first index is nonzero in place of $x_{1.0}$, and it is therefore a function of $x_{0.0}$ and $x_{0.1}$ alone. We then eliminate $x_{0.1}$ from this function, which becomes a function of $x_{0.0}$ and finally a known quantity.

The principle is therefore proved.

With this settled, let $F$ be a symmetric function of certain roots of the given equation. Set
\[\begin{aligned} F(x_{0.0}, x_{0.1}, x_{0.2}, \ldots) &= y_0 \\ F(x_{1.0}, x_{1.1}, x_{1.2}, \ldots) &= y_1 \\ F(x_{2.0}, x_{2.1}, x_{2.2}, \ldots) &= y_2.\end{aligned}\]
Take a function of $y_0$ $y_1$ $y_2\ldots$ invariant under the linear substitutions of these quantities. It is clear that this function is a function of the roots $x$ invariant under every substitution such as\Fn{We should no doubt read
\[(x_{k.l,\,ak+b.cl+d}).\]
} $(x_{k.l,\,ak+b.ck+d})$. This function is therefore known. So by the method I have given, we can find the values of $y_0$ $y_1$ $y_2$ $\ldots$ and hence split the given equation into factors, one of which has as roots $x_{0.0}$ $x_{0.1}$ $x_{0.2}$ $\ldots$

In the same way we can find a factor of the same equation whose roots are $x_{0.0}$ $x_{1.0}$ $x_{2.0}$ $\ldots$ So by finding the greatest common divisor of these two factors we can get $x_{0.0}$, which is one of the solutions sought. The same holds for the other roots.

\PaperStart{34}{2}{P. On the integration of linear equations}
\MMark{\NFolio{M}{60}}{P}{Two and a half pages of a double sheet ($23\times18$).}

\PTitle{Note I. On the Integration of Linear Equations}{}{}

Let the linear equation with variable coefficients be
\[\frac{d^ny}{dx^n}+P\frac{d^{n-1}y}{dx^{n-1}}+Q\frac{d^{n-2}y}{dx^{n-2}}+\ldots+S\frac{dy}{dx}+Ty = V.\]

To integrate it, suppose we know $n$ solutions
\[y=u_1,\quad =u_2,\quad =u_3,\quad \ldots,\quad =u_n\]
of this equation without its right-hand side. The complete solution
\[y = \alpha_1u_1+\alpha_2u_2+\alpha_3u_3+\ldots+\alpha_nu_n,\]
which applies to the equation without its right-hand side, still satisfies the equation when we put that right-hand side back, if, instead of treating $\alpha_1$ $\alpha_2$ $\alpha_3$ $\ldots$ $\alpha_n$ as constants, we take them to be determined by the following equations in $\frac{d\alpha_1}{dx}$ $\frac{d\alpha_2}{dx}\ldots\frac{d\alpha_n}{dx}$:
\[\left\{\begin{gathered} u_1\frac{d\alpha_1}{dx}+u_2\frac{d\alpha_2}{dx}+u_3\frac{d\alpha_3}{dx}+\ldots+u_n\frac{d\alpha_n}{dx} = 0 \\ \frac{du_1}{dx}\cdot\frac{d\alpha_1}{dx}+\frac{du_2}{dx}\cdot\frac{d\alpha_2}{dx}+\frac{du_3}{dx}\frac{d\alpha_3}{dx}+\ldots+\frac{du_n}{dx}\frac{d\alpha_n}{dx} = 0 \\ \frac{d^2u_1}{dx^2}\cdot\frac{d\alpha_1}{dx}+\frac{d^2u_2}{dx^2}\frac{d\alpha_2}{dx}+\frac{d^2u_3}{dx^2}\frac{d\alpha_3}{dx}+\ldots+\frac{d^2u_n}{dx^2}\frac{d\alpha_n}{dx} = 0 \\ \ldots \\ \frac{d^{n-1}u_1}{dx^{n-1}}\cdot\frac{d\alpha_1}{dx}+\frac{d^{n-1}u_2}{dx^{n-1}}\frac{d\alpha_2}{dx}+\frac{d^{n-1}u_3}{dx^{n-1}}\frac{d\alpha_3}{dx}+\ldots+\frac{d^{n-1}u_n}{dx^{n-1}}\frac{d\alpha_n}{dx} = V.\end{gathered}\right. \tag{1}\]

First we need to see whether or not the common denominator of the values found from these equations can be zero.

For that I observe that this denominator is the same as the one \NFolio{M}{61}in the following $n$ equations when solved for $P$ $Q$ $\ldots$ $S$ $T$:
\[\left\{\begin{gathered} \frac{d^nu_1}{dx^n}+P\frac{d^{n-1}u_1}{dx^{n-1}}+Q\frac{d^{n-2}u_1}{dx^{n-2}}+\ldots+S\frac{du_1}{dx}+Tu_1 = 0 \\ \frac{d^nu_2}{dx^n}+P\frac{d^{n-1}u_2}{dx^{n-1}}+Q\frac{d^{n-2}u_2}{dx^{n-2}}+\ldots+S\frac{du_2}{dx}+Tu_2 = 0 \\ \frac{d^nu_3}{dx^n}+P\frac{d^{n-1}u_3}{dx^{n-1}}+Q\frac{d^{n-2}u_3}{dx^{n-2}}+\ldots+S\frac{du_3}{dx}+Tu_3 = 0 \\ \ldots \\ \frac{d^nu_n}{dx^n}+P\frac{d^{n-1}u_n}{dx^{n-1}}+Q\frac{d^{n-2}u_n}{dx^{n-2}}+\ldots+S\frac{du_n}{dx}+Tu_n = 0.\end{gathered}\right. \tag{2}\]

Now these equations must be fully determinate, since the form of a differential equation depends solely on that of \Example{10}the integral equation.

So the denominator in question is never zero.

But we can also compute it in advance. Let $D$ be the denominator. It is easy to see that we have
\[\frac{dD}{dx} = D_n+D_{n-1}+D_{n-2}+D_{n-3}+\ldots+D_1,\]
with $D_n$ what $D$ becomes when we substitute $\frac{d^nu}{dx^n}$ everywhere for $\frac{d^{n-1}u}{dx^{n-1}}$,

\noindent $D_{n-1}$ what $D$ becomes when we put $\frac{d^{n-1}u}{dx^{n-1}}$ in place of $\frac{d^{n-2}u}{dx^{n-2}}$, and so on,

\noindent and finally $D_1$ what $D$ becomes when we substitute $\frac{du}{dx}$ for $u$

\noindent And since all the parts are zero except $D_n$, what remains is
\[\frac{dD}{dx} = D_n.\]
But we also have
\[P = -\frac{D_n}{D},\]
since $-D_n$ is the numerator of the expression for $P$ found from (2). So $D=e^{-\int P\,dx}$, the value sought for the denominator.

We could deduce from this last formula the one we found above, by treating a linear equation of \NFolio{M}{62}order $n$ as taking the place of $n$ simultaneous equations of only the first order. As for finding the numerators of the unknown quantities and examining the case in which we have only some of the solutions to the problem, we will not go into those details; the reader will supply them from the principles given above.

\PaperStart{35}{2}{Q. Investigation of surfaces of the 2nd degree}
\MMark{\NFolio{M}{63}}{Q}{}

\PTitle{Investigation of Surfaces of the 2nd Degree}{Despite its elementary character, I thought I should publish this note, which is not without interest for the history of analytic geometry and the theory of invariants. From its contents, we may suppose it goes back to the time when Galois was Mr. Richard’s pupil in the Special Mathematics class, or to the point when he left that class to enter the École Normale. Still, it seems the first possibility must be ruled out: had Mr. Richard known of it, he would no doubt have brought his pupil’s ideas into his teaching, and they would have spread at once. In any case, this note, like the preceding piece, looks like a schoolboy’s paper, with the signature at the top left; it looks just like some of Galois’s papers that Mr. Richard had kept and given to Hermite. Mr. Émile Picard found these papers of Galois among Hermite’s papers; he was kind enough to give them to me to be added to the precious treasure that Mme de Blignières is giving to the Academy of Sciences. One of these papers contains a little piece of work that Galois no doubt did of his own accord and handed in to his teacher, and in which his philosophical cast of mind already shows; I take from it this curious reflection:\par An author tells me: “arithmetic is the basis of all parts of mathematics, since it is always to numbers that the results of calculations have to be reduced.” From the author’s last phrase, it would be more natural to think that arithmetic is the end and complement of analysis; and that is how it is.\par All these papers, like this note, are on sheets measuring $23\times18$.}{}

Problem\Fn{There is a figure in the margin of Galois’s text.}. Given the three edges $m$, $m'$, $m''$ of a parallelepiped and the angles $\theta$, $\theta'$, $\theta''$ between $m'$ and $m''$, $m$ and $m''$, and $m$ and $m'$, in that order, find an expression for the angles the diagonal makes with the edges.

Let $m=OM$, $m'=OM'$, $m''=OM''$. If we seek the angle $POM$ that the diagonal $OP$ makes with $OM$, in triangle $OPM$ we have
\[\cos POM = \frac{m^2+OP^2-\overline{PM}^2}{2m.OP}.\]

But from geometry we have
\[\begin{aligned} \overline{OP}^2 &= m^2+m'^2+m''^2+2m'm''\cos\theta+2mm''\cos\theta'+2mm'\cos\theta'' \\ \overline{PM}^2 &= m'^2+m''^2+2m'm''\cos\theta,\end{aligned}\]
from which we get
\[m^2+\overline{OP}^2-\overline{PM}^2 = 2m(m+m''\cos\theta'+m'\cos\theta''),\]
\NFolio{M}{64}and finally
\[\cos POM = \frac{m+m''\cos\theta'+m'\cos\theta''}{OP}.\]

For the cosines of the angles $M'OP$ and $M''OP$ we find in the same way
\[\frac{m'+m''\cos\theta+m\cos\theta''}{OP}\quad \text{and}\quad \frac{m''+m'\cos\theta+m\cos\theta'}{OP}.\]

So the problem is solved.

Problem. For arbitrary axes, find the condition for a line and a plane to be perpendicular.

From the origin, take $OP=1$ in some direction. Call $m$, $m'$, $m''$ the coordinates of the point $P$. The equations of any line parallel to $OP$ are of the form
\[\frac{x-a}{m} = \frac{y-b}{m'} = \frac{z-c}{m''}.\]

The quantities $m$, $m'$, $m''$ are linked by the relation
\[1 = m^2+m'^2+m''^2+2m'm''\cos\theta+2mm''\cos\theta'+2mm'\cos\theta''.\]

Likewise, let us find the equation of a plane perpendicular to $OP$.

It is obvious that if we call $x$, $y$, $z$ the coordinates of this plane and project these coordinates orthogonally onto $OP$, the sum of the projections must be constant. Now from the preceding problem we know the cosines of the angles that the line $OP$ makes with the axes. So the equation of the plane is
\[\begin{aligned} (m+m'\cos\theta''+m''\cos\theta')x&+(m'+m\cos\theta''+m''\cos\theta)y \\ &+(m''+m\cos\theta'+m'\cos\theta)z+p = 0.\end{aligned}\]
And it is remarkable that the left-hand side of this equation also gives the distance to the plane of any point whose coordinates are $x$, $y$, $z$. This is obvious, since the left-hand side is nothing other than the sum of the projections of the coordinates of a point onto the line $OP$, plus the distance from the plane to the origin.

With this settled, let the equation of a \Example{63}surface of the second degree referred to oblique axes be
\[\begin{aligned} Ax^2+A'y^2+A''z^2&+2Byz+2B'xz+2B''xy \\ &+2Cx+2C'y+2C''z+D = \varphi(x, y, z) = 0.\end{aligned}\]

\NFolio{M}{65}When we seek the equation of the plane that bisects all the chords parallel to a given line, we substitute, in the equation $\varphi(x, y, z)=0$, for $x$, $y$, $z$,
\[x+\rho m\quad y+\rho m'\quad z+\rho m'',\]
and the roots of the resulting equation in $\rho$ give the distances from the point $(x, y, z)$ to the two points where a chord parallel to the line $\frac{x}{m}=\frac{y}{m'}=\frac{z}{m''}$, drawn through the point $(x, y, z)$, cuts the surface of the second degree. Since these two distances must be equal and of opposite signs, we need only set the second term in the equation in $\rho$ to zero to get the equation of the \Example{46}diametral plane.

Now the equation in $\rho$, if we set
\[\begin{gathered} M = \varphi(m, m', m'') \\ \begin{aligned} MP = {}&(Am+B''m'+B'm'')x+(A'm'+B''m+Bm'')y \\ &+(A''m''+B'm+Bm')z+Cm+C'm'+C''m'',\end{aligned} \end{gathered}\]
has the form
\[\rho^2+2P\rho+Q = 0.\]

If we seek the equation of a \Example{47}principal plane, the plane represented by $P=0$ must also be perpendicular to the line $\frac{x}{m}=\frac{y}{m'}=\frac{z}{m''}$, and so its equation must have the form
\[\begin{aligned} (m+m'\cos\theta''+m''\cos\theta')x&+(m'+m\cos\theta''+m''\cos\theta)y \\ &+(m''+m\cos\theta'+m'\cos\theta)z+p = S = 0.\end{aligned}\]

The coefficients of $MP$ and those of $S$ must therefore be proportional, and we must have
\[\frac{MP}{S} = \text{const} = s.\]

The quantity $s$ is then such that
\[\begin{aligned} (A-s)m+(B''-s\cos\theta'')m'+(B'-s\cos\theta')m'' &= 0 \\ (A'-s)m'+(B''-s\cos\theta'')m+(B-s\cos\theta)m'' &= 0 \\ (A''-s)m''+(B'-s\cos\theta')m+(B-s\cos\theta)m' &= 0.\end{aligned}\]

\NFolio{M}{66}From this we deduce the equation in $s$,
\[\begin{aligned} 0 = {}&(A-s)(B-s\cos\theta)^2+(A'-s)(B'-s\cos\theta')^2+(A''-s)(B''-s\cos\theta'')^2 \\ &-(A-s)(A'-s)(A''-s)-2(B-s\cos\theta)(B'-s\cos\theta')(B''-s\cos\theta''),\end{aligned}\]
which is of the third degree because there are indeed three principal planes.

But the quantity $s$ and the equation that determines it have a very remarkable property that no one until now seems to have noticed.

Suppose we transform the coordinates by expressing the old coordinates of a point in terms of the new ones. If we substitute the values of $x$, $y$, $z$ in terms of $x'$, $y'$, $z'$ into the function $\varphi(x, y, z)$, we get a function $\varphi'(x', y', z')$ of a different form, such that substituting the old coordinates of a given point into the function $\varphi$ and the new ones into the function $\varphi'$ gives the same result in both cases.

With this settled, let us go back to the expression for $s$ again, $s=\frac{MP}{S}$. The quantity $M$ is the result of substituting the coordinates of the point taken on a fixed line at a distance $=1$ from the origin, that is, of a fixed point, into the equation of the surface, so it does not vary when we transform the coordinates.

The quantity $P$, which expresses half the sum of the distances from a point $(x, y, z)$ to the surface, measured along a fixed line, is also invariant under the transformation of coordinates. Finally, the quantity $S$, which expresses the distance from a point to a given plane, cannot vary either.

The quantity $s$ is therefore itself invariant for a given principal plane, and the equation giving its three values has invariant coefficients. Now, expanding it, we have
\[\begin{aligned} &(1-\cos^2\theta-\cos^2\theta'-\cos^2\theta''+2\cos\theta\cos\theta'\cos\theta'')s^3 \\ &-s^2[A\sin^2\theta+A'\sin^2\theta'+A''\sin^2\theta''+2B(\cos\theta'\cos\theta''-\cos\theta) \\ &\qquad+2B'(\cos\theta\cos\theta''-\cos\theta')+2B''(\cos\theta\cos\theta'-\cos\theta'')] \\ &+s(A'A''+AA''+AA'-2AB\cos\theta-2A'B'\cos\theta'-2A''B''\cos\theta''-B^2-B'^2-B''^2 \\ &\qquad+2B'B''\cos\theta+2BB''\cos\theta'+2BB'\cos\theta'') \\ &+AB^2+A'B'^2+A''B''^2-AA'A''-2BB'B'' = 0.\end{aligned}\]

Dividing all the coefficients by the first or the last, we \NFolio{M}{67}get three functions of the constants in the equation of the surface that are invariant under the transformation of coordinates. If we take $\cos\theta$, $\cos\theta'$ and $\cos\theta''$ to be zero, we have, for all systems of axes where this can be so, that is, for rectangular axes, the equations
\[\begin{aligned} &A+A'+A'' = \text{const} \\ &B^2+B'^2+B''^2-A'A''-AA''-AA' = \text{const} \\ &AB^2+A'B'^2+A''B''^2-AA'A''-2BB'B'' = \text{const}.\end{aligned}\]

Likewise, if we also set $B$, $B'$, $B''$ equal to zero in the equation in $s$, that is, if we suppose the surface is referred to \Example{6}conjugate diameters, then on dividing the whole equation by the last term we find for all such systems
\[\begin{gathered} \frac{1-\cos^2\theta-\cos^2\theta'-\cos^2\theta''+2\cos\theta\cos\theta'\cos\theta''}{AA'A''} = \text{const} \\ \frac{\sin^2\theta}{A'A''}+\frac{\sin^2\theta'}{AA''}+\frac{\sin^2\theta''}{AA'} = \text{const} \\ \frac{1}{A}+\frac{1}{A'}+\frac{1}{A''} = \text{const}.\end{gathered}\]

And since $\frac{1}{A}$, $\frac{1}{A'}$, $\frac{1}{A''}$ in this case give the squares of the diameters, we recover the known theorems.

\PaperStart{36}{1}{Table of contents (1908)}
\NFolio{M}{69}\TocHead{TABLE OF CONTENTS.}{Pages.}
\TocTitle{\textsc{Introduction.}}
\TocEntryM{13}{1}{Description of the manuscripts of Évariste Galois that have been printed, and of various fragments}{1}
\TocEntryM{14}{2}{The letter to Auguste Chevalier}{2}
\TocEntryM{15}{5}{The memoir on the conditions for solvability by radicals}{5}
\TocEntryM{16}{13}{The fragment “On primitive equations that are solvable by radicals”}{13}
\TocEntryM{17}{16}{The fragments A, B, C, D, E, F, G}{16}
\TocTitle{\textsc{Unpublished papers of Galois.}}
\TocEntryM{18}{21}{A. Preliminary discourse}{21}
\TocEntryM{19}{23}{B. Two memoirs on pure analysis, followed by a dissertation on the classification of problems, by Évariste Galois}{23}
\TocEntryM{20}{25}{C. Two memoirs on pure analysis, by E. Galois}{25}
\TocEntryM{21}{28}{D. Mathematical sciences. Discussions on the progress of pure analysis}{28}
\TocEntryM{22}{30}{E. It would be out of keeping}{30}
\TocEntryM{23}{31}{F. Here as in all the sciences}{31}
\TocEntryM{24}{32}{G. Sciences; Hierarchy; Schools}{32}
\TocTitle{\textsc{Unpublished mathematical writings of Galois.}}
\TocEntryM{25}{33}{Description of the unpublished mathematical writings of Galois}{33}
\TocEntryM{26}{39}{H. Permutations}{39}
\TocEntryM{27}{43}{I. A group is a system}{43}
\TocEntryM{28}{45}{J. Equations. We will therefore be content}{45}
\TocEntryM{29}{49}{K. So let $\varphi(H)$ be a certain function}{49}
\TocEntryM{30}{51}{L. Given an equation}{51}
\TocEntryM{31}{52}{M. Note}{52}
\TocEntryM{32}{53}{N. Addition to the memoir on the solution of equations}{53}
\TocEntryM{33}{55}{O. On the division of the elliptic functions}{55}
\TocEntryM{34}{60}{P. On the integration of linear equations}{60}
\TocEntryM{35}{63}{Q. Investigation of surfaces of the 2nd degree}{63}
\PrinterLine{38518}{Paris. --- Printing House of GAUTHIER-VILLARS,}{55, Quai des Grands-Augustins.}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{French–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{French–English glossary}
\noindent Each entry links to an example in both texts, on the page of the print that is given below the term; pages of the \emph{Manuscrits} have the year 1908. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term or explains the concept. Where that work has another word, the word stands in parentheses.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{French term}English equivalent\hfill
\makebox[.082\linewidth][r]{French}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.6pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{french}{\Go{fr-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{fr-example-#1}{\PageFor{fr-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent Print p.~#4\enspace\textcolor{Hairline}{/}\enspace #5\strut\par\endgroup
\vskip 3.6pt\Rule\end{minipage}\par\penalty0}

\TermRow{1}{adjoindre (une quantité à une équation)}{to adjoin (a quantity to an equation)}{35}{\Go{ref-2}{[2] Dickson 1903}, p.~62}
\TermRow{2}{adjonction}{adjunction, adjoining}{25}{\Go{ref-2}{[2] Dickson 1903}, p.~62}
\TermRow{3}{amplitude}{amplitude}{57 (1908)}{\Go{ref-8}{[8] Cayley}, p.~3}
\TermRow{4}{congruence irréductible}{irreducible congruence}{16}{\Go{ref-3}{[3] Dickson 1901}, p.~14}
\TermRow{5}{décomposition propre}{proper decomposition}{25}{\Go{ref-2}{[2] Dickson 1903}, p.~32 (\emph{self-conjugate subgroup}). The decomposition into the cosets of a normal subgroup}
\TermRow{6}{diamètres conjugués}{conjugate diameters}{67 (1908)}{\Go{ref-11}{[11] Salmon}, p.~54}
\TermRow{7}{diviseur (d'un groupe)}{divisor (of a group)}{56}{\Go{ref-2}{[2] Dickson 1903}, p.~17 (\emph{subgroup}). Galois's word for a subgroup}
\TermRow{8}{équation auxiliaire}{auxiliary equation}{35}{\Go{ref-1}{[1] Netto}, p.~272}
\TermRow{9}{équation binôme}{binomial equation}{48}{\Go{ref-2}{[2] Dickson 1903}, p.~31}
\TermRow{10}{équation intégrale}{integral equation}{61 (1908)}{\Go{ref-8}{[8] Cayley}, p.~29. The relation found by integrating a differential equation, not the integral equation of today}
\TermRow{11}{équation irréductible}{irreducible equation}{36}{\Go{ref-1}{[1] Netto}, p.~175}
\TermRow{12}{équation littérale}{literal equation}{46 (1908)}{our own rendering, since no established term was found. An equation with letters as coefficients, as against a numerical equation}
\TermRow{13}{équation modulaire}{modular equation}{27}{\Go{ref-8}{[8] Cayley}, p.~172}
\TermRow{14}{équation non primitive}{nonprimitive equation}{11}{\Go{ref-1}{[1] Netto}, p.~74 (\emph{non-primitive group}); \Go{ref-4}{[4] Burnside}, p.~171 (\emph{imprimitive group})}
\TermRow{15}{équation numérique}{numerical equation}{6}{\Go{ref-5}{[5] Burnside and Panton}, p.~197}
\TermRow{16}{équation primitive}{primitive equation}{11}{\Go{ref-1}{[1] Netto}, p.~295}
\TermRow{17}{fonction entière}{rational integral function}{17}{\Go{ref-1}{[1] Netto}, p.~5}
\TermRow{18}{fonction intégrale}{function defined by an integral}{25}{our own rendering, since no established term was found. The older English name, integral function, now means an entire function}
\TermRow{19}{fonction invariable (par les substitutions)}{function invariant (under the substitutions)}{22}{\Go{ref-2}{[2] Dickson 1903}, p.~11 (\emph{unaltered by})}
\TermRow{20}{fonction symétrique}{symmetric function}{38}{\Go{ref-5}{[5] Burnside and Panton}, p.~46}
\TermRow{21}{fraction continue périodique}{periodic continued fraction}{1}{\Go{ref-7}{[7] Chrystal}, p.~453 (\emph{recurring continued fraction})}
\TermRow{22}{groupe alterne}{alternating group}{39 (1908)}{\Go{ref-2}{[2] Dickson 1903}, p.~18}
\TermRow{23}{groupe conjugué}{conjugate group}{51}{\Go{ref-2}{[2] Dickson 1903}, p.~32 (\emph{conjugate subgroup})}
\TermRow{24}{groupe de l'équation}{group of the equation}{25}{\Go{ref-2}{[2] Dickson 1903}, p.~52}
\TermRow{25}{groupe indécomposable}{indecomposable group}{26}{\Go{ref-2}{[2] Dickson 1903}, p.~37 (\emph{simple group})}
\TermRow{26}{groupe irréductible}{irreducible group}{39 (1908)}{\Go{ref-1}{[1] Netto}, p.~70 (\emph{transitive group}). Galois's own word}
\TermRow{27}{groupe non primitif}{nonprimitive group}{43 (1908)}{\Go{ref-4}{[4] Burnside}, p.~171 (\emph{imprimitive group})}
\TermRow{28}{groupe partiel}{partial group}{43}{our own rendering, since no established term was found. One of the groups of permutations into which a group is divided}
\TermRow{29}{groupe réductible}{reducible group}{43 (1908)}{\Go{ref-1}{[1] Netto}, p.~70 (\emph{intransitive}). Galois's own word}
\TermRow{30}{groupe simple, groupe composé}{simple group, composite group}{vii}{\Go{ref-2}{[2] Dickson 1903}, p.~37}
\TermRow{31}{groupes semblables}{similar groups}{39 (1908)}{our own rendering, since no established term was found. Groups of permutations of which one becomes the other by a single substitution; today cosets}
\TermRow{32}{imaginaire (de la théorie des nombres)}{imaginary (in the theory of numbers)}{15}{\Go{ref-3}{[3] Dickson 1901}, p.~9 (\emph{mark of a field})}
\TermRow{33}{immédiatement périodique}{immediately periodic}{1}{\Go{ref-7}{[7] Chrystal}, p.~458 (\emph{pure recurring})}
\TermRow{34}{incommensurable}{incommensurable}{15}{\Go{ref-5}{[5] Burnside and Panton}, p.~198 (\emph{commensurable root}). Not rational}
\TermRow{35}{intégrale abélienne}{Abelian integral}{viii}{\Go{ref-9}{[9] Harkness and Morley}, p.~249}
\TermRow{36}{intégrale (fonction) de première espèce}{integral (function) of the first kind}{ix}{\Go{ref-10}{[10] Baker}, p.~16}
\TermRow{37}{intégrale (fonction) de troisième espèce}{integral (function) of the third kind}{ix}{\Go{ref-10}{[10] Baker}, p.~16; \Go{ref-8}{[8] Cayley}, p.~14}
\TermRow{38}{inversion du paramètre et de l'argument}{interchange of parameter and argument}{ix}{\Go{ref-10}{[10] Baker}, p.~17}
\TermRow{39}{lettres conjointes}{associated letters}{29}{\Go{ref-1}{[1] Netto}, p.~74 (\emph{system}); \Go{ref-4}{[4] Burnside}, p.~171 (\emph{imprimitive system}). The letters of one system of imprimitivity}
\TermRow{40}{module (d'une congruence)}{modulus (of a congruence)}{15}{\Go{ref-6}{[6] Mathews}, p.~7}
\TermRow{41}{module (d'une fonction elliptique)}{modulus (of an elliptic function)}{12}{\Go{ref-8}{[8] Cayley}, p.~3}
\TermRow{42}{ordre (d'une substitution)}{order (of a substitution)}{46}{\Go{ref-1}{[1] Netto}, p.~35. On pp. 55–61 the number of letters that the substitution moves, which can differ from the length of its period}
\TermRow{43}{période (d'une fraction continue)}{period (of a continued fraction)}{2}{\Go{ref-7}{[7] Chrystal}, p.~457 (\emph{cycle})}
\TermRow{44}{période (d'une intégrale)}{period (of an integral)}{viii}{\Go{ref-10}{[10] Baker}, p.~16}
\TermRow{45}{permutation}{permutation}{35}{\Go{ref-1}{[1] Netto}, p.~12}
\TermRow{46}{plan diamétral}{diametral plane}{65 (1908)}{\Go{ref-11}{[11] Salmon}, p.~53}
\TermRow{47}{plan principal}{principal plane}{65 (1908)}{\Go{ref-11}{[11] Salmon}, p.~55}
\TermRow{48}{racine de l'unité}{root of unity}{43}{\Go{ref-6}{[6] Mathews}, p.~184}
\TermRow{49}{racine primitive}{primitive root}{16}{\Go{ref-6}{[6] Mathews}, p.~20; \Go{ref-3}{[3] Dickson 1901}, p.~13}
\TermRow{50}{rationnellement connu}{rationally known}{12}{\Go{ref-2}{[2] Dickson 1903}, p.~44 (\emph{in the domain of rationality})}
\TermRow{51}{réduite}{reduced equation}{12}{\Go{ref-2}{[2] Dickson 1903}, p.~6 (\emph{resolvent})}
\TermRow{52}{résidu quadratique}{quadratic residue}{28}{\Go{ref-6}{[6] Mathews}, p.~32}
\TermRow{53}{résidus des puissances}{power residues}{16}{\Go{ref-6}{[6] Mathews}, p.~17 (\emph{residues of powers})}
\TermRow{54}{restes \emph{minima}}{least residues}{55 (1908)}{\Go{ref-6}{[6] Mathews}, p.~7}
\TermRow{55}{soluble, résoluble par radicaux}{solvable by radicals}{11}{\Go{ref-2}{[2] Dickson 1903}, p.~31}
\TermRow{56}{sous-groupe invariant}{invariant subgroup}{vii}{\Go{ref-2}{[2] Dickson 1903}, p.~32}
\TermRow{57}{substitution}{substitution}{35}{\Go{ref-2}{[2] Dickson 1903}, p.~10}
\TermRow{58}{substitution circulaire}{cyclic substitution}{46}{\Go{ref-2}{[2] Dickson 1903}, p.~13 (\emph{circular substitution})}
\TermRow{59}{substitution complète}{complete substitution}{39 (1908)}{our own rendering, since no established term was found. One cycle through all the letters}
\TermRow{60}{substitution linéaire}{linear substitution}{55}{\Go{ref-1}{[1] Netto}, p.~153}
\TermRow{61}{substitution paire}{even substitution}{40 (1908)}{\Go{ref-2}{[2] Dickson 1903}, p.~17}
\TermRow{62}{substitutions semblables}{similar substitutions}{60}{\Go{ref-1}{[1] Netto}, p.~49}
\TermRow{63}{surface du second degré}{surface of the second degree}{64 (1908)}{\Go{ref-11}{[11] Salmon}, p.~45}
\TermRow{64}{système conjugué}{conjugate system}{40 (1908)}{our own rendering, since no established term was found. Cauchy's expression for a group of substitutions}
\TermRow{65}{théorème d'addition}{addition theorem}{33 (1908)}{\Go{ref-9}{[9] Harkness and Morley}, p.~298}
\TermRow{66}{théorie de l'ambiguïté}{theory of ambiguity}{ix}{our own rendering, since no established term was found. Galois's own expression; he explains it no further than in this passage}
\TermRow{67}{transcendante de première espèce, de première classe}{transcendental function of the first kind, of the first class}{57 (1908)}{\Go{ref-8}{[8] Cayley}, p.~4 (\emph{elliptic integral of the first kind})}
\TermRow{68}{transformée}{transformed equation}{2}{\Go{ref-5}{[5] Burnside and Panton}, p.~61}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both books keep their notation in both languages. The entries below explain the signs that recur, that have several meanings, or that are now written in another way. The links on the right open the printed page on which the sign stands. Unless 1908 is added, a page number belongs to the \emph{Œuvres} of 1897.\par
\Subhead{Conventions of this edition}
\noindent Capital Latin letters stand upright in the formulas and small letters in italics, as in the print. Fractions within a line have the full size of the print. The numbers of the formulas stand on the left, as in the print. The notes are numbered through each text, in the print on each page; ``Note 1 on page 33'' (p.~51) is therefore the note to the title of the memoir. The titles of the papers follow the table of contents of the print. A small circle marks a \Go{misprints}{misprint of the original}.\par
\Subhead{Functions and operations}
\KSym{9}{\(Fx,\quad\mathrm fx,\quad\varphi x\)}{Functions of \(x\), written without parentheses: \(Fx\) is \(F(x)\), and \(\varphi\varphi a\) on p.~13 is \(\varphi(\varphi(a))\). On p.~9 the small f stands upright, elsewhere in italics.}
\KSym{15}{\(\varphi x.\psi x\)}{The low dot is a sign of multiplication, as in \(5.4.3\) (p.~26) and \(1.2.3\ldots(n-2)\) (p.~49), today \((n-2)!\). On p.~5 the colon in \(x=-1:\ldots\) is a sign of division.}
\KSym{2}{\(a+\Kf{b,c}{x}{}\)}{A continued fraction in steps, today \(a+\dfrac{1}{b+\dfrac{1}{c+\dfrac1x}}\). Dots at the end: the period goes on.}
\KSym{14}{\(X',\quad Y',\quad F'x\)}{Derivatives of \(X\), \(Y\) and \(Fx\) (the last on p.~21). On p.~10, \(d.\bigl(\frac{dx}{ds}\bigr)\) is the differential of \(\frac{dx}{ds}\). In the memoir the accents only tell quantities apart, for example the roots \(V,V',V'',\ldots,V^{(n-1)}\) of one equation (p.~39).}
\Subhead{Theory of numbers}
\KSym{15}{\(Fx=0\)}{Galois writes congruences with the sign of equality, where Gauss has \(\equiv\). They are to be taken for the prime modulus \(p\). Where the modulus is named, the print has (mod.~\(p\)) on pp.~11, 12 and 17 and (mod \(p\)) elsewhere.}
\KSym{15}{\(i\)}{A root of an irreducible congruence of degree \(\nu\), not \(\sqrt{-1}\). The \(p^\nu\) expressions \(a+a_1i+a_2i^2+\ldots+a_{\nu-1}i^{\nu-1}\) form what is now called the finite field, or Galois field, with \(p^\nu\) elements.}
\Subhead{Permutations and groups}
\KSym{38}{\(\begin{array}{@{}l@{}}abcd\ldots k\\ bcd\ldots ka\end{array}\)}{Each line is a permutation, that is an arrangement, of the roots. The lines together make up the group. Its substitutions lead from one line to another.}
\KSym{22}{\([x_k,\ x_{(ak+b)^{p^r}}]\)}{A substitution. The roots are numbered by an index \(k\), and for every \(k\) the second letter takes the place of the first. The print also has \((x_k,x_{ak+b})\) (p.~23), \(x_k,\ x_{ak+b}\) (p.~47), a vertical stroke between the letters (p.~27) and, with the indices alone, \((k,\ mk+n)\) (p.~59).}
\KSym{26}{\(G=H+HS+HS'+\ldots\)}{The group \(G\) is divided into \(H\) and the sets that arise from \(H\) by the substitutions \(S\), \(S'\), \ldots; the plus sign joins the sets. \(G=H+TH+T'H+\ldots\) is the division with the factors in the other order. When the two coincide, the decomposition is proper; \(H\) is then what is now called a normal subgroup.}
\KSym{28}{\(x_{\frac{ak+b}{ck+d}},\quad\infty\)}{The index takes the values \(\infty,0,1,2,\ldots,p-1\), and the substitutions are the fractional linear ones. In \(b_{\frac10}\) (p.~59) the index \(\frac10\) is again \(\infty\).}
\KSym{39}{\(\varphi V,\ \varphi_1V,\ \ldots,\ \varphi_{m-1}V\)}{The \(m\) roots of the given equation, as rational functions of \(V\). \(V\) is a function of the roots that takes a different value for each of their permutations. \((V)\), \((V')\), \ldots{} are names of the permutations.}
\KSym{44}{\(\theta,\ \theta_1,\ \ldots,\ \theta_{p-1};\quad\alpha\)}{A function of the roots and what becomes of it when one substitution is applied again and again. With \(\alpha\), a \(p\)th root of unity, \(\theta+\alpha\theta_1+\ldots+\alpha^{p-1}\theta_{p-1}\) is now called a Lagrange resolvent.}
\KSym{53}{\(a_{m,n,0},\quad a_{k_1,k_2}\)}{Letters with several indices. In the edition of 1846, which follows the manuscript in this, points separate the indices, and the numbers of the \(k\) stand below them. The print of 1897 has commas.}
\Subhead{Integrals and elliptic functions}
\KSym{12}{\(k\)}{The modulus of an elliptic function. Elsewhere \(k\) is an intermediate value (p.~9), a number (p.~14) or an index of the roots (p.~21).}
\KSym{30}{\(\Pi(x,a),\quad\Pi(a),\quad\psi\)}{An integral of the third kind with the argument \(x\) and the parameter \(a\). \(\Pi(a)\) and \(\psi\) are the periods of \(\Pi(x,a)\) and of \(\psi x\). In \(\int\Phi(x,X)\,dx\) (p.~31), \(X\) is an irrational, that is algebraic, function of \(x\).}
\KSym{30}{\(FE'+EF'-FF'=\dfrac{\pi}{2}\)}{Legendre's relation between the complete elliptic integrals of the first and second kinds, \(F\) and \(E\), and those for the complementary modulus, \(F'\) and \(E'\). According to Jules Tannery (\emph{Manuscrits de Évariste Galois}, 1908, p.~5), Galois himself wrote \(E'F''-E''F'=\dfrac{\pi}{2}\sqrt{-1}\).}
\Subhead{The Manuscrits of 1908}
\KSymM{46}{\([\ \ ],\quad\text{(\emph{illis.})},\quad(?),\quad\ldots\ldots\)}{Tannery's signs. In square brackets stands what he supplies where a sheet is torn or a word is missing, and his own headings. \emph{illis.} means illegible; a question mark follows a doubtful reading. The drafts of letters on pp.~3 and~4 are set line by line, with the gaps that Galois left.}
\KSymM{32}{\(7^{\text{bre}},\quad \text{X}^{\text{bre}},\quad \text{j}^{\text{er}}\)}{Old abbreviations for the months \emph{septembre}, \emph{décembre} and \emph{janvier}. The translation writes the months out. The year in the draft on p.~3, ``14 mai 83'', is 1832.}
\KSymM{14}{\((\text{mod}\ Fp),\quad\equiv\)}{In the manuscripts Galois also writes congruences with the sign of Gauss. On p.~14 the congruence is taken for the modulus \(Fp\), the value of a polynomial.}
\KSymM{14}{\(a_{\substack{k\\1}.\substack{k\\2}}\)}{Galois sets the number of an index below it, as Liouville did in 1846. The volume of 1897 has \(a_{k_1,k_2}\).}
\KSymM{43}{\(GS,\quad HS,\quad HS^2\)}{The set of the permutations that arise when the substitution \(S\) is applied to the whole group \(G\) or \(H\). Galois calls it a group \emph{similar} to the first; it is now called a coset. \(\varphi(H)\) on pp.~49 and~51 is a function of the roots that keeps its value under the substitutions of \(H\), and \(\varphi(HS)\) is what it becomes under \(S\).}
\KSymM{44}{\(S'=T^{-1}ST\)}{Products of substitutions are read from left to right, and \(T^{-1}\) is the inverse substitution. \(S'\) is what is now called the conjugate of \(S\) by \(T\). \((k,\varphi k)\) puts the letter with the index \(\varphi k\) in the place of the letter with the index \(k\).}
\KSymM{57}{\((x,y),\quad(x)^k,\quad(p)^k\)}{If \(x\) and \(y\) are the sines of the amplitudes of two elliptic functions of the first kind, today \(x=\operatorname{sn}u\) and \(y=\operatorname{sn}v\), then \((x,y)\) is \(\operatorname{sn}(u+v)\) and \((x)^k\) is \(\operatorname{sn}(ku)\). It is no power. \((x)^m=0\) on p.~58 is therefore the equation of the division of the periods.}
\KSymM{58}{\(x_{k.l},\quad x_{2a+b.2c+d}\)}{A double index: a point separates the two parts, and \(2a+b\) is the first index, \(2c+d\) the second. In \(x_{00}\) and \(x_{0.0}\) both are zero.}
\KSymM{58}{\(\Delta\varphi\)}{Legendre's sign for \(\sqrt{1-k^2\sin^2\varphi}\), where \(k\) is the modulus of the elliptic function.}
\KSymM{61}{\(D,\quad D_n,\ \ldots,\ D_1\)}{The common denominator of the solutions of the linear equations (1), and what becomes of it when one row of derivatives is replaced by the next. \(D\) is, but for its sign, the determinant now called the Wronskian, and \(D=e^{-\int P\,dx}\) holds up to a constant factor.}
\KSymM{34}{\([m,n],\quad\Gamma m,\quad\varphi(n)\)}{In Tannery's note: Euler's first integral, today \(\mathrm B(m,n)\), the function \(\Gamma(m)\), and the derivative of \(\log\Gamma(n)\).}
\KSymM{63}{\(\overline{PM}^2,\quad m,\ m',\ m'',\quad\theta,\ \theta',\ \theta''\)}{The square of the length \(PM\). \(m,m',m''\) are the edges of a parallelepiped, from p.~64 on the coordinates of a point; \(\theta\) is the angle of the second and third axes, \(\theta'\) of the first and third, \(\theta''\) of the first and second.}
\KSymM{66}{\(s,\quad\text{const}\)}{\(s\) is a root of the equation that is now called the characteristic equation of the surface for oblique axes. Its three roots belong to the three principal planes. ``const'' means: the same for all systems of coordinates that are allowed.}

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The French text of both books follows the print, misprints included. A small circle in the text marks a misprint and leads to this list. ``1846'' is the first edition, by Joseph Liouville, in volume XI of the \emph{Journal de Mathématiques pures et appliquées}, of which this volume is a reprint. ``1829'' is the first printing of the paper on continued fractions, in volume XIX of the \emph{Annales de Mathématiques}. Jules Tannery compared the posthumous works with the manuscripts in \emph{Manuscrits de Évariste Galois} (Paris, 1908) and notes six of the misprints below. The translation gives the right reading.\par\medskip
\Subhead{Œuvres mathématiques, 1897}
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.075\linewidth][l]{Page}\makebox[.30\linewidth][l]{Print}\makebox[.31\linewidth][l]{Read}\hfill\makebox[.30\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{dev}{vi}{\emph{déveveloppent}}{\emph{développent}}{}
\Mis{par3}{3}{\(-b+\dfrac{1}{c+\ldots}\); so too with \(-c\) and \(-d\)}{\(-\Bigl(b+\dfrac{1}{c+\ldots}\Bigr)\)}{In 1829 and in 1846 a parenthesis opens after the minus sign, without being closed. The print of 1897 left it out, and so the signs became wrong.}
\Mis{par4}{4}{\(x=-d+\dfrac{1}{c+\ldots}\)}{\(x=-\Bigl(d+\dfrac{1}{c+\ldots}\Bigr)\)}{The same.}
\Mis{ap}{6}{\(x=a+\dfrac{1}{-\frac1B}=a-B\); \emph{or} \(a-B\)}{\(p\) for \(a\), three times}{The same in 1829 and 1846.}
\Mis{moins1}{6}{\emph{compris entre} \(0\) \emph{et} \(1\)}{\emph{entre} \(0\) \emph{et} \(-1\)}{The same in 1846, but right in 1829.}
\Mis{x3}{8}{second value of \(x\): \(3-\dfrac{1}{1+\ldots}\)}{\(3-\Bigl(1+\dfrac{1}{2+\ldots}\Bigr)\)}{The same in 1829 and 1846. The last expansion on the page is right.}
\Mis{psi13}{13}{\(\psi x=\sqrt[n]{\tfrac{X}{(x^n/Y)}}\)}{\(\psi x=\sqrt[n]{\tfrac{Y}{(X/x^n)}}\)}{The same in 1846. Only so is \(\psi x<x\) when \(\varphi x>x\).}
\Mis{b1}{22}{\([a(k+b^1)]^{p^r}\)}{\([a(k+b')]^{p^r}\)}{The same in 1846.}
\Mis{quelle}{28}{\emph{de quelle manière que l'on transforme}}{\emph{de quelque manière que}}{Right in 1846.}
\Mis{p29five}{29}{\(\infty,\ 1,\ 3,\ 5,\ 5,\ 9\)}{\(\infty,\ 1,\ 3,\ 4,\ 5,\ 9\)}{Right in 1846.}
\Mis{p29eq}{29}{\emph{cette équation n'est pas possible}}{\emph{cette réduction n'est pas possible}}{Right in 1846.}
\Mis{p34two}{34}{\emph{en fonction rationnelle des coefficients de la proposée.}}{\emph{\ldots{} de la proposée, en général par quantité rationnelle, une quantité qui s'exprime en fonction rationnelle des coefficients de la proposée.}}{Left out, right in 1846: ``and in general by a rational quantity a quantity expressed as a rational function of the coefficients of the given equation.''}
\Mis{dot35}{35}{\(\dfrac{x^n-1}{x-1}=0.\)}{\(=0,\)}{A comma in 1846.}
\Mis{theta}{44}{\(\theta_p=\theta_1,\ \theta_{p+1}=\theta_1\)}{\(\theta_p=\theta,\ \theta_{p+1}=\theta_1\)}{The same in 1846.}
\Mis{a00}{52}{\(a_0,\ a_{0,1},\ a_{0,2}\)}{\(a_{0,0},\ a_{0,1},\ a_{0,2}\)}{In 1846 only the point after the first index is left.}
\Mis{k133}{53}{\(a_{k_1,k_3,k_3,\ldots,k_\mu}\)}{\(a_{k_1,k_2,k_3,\ldots,k_\mu}\)}{Right in 1846.}
\Mis{psi}{53}{\(\psi(k)_2\)}{\(\psi(k_2)\)}{Right in 1846.}
\Mis{nk}{54}{\(a_{mk_1+nk_2}\)}{\(a_{mk_1+n,\,k_2}\)}{Right in 1846.}
\Mis{vertic}{54}{\emph{Il en sera de même pour les lignes qui}}{\emph{pour les lignes verticales qui}}{Right in 1846.}
\Mis{k23}{54}{\((a_{k_2,k_3},\ \ldots)\)}{\((a_{k_1,k_2},\ \ldots)\)}{Right in 1846.}
\Mis{nkA}{55}{\(a_{m_1k_1+n_1k+\alpha_1m_2k_1+n_2k_2+\alpha_2}\)}{\(a_{m_1k_1+n_1k_2+\alpha_1,\,m_2k_1+n_2k_2+\alpha_2}\)}{According to Tannery the manuscript and the edition of 1846 have \(n_2k_1\) for \(n_2k_2\).}
\Mis{p55m}{55}{\emph{où les substitutions seraient toutes} \(m\) \emph{de l'ordre} \(p^2\)}{\emph{toutes de l'ordre} \(p^2\)?}{The same in 1846. The letter \(m\) has no sense here.}
\Mis{p57p}{57}{\emph{en substituant} \(p\) \emph{à l'indice} \(k_2\)}{?}{The same in 1846. The substitutions that follow leave \(k_2\) unchanged.}
\Mis{p59m}{59}{\((rk+s)k-m(mk+n)=0\)}{\((rk+s)k-(mk+n)=0\)}{The same in 1846.}
\Mis{intro1}{63}{\emph{Introduction}: page 1}{page v}{}
\par\addvspace{18pt}\Subhead{Manuscrits, 1908}
\noindent Tannery printed the manuscripts as he found them, with the spelling of Galois and with his missing accents and full stops (\emph{tems}, \emph{celà}, \emph{prennons}, \emph{coëfficients}). These are no misprints and are not listed. The list has the places where a word or a sign is wrong or missing, whether by the hand of Galois or by the printer; where the print has a question mark in the third column, the right reading is not certain, and the translation keeps the printed form.\par\smallskip

\MisM{m11}{11}{\(f_2x_{m-2}\), last line of the table}{\(f_2x_{m-1}\)}{}
\MisM{m14a}{14}{\(v\) \emph{étant premier}}{\(\nu\)}{An italic \emph{v} in both printings.}
\MisM{m14b}{14}{\(\ldots(p^\nu-p^{\nu-1})=v\)}{\(=\nu\)}{The same.}
\MisM{m15}{15}{\emph{et non} \(a_{k_1,k_1,\ldots,k_\mu}\)}{\(a_{k_1,k_3,k_3,\ldots,k_\mu}\)}{So the volume of 1897 has it on p.~53.}
\MisM{m22}{22}{\emph{ont est conduit}}{\emph{on est conduit}}{}
\MisM{m29a}{29}{\emph{après explorations}»}{\emph{après} «\emph{explorations}»}{}
\MisM{m29b}{29}{\emph{qu'il y sont tombés}}{\emph{qu'ils y sont tombés}}{}
\MisM{m35a}{35}{\(30\times15\)}{\(31\times20\)?}{This is the size given for the letter to Chevalier on p.~2.}
\MisM{m35}{35}{\emph{dont les différentielles est algébrique}}{\emph{dont la différentielle est algébrique}}{}
\MisM{m45}{45}{\emph{valeur numériques}}{\emph{valeur numérique}}{}
\MisM{m46}{46}{\emph{une fonction de plusieurs lettres invariables}}{\emph{invariable}}{}
\MisM{m48}{48}{\emph{que l'obtient}}{\emph{que l'on obtient}}{}
\MisM{m51}{51}{\emph{du groupe} \(H\) \emph{par aucune autre}}{\emph{et par aucune autre}}{}
\MisM{m53}{53}{\(\equiv p^kr\)}{\(\equiv pr\)?}{The next congruence has \(pr\).}
\MisM{m54}{54}{\(\nu=1\)}{\(r=1\)?}{The lines before give \(r=1\).}
\MisM{m57}{57}{\emph{qui ont pour sinus, d'après}}{\emph{qui ont pour sinus} \(x\) \emph{et} \(y\), \emph{d'après}}{}
\MisM{m60}{60}{\emph{déterminés}}{\emph{déterminées}}{}
\MisM{m61}{61}{\(D_1\) \emph{étant ce que devient} \(D\)}{\(D_n\)}{\(D_1\) comes at the end of the sentence.}
\MisM{m65a}{65}{\emph{on substitue l'équation}}{\emph{on substitue dans l'équation}}{}
\MisM{m65b}{65}{\((m''+m\cos\theta'+m''\cos\theta)z\)}{\((m''+m\cos\theta'+m'\cos\theta)z\)}{Right on p.~64.}
\MisM{m65c}{65}{\emph{La quantité étant telle}}{\emph{La quantité} \(s\) \emph{étant telle}}{}
\MisM{m66a}{66}{\emph{telle que dans la fonction}}{\emph{telle que si dans la fonction}}{}
\MisM{m66b}{66}{\emph{ne variera quand on}}{\emph{ne variera pas quand on}}{}
\MisM{m67a}{67}{\(-A'A''-AA''AA'\)}{\(-A'A''-AA''-AA'\)}{}
\MisM{m67b}{67}{third term \(\dfrac{\sin^2\theta}{AA'}\)}{\(\dfrac{\sin^2\theta''}{AA'}\)}{}
\clearpage\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, revised by the author and translated by F.~N. Cole. Ann Arbor, 1892.\enspace\href{https://archive.org/details/theoryofsubstitu00nett}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8}, \Go{g-11}{11}, \Go{g-14}{14}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-26}{26}, \Go{g-29}{29}, \Go{g-39}{39}, \Go{g-42}{42}, \Go{g-45}{45}, \Go{g-60}{60}, \Go{g-62}{62}}
\GRef{2}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations}. New York: John Wiley and Sons, 1903.\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-5}{5}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-19}{19}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-30}{30}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-61}{61}}
\GRef{3}{Leonard Eugene Dickson, \emph{Linear Groups, with an Exposition of the Galois Field Theory}. Leipzig: B.~G. Teubner, 1901.\enspace\href{https://archive.org/details/lineargroupswith00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4}, \Go{g-32}{32}, \Go{g-49}{49}}
\GRef{4}{William Burnside, \emph{Theory of Groups of Finite Order}. Cambridge: at the University Press, 1897.\enspace\href{https://archive.org/details/cu31924086163726}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}, \Go{g-27}{27}, \Go{g-39}{39}}
\GRef{5}{William Snow Burnside and Arthur William Panton, \emph{The Theory of Equations}, second edition. Dublin: Hodges, Figgis, and Co., 1886.\enspace\href{https://archive.org/details/theoryofequat2ed00burnuoft}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15}, \Go{g-20}{20}, \Go{g-34}{34}, \Go{g-68}{68}}
\GRef{6}{George Ballard Mathews, \emph{Theory of Numbers}, Part~I. Cambridge: Deighton, Bell and Co., 1892.\enspace\href{https://archive.org/details/theoryofnumbersp01math}{\sffamily\footnotesize [Online]}}{\Go{g-40}{40}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-54}{54}}
\GRef{7}{George Chrystal, \emph{Algebra, an Elementary Text-Book}, Part~II, second edition. London: Adam and Charles Black, 1906.\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-21}{21}, \Go{g-33}{33}, \Go{g-43}{43}}
\GRef{8}{Arthur Cayley, \emph{An Elementary Treatise on Elliptic Functions}, second edition. London: George Bell and Sons, 1895.\enspace\href{https://archive.org/details/anelementarytre00caylgoog}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-10}{10}, \Go{g-13}{13}, \Go{g-37}{37}, \Go{g-41}{41}, \Go{g-67}{67}}
\GRef{9}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York and London: Macmillan, 1893.\enspace\href{https://archive.org/details/treatiseontheory00harkrich}{\sffamily\footnotesize [Online]}}{\Go{g-35}{35}, \Go{g-65}{65}}
\GRef{10}{Henry Frederick Baker, \emph{Abel's Theorem and the Allied Theory, Including the Theory of the Theta Functions}. Cambridge: at the University Press, 1897.}{\Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-44}{44}}
\GRef{11}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition. Dublin: Hodges, Figgis, and Co., 1882.\enspace\href{https://archive.org/details/treatiseonanalyt00salmuoft}{\sffamily\footnotesize [Online]}}{\Go{g-6}{6}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-63}{63}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains two books. The first is \emph{Œuvres mathématiques d'Évariste Galois}, published in Paris by Gauthier-Villars in 1897 under the auspices of the Société mathématique de France: the title pages, the portrait, Émile Picard's introduction, the papers that Galois published, his letter to Auguste Chevalier, the memoir on the solvability of equations by radicals, the fragment on primitive equations and the table of contents. It reprints the edition that Joseph Liouville gave in 1846 in volume XI of the \emph{Journal de Mathématiques pures et appliquées}, pp.~381--444. The second is \emph{Manuscrits de Évariste Galois}, published by Jules Tannery with the same house in 1908, whole as well: a reprint of his articles in the \emph{Bulletin des Sciences mathématiques}, second series, volume XXX (1906), pp.~226--248 and 255--263, and volume XXXI (1907), pp.~275--308. Tannery describes the manuscripts, corrects the volume of 1897 from them and publishes further papers that Galois left. The two books belong together, and Tannery's references lead to the pages of the first.\par\smallskip
\noindent Not included is what was first printed later, above all the sheets of calculations and the first part of the preface written in prison, of which Tannery gives the end, a little less than half. They are in \emph{Écrits et mémoires mathématiques d'Évariste Galois}, edited by Robert Bourgne and Jean-Pierre Azra (Paris, 1962).\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each part in both languages. The letters at the head of a page open the same part in the other language. The tables of contents of the print, for 1897 in \Go{fr-11}{French} and \Go{en-11}{English} and for 1908 in \Go{fr-36}{French} and \Go{en-36}{English}, lead to the parts and to the pages of the print. The numbers in the outer margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par

\Subhead{The printed text}
\noindent The French text is an AI transcription. That of 1897 was read whole against the print, page by page, on scans of two copies, and compared by program with the edition of 1846 and with the transcription of Project Gutenberg. That of 1908 rests on two whole readings, one of the articles in the \emph{Bulletin} and one of the book, made independently of each other. They were compared by program, sign by sign, and every difference was decided on the photographs of both printings. The text is that of the book, which changed the articles in eighteen places, mostly references to pages and single words. Misprints are kept in the French and \Go{misprints}{listed}. The notes of Galois, of Liouville (J.~Liouville) and of Auguste Chevalier (A.~Ch.) are those of the print; the notes to the manuscripts are by Tannery unless they are signed. Accents, spelling and brackets in the pieces of 1908 are those of the print.\par\smallskip
\noindent The English text is an AI translation. It is meant to let the reader hear the author: Galois is brief, impatient and proud, Tannery courteous and exact, and the English tries to keep them apart. The displayed formulas were carried over from the French by a program, and those within the lines were compared with it by a program. Two readers then compared the whole translation with the French, paragraph by paragraph, and it was read through once more from beginning to end. The \Go{glossary}{glossary} names works in English for the terms.\par\smallskip
\noindent The portrait is the photogravure by Dujardin, printed by Wittmann, that stands before the title page of the volume of 1897, taken from the scan of the copy in Warsaw. The publisher's device on the title pages, a monogram in a wreath with the motto \emph{Aei ho theos geōmetrei} (``God always does geometry''), is not reproduced.\par

\Subhead{Earlier translations into English}
\noindent Most of this has been put into English before. The present translation was made without these.\par\smallskip
\begingroup\small\raggedright
\noindent\hangindent=1.2em Louis Weisner, \emph{Galois on groups and equations and Abelian integrals}, in D.~E.~Smith, \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), p.~278: the \Go{en-8}{letter to Auguste Chevalier}.\par
\noindent\hangindent=1.2em Harold M. Edwards, \emph{Galois Theory} (New York: Springer, 1984): the \Go{en-9}{memoir} on the conditions for solvability by radicals.\par
\noindent\hangindent=1.2em Peter M. Neumann, \emph{The Mathematical Writings of Évariste Galois} (Zürich: European Mathematical Society, 2011): all the published papers, the letter, both memoirs and the minor manuscripts, newly transcribed from the manuscripts, with an English translation and notes.\par
\noindent\hangindent=1.2em MacTutor History of Mathematics Archive, University of St Andrews: the whole of the \href{https://mathshistory.st-andrews.ac.uk/Extras/Galois_Sainte_Pelagie_preface}{preface} written in prison, of which \Go{en-20}{piece C} is the end.\par
\endgroup

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent \emph{1897, French.} OpenAI Codex at reasoning effort ultra transcribed the text in August 2026. It took over much of the \LaTeX{} of the Project Gutenberg edition of 2012 (\href{https://www.gutenberg.org/ebooks/40213}{eBook 40213}), which was produced by Andrew D. Hwang, K.~F. Greiner, Paul Murray and the Online Distributed Proofreading Team. This holds above all for the paper on continued fractions and the last fragment. On 22~December 2026 Claude Opus 5.6 at effort max compared the whole text with the print and corrected it.\par\smallskip
\noindent \emph{1908, French.} On 23~December 2026 Claude Opus 5.6 at effort low read the articles in the \emph{Bulletin} and Claude Sonnet 5.6 at effort low read the book. Claude Opus 5.6 at effort max compared the two readings, decided every difference and set the text.\par\smallskip
\noindent \emph{English.} OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated both books on 23~December 2026. For the volume of 1897 this replaces a translation that GPT-5.6 Sol at reasoning effort ultra made in August 2026; the titles of the papers were kept from it. Claude Opus 5.6 at effort max translated the title pages and the table of contents of 1908. Two runs of Claude Opus 5.6 at effort high compared the translation with the French; Claude Opus 5.6 at effort max read it through, decided on the corrections and made them.\par\smallskip
\noindent Claude Opus 5.6 at effort max compiled the glossary, the notation guide and the lists of misprints, and set the reader.\par\smallskip
\noindent \emph{Scans.} For 1897, a copy digitized by Google, in the \href{https://archive.org/details/uvresmathmatiqu00frangoog}{Internet Archive}, and the copy of the Institute of Mathematics of the Polish Academy of Sciences in Warsaw, from the \href{https://rcin.org.pl}{Digital Repository of Scientific Institutes} (RCIN). For 1908, the copy of the University of Michigan (\href{https://archive.org/details/aan9280.0001.001.umich.edu}{Internet Archive}), and for the \emph{Bulletin} the volumes digitized with funding from the University of Ottawa (\href{https://archive.org/details/s2bulletindessci30fran}{XXX}, \href{https://archive.org/details/s2bulletindessci31fran}{XXXI}). The first printing of the paper on continued fractions (1829) is at \href{http://www.numdam.org/item/AMPA_1828-1829__19__294_0/}{Numdam}.\par\smallskip
\noindent Editable sources and earlier versions are in the repositories of the \href{https://github.com/KokunoYumeto/evariste-galois-fr}{French} and the \href{https://github.com/KokunoYumeto/evariste-galois-en}{English} text. Évariste Galois died in 1832, Auguste Chevalier in 1868, Joseph Liouville in 1882, Jules Tannery in 1910 and Émile Picard in 1941. The two volumes, with the portrait, appeared in 1897 and 1908. They are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}